\documentclass[11pt,leqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.5in,textheight=9.05in,centering,headheight=13pt,headsep=13pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{rgb}{0.01,0.07,0.45}
\definecolor{magenta}{rgb}{1,0,1}
\usepackage[colorlinks=true,linktoc=page,linkcolor=red,citecolor=magenta,urlcolor=navy,bookmarksnumbered=true,bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\let\originaleqref\eqref
\renewcommand*{\eqref}[1]{\begingroup\hypersetup{linkcolor=blue}\color{blue}\originaleqref{#1}\endgroup}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\cH}{\mathcal H}
\newcommand{\bZ}{\boldsymbol{Z}}
\newcommand{\g}{\mathsf{g}}
\newcommand{\Force}{\mathsf{K}}

\newcommand{\sweak}{\overset{*}{\rightharpoonup}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\TT}{\mathbb T}

\newcommand{\Z}{\mathbb Z}

\newcommand{\D}{\mathbb D}
\newcommand{\U}{\mathsf U_N}
\newcommand{\Proj}{\mathsf P_t}

\newcommand{\M}{\mathsf M}
\newcommand{\rdim}{\mathsf{d}}
\newcommand{\rs}{\mathsf{s}}
\newcommand{\nn}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\Pe}{\mathbb P_t}
\newcommand{\A}{\mathcal A}

\newcommand{\cV}{\mathsf V_N}
\newcommand{\Kp}{K^{\natural}}
\newcommand{\Lp}{L^{\natural}}

\title[Propagation of chaos for kinetic Riesz systems]{On the propagation of chaos\\ for kinetic Riesz systems}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\address{Matthew Rosenzweig, Carnegie Mellon University, Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\thanks{M.R. is supported in part by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349.}
\hypersetup{pdfauthor={Matthew Rosenzweig},pdftitle={On the propagation of chaos for kinetic Riesz systems},pdfsubject={Mean-field limits, correlations and fluctuations}}
\begin{document}
\begin{abstract}
We study the effect of initial correlations on the mean-field limit of Newtonian particles with Riesz interactions. For i.i.d.\ data we prove propagation of chaos and identify the fluctuations in a range of exponents including $0\le \rs\le 0.902$ in dimension three. The convergence result extends to symmetric laws contiguous to the product. For more singular interactions we construct correlated data for which there is propagation of chaos. In particular, for the repulsive Coulomb interaction in dimensions three and four, we exhibit two chaotic sequences with the same prescribed first marginal, convergence of the energy and vanishing relative entropy of every fixed marginal. One sequence propagates chaos. For the other, a function of the position of a single particle at time one distinguishes its evolution from that of the Vlasov equation. A mixture of the two fails to be chaotic at time one.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:problem}

\subsection{The problem}
Consider $N$ particles moving in $\R^\rdim$ according to Newton's second law, with positions $x_1,\ldots,x_N$ and velocities $v_1,\ldots,v_N$. We are interested in the extent to which the correlations between the particles at time zero affect their macroscopic evolution. More precisely, let $\rdim\ge1$ and $0\le \rs<\rdim$, and define the Riesz potential $\g_\rs$ and associated force $\Force_\rs$ by
\begin{equation}\label{eq:potential}
 \g_\rs(x)=\begin{cases}|x|^{-\rs}/\rs &\rs>0,\\-\log |x| &\rs=0,\end{cases}
 \qquad \Force_\rs(x)=-\nabla\g_\rs(x)=\frac{x}{|x|^{\rs+2}} .
\end{equation}
We consider the system of ordinary differential equations
\begin{equation}\label{eq:ode}
 \dot x_i=v_i,\qquad \dot v_i=\frac1N\sum_{j\ne i}\Force_\rs(x_i-x_j),
 \qquad 1\le i\le N ,
\end{equation}
and the Vlasov equation
\begin{equation}\label{eq:vp}
 \partial_t f+v\cdot\nabla_x f+F\cdot\nabla_v f=0,\qquad
 \rho=\int f\dd v,\qquad F=-\g_\rs*\nabla\rho,\qquad f|_{t=0}=f_0 .
\end{equation}
For $\rs<\rdim-1$ the force in~\eqref{eq:vp} is given by $\Force_\rs*\rho$. For $\rdim-1\le \rs<\rdim$ we understand it as in~\eqref{eq:vp}, putting the derivative on the density. In this latter range we only consider smooth, rapidly decreasing solutions. We call $\rs=\rdim-2$ the Coulomb case. We write $Z_i=(x_i,v_i)$, $\bZ=(Z_1,\ldots,Z_N)$ and set
\begin{align}
 H_N(\bZ)&=\frac1{2N}\sum_i|v_i|^2+\frac1{N^2}\sum_{i<j}\g_\rs(x_i-x_j),
 \notag\\
 H(f)&=\frac12\int |v|^2 f\dd x\dd v
       +\frac12\iint\g_\rs(x-y)\rho(x)\rho(y)\dd x\dd y .
\end{align}
The first energy is conserved by the particle flow, which is global
and preserves volume off the initial diagonals. Indeed for $\rs>0$ the
two positive terms bound speeds and keep positions apart for each
fixed $N$. For $\rs=0$ write $I=N^{-1}\sum_i|x_i|^2$. The negative
part of the interaction energy is bounded by $C(1+I)$. Thus
$|I'|\le C(1+I+|H_N|)$ and the same conclusion follows on every
bounded interval. Volume preservation follows from zero divergence.
For smooth rapidly decreasing solutions the second energy is conserved
as well. The continuity equation and integration by parts give opposite
derivatives for its two terms, using local integrability of $\g_\rs$.

Here and below we identify a density with the measure having that density. We write $\D=\R^\rdim\times\R^\rdim$, $z=(x,v)$, and denote by $Q_N$ the initial law of the particles and by $Q_{N,k}(t)$ the law of the first $k$ particles at time $t$. We omit the time argument at time zero. We say that a sequence of symmetric laws $(Q_N)_N$ is $f_0$-chaotic if, for every fixed $k\ge1$,
\begin{equation}
 Q_{N,k}\sweak f_0^{\otimes k}\qquad\text{as }N\to\infty
\end{equation}
in the weak topology of probability measures. By propagation of chaos, we mean that if initially we have this convergence, then we also have it at time $t$, with $f_0$ replaced by the solution $f_t$ of~\eqref{eq:vp}. Of course, one must specify the class of initial laws for which such an implication is asserted. This qualification is important here.

Indeed, suppose that we prescribe a smooth, compactly supported probability density $f_0$ and impose the following conditions on the initial data, namely
\begin{align}
 Q_{N,1}&=f_0,\qquad
 \cH(Q_{N,k}\mid f_0^{\otimes k})\longrightarrow0
      \quad\text{for every fixed }k,\label{eq:init}\\
 \E_{Q_N}|H_N-H(f_0)|&\longrightarrow0.\label{eq:energy}
\end{align}
Here $\cH(P\mid Q)=\int\log(\mathrm dP/\mathrm dQ)\dd P$ if $P\ll Q$, and is $+\infty$ otherwise. By Pinsker's inequality, the second condition in~\eqref{eq:init} implies convergence in total variation, a fortiori chaos. One might expect~\eqref{eq:energy} to rule out the ill-prepared configurations which could be problematic for a singular interaction. It does rule out, for instance, a positive fraction of particles arranged in pairs at distances comparable to $N^{-1/\rs}$ if $\rs>0$. To see this, first truncate the potential from above at a fixed height. The expectation of the truncated interaction energy converges by~\eqref{eq:init}, while such pairs contribute an amount bounded away from zero to the truncation error, independently of the height. We will see that one can arrange for these pairs to form \emph{after} the initial time.

We state first a consequence of our results which illustrates the issue for the Coulomb interaction. We use $\Phi_t$ for the characteristic flow of~\eqref{eq:vp} starting at time zero.
\begin{theorem}\label{th:contrast}
Let $\rdim=3$ or $4$ and $\rs=\rdim-2$. There exist a probability density $f_0\in C_c^\infty(\D)$, a function $0\le\varphi\le1$ in $C_c^\infty(\R^\rdim)$ and two sequences of symmetric probability densities $Q_N^+,Q_N^-\in C_c^\infty(\D^N)$ satisfying~\eqref{eq:init} and~\eqref{eq:energy} for this same $f_0$, with the following properties.
\begin{enumerate}
\item Under $Q_N^+$ the paths of any fixed number of particles converge in law, on any bounded time interval $[0,T]$, to independent characteristics with initial law $f_0$.
\item We have
\begin{equation}
 \lim_{N\to\infty}\E_{Q_N^+}[\varphi(x_1(1))]
 =\int_{\R^\rdim}\varphi\rho_1=1,\qquad
 \limsup_{\substack{N\to\infty\\2\mid N}}\E_{Q_N^-}[\varphi(x_1(1))]\le\frac12.
\end{equation}
\item The sequence $Q_N=(Q_N^++Q_N^-)/2$ also satisfies~\eqref{eq:init} and~\eqref{eq:energy}, but
\begin{equation}
 \liminf_{\substack{N\to\infty\\2\mid N}}\Cov_{Q_N}
     \big(\varphi(x_1(1)),\varphi(x_2(1))\big)\ge\frac1{16}.
\end{equation}
\end{enumerate}
\end{theorem}
The last assertion bears emphasizing. If the marginals at time one were to converge to the tensor powers of \emph{any} probability measure, then the covariance would tend to zero. By the scaling~\eqref{eq:scale} below we could have fixed any positive time in place of one. We emphasize that the question of propagation of chaos for i.i.d.\ initial data in the three-dimensional Coulomb case is left open by our results.

There are two natural questions suggested by Theorem~\ref{th:contrast}. How singular an interaction can we treat if we take the particles to be independent at time zero? Conversely, if we fix a more singular interaction, for which one-particle distributions can we construct chaotic sequences for which there is propagation of chaos? We start with the former question.

\subsection{Initial data contiguous to the product}\label{sec:iidstatement}
For this result we allow more general forces $K$, without a sign or symmetry assumption. We write the equations in the form
\begin{equation}\label{eq:newton}
\dot x_i=v_i,\qquad \dot v_i=\frac{1}{N-1}\sum_{j\ne i}K(x_i-x_j),\qquad 1\le i\le N,
\end{equation}
and
\begin{equation}\label{eq:vlasov}
\partial_t f+v\cdot\nabla_x f+F_t(x)\cdot\nabla_v f=0,\qquad F_t(x)=\int_{\D} K(x-y)f_t(y,w)\dd y\dd w\,.
\end{equation}

The use of $1/(N-1)$ in~\eqref{eq:newton} will simplify the centering of certain sums over pairs of particles. We pass from one normalization to the other in the proof of Proposition~\ref{prop:criterion}. Set~$P_t=f_t^{\otimes N}$. We say that a sequence~$(G_N)$ is \emph{contiguous} to~$(P_{t_N})$ if, for every sequence of measurable sets~$A_N\subset\D^N$,
\begin{equation}
P_{t_N}(A_N)\longrightarrow0\qquad\Longrightarrow\qquad G_N(A_N)\longrightarrow0\,.
\end{equation}
This definition also makes sense for subprobability measures. For probability laws, contiguity follows from a uniform bound on~$\int G_N^2/P_{t_N}$ by Cauchy--Schwarz.

A uniform bound on the \emph{total} relative entropy suffices as well. Indeed, if $Q\ll P$ and $0<P(A)<1$, Jensen's inequality on $A$ and $A^c$ gives
\begin{align}
 \cH(Q\mid P)&\ge Q(A)\log\frac{Q(A)}{P(A)}
                 +Q(A^c)\log\frac{Q(A^c)}{P(A^c)}\notag\\
 &\ge Q(A)\log\frac1{P(A)}-\log2 .
\end{align}

In particular, one may condition the product on an event of probability bounded away from zero. The entropy bound here is on the \emph{full} distribution of the particles.

\smallskip
\noindent\emph{Assumptions on the one-particle density.} Every compactly supported $C^{2,1/2}$ probability density is
admissible. More generally, one can use any positive $C^2$ weight
$w$ satisfying
\begin{equation}\label{eq:weight}
 |\nabla w|+|\nabla^2w|\le C w,\qquad
 \int_{\D}(1+|v|^2)w(x,v)\dd x\dd v<\infty .
\end{equation}
A sufficient condition on the initial density is
\begin{equation}\label{eq:easy}
 f_0=w g,\qquad 0\le g\in C_b^{2,1/2}(\D),\qquad \int_\D f_0=1 .
\end{equation}
Here $C_b^{2,1/2}$ denotes bounded functions with bounded first
and second derivatives and uniformly $1/2$-H\"older Hessian.
No restriction is imposed on the zero set. No spatial moment is
required. For instance, writing $\langle y\rangle=(1+|y|^2)^{1/2}$,
one can take
\begin{equation}
 w(x,v)=\langle x\rangle^{-\rdim}\log^{-2}(2+\langle x\rangle)
               \langle v\rangle^{-\rdim-3}.
\end{equation}
One can verify~\eqref{eq:easy} directly from local norms of $f_0$.
Let $a_j$ be the $C^{2,1/2}$ norm of $f_0$ on the cube of side
three centered at $j=(j_x,j_v)\in\mathbb Z^{2\rdim}$. If
$\sum_j(1+|j_v|^2)a_j<\infty$, use $w=\sum_j a_j e^{-\langle z-j\rangle}$.
Indeed all derivatives through order three are bounded by $Cw$,
and $w\ge c_\rdim a_j$ on each such cube. The quotient rule gives
the claimed uniform norm of $g$ by comparison of $w$ at points
of distance at most one.

More generally, let $f_0\in C^{1,1}_{\rm loc}$ be a probability
density. Suppose there is a Lipschitz function $\mathsf a_0\colon\D\to[0,1]$,
positive precisely where $f_0>0$, such that on that set
\begin{equation}\label{eq:length}
 f_0\le C w \mathsf a_0^2,\qquad
 \mathsf a_0|\nabla f_0|+\mathsf a_0^2|\nabla^2 f_0|\le C f_0,\qquad
 \int_{\{f_0>0\}} f_0 \mathsf a_0^{-5/2}<\infty .
\end{equation}
Second derivatives may be taken almost everywhere. For instance,
$\mathsf a_0=1$ works if $g=f_0/w$ is bounded above and below by positive
constants and belongs to $W^{2,\infty}$. For $g=h^2$ with
$0\le h\in W^{2,\infty}$ we can take $\mathsf a_0=\min(1,\sqrt h)$.
Indeed, $|\nabla h|\le C\sqrt h$ by Taylor's inequality and
nonnegativity, which also gives the Lipschitz bound by regularizing
the square root. We prove below that~\eqref{eq:easy} implies
\eqref{eq:length}.

Write $w_t(x,v)=w(x-tv,v)$.
Let $T_*$ be the maximal time of the characteristic solution with
$(f_t,\nabla f_t,\nabla^2 f_t)$ bounded by a constant times $w_t$
on compact subintervals of $[0,T_*)$. We construct it in
Appendix~\ref{sec:continuum}.
\begin{theorem}\label{thm:main}
Assume $\rdim\ge2$ and $K\in C^2(\R^\rdim\setminus\{0\})$, with values in $\R^\rdim$.
For $j=0,1,2$, assume
\begin{equation}\label{eq:K}
 |\nabla^jK(y)|\le C_K |y|^{-1-\rs-j}\quad (0<|y|\le1),\qquad
 \sup_{|y|\ge1}|\nabla^jK(y)|\le C_K,
\end{equation}
where $\rs\ge0$ satisfies
\begin{equation}\label{eq:range}
\begin{array}{c|cccc}
 \rdim&2&3&4&\rdim\ge5\\ \hline
 &\rs<5-\sqrt{22}&\rs\le0.902&\rs\le1.455&\rs<(\rdim-1)/2 .
\end{array}
\end{equation}
Let $f_0$ satisfy~\eqref{eq:length} with a weight as
in~\eqref{eq:weight}. In particular one can take~\eqref{eq:easy}.
Fix $0<T<T_*$ and let $\Phi_t$ denote the Vlasov characteristic
flow from time zero. Draw the initial points from
any law $Q_N$ contiguous to $P_0$. Then the classical particle solution exists
without collisions on $[0,T]$ with probability tending to one, and
\begin{equation}\label{eq:path}
 \frac1N\sum_{i=1}^N\sup_{0\le t\le T}
 |z_i(t)-\Phi_t(z_i(0))|\longrightarrow0
 \qquad\text{in probability}.
\end{equation}
For any sequence $t_N\in[0,T]$ the law $Q_N(t_N)$ is contiguous
to $P_{t_N}$. If $Q_N$ is symmetric, then for every sequence $1\le k=k_N=o(N)$,
\begin{equation}\label{eq:TV}
 \lim_{N\to\infty}\sup_{0\le t\le T}
 \|Q_{N,k}(t)-f_t^{\otimes k}\|_{\TV}=0.
\end{equation}
The conclusions hold also with $1/N$ in place of $1/(N-1)$ in
\eqref{eq:newton}.
\end{theorem}

On the exceptional event of breakdown we set the whole particle path equal to zero. As a consequence of~\eqref{eq:path}, we have, weakly in probability on $C([0,T],\D)$,
\begin{equation}\label{eq:paths}
 \frac1N\sum_i\delta_{(x_i(\cdot),v_i(\cdot))}
 \sweak (z\mapsto\Phi_\cdot(z))_\#f_0.
\end{equation}
To see this, let $\varphi$ be a bounded Lipschitz function on the path space. By independence,
\begin{equation}
 \E_{P_0}\left|\frac1N\sum_i\varphi(\Phi_\cdot(z_i))-
 \int_\D\varphi(\Phi_\cdot(z))f_0(z)\dd z\right|^2
 \le \frac{\|\varphi\|_\infty^2}N .
\end{equation}
Hence the difference tends to zero in probability also under $Q_N$. On the other hand,
\begin{equation}
 \left|\frac1N\sum_i\big(\varphi(z_i(\cdot))-\varphi(\Phi_\cdot(z_i(0)))\big)\right|
 \le\frac{\operatorname{Lip}(\varphi)}N\sum_i\sup_{t\le T}|z_i(t)-\Phi_t(z_i(0))|,
\end{equation}
which tends to zero in probability by~\eqref{eq:path}. For symmetric laws the first $k$ paths, conditionally on the empirical measure, are sampled without replacement. In sampling with replacement the probability of repeating a label is bounded by
\begin{equation}
 1-\prod_{j=0}^{k-1}(1-j/N)\le \sum_{j=0}^{k-1}\frac jN=\frac1N\binom k2 .
\end{equation}
This proves the convergence of the joint law of any fixed number of paths to the corresponding product.

\begin{corollary}\label{cor:global}
For $K(x)=c x/|x|^{\rs+2}$ and either sign of $c$, the conclusions
hold on \emph{every} finite time interval in dimensions three
and four throughout~\eqref{eq:range}. The same holds in any
dimension $\rdim\ge2$ for $\rs=0$, and in $\rdim\ge5$ in the range
\begin{equation}\label{eq:global}
 0<\rs\le\frac{3(\rdim-1)}{\rdim+2},\qquad
 \rs<2\ \text{ if }c<0 ,
\end{equation}
subject to~\eqref{eq:range}. In these assertions the initial
hypotheses alone suffice.
\end{corollary}

For other forces and exponents the following criterion uses only
the spatial marginal in dimensions at least three.
\begin{corollary}\label{cor:weak}
Under the initial and force assumptions of Theorem~\ref{thm:main},
let $g$ be a narrowly continuous distributional probability solution
on $[0,T]$ with initial datum $f_0$. In $\rdim\ge3$ suppose the spatial
marginal has a density $\rho_g\in L^2((0,T)\times\R^\rdim)$. More
generally it suffices that
\begin{equation}\label{eq:spatial}
 \rho_g\in L^2(0,T;L^p(\R^\rdim)),\qquad
 1<p\le2,\quad p>\frac{2\rdim}{2\rdim-\rs-2},\quad p\ge\frac{\rdim-1}{\rdim-1-\rs}.
\end{equation}
In $\rdim=2$ suppose instead that the force belongs to
$L^1(0,T;W^{1,\infty}(\R^2))$, using its Lipschitz representative.
Then $T<T_*$ and $g=f$ on $[0,T]$. In particular all the conclusions
hold with this $g$ as the limiting solution.
\end{corollary}
Both lower bounds on $p$ in~\eqref{eq:spatial} are strictly below
two in~\eqref{eq:range}. There is no assumption on the conditional
velocity distributions of $g$. In dimension two the force hypothesis
follows, for example, from $\rho_g\in L^1(0,T;C_b^\gamma(\R^2))$
with $\rs<\gamma<1$, by the subtraction in Appendix~\ref{sec:continuum}.

Under the assumptions of Theorem~\ref{thm:main} we also prove convergence of the fluctuations of the empirical
measure in $C([0,T];H^{-q}(\D))$ for every $q>\rdim$, assuming convergence
of the initial fluctuations on finite lists of tests. For independent
initial points we identify the joint limiting law of the position
and velocity deviations of finitely many particles after multiplication
by $\sqrt N$. See Theorems~\ref{thm:fluct} and~\ref{thm:tagged} for the
topologies, in particular for the velocity deviations.

\subsection{Correlations obtained by rotations}\label{sec:rotstatement}
We return to the repulsive interaction~\eqref{eq:potential} with the normalization~\eqref{eq:ode}. Here $\rdim\ge2$ and $0\le \rs<\rdim-1$, so that $F=\Force_\rs*\rho$ is well defined for a bounded probability density $\rho$. We sample a smaller number of initial conditions, apply a family of rotations to each, and slightly perturb the resulting configuration. We can do this in such a way that the first marginal is \emph{exactly} the one prescribed, even for discontinuous data.

Let $q$ be a nonnegative integer with $2q\le \rdim$, and put $p=\rdim-q\ge2$.
We write $O_\alpha$, $\alpha\in\TT^q=(\R/2\pi\Z)^q$, for independent
rotations in the first $q$ coordinate planes
$(x_{2j-1},x_{2j})$, acting simultaneously on $x$ and $v$.
For $q=0$ the group is trivial and no symmetry is assumed.
Let $f_0$ be a probability density of finite second velocity
moment admitting an invariant lower semicontinuous representative.
For $\nu\in\mathbb Z^\rdim$ set $D_\nu=\R^\rdim\times(\nu+[-1,1]^\rdim)$.
We assume
\begin{equation}\label{eq:slabs}
 \sum_\nu\sup_{D_\nu} f_0<\infty,\qquad
 \text{and, if }\rs>\rdim-2,\qquad
 \sum_\nu \operatorname{Lip}_{D_\nu} f_0<\infty .
\end{equation}
Here $\operatorname{Lip}$ is the Lipschitz seminorm in both variables.
In particular, at and below Coulomb we require no derivative.
For example, in this range we may take the normalized indicator of
any bounded nonempty invariant open set. No spatial moment is needed
for propagation of chaos.

We call $f_t$ a characteristic solution if it is the pushforward
of $f_0$ by the flow $\Phi_t$ of its own force. We require locally
in time a uniform bound on the spatial density, and for $\rs>\rdim-2$
also on the spatial Lipschitz constant of the force. We use the
continuous flow on the whole phase space. Appendix~\ref{sec:continuum}
gives existence and uniqueness in this class up to a maximal time
$T_{\max}>0$. In particular,
\begin{equation}\label{eq:life}
 T_{\max}=\infty\qquad\text{if}\qquad
 0\le \rs\le\min\left\{\rdim-2,\max\left\{2,\frac{3(\rdim-1)}{\rdim+2}\right\}\right\}.
\end{equation}
For the particle approximation we impose the following further
restrictions.

Set
\begin{equation}\label{eq:orbits}
 e=\left(\rs+1-\frac{\rdim+q}{2}\right)_+,\qquad e<\frac14 .
\end{equation}
For the construction with $q>0$, in case $p\ge4$ we impose also
\begin{equation}\label{eq:extra}
 \frac{1-2e/(p-2)}{p-2+2e}>\frac{1+e}{p}.
\end{equation}
Equivalently, for $p\ge4$ the additional condition is
\begin{equation}\label{eq:poly}
 2-\left(p+\frac{2p}{p-2}\right)e-2e^2>0 .
\end{equation}
In particular $e<2/(p+5)$ suffices for every $p\ge4$,
since $2p/(p-2)\le4$ and $2e<1/2$.
For $p=4$ the exact additional condition is $e<\sqrt5-2$.

\begin{theorem}\label{th:main}
Let $f_0$ be as above. Assume~\eqref{eq:orbits} and, if $q>0$
and $p\ge4$, also~\eqref{eq:extra}. There are symmetric probability densities $Q_N$ on $\D^N$ for every $N$ satisfying~\eqref{eq:init} and, whenever $H(f_0)$ is finite,~\eqref{eq:energy}. For every $0<T<T_{\max}$ we have~\eqref{eq:paths}.

In particular the trajectories of any fixed number of labels
converge in law to independent Vlasov characteristics.
Moreover, writing $Z_i(t)=(x_i(t),v_i(t))$, we have
\begin{equation}\label{eq:tracking}
 \E_{Q_N}\left[\sup_{0\le t\le T}\frac1N\sum_{i=1}^N
     |Z_i(t)-\Phi_t(Z_i(0))|^2\right]\longrightarrow0 .
\end{equation}
We can take $Q_N$ lower semicontinuous. If $f_0$ is continuous,
locally Lipschitz, $C^k$, $C^{k,\eta}_{\rm loc}$ $(0<\eta\le1)$
or $C^\infty$, respectively, then $Q_N$
can be taken in the same class, and compact support is preserved
when present. When $q=0$ the laws may be chosen as mixtures of two
tensor products with
\begin{equation}\label{eq:fullH}
 \frac1N\cH(Q_N\mid f_0^{\otimes N})\longrightarrow0 .
\end{equation}
Their fixed marginals converge in total variation uniformly on
$[0,T]$ in this case.
\end{theorem}

The energy in~\eqref{eq:energy} is always finite for $\rs>0$. For $\rs=0$
it is finite precisely when $\int\log(2+|x|)f_0\dd Z<\infty$.
Indeed $\rho_{f_0}$ is bounded, so the local singularity is
integrable. For the negative part use $|x-y|\le(2+|x|)(2+|y|)$
in one direction and restrict $y$ to a fixed ball of positive
mass in the other. Without this logarithmic moment the conclusion
holds with $\g_0$ replaced in both initial energies by
$\max(\g_0,-L)$ for each fixed $L\ge0$. In particular $H_N\to-\infty$
in probability in that case. The dynamics always use $\Force_\rs$.

The hypotheses on the one-particle density include all the invariant
data of Theorem~\ref{thm:main}. Indeed~\eqref{eq:slabs} and
the moment hypothesis here follow if $f_0+|\nabla f_0|\le Cw$
a.e.\ for a positive integrable weight
with bounded logarithmic derivative and finite second velocity
moment, with the gradient understood weakly. The supremum of $w$
on any unit phase cube is bounded by a constant times its integral
there. Summing first in position, then in velocity, proves both
bounds in~\eqref{eq:slabs}. Here we need neither a second
derivative nor any control on the rate of vanishing of $f_0$.
On the other hand a smooth compactly supported joint density
necessarily has a smooth compactly supported first marginal, by
differentiation under the integral. This explains the regularity
of the conclusion in Theorem~\ref{th:main}.

The order of the supremum and the sum in~\eqref{eq:tracking}
is relevant. By symmetry the estimate implies convergence in
mean square for any fixed label at any prescribed sequence of times
in $[0,T]$. We do not estimate the mean of the supremum of the
squared velocity error of one label.

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{c|c|c|c}
$\rdim$ & Theorem~\ref{thm:main}, including i.i.d.\ data & Theorem~\ref{th:main} & Coulomb\\ \hline
$2$ & $\rs<5-\sqrt{22}$ & $\rs<1/4$ & $0$\\
$3$ & $\rs\le0.902$ & $\rs<5/4$ & $1$\\
$4$ & $\rs\le1.455$ & $\rs<9/4$ & $2$\\
$5$ & $\rs<2$ & $\rs<11/4$ & $3$\\
$6$ & $\rs<5/2$ & $\rs<15/4$ & $4$\\
$7$ & $\rs<3$ & $\rs<2+\sqrt5$ & $5$\\
$8$ & $\rs<7/2$ & $\rs<3+\sqrt5$ & $6$
\end{tabular}
\end{center}
The table gives the ranges for nonnegative $\rs$, with $q=\lfloor \rdim/2\rfloor$ in the third column for $\rdim\ge3$ and $q=0$ for $\rdim=2$. The hypotheses on $f_0$ in the two columns are different. When $q=0$, Theorem~\ref{th:main} also gives an approximation of rough data by mixtures of products in dimensions $\rdim\ge3$, for $\rs<\rdim/2-3/4$. When $q>0$ we do not obtain~\eqref{eq:fullH}.

The additional condition~\eqref{eq:extra} enters only in fitting
the grids to every sufficiently large integer $N$. For equal grids
we can dispense with it along a sequence of particle numbers, as shown in Corollary~\ref{cor:equal}.

In dimension three one plane suffices for Coulomb. In dimension
four we use two planes. In both cases~\eqref{eq:life} applies.
For instance the density
\begin{equation}
 f_0(x,v)=c\,\frac{\ind_{\{|v|<1\}}}
 {(1+|x|)^\rdim\log^2(2+|x|)}
\end{equation}
with normalizing constant $c$ has no positive spatial moment, has
a jump in velocity, and gives an example on every finite time
interval. More generally a continuous invariant probability
density bounded by $C(1+|v|)^{-\rdim-\epsilon}$ for $\epsilon>0$
satisfies the first bound in~\eqref{eq:slabs}. We still require
finite kinetic energy.

\subsection{Failure of propagation of chaos at a fixed time}
Can one detect the correlations responsible for the conclusion of Theorem~\ref{th:main} by looking at a fixed number of particles at time zero and the energy of the system? The following result shows one difficulty with such a characterization.

\begin{theorem}\label{th:failure}
Suppose that $0<\rs<\rdim$, or that $\rs=0$ and $\rdim\ge2$. There exist a probability density
$f_0\in C_c^\infty(\R^{2\rdim})$, a function $0\le\varphi\le1$ in
$C_c^\infty(\R^\rdim)$ and symmetric probability densities
$Q_N\in C_c^\infty((\R^{2\rdim})^N)$ satisfying~\eqref{eq:init} and~\eqref{eq:energy} such that
the smooth solution of~\eqref{eq:vp} exists through time one. Set $m=2$
in dimensions $\rdim\ge2$ and $m=3$ on the line. Along multiples of $m$
we have
\begin{equation}\label{eq:gap}
 \int\varphi(x)\rho_1(x)\dd x=1,\qquad
 \limsup_{N\to\infty}\E_{Q_N}[\varphi(x_1(1))]\le\frac12 .
\end{equation}
For $\rdim\ge2$ we may require invariance of $f_0$ under simultaneous
orthogonal transformations of position and velocity fixing $e_\rdim$.
For $\rs>0$, along these same sizes, we can take
\begin{equation}\label{eq:paircost}
 \frac{\cH(Q_N\mid f_0^{\otimes N})}{N\log N}
 \longrightarrow \frac{m-1}{m}\left(\frac{\rdim}{\rs}-1\right).
\end{equation}
For $\rs=0$ the construction at even sizes costs $\asymp N^2$ in full relative entropy.
\end{theorem}

The particle system and the Vlasov equation in~\eqref{eq:gap} start with the same one-particle law for every $N$. Moreover the test does not see velocities. The
time one can be replaced by any prescribed positive time by scaling.
The restrictions $0\le \rs<\rdim$ concern the potential. For $\rs\ge \rdim$ even
the continuum interaction energy of a nonzero smooth spatial density
is infinite.

\begin{corollary}\label{cor:cov}
Let $\rdim\ge2$. Suppose that either~\eqref{eq:range} holds or there exists an integer $1\le q\le\lfloor \rdim/2\rfloor$, with $p=\rdim-q\ge2$, satisfying~\eqref{eq:orbits} and, if $p\ge4$,~\eqref{eq:extra}. Then the conclusions of Theorem~\ref{th:contrast} hold for $\g_\rs$ on the interval $[0,1]$. In~\eqref{eq:range} one can take $Q_N^+=f_0^{\otimes N}$. In the second case the convergence for $Q_N^+$ holds on every $[0,T]$ with $T<T_{\max}$.
\end{corollary}
There is a small point concerning the symmetry in this corollary. In even dimension $\rdim\ge4$, if we wish to use $\rdim/2$ independent rotations, there is no longer a preferred axis fixed by all the rotations. For this reason, in the proof we will also give a variant of the example in which we exchange two orthogonal planes.

\subsection{Relative entropy of the initial data}
For $\rs>0$, the cost in~\eqref{eq:paircost} has a simple explanation. For a pair, constraining the relative position at the time of closest approach costs $(\rdim/\rs)\log N+O(1)$, while forgetting the pairing saves $\log N+O(1)$ per pair. One can considerably reduce the cost by replacing pairs by groups with an increasing number of particles. We make this precise in the following result.

\begin{theorem}\label{th:slow}
Let $\rdim\ge2$ and $0<\rs<\rdim$.
There exist a fixed smooth probability density $f_0$, a smooth
solution through time one and a smooth bounded test $0\le\varphi\le1$
with the following property. For every sequence $b_N\to\infty$ there
are smooth symmetric compactly supported initial densities satisfying
\begin{align}
 \E_{Q_N}|H_N-H(f_0)|&\to0,\qquad
 \cH(Q_{N,k}\mid f_0^{\otimes k})\to0\quad\text{for every fixed }k,
 \notag\\
 \frac1N\cH(Q_N\mid f_0^{\otimes N})&\le b_N\quad\text{for all sufficiently large }N,
 \label{eq:slow}\\
 \limsup_N\left|\E_{Q_N}[\varphi(Z_1(1))]-
                   \int\varphi(z)f_1(z)\dd z\right|&>0 .\notag
\end{align}
More precisely,
\begin{enumerate}
 \item In~\eqref{eq:range}, or if $\rdim\ge3$ and
 $\rs$ belongs to the range in~\eqref{eq:life}, we can take $f_0\in C_c^\infty$ and
 $Q_{N,1}=f_0$ exactly. The test is a compactly supported function
 of position alone.
 \item In the remaining cases we obtain $f_0$ either smooth
 and compactly supported or strictly positive and Schwartz.
 In the first alternative the example is a product law and the
 test may depend on phase. In the second the first marginal converges
 in relative entropy and the test is a compactly supported function
 of position alone.
\end{enumerate}
\end{theorem}

Thus no prescribed diverging upper bound on the relative entropy per
particle suffices for propagation of chaos in the indicated classes. In~\eqref{eq:range} we can also force
a nonvanishing covariance under the budget, by Remark~\ref{rem:rate}.

The distinction between Theorems~\ref{th:failure} and~\ref{th:slow} is worth pointing out. The first gives an explicit counterexample. For part of the second we argue by an alternative. Either one already has a counterexample for some fixed smooth compactly supported datum with product initial law, or we can use convergence for such data to construct the desired correlated laws. In~\eqref{eq:range} Theorem~\ref{thm:main} rules out the former possibility. Outside this range, the argument by itself does not decide the product problem. In particular, it does not disprove the sufficiency of a bounded, or of a vanishing, relative entropy per particle.

Theorem~\ref{th:round} gives another refinement for positive powers
in dimensions at least two. One can know all positions exactly
and all velocities except for rounding some transverse components
at a resolution tending to zero, and still find vanishing specific
relative entropy for the observations. Proposition~\ref{pr:gibbs}
allows a modulated Gibbs reference measure at bounded inverse
temperature in the bounds for the full relative entropy and for the relative entropy of the observations.

\subsection{Relation to previous work}
Let us first recall what one can expect for a regular interaction. In this case the stability of the Vlasov equation with respect to its initial datum allows one to treat the empirical measure as a solution of the equation in its own right. In particular, there is considerable freedom in the choice of the initial configurations. We refer to the classical works of Braun and Hepp~\cite{BH} and Dobrushin~\cite{Dob}. In view of Theorem~\ref{th:contrast}, it is precisely this freedom that we lose for the Coulomb interaction. Even specifying the first marginal and the limiting energy in addition to requiring chaos at time zero does not suffice to determine the evolution of the first marginal.

For singular forces we refer to Hauray and Jabin~\cite{HJ} and, for the relative entropy method for bounded forces, to Jabin and Wang~\cite{JW}. Two ways of treating the three-dimensional Coulomb singularity are particularly relevant here. One can regularize the force at a distance which tends to zero with $N$. For i.i.d.\ data, Lazarovici and Pickl~\cite[Theorem~4.2 and Corollary~4.3]{LP} treat a cutoff at $N^{-\delta}$, $0<\delta<1/3$, and Feistl-Held and Pickl~\cite[Theorem~2.1]{FHP} treat a cutoff at $N^{-5/12+\epsilon}$, for $\epsilon>0$ arbitrarily small. One can also keep the Coulomb interaction and consider a monokinetic limiting distribution, as in the appendix by Duerinckx and Serfaty to~\cite{Ser}. In Theorem~\ref{th:main} we keep the point interaction and allow the velocity distribution at a given position to have support with nonempty interior. For the Coulomb interaction in dimensions three and four, we use the rotational symmetries of $f_0$ to introduce correlations among the initial points.

For the duality approach to singular interactions we refer to
Bresch, Duerinckx and Jabin~\cite{BDJ} and to Duerinckx and
Jabin~\cite{DJ}. For the deterministic equation in $\rdim\ge2$,
\cite[Theorem~1.1, (1.11)]{DJ} uses local integrability of $K$
to the power $2\rdim/(\rdim+2\gamma)$ with
\begin{equation}
 0\le\gamma<\frac{5\rdim+4-\sqrt{(5\rdim+4)^2-32\rdim}}{16}.
\end{equation}
For a Riesz force this requires $\rs+1<\rdim/2+\gamma$. For instance, in dimension three the resulting range for the potential is $\rs<1/2+(19-\sqrt{265})/16$. Theorem~\ref{thm:main} reaches $\rs=0.902$ in this dimension. The hypotheses are different. In particular,~\cite{DJ} applies to weak duality solutions and requires no differentiability of the interaction kernel away from the origin, whereas we use~\eqref{eq:K}.
Nam and Nguyen~\cite[Theorem~1.1]{NN} treat $\rs<(\rdim-1)/2$ with
a velocity diffusion coefficient $\nu_N=N^{-\delta}$,
$1/2<\delta<1$. Here $\nu_N=0$ at every $N$.

There are two questions concerning fluctuations which it is useful to distinguish. In~\cite[Theorem~1.1]{DJlin}, Duerinckx and Jabin consider the first variation of the $N$-particle dynamics about Gibbs equilibrium on the torus. They start with a signed density obtained by multiplying the Gibbs density by a sum of centered one-particle functions. They identify the limit of its marginals, in the sense of distributions in time and phase space, in terms of the Vlasov equation linearized about a spatially homogeneous Maxwellian. Their theorem includes the three-dimensional Coulomb interaction at sufficiently high temperature. As observed in~\cite[Remark~1.2]{DJlin}, it suffices to bound the spatial partition function uniformly in $N$ to remove this temperature restriction. For the repulsive Coulomb interaction in dimension three, such a bound at every fixed positive temperature follows from Delgadino, Gvalani and the author~\cite[Remark~2.1 and Theorem~2.2(i)]{DGR}.

In Section~\ref{sec:emp} the initial distribution is a probability measure and we study the random difference between the empirical measure and the Vlasov solution, multiplied by $\sqrt N$. The linearization is now about the possibly time-dependent solution $f_t$. For singular interactions the result most closely related to ours in this direction is~\cite[Theorem~1.4]{DJ}. The equilibrium result above does not give convergence for independent initial points with an arbitrary smooth common density in the three-dimensional Coulomb case.

\subsection{Ideas of the proofs}
Let us explain the connection between the two positive results. In both cases we compare two volume-preserving flows. For the first result the variables are the phases of the $N$ particles. For the second they are the phases of a much smaller number of particles, one for each orbit of a finite group of rotations. In either case the density transported by the comparison flow is a product $G_t$. If $\bZ(t)$ is a trajectory of the interacting system and $Q$ is any sufficiently regular function, then, as long as the densities are positive,
\begin{align}\label{eq:change}
 \log\frac{G_0(\bZ(0))}{G_t(\bZ(t))}
 &=Q(t,\bZ(t))-Q(0,\bZ(0))\notag\\
 &\quad-\int_0^t \mathcal D(\log G_u+Q)(u,\bZ(u))\dd u ,
\end{align}
where $\mathcal D$ denotes differentiation along the interacting flow. The left-hand side is precisely the logarithm of the density of the image of $G_0$ relative to $G_t$, evaluated along that trajectory. The point of introducing $Q$ is that we can estimate the last integrand, suitably truncated, \emph{under the product measure}. A stopping argument then allows us to use this estimate for the interacting particles.

\smallskip
\noindent\emph{The choice of the correction.} For $Q=0$, differentiating the product as in~\cite[(1.22)]{DJ} gives a sum over ordered pairs which is centered in each of its two variables. Thus, for instance, a bound in $L^2$ for the pair kernel suffices to bound the sum in $L^2$, uniformly in the number of particles. The singularities of interest to us are precisely ones for which such a bound is unavailable.

Write $\alpha=1+\rs$ for the order of the force. On the scale $r$
the pair kernel in the logarithmic derivative has $L^2$-norm of
order at most $r^{\rdim/2-\alpha}$. Averaging over a time $h$ replaces
this by a bound of order $r^{(\rdim+1)/2-\alpha}/\sqrt h$.
The gain comes from integrating in the relative velocity of two
particles. We put the time primitive in the logarithm of the
comparison density. The new error is the difference of the particle and Vlasov
transport operators applied to this primitive.

We distinguish two contributions to this error. The force between
the two particles is particularly costly in dimension two. There
we include part of this force in the equation for the pair used
in the time primitive. The force of a third particle leads to a
centered statistic of order three. In dimension at least six it
can be estimated directly down to the scale where absolute
summation suffices. In dimensions three to five we shift the
velocity in the argument of the characteristic flow. On still
smaller scales in dimensions three and four we shift the position
by the first variation of the flow against the exterior field.

Two points are useful in making these shifts. We truncate the sum
of the original primitive and its change together. Thus the cost
of truncation involves a force between two particles only. Also,
when differentiating the shift in the velocity of a source we
separate its mean in that source. Young's inequality for convolution
controls this mean in $L^{100/61}$ in dimension three and in $L^2$
in dimensions four and five. The remaining centered sum gives an
additional power of $N$. In three dimensions we also take the
second moment in one label before the lower moment in the other
two in~\eqref{eq:mixed3}. This allows us to pass directly to the
velocity shift without taking a second time average of a
three-particle kernel.

We need two variations
of the Vlasov flow, and must truncate the logarithmic derivative
near vacuum. The function $\mathsf a_0$ in~\eqref{eq:length}
measures a length on which $f_0$ varies by at most a fixed
factor. We transport this length along the characteristics. A single choice of truncation,
given in~\eqref{eq:floor}, exploits both the $L^1$- and $L^2$-norms of the discarded part. This leaves the gain from integration
in relative velocity unchanged.

\smallskip
\noindent\emph{The effect of the rotations.} Suppose first that each particle is replaced by the uniform probability measure on its orbit and that the radii of the orbits are bounded below.

Averaging over $q$ angles reduces the dimension of the relevant
position variable to $p=\rdim-q$ and, for $\rs+1>q$, lowers the order of the force
singularity by $q$ powers. Two additional issues arise. The square
of the averaged force need not be locally integrable. We integrate
each dyadic piece along the pair of independent Vlasov characteristics
for a time equal to the square root of its spatial scale. The error
is a derivative and gives a correction to the logarithm of the
tensor product. We will see that the averaged term and the velocity
derivative of the correction both gain the power $1/4-e$.

The second issue is that an arbitrary $N$ need not be a multiple
of the size of a grid. We arrange that all but a small number of
grids are identical and compare the identical grids using their
\emph{exact} finite angular sum. This matters because only the
remaining pairs of grids require an exponentially accurate
quadrature estimate in the stability argument. Moreover, we include
the force of each grid on itself in the reference transport, even
when this force is larger than $n^{-1/2}$.

For the extension to rough data we approximate the initial density
from below. In this way the missing mass can be restored by a
single mixture of probabilities, no matter how many particles
there are. The estimates comparing the grid dynamics need only
hold for each fixed smooth approximation. The uniform estimates
concern the continuum equation. For the bounded-density uniqueness
question in Vlasov--Poisson, see Loeper~\cite{Loe}. We use a direct
comparison of the flows. Katriadakis~\cite[Theorem~1.2]{Kat} treats
global classical existence for compactly supported $C^1$ data
for four-dimensional repulsive Vlasov--Poisson. To treat unbounded
velocities, we use his estimates for selected populations in a
separate moving frame on each initial velocity cube. We then
group the sources by the smaller of the accumulated absolute
acceleration and the current relative speed.

\smallskip
\noindent\emph{The counterexamples.} To give an idea of the proof, consider a pair of particles in dimension three which approach one another with relative velocity nearly parallel to the third coordinate axis and leave with relative velocity nearly parallel to the first. If we interchange the first and third coordinates after the encounter, the incoming and transformed outgoing one-particle distributions can be made the same in the limit. Moreover, we can arrange that the spatial supports of the free evolution of this distribution at time one and of its image by the interchange be disjoint. The same is then true of the Vlasov evolution for sufficiently weak coupling.

At first sight there is a difficulty with this construction. The scattering analysis tells us what happens in a small time interval about the encounter. How do we know that on the much longer remaining time interval the particles do not encounter one another again, undoing the effect of the first encounter? We have no estimate ruling this out. Instead we use \emph{both} choices of initial data, just before and just after the encounter, interchanging coordinates in the second case. At time one the two evolutions are related by the same interchange up to a small time translation. For a Lipschitz function of position we can estimate the error due to the time translation by the energy. Consequently the two empirical distributions cannot both be close to the Vlasov solution. This argument is made precise in~\eqref{eq:time}.

On the line scattering of two particles preserves the unordered pair of asymptotic velocities. We use three particles instead. For the logarithmic interaction in dimension at least two the turning distance is exponentially small in $N$. The difficulty in this case is to prove convergence in relative entropy of the two-particle marginal, since the probability of sampling partners is only of order $1/N$. Finally, to prove Theorem~\ref{th:slow} we use a dispersing solution of the continuum equation in place of an isolated pair. The small-data argument is related to that of Bardos and Degond~\cite{BD}.

\smallskip
\noindent\emph{Organization of the paper.}\enspace
The proofs of Theorems~\ref{thm:main} and~\ref{th:main} occupy Sections~\ref{sec:iid} and~\ref{sec:grids}, respectively. The reader interested in the construction by rotations can go directly to Section~\ref{sec:grids} after the estimates of Section~\ref{sec:statistics}. In Section~\ref{sec:emp} we deduce the fluctuation results from the comparison with the product measure. Section~\ref{sec:compare} is devoted to the counterexamples and the proof of Theorem~\ref{th:contrast}. In Section~\ref{sec:entropy} we estimate the relative entropy of the counterexamples, both for the full initial configuration and for partial observations of it. We have deferred the verification of the exponents in the proof of Theorem~\ref{thm:main} to Appendix~\ref{sec:powers} and the results on the Vlasov equation to Appendix~\ref{sec:continuum}.

\smallskip
\noindent\emph{Notation.}\enspace We write $A\lesssim B$ if $A\le CB$ for some constant $C>0$, which may change from line to line. We indicate additional dependence on a parameter by a subscript when appropriate. Unless otherwise specified, constants may depend on the dimension, the interaction, the fixed initial datum and the time interval, and are independent of the number of particles. We write $A\asymp B$ if $A\lesssim B$ and $B\lesssim A$. We use $\langle x\rangle=(1+|x|^2)^{1/2}$ and $\ind_E$ for the indicator function of a set $E$. Expectations under a measure are denoted by $\E$, with a subscript when the measure is not clear from the context. We write $\|\lambda\|_{\TV}=\sup_{|g|\le1}|\int g\dd\lambda|$ for the total variation norm of a signed measure. For two probability measures this is twice the supremum of the absolute difference of their probabilities of an event.

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT was used extensively in the course of this work, including in the formulation of the results, the development and checking of the arguments, the construction of the counterexamples, the literature search, and the writing of the manuscript. The proofs in this review copy remain subject to verification by the author.

\section{Propagation of chaos for initial data contiguous to the product}\label{sec:iid}

We prove Theorem~\ref{thm:main}. Let us recall the difficulty with comparing the law of the particles to $P_t=f_t^{\otimes N}$. At a given time we know how to exploit the independence of the coordinates under $P_t$, whereas we wish to estimate a quantity integrated along the trajectories of the interacting particles. Proposition~\ref{prop:criterion} will allow us to pass from one to the other. What we need for this purpose is a correction to $\log P_t$ whose derivative along the particle flow cancels the most singular part of the derivative of $\log P_t$.

We first give the estimates on sums of centered kernels which we will use here and again in Section~\ref{sec:grids}. We then reduce the proof to the construction of the correction on each spatial scale. The point of distinguishing three ranges of scales is that, as the distance between two particles decreases, we need to take into account more and more accurately the influence of the remaining particles on their relative position.

\subsection{Estimates for sums of centered kernels}\label{sec:statistics}\label{sec:common}
We allow the factors of the product to be different, as will be the case for the representatives of the orbits. It will be important in that application to keep track of the dependence on the order of the moment. Let $Z_i$ be independent with laws $\mu_i$, $1\le i\le n$. We say that $b_{ik}(Z_i,Z_k)$ is centered in each variable if its conditional expectation given either variable vanishes. Set
\begin{align}
 \mathcal U(b)&=\frac1n\sum_{i<k} b_{ik}(Z_i,Z_k),\qquad
 B=\max_{i<k}\|b_{ik}\|_2,\qquad M=\max_{i<k}\|b_{ik}\|_\infty,\notag\\
 L&=\max_{i<k}\max\Big\{\mathop{\rm ess\,sup}_{z}\|b_{ik}(z,\cdot)\|_{L^2(\mu_k)},
                  \mathop{\rm ess\,sup}_{z'}\|b_{ik}(\cdot,z')\|_{L^2(\mu_i)}\Big\}.
\end{align}
\begin{lemma}\label{lem:mom}
For centered kernels and any even integer $j\ge2$,
\begin{equation}\label{eq:nonident}
 \|\mathcal U(b)\|_j\le C j\big(B^2+2jL^2/n+j^2 M^2/n^2\big)^{1/2},
\end{equation}
where $C$ is an absolute constant. In particular, if $B$ is bounded by a fixed $B_0>0$, $L\le C(1+\log n)^C$ and $M\le n^{1-c_0}$ for some fixed $c_0>0$, then, for all sufficiently large $n$,
\begin{equation}\label{eq:tailgrid}
 \PP(|\mathcal U(b)|>u)\le C\exp(-cu/B_0),\qquad 1\le u\le(\log n)^2 .
\end{equation}
Consequently the exponential moment of order $c/(2B_0)$ restricted to $|\mathcal U(b)|\le(\log n)^2$ is bounded.
\end{lemma}
\begin{proof}
Retain each index independently with probability $1/2$, independently of the $Z_i$, and denote by $I$ the resulting set and by $J$ its complement. Setting $b_{ik}=0$ for $i\ge k$, we have by Jensen's inequality
\begin{equation}
 \|\mathcal U(b)\|_j
 =\frac4n\left\|\E_I\sum_{i\in I,k\in J}b_{ik}(Z_i,Z_k)\right\|_j
 \le\frac4n\max_I\left\|\sum_{i\in I,k\in J}b_{ik}(Z_i,Z_k)\right\|_j .
\end{equation}
Indeed, $\PP(i\in I,k\in J)=1/4$ for $i<k$. Fix $I$, let the $\widetilde Z_i$ be independent copies, and let $\varepsilon_i,\varepsilon'_k$ be independent symmetric signs, independent of the points. Writing $b_{ik}$ for $b_{ik}(Z_i,Z_k)$ and summing over $I\times J$, we find
\begin{align}
 \Big\|\sum b_{ik}\Big\|_j
 &\le\Big\|\sum\big(b_{ik}-b_{ik}(\widetilde Z_i,Z_k)\big)\Big\|_j\notag\\
 &=\Big\|\sum\varepsilon_i\big(b_{ik}-b_{ik}(\widetilde Z_i,Z_k)\big)\Big\|_j\notag\\
 &\le 2\Big\|\sum\varepsilon_i b_{ik}\Big\|_j
 \le 4\Big\|\sum\varepsilon_i\varepsilon'_k b_{ik}\Big\|_j .
\end{align}
The first inequality follows by centering in the first variable and Jensen's inequality in $\widetilde Z$. The equality follows by exchanging $Z_i$ and $\widetilde Z_i$ for each $i\in I$ with $\varepsilon_i=-1$. For the last inequality we repeat the argument in the second variable.

For fixed coefficients, expanding the even moment and pairing equal indices gives
\begin{equation}
 \E_\varepsilon\Big|\sum_i\varepsilon_i a_i\Big|^j
 \le (j-1)!!\Big(\sum_i|a_i|^2\Big)^{j/2}.
\end{equation}
Applying this inequality twice at fixed points, with Minkowski's inequality in between, we find
\begin{align}
 \Big\|\sum_{i\in I,k\in J}\varepsilon_i\varepsilon'_k b_{ik}\Big\|_{L^j_{\varepsilon,\varepsilon'}}^2
 &\le j\Big\|\sum_{i\in I}\Big|\sum_{k\in J}\varepsilon'_k b_{ik}\Big|^2\Big\|_{L^{j/2}_{\varepsilon'}}\notag\\
 &\le j\sum_{i\in I}\Big\|\sum_{k\in J}\varepsilon'_k b_{ik}\Big\|_{L^j_{\varepsilon'}}^2
 \le j^2\sum_{i\in I,k\in J}|b_{ik}|^2 .
\end{align}

Expand the $j/2$-th power of the sum of squares in the last display. In an ordered list of pairs, call an index new if it occurs for the first time in that pair. We integrate out the new indices in \emph{reverse} order. If both indices are new we use $B^2$, if one is new we use $L^2$, and if neither is new we use $M^2$. These bounds are uniform in the indices which have yet to be integrated out. Given the preceding pairs, the numbers of choices in the three cases are bounded, respectively, by $n^2$, $2jn$ and $j^2$, since at most $j$ indices have already occurred. Summing over the three possibilities at each step, we obtain
\begin{equation}
 \E\Big(\sum_{\substack{i\in I,\,k\in J\\i<k}} |b_{ik}(Z_i,Z_k)|^2\Big)^{j/2}
 \le (n^2B^2+2jnL^2+j^2M^2)^{j/2}.
\end{equation}
Taking the $j$-th root and multiplying by $16j/n$ proves~\eqref{eq:nonident}. Under the additional hypotheses $\|\mathcal U(b)\|_j\le C'jB_0$ for $j\le C_0(\log n)^2$, for any fixed $C_0$ and all sufficiently large $n$. Take $j$ to be the largest even integer at most $u/(2C'B_0)$. Provided $j\ge2$,
\begin{equation}
 \PP(|\mathcal U(b)|>u)\le (C'jB_0/u)^j\le 2^{-j}\le C e^{-cu/B_0}.
\end{equation}
For smaller $u$ we increase $C$. Writing $\lambda=c/(2B_0)$ and $M_n=(\log n)^2$, we conclude that
\begin{equation}
 \E\big[e^{\lambda|\mathcal U(b)|}\ind_{\{|\mathcal U(b)|\le M_n\}}\big]
 \le e^\lambda+\lambda\int_1^{M_n}e^{\lambda u}\PP(|\mathcal U(b)|>u)\dd u
 \le e^\lambda+C .
\end{equation}
\end{proof}

For a product of copies of $f_t$ we say interchangeably that a kernel centered in each variable is canonical. Our convention for ordered pairs will be
\begin{equation}\label{eq:U}
\U(a)=\frac{1}{N-1}\sum_{i\ne j}a(z_i,z_j)\,.
\end{equation}
We write~$\E_t$ for expectation under the product of the requisite number of copies of~$f_t$.

At fixed time we take norms under the pertinent product of copies
of $f_t$, and write
\begin{equation}
 d_2(b)=\max\{\mathop{\rm ess\,sup}_{z}\|b(z,\cdot)\|_2,
                      \mathop{\rm ess\,sup}_{z}\|b(\cdot,z)\|_2\}.
\end{equation}

\begin{lemma}\label{lem:stats}
For canonical $b$,
$\|\U(b)\|_2\le2\|b\|_2$. For even integers $j\ge2$,
\begin{equation}\label{eq:moment}
 \|\U(b)\|_j\le C_j(\|b\|_2+N^{-1/2}d_2(b)+N^{-1}\|b\|_\infty).
\end{equation}
If $b_N$ are canonical and converge in $L^2$ to $b$ with
$\|b\|_2\le L$, then for $q\ge1$ and an absolute constant $C$,
\begin{equation}\label{eq:tail}
 \limsup_N\E_t (|\U(b_N)|-C L q)_+\le C L e^{-q}.
\end{equation}
For a kernel $G$ centered in each of three variables and $1\le p\le2$,
\begin{equation}\label{eq:triple}
 \left\|\frac1{(N-1)^2}\sum_{i,j,k\ {\rm distinct}}G(z_i,z_j,z_k)\right\|_p
 \le C N^{3/p-2}\|G\|_p .
\end{equation}
\end{lemma}

\begin{proof}
Write $b_{ij}=b(z_i,z_j)$. If an index occurs only once in $b_{ij}b_{kl}$, integration in that index gives zero. Consequently,
\begin{align}
 \E_t|\U(b)|^2
 &=\frac1{(N-1)^2}\sum_{i\ne j}\E_t\big[|b_{ij}|^2+b_{ij}b_{ji}\big]\notag\\
 &\le\frac{2N}{N-1}\|b\|_2^2\le4\|b\|_2^2 .
\end{align}
Applying~\eqref{eq:nonident} with $n=N$ and the kernels $\frac{N}{N-1}(b(z,z')+b(z',z))$ gives
\begin{equation}
 \|\U(b)\|_j\le Cj\left(\|b\|_2+\sqrt{j/N}\,d_2(b)+\frac jN\|b\|_\infty\right),
\end{equation}
which implies~\eqref{eq:moment}. For a fixed bounded canonical $b$ we obtain $\limsup_N\|\U(b)\|_j\le Cj\|b\|_2$.

For a bounded canonical $h$ of $L^2$ norm at most $L>0$, take the smallest even $j\ge q$. Since $j\le 3q$, for $A$ an absolute constant sufficiently large we have
\begin{align}
 \limsup_N \E_t (|\U(h)|-ALq)_+
 &\le (ALq)^{1-j}\limsup_N\E_t|\U(h)|^j\notag\\
 &\le ALq\left(\frac{Cj}{Aq}\right)^j\le ALq e^{-2j}\le AL e^{-q}.
\end{align}
Denote by $\Pi_i$ integration in the $i$-th argument and take
$h=(1-\Pi_1)(1-\Pi_2)(b\ind_{\{|b|\le M\}})$. The two orthogonal projections commute and their product fixes $b$, by closedness of the space of canonical kernels. Thus $\|h\|_2\le L$ and
\begin{equation}
 \limsup_N \E_t|\U(b_N)-\U(h)|
 \le 2\limsup_N\|b_N-h\|_2
 \le 2\|b\ind_{\{|b|>M\}}\|_2\xrightarrow[M\to\infty]{}0 .
\end{equation}
The function $y\mapsto (|y|-ALq)_+$ is $1$-Lipschitz. This proves~\eqref{eq:tail}, the case $L=0$ following directly from the second moment bound.

For later use, if the $Y_i$ are independent centered random vectors in a Hilbert space, then
\begin{equation}\label{eq:singlemoment}
 \E\left|\sum_iY_i\right|^p\le 2^p\sum_i\E|Y_i|^p,\qquad 1\le p\le2.
\end{equation}
Indeed, with independent copies and signs as above,
\begin{align}
 \E\Big|\sum_iY_i\Big|^p
 &\le \E\E_\varepsilon\Big|\sum_i\varepsilon_i(Y_i-\widetilde Y_i)\Big|^p
 \le \E\Big(\sum_i|Y_i-\widetilde Y_i|^2\Big)^{p/2}\notag\\
 &\le \sum_i\E|Y_i-\widetilde Y_i|^p\le 2^p\sum_i\E|Y_i|^p .
\end{align}
To prove~\eqref{eq:triple}, partition the indices independently and uniformly into three classes $I,J,K$. Each ordered triple of distinct indices belongs to $I\times J\times K$ with probability $1/27$. For fixed classes, writing $G_{ijk}=G(z_i,z_j,z_k)$, we have
\begin{align}
 \E_t\Big|\sum_{I\times J\times K}G_{ijk}\Big|^p
 &\le 2^p\sum_{i\in I}\E_t\Big|\sum_{J\times K}G_{ijk}\Big|^p
 \le 2^{2p}\sum_{I\times J}\E_t\Big|\sum_{k\in K}G_{ijk}\Big|^p\notag\\
 &\le 2^{3p}|I||J||K|\|G\|_p^p.
\end{align}
At each step we applied~\eqref{eq:singlemoment} conditionally on the variables in the other two classes. Taking the $p$-th root, averaging over the partition and multiplying by $27/(N-1)^2$ gives~\eqref{eq:triple}.
\end{proof}

\subsection{Comparison with the Vlasov flow}\label{sec:vacuum}
In the remainder of the proof of Theorem~\ref{thm:main} we use the normalization~\eqref{eq:newton}, write $D_N$ for the derivative along this system including the time derivative, and put $\alpha=1+\rs$. In order to use~\eqref{eq:change} we will need to differentiate the logarithm of $f_t$. Since we make no assumption of strict positivity, let us first explain how to truncate this logarithmic derivative. The estimates on the characteristic solution used here are proved in Appendix~\ref{sec:continuum}.

By~\eqref{eq:weight} the values of $w$ on each unit cube are
comparable, so the cube suprema are summable, also after multiplication
by $1+|v|^2$. The same holds for $w_t$ uniformly on $[0,T]$.
In particular $w_t$ tends to zero uniformly at infinity. We have
\begin{equation}\label{eq:envelope}
 \int_{\R^\rdim}\sup_{x,\ |v'-v|\le P} w(x,v')\dd v\le C(1+P)^\rdim .
\end{equation}
Indeed the supremum is bounded by a constant times the integral
of $w$ over $\R^\rdim\times B(v,P+1)$ by local comparison. Along
any characteristic of bounded acceleration the weights $w_t$
at two times are comparable, since
$\frac{\mathrm d}{\mathrm d t}(x-tv,v)=(-t\dot v,\dot v)$.

\smallskip
\noindent\emph{A sufficient condition on the initial density.}\enspace We verify~\eqref{eq:length} for~\eqref{eq:easy}. By rescaling $g$
by a constant in the construction we may suppose $g\le1$. Put
\begin{equation}
 M=g^{1/5}+|\nabla^2 g|,\qquad
 l=(g/M)^{1/2}\ \text{ on }\{g>0\},\qquad l=0\ \text{ elsewhere}.
\end{equation}
Then $l\le g^{2/5}$, so $l^{1/2}\le M$. On $B(z,l(z))$ the Hessian
is bounded by $C M(z)$. Taylor expansion at $z$ in the direction
opposite to the gradient gives
\begin{equation}
 |\nabla g(z)|\le g(z)/l(z)+C l(z) M(z)\le Cg(z)/l(z)
\end{equation}
at positive points. Hence $g(y)$ is comparable to $g(z)$ and
$M(y)\le C M(z)$ for $|y-z|\le c l(z)$ with $c>0$ sufficiently small.
Thus $\mathsf a_0(z)=\inf_y(l(y)+|y-z|)$ is Lipschitz and comparable to $l$.
Since $l^2M=g$ and $M$ is bounded, we obtain
\begin{align}
 f_0&=wMl^2\le Cw\mathsf a_0^2,\notag\\
 \mathsf a_0|\nabla f_0|+\mathsf a_0^2|\nabla^2f_0|
 &\le Cw\big(g+l|\nabla g|+l^2|\nabla^2g|\big)\le Cf_0,
\end{align}
where we used~\eqref{eq:weight}. It remains to integrate
\begin{equation}
 f_0\mathsf a_0^{-5/2}\le Cwg^{-1/4}M^{5/4}
 \le Cw\big(1+g^{-1/4}|\nabla^2g|^{5/4}\big)
 \quad\text{on }\{g>0\}.
\end{equation}
By polarization it suffices to use finitely many second directional
derivatives. On any unit interval in one such direction denote the
restriction by $G$. For each dyadic $A\le\|\nabla^2 g\|_\infty$
partition into equal intervals of length comparable to $c A^2$,
taking $c$ small depending on the norm in~\eqref{eq:easy}. Retain
those meeting $\{A\le |G''|<2A\}$. On a retained interval $I$,
$A/2\le |G''|\le 3A$, so the retained intervals over all $A$ have
bounded overlap. In the convex case $G(y)\ge A|y-y_0|^2/4$ for a
minimum point $y_0$ on $\bar I$, also if it is an endpoint. In the
concave case $G(y)\ge A(y-\inf I)(\sup I-y)/4$ by comparison with
the chord. In either case
\begin{equation}
 \int_{I\cap\{G>0\}}G^{-1/4}|G''|^{5/4}
 \le C A |I|^{1/2}\le C' |I| .
\end{equation}
Sum, apply Fubini on unit cubes in the corresponding coordinates
and use summability of their suprema of $w$. This proves the claim.

\smallskip
\noindent\emph{Transport of the estimates.}\enspace Fix $T<T_*$. Let $Z_{u,t}$ be the Vlasov flow from $t$ to $u$.
Set $\mathsf a_t=\mathsf a_0\circ Z_{0,t}$. The bounds~\eqref{eq:length} hold
uniformly with $f_t,\mathsf a_t,w_t$ in place of $f_0,\mathsf a_0,w$ by transport,
the weight comparison and the bounds on the first two variations.
The functions $\mathsf a_t$ are uniformly Lipschitz in phase space. We abbreviate
$\omega_t^2=w_t$, suppressing the subscript when the time of the
phase coordinate is specified. Write $\sigma_t=1/\mathsf a_t$
and $\ell_t=\nabla_v f_t/f_t$ on $\{f_t>0\}$, and
set the last two quantities to zero elsewhere. We refer to
$\ell_t$ as the velocity score. In particular
\begin{equation}\label{eq:glaeser}
 f_t\ell_t=\nabla_v f_t,\quad
 |\nabla f_t|\le C\omega\sqrt{f_t},\quad
 f_t\sigma_t^2\le C\omega^2,\quad \int f_t\sigma_t^{5/2}\le C .
\end{equation}
Choose a smooth nondecreasing function $\psi$ on $[0,\infty)$
equal to zero on $[0,1]$ and to one on $[2,\infty)$. For $0<b\le1$ put
\begin{equation}\label{eq:regscore}
 \ell_t[b]=\ell_t\,\psi(\mathsf a_t/b),\qquad \sigma_t[b]=(\mathsf a_t+b)^{-1}.
\end{equation}
Let us check the powers of $b$ in the estimates for this truncation. Suppressing $t$, we have on $\{\mathsf a>b\}$
\begin{align}
 |\nabla\ell[b]|&\le \frac{|\nabla^2f|}f+\frac{|\nabla f|^2}{f^2}
 +C\frac{|\nabla f|}{bf}\ind_{\{\mathsf a<2b\}}
 \le C\mathsf a^{-2}\le C\sigma[b]^2,\notag\\
 |\nabla(f\ell[b])|
 &\le |\nabla^2f|+\frac Cb|\nabla f|\ind_{\{\mathsf a<2b\}}
 \le C f\mathsf a^{-2}\le C\omega^2 .
\end{align}
Both derivatives vanish a.e.\ on the complementary set. Using also
$\sigma[b]\le\min(\sigma,b^{-1})$ on $\{f>0\}$, we conclude from~\eqref{eq:glaeser} that
\begin{align}
 |\ell[b]|+|\nabla\log\sigma[b]|&\le C\sigma[b],\qquad
 |\nabla\ell[b]|\le C\sigma[b]^2,\notag\\
 |f\ell[b]|+|\nabla(f\ell[b])|&\le C\omega^2,\qquad
 \int f\sigma[b]^j\le C_j b^{-(j-5/2)_+}\quad(j\ge0).
 \label{eq:scorebounds}
\end{align}
All phase derivatives here and below can be interpreted weakly.
The truncation is Lipschitz for fixed $b$, since it vanishes in
a neighborhood of every zero. Its error is supported where
$\sigma\ge(2b)^{-1}$ up to a null set for $f$. Hence
\begin{equation}\label{eq:scoretail}
 \int f|\ell-\ell[b]|^j\le C\int_{\sigma\ge1/(2b)} f\sigma^j
 \le C (2b)^{5/2-j}\int f\sigma^{5/2}\le C b^{5/2-j},\qquad j=1,2 .
\end{equation}
The different powers for $j=1,2$ will permit the same truncation
on all scales.

\smallskip
\noindent\emph{The stopping argument.}\enspace We give a sufficient condition for Theorem~\ref{thm:main}. The time integral assertion in the following proposition will be useful also for the study of fluctuations. The parameter $m$ controls the size of the correction in~\eqref{eq:change}.

\begin{proposition}\label{prop:criterion}
Under the hypotheses of Theorem~\ref{thm:main}, suppose for every $m\ge1$
there are nonnegative locally Lipschitz
functions $Q_{N,m}$, and constants $A,B\ge1$ independent of $m,N$,
such that
\begin{align}
 e^{-m}P_t\le Q_{N,m}(t)&\le e^m P_t,\notag\\
 \limsup_N\int_0^T\E_t
 (|D_N\log Q_{N,m}|-Am)_+\dd t&\le Be^{-6m}.\label{eq:criterion}
\end{align}
We set the logarithmic derivative equal to zero on the zero set.
Then the conclusions of Theorem~\ref{thm:main} hold. For the
normalization in~\eqref{eq:newton} the integral of any nonnegative
Borel function $G_N$ along the particle trajectory tends to zero in
probability whenever $\int_0^T\E_t G_N\dd t\to0$.
\end{proposition}
\begin{proof}
Write~$\Omega_N$ for the open subset of~$\D^N$ with distinct positions. On this set we have a classical local flow, preserving volume on its domain by zero divergence. Along almost every trajectory the locally Lipschitz comparison
functions satisfy the chain rule almost everywhere in time, by
differentiability almost everywhere, volume preservation and Fubini.
First fix $N$. Denote the local flow by $X_{t,a}$ and the maximal forward lifetime from $a$ by $\tau_*$, measured in absolute time. We claim that for any $R<\infty$ the set
\begin{equation}
 A_R=\left\{\mathbf Z:\tau_*\le T,\quad
          \sup_{a\le t<\tau_*}|X_{t,a}(\mathbf Z)|\le R\right\}
\end{equation}
is Lebesgue null. Indeed, on $A_R$ the positions have limits at $\tau_*$ since the velocities are bounded. Two limiting positions coincide, for otherwise the accelerations would remain bounded and the solution could be continued. Take $t_j=a+j\epsilon$ and set
\begin{equation}
 B_\epsilon=\left\{\mathbf Z:|\mathbf Z|\le R,\quad\min_{i\ne k}|x_i-x_k|\le2R\epsilon\right\}.
\end{equation}
At the last $t_j$ strictly before $\tau_*$ the configuration lies in $B_\epsilon$. Thus by injectivity and preservation of volume on the domain of the local flow,
\begin{align}
 |A_R|&\le\sum_{t_j<T}\left|\left\{\mathbf Z:\tau_*>t_j,\ X_{t_j,a}(\mathbf Z)\in B_\epsilon\right\}\right|\notag\\
 &\le (1+T/\epsilon)|B_\epsilon|\le C_{N,R}(1+T/\epsilon)\epsilon^\rdim
 \xrightarrow[\epsilon\downarrow0]{}0 ,
\end{align}
where the last bound follows by integrating in one position of each pair and summing. Here we used $\rdim\ge2$. Taking the union over positive integers $R$ proves the claim for all bounded trajectories.

Let us now fix an interval~$[a,b]$ of length at most~$1/A$. We start the particles with law~$P_a$ and, with the comparison functions of~\eqref{eq:criterion}, set
\begin{equation}
 E_{N,m}=(|D_N\log Q_{N,m}|-Am)_+.
\end{equation}
Write $\mathbf Z(t)=X_{t,a}(\mathbf Z(a))$ and let $\tau$ be the first time the integral of $E_{N,m}$ along the trajectory reaches one, with $\tau=\infty$ if there is no such time. Almost surely $Q_{N,m}(a,\mathbf Z(a))>0$. Up to $\tau$, as long as the trajectory exists and this density is positive,
\begin{align}
 \log\frac{Q_{N,m}(t,\mathbf Z(t))}{Q_{N,m}(a,\mathbf Z(a))}
 &=\int_a^t D_N\log Q_{N,m}(s,\mathbf Z(s))\dd s\notag\\
 &\ge -Am(t-a)-\int_a^t E_{N,m}(s,\mathbf Z(s))\dd s\ge -m-1.
\end{align}
Using both inequalities in the first line of~\eqref{eq:criterion}, we deduce that
\begin{equation}\label{eq:pathratio}
 Q_{N,m}(t,\mathbf Z(t))\ge e^{-m-1} Q_{N,m}(a,\mathbf Z(a)),\qquad
 P_t(\mathbf Z(t))\ge e^{-3m-1}P_a(\mathbf Z(a)).
\end{equation}
The first lower bound precludes a first zero. For fixed $N,m$ the second precludes escape to infinity by the uniform decay of $P_t$. Hence the volume argument above excludes breakdown up to and including the stopping time, almost surely.

For any nonnegative Borel function $H$, the change of variables $\mathbf Y=X_{t,a}(\mathbf Z)$ gives
\begin{align}
 \E_{P_a}\big[\ind_{\{\tau>t\}}H(\mathbf Z(t))\big]
 &=\int_{\{\tau>t\}} H(X_{t,a}(\mathbf Z))P_a(\mathbf Z)\dd\mathbf Z\notag\\
 &\le e^{3m+1}\int_{\{\tau>t\}} H(X_{t,a}(\mathbf Z))P_t(X_{t,a}(\mathbf Z))\dd\mathbf Z\notag\\
 &\le e^{3m+1}\E_t H .\label{eq:survivor}
\end{align}
Taking $H=E_{N,m}(t,\cdot)$ and integrating in time, we obtain
\begin{equation}
 \PP_{P_a}(\tau\le b)
 \le \E_{P_a}\int_a^{b\wedge\tau} E_{N,m}(t,\mathbf Z(t))\dd t
 \le 
 e^{3m+1}\int_a^b\E_t E_{N,m}(t)\dd t.
\end{equation}
In particular the upper limit of this probability is at most $eB e^{-3m}$. Given $\epsilon>0$ and a Borel set $A_N$, let $E_N$ be the event of breakdown by time $b$, arrival in $A_N$ at time $b$ or accumulation of an integral of $G_N$ exceeding $\epsilon$ on $[a,b]$. By~\eqref{eq:survivor} with $H=\ind_{A_N}$ and $H=G_N(t,\cdot)$, respectively,
\begin{align}
 \PP_{P_a}(E_N)
 &\le\PP_{P_a}(\tau\le b)+\E_{P_a}\left[\ind_{\{\tau>b\}}\ind_{A_N}(\mathbf Z(b))
 +\frac1\epsilon\int_a^{b\wedge\tau} G_N(t,\mathbf Z(t))\dd t\right]\notag\\
 &\le\PP_{P_a}(\tau\le b)+e^{3m+1}\left(P_b(A_N)+\epsilon^{-1}\int_a^b\E_tG_N(t)\dd t\right).
\end{align}
If $P_b(A_N)\to0$ and the integral on the right tends to zero, we first let $N\to\infty$, then $m\to\infty$. Since $E_N$ is an event in the initial variables independent of $m$, the conclusion $\PP_{P_a}(E_N)\to0$ transfers to any initial subprobabilities contiguous to $P_a$. Measurability follows from continuity on the open domains of the local flow and integration of Borel functions. At each endpoint of a finite partition into intervals of length at most $1/A$, use the law restricted to surviving trajectories as the initial subprobability for the next interval. Induction gives the three assertions on $[0,T]$.

One can insert $t_N$ in the partition. The preceding bounds are
uniform for varying endpoints, since the full time integral bounds
the one on any subinterval. This proves the asserted contiguity.
For $k=o(N)$ and $|\varphi_N|\le1$ on $\D^k$, set
$L_N=\lfloor N/k\rfloor$ and average over disjoint blocks,
\begin{equation}
 B_N=\frac1{L_N}\sum_{l=0}^{L_N-1}
       \varphi_N(z_{lk+1},\ldots,z_{lk+k}).
\end{equation}
Under $P_{t_N}$ the variance is at most $1/L_N$ by independence.
Hence $B_N-\int\varphi_N f_{t_N}^{\otimes k}$ tends to zero
in probability also under $Q_N(t_N)$.
Writing $c_N=\int\varphi_N f_{t_N}^{\otimes k}$, we thus obtain for every $\epsilon>0$,
\begin{align}
 \left|\int\varphi_N\dd(Q_{N,k}(t_N)-f_{t_N}^{\otimes k})\right|
 &=\left|\int(B_N-c_N)\dd Q_N(t_N)\right|\notag\\
 &\le\epsilon+2 Q_N(t_N)(|B_N-c_N|>\epsilon).
\end{align}
The equality uses symmetry. Since the right-hand side tends to $\epsilon$ and both the observable and the time may vary with $N$, this proves~\eqref{eq:TV}.

Set $L_t(z,z')=K(x-x')-F_t(x)$ and
$\Delta_i=(N-1)^{-1}\sum_{j\ne i}L_t(z_i,z_j)$. For
$1<p<\min(2,\rdim/\alpha)$ we have $\sup_z\E_{z'}|L_t(z,z')|^p<\infty$
uniformly in time. Indeed, the integral near the origin is bounded by $C\|\rho_t\|_\infty\int_0^1 r^{\rdim-1-p\alpha}\dd r$. Since $\E_t[L_t(z_i,z_j)\mid z_i]=0$, applying~\eqref{eq:singlemoment} conditionally on $z_i$ yields
\begin{align}
 \E_t|\Delta_i|^p
 &\le\frac{2^p}{(N-1)^p}\sum_{j\ne i}\E_t|L_t(z_i,z_j)|^p
 \le C_p N^{1-p},\notag\\
 \E_t\frac1N\sum_i|\Delta_i|&\le\left(\frac1N\sum_i\E_t|\Delta_i|^p\right)^{1/p}
 \le C_p N^{1/p-1}.
\end{align}
Apply the assertion for time integrals to this average. To conclude, let $(\bar x_i(t),\bar v_i(t))=\Phi_t(z_i(0))$. Subtraction of the equations gives
\begin{align}
 \frac{\dd}{\dd t}\big(|x_i-\bar x_i|+|v_i-\bar v_i|\big)
 &\le |v_i-\bar v_i|+|F_t(x_i)-F_t(\bar x_i)|+|\Delta_i|\notag\\
 &\le |v_i-\bar v_i|+\|\nabla F_t\|_\infty|x_i-\bar x_i|+|\Delta_i|
\end{align}
a.e.\ in time. Gronwall's inequality, followed by summation, gives
\begin{equation}
 \frac1N\sum_i\sup_{t\le T}|z_i(t)-\Phi_t(z_i(0))|
 \le C_T\int_0^T\frac1N\sum_i|\Delta_i(t)|\dd t
\end{equation}
on surviving paths.

Finally put $b=\sqrt{(N-1)/N}$ and $D_b(x,v)=(x,bv)$. For the
normalization $1/N$ the solution is $D_b\widetilde z_i(bt)$, where
$\widetilde z$ solves~\eqref{eq:newton} with data $D_{1/b}z_i(0)$.
For $a$ near one,
\begin{equation}
 \|\sqrt{(D_a)_\# f_t}-\sqrt{f_t}\|_2\le C|a-1|.
\end{equation}
Indeed~\eqref{eq:glaeser} implies
$\||v|\nabla_v\sqrt{f_t}\|_2\le C$. Differentiate
$a^{-\rdim/2}\sqrt{f_t(x,v/a)}$ in $a$, first replacing $\sqrt f$ by
$\sqrt{f+\epsilon}-\sqrt\epsilon$, and use dominated convergence.
Also $\partial_t\sqrt{f_t}$ is uniformly bounded in $L^2$ by the
equation and the same approximation. Thus the square roots of the
densities $f_{bt}$ and $f_t$ differ by $O_T(|1-b|)$ in $L^2$.
To see the effect of taking tensor powers, let $g,h$ be probability densities. Then
\begin{align}
 \left\|\sqrt{g^{\otimes N}}-\sqrt{h^{\otimes N}}\right\|_2^2
 &=2\left(1-\left(\int\sqrt{gh}\right)^N\right)
 \le N\|\sqrt g-\sqrt h\|_2^2 .
\end{align}
Factoring the difference of densities and using Cauchy--Schwarz, we deduce that
\begin{align}
 &\|((D_{1/b})_\# f_0)^{\otimes N}-P_0\|_{\TV}
 +\sup_{t\le T}\|((D_b)_\# f_{bt})^{\otimes N}-P_t\|_{\TV}\notag\\
 &\hspace{25mm}\le C_T\sqrt N\big(|1-b|+|1-1/b|\big)\le C_T N^{-1/2}.
\end{align}
This transfers contiguity under both changes. Finally
$\sup_{t\le T}|D_b\Phi_{bt}(D_{1/b}z)-\Phi_t(z)|
\le C_T|1-b|(1+|v|)$ by the characteristic equations and Gronwall.
The empirical mean of $1+|v|$ is bounded in probability by initial
contiguity. This proves the last assertion.
\end{proof}

\begin{remark}[Weak duality solutions]
The one-time conclusions also apply to symmetric weak duality
solutions in the sense of~\cite[Definition A.1]{BDJ} with initial
probability densities contiguous to $P_0$. Indeed for a symmetric
terminal test of modulus at most one at time $\tau\le T$ use the
bounded backward solution in that definition. On the open set of
initial points surviving through $\tau$, its initial trace agrees
almost everywhere with the terminal test composed with the flow.
To verify this, on any relatively compact open subset of that set,
transport a compactly supported smooth initial test by the flow.
Its support stays in a compact subset of the collision-free domain.
Indeed, let $u$ be the bounded backward solution with terminal test $\varphi$, $A_\tau$ the set of initial configurations surviving through $\tau$ and $\psi\in C_c^\infty(A_\tau)$. For $\psi_t=\psi\circ X_{0,t}$ extended by zero off the transported support, the backward equation and zero divergence give
\begin{align}
 \int u(0,\mathbf Z)\psi(\mathbf Z)\dd\mathbf Z
 &=\int \varphi(\mathbf Y)\psi_\tau(\mathbf Y)\dd\mathbf Y\notag\\
 &=\int \varphi(X_{\tau,0}(\mathbf Z))\psi(\mathbf Z)\dd\mathbf Z .
\end{align}
Here $\psi_t$ is admissible by $C^1$ approximation on the compact tube swept out by its support, and the endpoint identities follow by weak-$*$ continuity. Thus the two integrands paired with $\psi$ agree a.e.\ on $A_\tau$. Write $Q_N^{\rm w}$ and $Q_N^{\rm cl}$ for the weak and classical laws, respectively, using the zero-path convention for the latter. By duality and absolute continuity of the initial law,
\begin{equation}
 \left|\int\varphi\dd(Q_N^{\rm w}(\tau)-Q_N^{\rm cl}(\tau))\right|
 \le 2 Q_N(A_\tau^c)\le 2 Q_N(A_T^c)\xrightarrow[N\to\infty]{}0 .
\end{equation}
Symmetrization extends this estimate to arbitrary bounded continuous tests of modulus at most one, hence to total variation by regularity.
\end{remark}

\subsection{Decomposition of the logarithmic derivative}\label{sec:setup}
We turn to the verification of~\eqref{eq:criterion}. Let us first compute the logarithmic derivative for $P_t$ itself. This computation will indicate which terms have to be corrected and, in particular, at which scales the absolute value estimate already suffices.

We can increase the exponent in~\eqref{eq:K}. We always work with
$\alpha=\rdim/2+e=1+\rs$ after this increase and set
\begin{equation}
 x_*=\tfrac12-e,\qquad \rho=\rdim-\alpha,\qquad
 \eta=\rho/\rdim,\qquad \theta=\alpha/\rdim .
\end{equation}
Thus $x_*>0$ is the gain after averaging in time. We reserve $x$ for
a position. Denote by $\Pi_i$ integration of variable $i$ against
$f_t$ and let $\Proj=\prod_i(1-\Pi_i)$ on kernels of two or three
variables. The derivative $\M$ along the Vlasov flow, including
one time derivative, commutes with these projections by transport.
The product rule gives, $P_t$-almost everywhere,
\begin{equation}\label{eq:logP}
 D_N=\M+\sum_i\Delta_i\cdot\nabla_{v_i},\qquad
 D_N\log P_t=\U(\Proj[K(x_1-x_2)\cdot\ell_t(z_1)]) .
\end{equation}
Indeed, by transport of $f_t$ and~\eqref{eq:glaeser},
\begin{align}
 D_N\log P_t
 &=\sum_i\Delta_i\cdot\ell_t(z_i)
 =\frac1{N-1}\sum_{i\ne j}
 (K(x_i-x_j)-F_t(x_i))\cdot\ell_t(z_i),\notag\\
 \Pi_1[K(x_1-x_2)\cdot\ell_t(z_1)]
 &=\int K(x_1-x_2)\cdot
 \left(\int\nabla_v f_t(x_1,v)\dd v\right)\dd x_1=0.
\end{align}
Thus centering in the second variable gives the subtraction in
the first line, and centering in the first leaves it unchanged.

Fix a smooth radial nonincreasing cutoff $\chi$, equal to one in
the unit ball and zero outside the ball of radius two. For dyadic
$r\le r_0\ll1$ let $K_r=K(\chi(\cdot/r)-\chi(2\cdot/r))$, and
$K_{\rm far}=K(1-\chi(\cdot/r_0))$. Every such piece is extended
by zero at zero. Use $k_r,k_{\rm far}$ for the corresponding
projected kernels in~\eqref{eq:logP}. We have
\begin{equation}
 \|k_{\rm far}\|_2\le C_{r_0},\qquad
 \|k_r\|_1\le C r^\rho,\qquad \|k_r\|_2\le C r^{-e}.
\end{equation}
In fact, for $j=1,2$ and any vector function $q$, we have
\begin{align}
 \nn{\Proj[K_r(x_1-x_2)\cdot q(z_1)]}_j^j
 &\le C\int |q(z_1)|^jf_t(z_1)
 \int |K_r(x_1-y)|^j\rho_{f_t}(y)\dd y\dd z_1\notag\\
 &\le C r^{\rdim-j\alpha}\int |q|^jf_t .
\end{align}
Here we used boundedness of $\rho_{f_t}$, and for $q=\ell_t$
the last integral is bounded by~\eqref{eq:glaeser}. For $K_{\rm far}$
one simply uses its supremum norm. We use $r=N^{-c}$, $h=h_0r^a$, and the
following choices. All terminating decimals are exact.
\begin{equation}\label{eq:table}
\begin{array}{c|ccccc}
 \rdim&e&a&c_0&c_1&c_2\\ \hline
 2&e&2x_*-\epsilon&1/\rho+\epsilon&c_0&c_0\\
 3&.402&.19598&.38&.703&.915\\
 4&.455&.08998&.338&.58&.65\\
 5&.5-x_*&x_*&1/3&.5&.5\\
 \ge6&.5-x_*&x_*&1/\rho+\epsilon&c_0&c_0
\end{array}
\end{equation}
In dimension two take $e<5-\sqrt{22}$ sufficiently close to this
upper bound. In dimensions at least five take $x_*>0$ sufficiently
small. Then choose $\epsilon>0$ sufficiently small. The original
force bound is preserved by choosing the enlarged exponent this way.
All parameters are fixed before taking $N\to\infty$.
Take $h_0$ small in terms of the field bounds, and $r_0$ dyadic so
small that $r<h$ and the smallness conditions below hold.

The same pair primitive is used in three ways. Empty ranges
are omitted.
\begin{enumerate}
 \item For $c\le c_0$ we use a time primitive on two characteristics.
 \item For $c_0<c\le c_1$ we shift the velocity in the force
       argument of this primitive.
 \item For $c_1<c\le c_2$ we use a displacement in position.
\end{enumerate}
Since $c_2\rho>1$, the sum of the remaining terms satisfies
\begin{equation}
 \sum_{r<N^{-c_2}}\|\U(k_r)\|_1
 \le \sum_{r<N^{-c_2}}\frac{N(N-1)}{N-1}\|k_r\|_1
 \le C N\sum_{r<N^{-c_2}} r^\rho\le C N^{1-c_2\rho}.
\end{equation}
Throughout, norms of random variables and the notation $\Pe$
refer to the product $P_t$ unless specified otherwise. The constant
$C$ may depend on the fixed
exponents, $\rdim,T,C_K$, the bounds in~\eqref{eq:length}, the
weight, and the field bounds through order two on $[0,T]$.
Write $\gamma$ for a strictly positive constant independent of
$N,r,t$, possibly smaller at each occurrence. When we bound an
expression by a negative power of $N$ we mean $O(N^{-\gamma})$,
uniformly on the range in question. We collect the power checks
in Appendix~\ref{sec:powers}.

\smallskip
\noindent\emph{Truncation near the vacuum.}\enspace Throughout $c\le c_2$ put
\begin{equation}\label{eq:floor}
 \A=N r^\rho,\quad \lambda=N^{-1}r^{1-\alpha-\kappa},
 \quad\beta=1+2e,\quad b=\max\{r^\beta,\lambda^{2/3}\}.
\end{equation}
Choose $\kappa>0$ sufficiently small. We have $\lambda=o(1)$
uniformly, and $\A\lambda=r^{2x_*-\kappa}$. Consider replacing
$\ell$ by $\ell[b]$ in a projected pair statistic with force
$K_r$. First truncate at $r^\beta$. By the preceding estimate
with $j=2$ and~\eqref{eq:scoretail},
\begin{align}
 \nn{\Proj[K_r\cdot(\ell_t-\ell_t[r^\beta])]}_2
 &\le C r^{\rdim/2-\alpha}
 \left(\int f_t|\ell_t-\ell_t[r^\beta]|^2\right)^{1/2}\notag\\
 &\le C r^{-e+\beta/4}=C r^{x_*/2}.\label{eq:scorefirst}
\end{align}
If $b>r^\beta$, use instead $j=1$ for the further truncation.
By monotonicity of $\psi$,
\begin{align}
 \nn{\U(\Proj[K_r\cdot(\ell_t[r^\beta]-\ell_t[b])])}_1
 &\le C N r^\rho\int f_t|\ell_t-\ell_t[b]|\notag\\
 &\le C\A b^{3/2}=C\A\lambda=C r^{2x_*-\kappa}.
\end{align}
For each fixed $r$, eventually $b=r^\beta$. Since $2x_*-\kappa>0$, dominated convergence on the dyadic scales shows that the errors of this second truncation vanish in summed $L^1$-norm. On the third range one may use the
$L^1$-norm from the outset, since
\begin{equation}\label{eq:floorsmall}
 \A b^{3/2}\le \A r^{3\beta/2}+r^{2x_*-\kappa}=O(N^{-\gamma}).
\end{equation}

\smallskip
\noindent\phantomsection\label{sec:aim}\emph{Reduction to an estimate on each scale.}\enspace For each retained scale we construct a primitive $S_r$ such that
\begin{gather}
  \U(k_r)-D_NS_r=\U(a_{r,N})+\mu_{r,N}+E_{r,N},\notag\\
  \|a_{r,N}\|_2+|\mu_{r,N}|\le C r^\gamma ,\qquad
  \sum_r\int_0^T\E_t|E_{r,N}|\dd t=o(1).\label{eq:goal}
\end{gather}
Here $\mu_{r,N}$ is deterministic, and the canonical kernels
$a_{r,N}$ converge in $L^2$ at fixed $r,t$. The correction
to $\log P_t$ will be the negative sum of the $S_r$, truncated
at $m r^{\xi_0}$ for a sufficiently small fixed $\xi_0>0$.
In particular, in the last two ranges we need only bound the
first moment of $|\U(k_r)|$ on the event of truncation, since
there all terms on the right of~\eqref{eq:goal} are small after
summation. This observation will allow the same truncation
argument for the two displacements.

\subsection{Time integration along a pair of characteristics}\label{sec:pair}
Write $Z_{u,t}=(X_{u,t},V_{u,t})$ for the Vlasov flow from $t$ to $u$. For the first two ranges we integrate a pair along this flow, with one modification. In dimension two use the accelerations
\begin{equation}\label{eq:partner}
 F_w(x_i)+\frac{K^{[R]}(x_i-x_j)}{N-1},\qquad
 K^{[R]}(y)=K(y)(1-\chi(y/R)),\quad R=r^{.46},
 \qquad \{i,j\}=\{1,2\}.
\end{equation}
Write $K^{[R]}=0$ in other dimensions. In this subsection $z_i(u)$
denotes the phase at time $u$ on the chosen pair of characteristics
with prescribed endpoint at $t$. For $\rdim\ge3$ these are just
$z_i(u)=Z_{u,t}(z_i)$. Denote the differences by $Y(u),W(u)$.
In the first range put
\begin{equation}\label{eq:G}
 G_u(z_1,z_2)=K_r(x_1-x_2)\cdot\ell_u[b](z_1)
 \left(1-\chi\left(\frac{v_1-v_2}{\lambda\sigma_u[b](z_1)}\right)\right).
\end{equation}
In the second range omit the
velocity cutoff in~\eqref{eq:G}. For $u_0=(t-h)\vee0$ set
\begin{align}
 B_t&=\int_{u_0}^t(1-(t-u)/h)G_u(z_1(u),z_2(u))\dd u,\notag\\
 A_t&=\frac1h\int_{u_0}^t G_u(z_1(u),z_2(u))\dd u,\qquad S=\U(\Proj B_t).
 \label{eq:BA}
\end{align}
The choice of the weight in $B_t$ is useful here. Differentiating the upper endpoint recovers the original kernel, while differentiating the weight gives the time average with the opposite sign. There is no contribution at the lower endpoint, even for $t<h$, since in this case the endpoint is fixed. Differentiating along the pair flow and then centering, we find
\begin{equation}\label{eq:transport}
 \M\Proj B_t=\Proj(G_t-A_t)-\frac1{N-1}\Proj\left[
 \sum_{i\ne j\le2} K^{[R]}(x_i-x_j)\cdot\nabla_{v_i} B_t\right].
\end{equation}
Here and below the two indices in this sum belong to $\{1,2\}$.
The lower endpoint has zero weight when it moves. In~\eqref{eq:transport}
we commute only the Vlasov derivative with the projection.

\begin{lemma}\label{lem:pair}
Uniformly on both ranges we have, for $1<p<2$,
\begin{align}
 \|B_t\|_2+h\|A_t\|_2&\le C r^{x_*}\sqrt h,\label{eq:B2}\\
 \|B_t(z,\cdot)\|_2+\|B_t(\cdot,z)\|_2
 &\le C \sigma_t[b](z)r^{x_*}\sqrt h,\label{eq:rows}\\
 \|\nabla_{v_1,v_2}B_t\|_p
 &\le C_p r^{(\rdim-1)/p+1-\alpha}h^{1/p}
 (h/r+b^{-(2-5/(2p))_+}).\label{eq:Bp}
\end{align}
In~\eqref{eq:Bp} one may delete $h/r$ when only differentiating the
score in the second range. When using the velocity cutoff,
$\|B_t\|_\infty\le C r^{1-\alpha}/\lambda$.
\end{lemma}
\begin{proof}
The pair flow preserves Lebesgue measure. Its acceleration has Lipschitz
constant $L\le C(1+\ind_{\{\rdim=2\}}N^{-1}R^{-\alpha-1})$, with
$h^2L\ll1$. Its displacement from independent Vlasov characteristics
in phase space is bounded by $C\ind_{\{\rdim=2\}}N^{-1}hR^{-\alpha}$,
by integrating the additional force and applying Gronwall.
Thus $\omega$ is comparable at either time along either path.
The same holds for $\sigma[b]$. In dimension two
$N^{-1}hR^{-\alpha}\le C\lambda\le C b$ because
$a-.46\alpha+\alpha-1>0$. Thus $\mathsf a_u$ changes by at most $Cb$
relative to its constant value on an independent characteristic.
This is the only place where the pair flow affects the truncation.
If $|Y(u)|\le2r$, double integration of the relative acceleration,
which is bounded by $CL|Y|$, yields
\begin{equation}\label{eq:geo}
 |Y(u+\tau)-Y(u)-\tau W(u)|
 \le CL\tau^2(r+|\tau|\,|W(u)|)
\end{equation}
on the interval. In fact, with the supremum taken between
$u$ and $u+\tau$, we have
\begin{align}
 \sup_s|Y(s)|&\le 2r+|\tau|\,|W(u)|+CL\tau^2\sup_s|Y(s)|,\notag\\
 \left|\int_0^\tau(\tau-s)\dot W(u+s)\dd s\right|
 &\le CL\tau^2\sup_s|Y(s)|\le CL\tau^2(r+|\tau|\,|W(u)|).
\end{align}
Denote by $E$ the set of $u\in[u_0,t]$ for which $|Y(u)|\le 2r$.
If $u,u+\tau\in E$, then
\begin{equation}
 |\tau|\,|W(u)|\le 4r+CLh^2(r+|\tau|\,|W(u)|),
 \qquad |E|\le Cr/|W(u)|.
\end{equation}
In the presence of the velocity cutoff, at each time contributing to
$B_t$ we have $|W(u)|\ge\lambda\sigma_u[b](z_1(u))$. Hence
$|E|\,|G_u(z_1(u),z_2(u))|\le C r^{1-\alpha}/\lambda$,
which proves the supremum bound. For $J\ge0$ supported in $E$,
H\"older's inequality gives
\begin{equation}\label{eq:occupation}
 \left(\int J(u)\dd u\right)^p
 \le |E|^{p-1}\int_E J(u)^p\dd u
 \le C_p\int_E (r/|W(u)|)^{p-1}J(u)^p\dd u .
\end{equation}
At fixed first endpoint the map from the second endpoint to
$(Y(u),W(u))$ is a change of variables with Jacobian bounded above
and away from zero. To see this, vary only $z_j$ by $(y,w)$,
and denote by $\delta$ the resulting difference. Integration of the
equations for the two paths gives
\begin{align}
 \max_{l=1,2}\sup_{s\in[u,t]}|\delta x_l(s)|
 &\le |y|+h|w|+CLh^2\max_{l=1,2}\sup_{s\in[u,t]}|\delta x_l(s)|,\notag\\
 |\delta Y(u)\mp(y+(u-t)w)|+h|\delta W(u)\mp w|
 &\le CLh^2(|y|+h|w|),
\end{align}
where the minus sign is for $j=1$. In the norm $|y|+h|w|$
the free linear map and its inverse have norm at most two.
Composing with its inverse thus gives the identity plus a map
of Lipschitz constant less than $1/2$. This proves injectivity
and the Jacobian bounds, since the rescaling of the velocity in
the domain and range cancels in the determinant.
Moreover $|W(u)-(v_1-v_2)|\le C$ by boundedness of the accelerations.
It follows that for $0\le b'<\rdim$,
\begin{equation}\label{eq:occint}
 \sup_{z_i}\int\ind_{\{|Y(u)|\le2r\}}|W(u)|^{-b'}
                  \omega(z_j)^2\dd z_j\le C_{b'}r^\rdim.
\end{equation}
Indeed for $i=1$, put $m(v)=\sup_{x,\,|v'-v|\le C}w(x,v')$.
By~\eqref{eq:envelope}, $m\in L^1\cap L^\infty$. The integral
on the left of~\eqref{eq:occint} is bounded by
\begin{equation}
 C\int_{|Y|\le2r}\int |W|^{-b'}m(v_1-W)\dd W\dd Y
 \le Cr^\rdim\left(\|m\|_\infty
 \int_{|W|\le1}|W|^{-b'}\dd W+\|m\|_1\right).
\end{equation}
For $i=2$ one replaces $v_1-W$ by $v_2+W$.

Put $\Sigma=\sigma_u[b](z_1(u))$ and
$\Sigma_1=\sigma_t[b](z_1)$. We have $\Sigma\asymp\Sigma_1$.
By~\eqref{eq:occupation} with $p=2$,
\begin{align}
 |B_t|^2+h^2|A_t|^2
 &\le C r^{1-2\alpha}\Sigma_1^2
 \int_{u_0}^t\frac{\ind_{\{|Y(u)|\le2r\}}}{|W(u)|}\dd u,\notag\\
 \Pi_2(|B_t|^2+h^2|A_t|^2)
 &\le C h r^{\rdim+1-2\alpha}\Sigma_1^2,\notag\\
 \Pi_1(|B_t|^2+h^2|A_t|^2)
 &\le C h r^{\rdim+1-2\alpha}.
\end{align}
In the last two lines we used~\eqref{eq:occint} with $b'=1$
and respectively $f_t\le C\omega^2$ and $f_t\Sigma_1^2\le C\omega^2$
in the integrated variable. Since $\rdim+1-2\alpha=2x_*$
and $\sigma_t[b]\ge1/2$, this proves~\eqref{eq:B2}--\eqref{eq:rows}.

Let $\partial$ be a derivative in either endpoint velocity.
The preceding variation estimate with $h$ replaced by $t-u$
gives $|\partial x_l(u)|\le C(t-u)$ and $|\partial v_l(u)|\le C$.
On the support of the derivative of the cutoff we have
$\lambda\Sigma\le |W(u)|\le2\lambda\Sigma$. Thus
\begin{align}
 |\partial K_r(Y(u))|&\le Cr^{-\alpha-1}(t-u)\ind_{\{|Y(u)|\le2r\}},
 \qquad |\partial(\ell_u[b](z_1(u)))|\le C\Sigma^2,\notag\\
 \abs{\partial\left[\chi\left(\frac{W(u)}{\lambda\Sigma}\right)\right]}
 &\le C\left(\frac{|\partial W(u)|}{|W(u)|}
             +|\partial\log\Sigma|\right)
 \le C\left(\frac1{|W(u)|}+\Sigma\right).
\end{align}
By the product rule the differentiated integrand is bounded by
\begin{equation}\label{eq:intder}
 C r^{-\alpha}\ind_{\{|Y(u)|\le2r\}}\Sigma
 \left(\frac{t-u}{r}+\Sigma+\frac1{|W(u)|}\right).
\end{equation}
For $j=1,2$, apply~\eqref{eq:occupation} and integrate in the
second point first. We obtain
\begin{align}
 &\nn{r^{-\alpha}\int_{u_0}^t\ind_{\{|Y(u)|\le2r\}}\Sigma^j\dd u}_p^p
 \notag\\
 &\quad\le C_p r^{p-1-\alpha p}
 \int_{u_0}^t\int f_t(z_1)\Sigma_1^{jp}
 \left(\int_{\{|Y(u)|\le2r\}}\frac{f_t(z_2)}{|W(u)|^{p-1}}\dd z_2\right)
 \dd z_1\dd u\notag\\
 &\quad\le C_p h r^{\rdim-1+p-\alpha p}b^{-(jp-5/2)_+}
\end{align}
by~\eqref{eq:occint} and~\eqref{eq:scorebounds}. For $j=1$
multiply the $p$-th root by $h/r$. For the last term
of~\eqref{eq:intder}, which comes only from the speed cutoff, we
use Minkowski's inequality before integrating in velocity. This gives
\begin{align}
 &\nn{r^{-\alpha}\int_{u_0}^t
 \ind_{\{|Y(u)|\le2r\}}\frac{\Sigma}{|W(u)|}\dd u}_p
 \notag\\
 &\quad\le C r^{-\alpha}\int_{u_0}^t
 \left(\int f_t(z_1)\Sigma_1^p
 \int_{\{|Y(u)|\le2r\}}\frac{f_t(z_2)}{|W(u)|^p}\dd z_2\dd z_1\right)^{1/p}
 \dd u\notag\\
 &\quad\le C_p h r^{\rdim/p-\alpha}
 = C_p r^{(\rdim-1)/p+1-\alpha}h^{1/p}
 \frac hr\left(\frac rh\right)^{1/p}.
\end{align}
Here $p<\rdim$ and $r<h$, proving~\eqref{eq:Bp}. Using~\eqref{eq:occupation} instead
would require the inverse velocity moment of order $2p-1$, which
need not be finite in dimension two.
\end{proof}

\smallskip
\noindent\emph{The force between the two particles.}\enspace In differentiating $S$, the force with source equal to the other
member of the pair occurs with the normalization $(N-1)^{-2}$.
Include here the last term of~\eqref{eq:transport}. We claim that
the resulting statistic is the sum of a scalar, bounded by a
summable power of $r$, and an error tending to zero in integrated
$L^1$-norm after summation.

First consider the unprojected derivative in~\eqref{eq:intder},
multiplied by $K-K^{[R]}$ at the current separation. We can integrate
with weights $\omega^2\otimes\omega^2$ after removing $\Sigma$ or
$\Sigma^2$. Change both variables to time $u$ and put $\tau=t-u$.
The weighted integral of $\ind_{\{|Y(u)|\le2r\}}$ times the
absolute force difference is bounded by
\begin{equation}\label{eq:diagvol}
 C r^\rdim (r+\tau)^{-\alpha}
 \begin{cases}
 \min(1,(R/\tau)^\rho),&\rdim=2,\\
 1,&\rdim\ge3 .
 \end{cases}
\end{equation}
For $\tau\le r$ fix both velocities and the second position at
time $u$. In the change $x_1(u)\mapsto Y(t)$ the derivative is
$I+O(L\tau^2)$ by the variation estimate above. The image $D$ of
$|Y(u)|\le2r$ has volume at most $Cr^\rdim$. Consequently
\begin{equation}
 \int_D (1+|y|^{-\alpha})\dd y
 \le (1+r^{-\alpha})|D|+C\int_0^r s^{\rho-1}\dd s
 \le C r^\rho .
\end{equation}
With $m$ as in the proof of~\eqref{eq:occint}, the first weight is bounded by $m(v_1(u))$, leaving an
integrable weight in the second point. For $\tau>r$ fix the positions
and the second velocity at $u$. Now the derivative of
$v_1(u)\mapsto y=Y(t)/\tau$ is $I+O(L\tau^2)$.
Both changes are injective by the same Lipschitz estimates.
Writing $v_1(u)=v_1(u,y)$ in the second change, we have
\begin{align}
 \int (1+|\tau y|^{-\alpha})m(v_1(u,y))\dd y
 &\le C(1+\tau^{-\alpha})\|m\|_1+
 C\tau^{-\alpha}\|m\|_\infty\int_0^1 s^{\rho-1}\dd s\notag\\
 &\le C\tau^{-\alpha}.
\end{align}
If $\rdim=2$ and $\tau>R$, the force difference vanishes for
$|y|>2R/\tau$, so the bound improves to
\begin{equation}
 C\tau^{-\alpha}\|m\|_\infty\int_0^{2R/\tau}s^{\rho-1}\dd s
 \le C\tau^{-\alpha}(R/\tau)^\rho .
\end{equation}
Integration in $x_1(u)$ gives the remaining factor $Cr^\rdim$
in~\eqref{eq:diagvol}.

For the additional factor $|W(u)|^{-1}$ in~\eqref{eq:intder}, the
same small-time bound holds. For $\tau>r$, on $|W(u)|\le C_0 r/\tau$
use the position change, giving $C r^{\rdim-\alpha}(r/\tau)^{\rdim-1}$.
On the complement~\eqref{eq:geo} gives
$|Y(t)|\ge\tau |W(u)|/2$ for $C_0$ large. For $|W(u)|\ge1$
one can use~\eqref{eq:diagvol}. The integral over the remaining
velocities is bounded by
\begin{equation}
 C r^\rdim\tau^{-\alpha}\int_{r/\tau}^1 s^{\rho-2}\dd s
 \le C r^\rdim\tau^{-\alpha}
 \begin{cases}
 1,&\rdim\ge3,\\
 (r/\tau)^{\rho-1},&\rdim=2 .
 \end{cases}
\end{equation}
Indeed $\rho>1$ for $\rdim\ge3$ and $\rho<1$ for $\rdim=2$.
The low-speed bound is exactly
$C r^\rdim\tau^{-\alpha}(r/\tau)^{\rho-1}$.
Thus for $\rdim\ge3$ the total $L^1$-norm
is bounded by
\begin{equation}\label{eq:samepair}
 C r^\rho\int_0^h (1+\tau/r)(r+\tau)^{-\alpha}\dd\tau
 \le C\big(r^{2x_*}+\ind_{\{\alpha<2\}}r^{\rho-1}h^{2-\alpha}\big).
\end{equation}
Indeed the contribution above $r$ is at most
$C r^{\rho-1}\int_r^h\tau^{1-\alpha}\dd\tau$ and
$\rho+1-\alpha=2x_*$. Our choices avoid $\alpha=2$.
For $\rdim=2$ the inverse speed costs at most
$C r^{3-2\alpha}\int_r^h\dd\tau/\tau$ above $r$.
For the other terms in~\eqref{eq:intder}, splitting at $r,R$
gives the bound
\begin{equation}
 C r^{2x_*}
 + C r^{\rho-1}\left(\int_r^R\tau^{1-\alpha}\dd\tau
 +R^\rho\int_R^1\tau^{1-\alpha-\rho}\dd\tau\right)
 \le C r^{2x_*}+C r^{\rho-1}R^\rho(1+|\log R|).
\end{equation}
Since $3-2\alpha=2x_*$, $\alpha+\rho=2$ and
$.46\rho>1-\rho$, the total is bounded by
$C(1+|\log r|)(r^{2x_*}+r^{\rho-1}R^\rho)$.

Let us make explicit the other terms in the contribution of
the pair. Write $D_i=\nabla_{v_i}B_t$ and
$Q_{ij}=K^{[R]}(x_i-x_j)\cdot D_i$ for $\{i,j\}=\{1,2\}$.
Since $\nabla_{v_i}\Proj B_t=(1-\Pi_j)D_i$, the kernel,
before the factor $(N-1)^{-2}$, is a sum over the two orders of
\begin{align}
 L_t(z_i,z_j)\cdot(1-\Pi_j)D_i-\Proj Q_{ij}
 &=(K-K^{[R]})(x_i-x_j)\cdot D_i-F_t(x_i)\cdot D_i\notag\\
 &\quad-L_t(z_i,z_j)\cdot\Pi_jD_i+(1-\Proj)Q_{ij}.
\end{align}
The first term was just estimated. For the next two use
$\sup_{z_i}\Pi_j|L_t(z_i,z_j)|\le C$ and~\eqref{eq:intder}
to obtain
\begin{align}
 \E_t\left(|F_t(x_i)||D_i|+|L_t(z_i,z_j)||\Pi_jD_i|\right)
 &\le C\E_t|D_i|\notag\\
 &\le C r^{\rdim-\alpha}\int_0^h(1+\tau/r)\dd\tau
 \le C h r^\rho(1+h/r).
\end{align}
This power is summable.
There remains in dimension two the difference between
$K^{[R]}\cdot\nabla_v B_t$ and its double centering in
\eqref{eq:transport}, for either order. We have
\begin{align}
 (1-\Proj)Q_{ij}
 &=\E_t Q_{ij}+(1-\Pi_i)\Pi_jQ_{ij}+(1-\Pi_j)\Pi_iQ_{ij},\notag\\
 \abs{\E_t Q_{ij}}
 &=\abs{\E_t[K^{[R]}(x_i-x_j)\cdot\ell_t(z_i) B_t]}
 \le C R^{-\alpha}h r^\rho .
\end{align}
In the second line we integrated by parts in $v_i$ and used
$f|\ell|\sigma[b]\le C\omega^2$ and~\eqref{eq:occint} with $b'=0$.
For either $l=1,2$ let $q(z_l)$ denote the centered one-variable
term depending on $z_l$. With~\eqref{eq:intder} and~\eqref{eq:occint}
for $b'=0,1$, we obtain
\begin{align}
 |q(z_l)|&\le C R^{-\alpha}h r^\rho
 \left((1+h/r)\sigma_t[b](z_l)+\sigma_t[b](z_l)^2\right),\notag\\
 \nn{\frac1{(N-1)^2}\sum_{n\ne m}q(z_n)}_2
 &=\frac{\sqrt N}{N-1}\|q\|_2
 \le C N^{-1/2}R^{-\alpha}h r^\rho(h/r+b^{-1}).
\end{align}
Here $\|\sigma[b]\|_2\le C$ and $\sigma[b]\le b^{-1}$.
The mean is bounded by a summable power of $r$, the fluctuations
by a negative power of $N$.

For each fixed $r,t$ the pair kernels just estimated converge in
$L^1$-norm as $N\to\infty$. The extra force in the auxiliary flow
and the speed cutoff disappear. For the derivative of the speed
cutoff, first restrict to $|W(u)|\ge\delta$, where it eventually
vanishes. On the complement, for fixed $r$, its contribution
tends uniformly to zero with $\delta$. In time-$u$ coordinates
integrate the current singularity first in position at fixed
velocities as above, then integrate $|W|^{-1}$ on its $\delta$-ball.
For the remaining terms $b=r^\beta$ eventually. The
derivatives of the truncated score need only be bounded measurable.
Their compositions with the pair flows converge in local $L^1$-norm by approximation by continuous functions, since the maps
preserve volume, converge locally uniformly with their first
variations, and send compact sets into a common compact set.
The integrable current force can first be truncated and the
spatial tails discarded uniformly, using boundedness of all the
other factors at fixed $r$. The same argument applies inside
projections by adding independent variables. An average over ordered distinct pairs of any fixed integrable kernel
converges to its mean in $L^1$, by truncation and the overlap
variance bound. The summable estimates and dominated convergence
in time prove the claim.

\smallskip
\noindent\phantomsection\label{sec:third}\emph{The force of a third particle.}\enspace For functions of three variables define
\begin{equation}
 \cV(H)=\frac1{(N-1)^2}\sum_{i,j,k\ {\rm distinct}}H(z_i,z_j,z_k).
\end{equation}
Put
\begin{align}
 d_t(z_i,z_j)&=\nabla_{v_i}\big(B_t(z_i,z_j)+B_t(z_j,z_i)\big),\notag\\
 H_t(z_i,z_j,z_k)&=L_t(z_i,z_k)\cdot(1-\Pi_j)d_t(z_i,z_j),
 \qquad J_t=\Pi_i H_t .
\end{align}
In addition to~\eqref{eq:transport} and the equal-label terms, the
derivative of $S$ contains precisely
\begin{equation}\label{eq:third}
 \frac{N-2}{N-1}\U(J_t)+\cV(\Proj H_t).
\end{equation}
Indeed both averages in $j,k$ vanish. By integration by parts in
$v_i$,
\begin{equation}
 J_t=-\Pi_i\left[L_t(z_i,z_k)\cdot\ell_t(z_i)
 \big(\Proj B_t(z_i,z_j)+\Proj B_t(z_j,z_i)\big)\right].
\end{equation}
Here one can insert centering in $i$ before differentiating, and
$L_t$ is independent of $v_i$. Minkowski in $z_j$, the row bound
\eqref{eq:rows} and $f|\ell|\sigma[b]\le C\omega^2$ give
\begin{align}
 \|J_t(\cdot,z_k)\|_2
 &\le C r^{x_*}\sqrt h\int |L_t(z_i,z_k)|\,|\ell_t(z_i)|
 (1+\sigma_t[b](z_i))f_t(z_i)\dd z_i\notag\\
 &\le C r^{x_*}\sqrt h\int(1+|x_i-x_k|^{-\alpha})\omega(z_i)^2\dd z_i
 \le C r^{x_*}\sqrt h .
\end{align}
The $1$ in the first line allows for averaging the row in $i$.
The last estimate is uniform in $z_k$ by~\eqref{eq:envelope}
and $\alpha<\rdim$.

Take $1<p<\rdim/\alpha$ sufficiently close to $\rdim/\alpha$. Write
$t_p=1/p$. For each part of $d_t$, denoted here by $d$, we have
\begin{align}
 \|\cV(\Proj[L_t\cdot(1-\Pi_j)d])\|_p
 &\le C N^{3t_p-2}\left(\E_{i,j}
 [|(1-\Pi_j)d|^p\Pi_k|L_t(z_i,z_k)|^p]\right)^{1/p}\notag\\
 &\le C_p N^{3t_p-2}\|d\|_p
\end{align}
by Lemma~\ref{lem:stats} and $\alpha p<\rdim$. Thus by~\eqref{eq:Bp}
in both ranges the centered triple from differentiating the score,
including the factor $\sigma[b]$ in the speed cutoff, costs at most
\begin{equation}\label{eq:score3}
 C_p N^{3t_p-2}r^{(\rdim-1)t_p+1-\alpha}h^{t_p}
            b^{-(2-5t_p/2)_+}.
\end{equation}
For the remaining terms in the first range the bound is
\begin{equation}\label{eq:coarse3}
 C_p N^{3t_p-2}r^{(\rdim-1)t_p-\alpha}h^{1+t_p}.
\end{equation}
These are negative powers of $N$ with one exception,
\eqref{eq:coarse3} in dimension three. There we return to
the term with the inverse speed in~\eqref{eq:intder}. With the
notation of the proof of Lemma~\ref{lem:pair} we have
\begin{align}
 \nn{r^{-\alpha}\int_{u_0}^t
 \ind_{\{|Y(u)|\le2r\}}\frac{\Sigma}{|W(u)|}\dd u}_p^p
 &\le C_p r^{p-1-\alpha p}\int_{u_0}^t
 \E_t\left[\frac{\Sigma_1^p\ind_{\{|Y(u)|\le2r\}}}
 {|W(u)|^{2p-1}}\right]\dd u\notag\\
 &\le C_p h r^{\rdim-1+p-\alpha p}.
\end{align}
Here we used~\eqref{eq:occupation} and $2p-1<3$ in~\eqref{eq:occint}.
Thus this part also satisfies~\eqref{eq:score3}.
For the derivative of the force argument in dimension three we use
\begin{equation}\label{eq:mixed3}
 \|\cV(\Proj H_t^{\rm pos})\|_1
 \le C_p N^{2t_p-3/2} r^{x_*-1}h^{3/2}.
\end{equation}
Indeed, separate the three sets of labels by coloring as in
Lemma~\ref{lem:stats}. Apply the centered $p$-moment estimate in
$i,k$, keeping the sum in $j$ inside. Conditional on $i,k$ the
latter costs at most $\sqrt N$ times the $L^2$-norm in $j$.
Explicitly, for a kernel $G$ centered in all three slots and
disjoint color classes $I,J,K'$ one has
\begin{equation}
 \E_t\left|\sum_{i\in I,k\in K'}\sum_{j\in J}G(z_i,z_j,z_k)\right|^p
 \le C_p N^2 \E_{i,k}\left(N\E_j |G(z_i,z_j,z_k)|^2\right)^{p/2}.
\end{equation}
By Minkowski and Jensen each $\Pi_l$ is contractive in
$L^p_{i,k}L^2_j$. Write $d_t^{\rm pos}$ for the part of $d_t$
differentiating the force argument. Then
\begin{align}
 \nn{\Proj H_t^{\rm pos}}_{L^p_{i,k}L^2_j}
 &\le C\left(\E_i\left[(\E_k |L_t(z_i,z_k)|^p)
 (\E_j|d_t^{\rm pos}|^2)^{p/2}\right]\right)^{1/p}\notag\\
 &\le C_p\left(\E_i\E_j|d_t^{\rm pos}|^2\right)^{1/2}
 \le C_p\frac hr r^{x_*}\sqrt h .
\end{align}
Here $p\alpha<\rdim$ gives the uniform bound on the $k$ integral.
In the last step one repeats the proof of~\eqref{eq:B2} with
$|K_r|$ replaced by $C h r^{-1-\alpha}\ind_{\{|Y|\le2r\}}$.
Taking the $p$-th root in the estimate for the colored sum
and multiplying by $(N-1)^{-2}$ gives the factor
$C_p N^{2t_p-3/2}$ in~\eqref{eq:mixed3}.

\smallskip
\noindent\emph{Removing the projections in the second range.}\enspace In this range put $u_0=(t-h)\vee0$, $z_i(u)=Z_{u,t}(z_i)$ and
$Y^0_{ij}(u)=X_{u,t}(z_i)-X_{u,t}(z_j)$. For any argument $Y$ set
\begin{equation}\label{eq:W}
 \mathcal W(Y)=\frac1{N-1}\sum_{i\ne j}\int_{u_0}^t
 (1-(t-u)/h)\,\ell_u[b](z_i(u))\cdot K_r(Y_{ij}(u))\dd u.
\end{equation}
Let $\mathcal R$ be the part of
$(D_N-\M)\mathcal W(Y^0)$ differentiating $K_r$ alone.
Then
\begin{equation}\label{eq:removeproj}
 \|\cV(\Proj H_t^{\rm pos})-\mathcal R\|_1\le C N^{-\gamma}.
\end{equation}
To see this, the repeated label costs~\eqref{eq:samepair}.
For distinct labels the unprojected kernel, in either order, is
$L_t(z_i,z_k)\cdot P(z_i,z_j)$ where $P$ contains the velocity
derivative of the force argument and the undifferentiated score.
It is centered in $k$. We spell out the other two projections.
Consider first the order with score on $i$. In the integral for
$P$ the force derivative is
$\nabla K_r(X_{u,t}(z_i)-X_{u,t}(z_j))\partial_{v_i}X_{u,t}(z_i)$.
Changing $z_j$ to $(y,w)=Z_{u,t}(z_j)$, we have, componentwise,
\begin{equation}
 \int\nabla K_r(X_{u,t}(z_i)-y) f_u(y,w)\dd y\dd w
 =\int K_r(X_{u,t}(z_i)-y)\otimes\nabla_y f_u(y,w)\dd y\dd w .
\end{equation}
For the reversed order one transfers the derivative to
$f_u\ell_u[b]$ instead. Since both first derivatives are bounded
by $C\omega^2$ by~\eqref{eq:scorebounds}, we find
\begin{align}
 |\Pi_j P|
 &\le C(1+\sigma_t[b](z_i))\int_{u_0}^t(t-u)
 \int |K_r(X_{u,t}(z_i)-y)|\omega_u(y,w)^2\dd y\dd w\dd u\notag\\
 &\le C h^2 r^\rho(1+\sigma_t[b](z_i)).
\end{align}
For $\Pi_i(L_t\cdot P)$, integrate by parts in $v_i$ at $t$.
The force $L_t$ is independent of this velocity. For the score on
$i$ the differentiated factor satisfies
\begin{equation}
 \abs{\partial_{v_i}\left(f_t(z_i)\ell_u[b](Z_{u,t}(z_i))\right)}
 =\abs{\partial_{v_i}\left[(f_u\ell_u[b])\circ Z_{u,t}\right](z_i)}
 \le C\omega_t(z_i)^2 .
\end{equation}
For the other order the bound is multiplied by $C\sigma_t[b](z_j)$.
Minkowski in $k$ thus gives
\begin{align}
 \nn{\Pi_i(L_t\cdot P)}_{L_k^p}
 &\le C(1+\sigma_t[b](z_j))\int_{u_0}^t\int
 |K_r(\pm Y^0_{ij}(u))|\nn{L_t(z_i,\cdot)}_p\,\omega_t(z_i)^2\dd z_i\dd u
 \notag\\
 &\le C_p(1+\sigma_t[b](z_j)) h r^\rho ,
\end{align}
by changing $z_i$ to time $u$. Taking the norm in $j$ costs a
constant since $p<2$.

Put $Q=L_t\cdot P$. By the bound on $\Pi_jP$ and the uniform
$p$-moment of $L_t(z_i,\cdot)$ we have $\|\Pi_jQ\|_p\le C_p h^2r^\rho$.
Integrating instead in $i$ against $f_t(1+\sigma_t[b])\le C\omega^2$
gives $\|\Pi_i\Pi_jQ\|_\infty\le C h^2r^\rho$. Since $\Pi_k Q=0$,
\begin{align}
 Q-\Proj Q
 &=(1-\Pi_j)\Pi_i Q+(1-\Pi_i)\Pi_j Q+\Pi_i\Pi_j Q,\notag\\
 \|\cV(Q-\Proj Q)\|_1
 &\le C_p N^{2t_p-1}\left(\|\Pi_iQ\|_p+\|\Pi_jQ\|_p\right)
 +C\sqrt N\|\Pi_i\Pi_jQ\|_2\notag\\
 &\le C_p N^{2t_p-1}h r^\rho+C\sqrt N h^2r^\rho .
\end{align}
In the first two terms the unused index contributes $N-2$
and the centered pairs cost $C_p N^{2t_p}$ before normalization
by coloring and~\eqref{eq:singlemoment}. In the last term the
unused indices contribute $(N-1)(N-2)$, leaving a sum of
independent centered variables. This proves~\eqref{eq:removeproj}.

\smallskip
\noindent\emph{The remaining error.}\enspace The cost of the speed cutoff in~\eqref{eq:G} is bounded in $L^1$ by
\begin{equation}
 C\A\int f_t|\ell_t[b]|\min(1,(\lambda\sigma_t[b])^\rdim)
 \le C\A\lambda=C r^{2x_*-\kappa}.
\end{equation}
At fixed $r$ the $\rdim$-th power gives convergence to zero. Together
with~\eqref{eq:scorefirst} and the preceding estimates this gives
\begin{equation}\label{eq:red}
 \U(k_r)-D_N S=\U(a_{r,N})+\mu_{r,N}
 -\ind_{\{c>c_0\}}\mathcal R+E_{r,N},
\end{equation}
where $a_{r,N}$ is the difference kernel estimated in~\eqref{eq:scorefirst} plus
$\Proj A_t-(N-2)J_t/(N-1)$. In particular,
\begin{equation}
 \|a_{r,N}\|_2\le C(r^{x_*/2}+r^{x_*}/\sqrt h+r^{x_*}\sqrt h)
 \le C r^\gamma
\end{equation}
since $a<2x_*$. We also have $|\mu_{r,N}|\le C r^\gamma$.
To see the summation explicitly, the errors bounded uniformly
by $CN^{-\gamma}$ contribute at most $CT(1+\log N)N^{-\gamma}$.
For the others, extend each error by zero off its range of scales.
Its integral tends to zero for each fixed $r$ and is dominated by
$CT r^\gamma$, decreasing $\gamma$ if necessary to absorb logarithms.
Hence $\sum_r\int_0^T\E_t|E_{r,N}|\dd t\to0$. Here $\mu_{r,N}$ is the
negative of the mean of the equal-label terms. The kernels
$a_{r,N}$ converge in $L^2$ at fixed $r,t$ by dominated
convergence, using the row bound for the displayed integral for
$J_t$. Thus $S_r=S$ gives~\eqref{eq:goal} in the first range.
In the second range we have only to cancel $\mathcal R$.
For $\rdim=2$ and $\rdim\ge6$ no displacements are needed and one may
go directly to Section~\ref{sec:finish}.

\subsection{The displacements due to the other particles}\label{sec:shifts}
We are left with dimensions three through five. To understand the choice of the displacement, recall how $\mathcal R$ in~\eqref{eq:red} arose. We integrated the force of a pair along two Vlasov characteristics. Differentiating with respect to the terminal velocity of one of these characteristics brought down a derivative of the force, multiplied by the field due to the other particles. We would like to include this field in the two characteristics themselves. The difficulty then is that, when we integrate out one member of the pair, the characteristics of the other particles depend on it. This is why in~\eqref{eq:field} below we omit \emph{both} members of the pair from the sum.

In the second range
let $H=N^{-q}$, and in the third let $H=h$. In both let $M=N^{-m_0}$.
For $c_0\le c\le c_1$ interpolate $(q,m_0)$ affinely between the
two entries in the middle columns. The last column gives $m_0$
in the third range.
\begin{equation}\label{eq:params}
\begin{array}{c|ccc}
\rdim&c=c_0&c=c_1&c_1<c\le c_2\\ \hline
3&(.441,.742)&(.178,.598)&.598\\
4&(.24,.489)&(.05265,.3754)&.3754\\
5&(1/4+x_*/3,1/3)&(.6x_*,1/4)&\text{empty}
\end{array}
\end{equation}
We have $M<H\le h$ for large $N$. We do not require $H\ge r$.
For a sufficiently small fixed $\delta>0$, put
\begin{align}
 \delta_L&=N^{-1+\delta} H L^{-\alpha},\notag\\
 \Kp(z,z')&=K_{\rm far}(x-x')+
 \sum_{L\ge M}K_L(x-x')\big(1-\chi((v-v')/\delta_L)\big),\notag\\
 \Lp_w(z,z')&=\Kp(z,z')-\int\Kp(z,y)f_w(y)\dd y.
 \label{eq:trunc}
\end{align}
The sum uses our dyadic pieces. Write $z_i(w)=Z_{w,t}(z_i)$,
and define for each pair a field omitting both labels,
\begin{equation}\label{eq:field}
 B_i^{ij}(w)=\frac1{N-1}\sum_{k\ne i,j}
       \Lp_w(z_i(w),z_k(w)).
\end{equation}
Only the auxiliary characteristics involve this truncation.
The upper endpoint in the time integrals defining the shifts is $t$.
For $t_0=(t-H)\vee0$ put
\begin{align}
 U_i^{ij}&=\int_{t_0}^t(1-(t-w)/H)B_i^{ij}(w)\dd w,\qquad
 V_i^{ij}=H^{-1}\int_{t_0}^t B_i^{ij}(w)\dd w,\notag\\
 \widetilde X_i(u)&=X_{u,t}(x_i,v_i-\zeta U_i^{ij}),\qquad
 \widetilde Y_{ij}(u)=\widetilde X_i(u)-\widetilde X_j(u),
 \quad 0\le\zeta\le1.\label{eq:vel}
\end{align}
These are the characteristics in the second range. For the third put
\begin{align}
 E_i^{ij}(u)&=-\int_u^t \partial_v X_{u,w}(z_i(w)) B_i^{ij}(w)\dd w,
 \notag\\
 \widehat X_i(u)&=X_{u,t}(z_i)+E_i^{ij}(u),\qquad
 \widehat Y_{ij}(u)=\widehat X_i(u)-\widehat X_j(u).\label{eq:pos}
\end{align}
Let us point out the difference between~\eqref{eq:vel} and~\eqref{eq:pos}. In the former we change the velocity at the endpoint $t$ by the same amount for every $u$. In the latter we change the position at $u$ itself. Differentiating the upper endpoint of the integral defining $E_i^{ij}(u)$ produces precisely $-\partial_v X_{u,t}(z_i)B_i^{ij}(t)$. In this way we cancel the contribution of $B_i^{ij}(t)$ to the derivative of $X_{u,t}(z_i)$, even if the displacement is large compared to $r$.

\smallskip
\noindent\emph{Bounds uniform in the target.}\enspace For $y=x-x'$, $p'=v-v'$ use the majorant
\begin{equation}\label{eq:g}
 g=C H+C\sum_{L\ge M}\ind_{\{|y|\le 2L\}}
 \left(H L^{-\alpha-1}\ind_{\{|p'|\ge\delta_L\}}
 +L^{-\alpha}\delta_L^{-1}\ind_{\{\delta_L\le |p'|\le2\delta_L\}}\right).
\end{equation}
It bounds $H|\Kp|$ and $H$ times the position derivatives plus the
velocity derivatives. In $g$ replace the indicators by smooth
majorants with spatial radius $3L$, lower speed $\delta_L/2$ and
upper speed $3\delta_L$ where present. Write
$J_{ik}^H=\int_{t_0}^t g(z_i(w),z_k(w))\dd w$.
With either point fixed, against $f_w$ or $\omega^2$ in the other,
\begin{align}
 \int g\,\omega^2&\le C H,\qquad
 \int |K-\Kp|\,\omega^2\le C M^\rho,\notag\\
 \frac{J_{ik}^H}{N-1}&\le C(1+\log N)N^{-\delta},
 \qquad \int J_{ik}^H\,\omega^2\le CH^2 .\label{eq:J}
\end{align}
Indeed $\sup_{L\ge M}\delta_L=o(1)$ by Appendix~\ref{sec:powers}.
For the smooth majorants the volumes in position and, when
restricted above, in velocity are at most $CL^\rdim$ and
$C\delta_L^\rdim$, respectively. Thus
\begin{align}
 \int g\,\omega^2
 &\le C H+C\sum_{L\ge M}
 \left(H L^{\rho-1}+L^\rho\delta_L^{\rdim-1}\right)\notag\\
 &\le C H+C(N^{-1+\delta}H)^{\rdim-1} M^{\rho-\alpha(\rdim-1)}
 \le C H,\notag\\
 \int |K-\Kp|\,\omega^2
 &\le C\sum_{L<M}L^\rho+C\sum_{L\ge M}L^\rho\delta_L^\rdim
 \le C M^\rho\left(1+(N^{-1+\delta}H M^{-\alpha})^\rdim\right).
\end{align}
Here $\rho>1$ and $\rho-\alpha(\rdim-1)<0$. We used
the fifth inequality of~\eqref{eq:commonpowers} for the velocity
derivative. For each $L$ the time spent on the support of the
first summand in~\eqref{eq:g} is at most $CL/\delta_L$
by~\eqref{eq:geo}. For the second summand we simply use length $H$.
Hence
\begin{align}
 \frac{J_{ik}^H}{N-1}
 &\le \frac{C H^2}N+\frac CN\sum_{L\ge M}
 \left(HL^{-\alpha-1}\frac{L}{\delta_L}
 +L^{-\alpha}\delta_L^{-1}H\right)\notag\\
 &\le \frac{C H^2}N+C(1+\log N)N^{-\delta}.
\end{align}
Changing $z_k$ to $z_k(w)$ and using comparability of the weights
along the flow gives $\int J_{ik}^H\omega_t(z_k)^2\dd z_k\le
C\int_{t_0}^t H\dd w\le CH^2$, and likewise in $i$.

For any subset of independently sampled sources, except with
probability $O_D(N^{-D})$ for every $D$, uniformly in the target
endpoint $z$,
\begin{equation}\label{eq:good}
 (N-1)^{-1}\sum_k J^H(z,z_k)=o(1).
\end{equation}
For fixed $z$ write $Y_k=J^H(z,z_k)/(N-1)$ and put
$B=C(1+\log N)N^{-\delta}$. Since $0\le Y_k\le B$, convexity
and independence give
\begin{align}
 \Pe\left(\sum_k Y_k>N^{-\delta/3}\right)
 &\le e^{-N^{-\delta/3}/B}\prod_k\E_t e^{Y_k/B}\notag\\
 &\le e^{-N^{-\delta/3}/B}\prod_k(1+(e-1)\E_t Y_k/B)\notag\\
 &\le \exp\left(\frac{-N^{-\delta/3}+CH^2}{B}\right).
\end{align}
Decrease $\delta$ so that $H^2=o(N^{-\delta/3})$.
The smooth majorants have
Lipschitz constants bounded by a fixed power of $N$. A polynomial
grid therefore suffices on each ball of radius $N^{D_0+1}$ centered
at a source point, for any fixed large $D_0$. Condition on that
source, apply the bound to the others on the translated grid and
use~\eqref{eq:J} for the conditioned summand. A union bound covers
all balls. Outside their union, for each source either the endpoint
relative position precludes a hit on this time interval, or the
relative speed is at least $N^{D_0}/2$. In the latter case the
length bound costs $CH N^{-D_0} M^{-\alpha}$ besides the bounded
part, since the speed derivatives vanish. Choose $D_0$ large.
By~\eqref{eq:J}
one may now add up to ten arbitrary sources, or reduce any source
weights to numbers in $[0,1]$.

On this event, the chain rule gives
\begin{equation}\label{eq:UD}
 \sum_k(H|\partial_{x_k}U_i^{ij}|+|\partial_{v_k}U_i^{ij}|)=o(1),
 \qquad |U_i^{ij}|\le C .
\end{equation}
Indeed, writing $\sigma=t-w$ temporarily, the chain rule gives
\begin{align}
 &\sum_{l\in\{i,k\}}
 \left(H\abs{\partial_{x_l}[\Kp(z_i(w),z_k(w))]}
 +\abs{\partial_{v_l}[\Kp(z_i(w),z_k(w))]}\right)\notag\\
 &\quad\le C\left((H+\sigma)|\nabla_x\Kp|+
 (1+H\sigma)|\nabla_v\Kp|\right)(z_i(w),z_k(w))
 \le C g(z_i(w),z_k(w)).
\end{align}
For the centering, average the same bound in $z_k$
by transport. Thus the first quantity in~\eqref{eq:UD} is at most
$CH^2+C(N-1)^{-1}\sum_{k\ne i,j}J_{ik}^H=o(1)$.
For the second, on $L\le H$ the integral of the absolute kernel is bounded by
$CJ^H$. On $L>H$ each source contributes at most $CH^{1-\alpha}/N$
and the sum of expectations is $O(H)$. This individual bound is
a negative power of $N$ since $H>M$ and $N^{-1}HM^{-\alpha}=o(1)$.
Apply the same grid argument at threshold one to smooth majorants
on these scales, without speed restrictions. The assertion about
additional sources continues to hold.

For $H=h$, $P_{u,w}=\partial_v X_{u,w}$ satisfies
$|P_{u,w}|\le C(w-u)$, $|\nabla_z P_{u,w}|\le C(w-u)^2$.
Their derivatives in $u$ are bounded respectively by $C,C(w-u)$.
Indeed the first variations solve the linearized equation, and the
second position variations have vanishing initial position and
velocity and bounded acceleration on the interval, since
$\nabla^2 F$ is bounded. Thus for $\tau=t-u$,
\begin{align}
 \sum_k|\partial_{x_k}E_i^{ij}(u)|&=o(1),&
 \sum_k|\partial_{v_k}E_i^{ij}(u)|&=\tau o(1),\notag\\
 \sum_k|\partial_{x_k}\partial_u E_i^{ij}(u)|&=h^{-1}o(1),&
 \sum_k|\partial_{v_k}\partial_u E_i^{ij}(u)|&=o(1).\label{eq:ED}
\end{align}
For details set
$G_i(w)=H+(N-1)^{-1}\sum_{k\ne i,j}g(z_i(w),z_k(w))$.
With $H=h$, the preceding computation and~\eqref{eq:g} give
\begin{equation}
 h|B_i^{ij}(w)|+\sum_k(h|\partial_{x_k}B_i^{ij}(w)|
 +|\partial_{v_k}B_i^{ij}(w)|)\le C G_i(w),
 \qquad\int_{t_0}^t G_i(w)\dd w=o(1).
\end{equation}
In differentiating~\eqref{eq:pos} in $u$ the boundary term
vanishes because $P_{u,u}=0$. Thus, for $l=0,1$,
\begin{align}
 \sum_k|\partial_{x_k}\partial_u^l E_i^{ij}(u)|
 &\le C\int_u^t\left(\frac{(w-u)^{2-l}}h+
 \frac{(w-u)^{1-l}}h\right)G_i(w)\dd w
 \le h^{-l}o(1),\notag\\
 \sum_k|\partial_{v_k}\partial_u^l E_i^{ij}(u)|
 &\le C\int_u^t\left(\frac{(w-u)^{2-l}}h+
 (w-u)^{1-l}\right)G_i(w)\dd w
 \le \tau^{1-l}o(1).
\end{align}
The first term in each integral comes from the derivative of the
matrix. We also have $|E_i^{ij}|\le C\int_u^t G_i(w)\dd w=o(1)$.
In the sequel we apply the event to the sources outside at most four
integrated labels and two prescribed ones, then add these labels.
Its complement costs less than any prescribed power of $N$. Indeed
all regularized factors and derivatives are polynomially bounded.
An untruncated force on two random points has a bounded $p$-moment
for $1<p<\rdim/\alpha$, so H\"older suffices when it occurs once.

\smallskip
\noindent\phantomsection\label{sec:geometry}\emph{Changes of variables for the shifted positions.}\enspace Call $|Y_{ij}(u)|\le2r$ a hit for any of the three position
differences. With one endpoint fixed, integration of the other
against $\omega^2$ has the following bounds, also valid for the
unshifted Vlasov case. We have
\begin{align}
 \int\ind_{\rm hit}\omega^2&\le C r^\rdim,\notag\\
 \int\ind_{{\rm hit}(u)}\ind_{{\rm hit}(u')}\omega^2
 &\le C r^\rdim\min\{1,(r/|u-u'|)^\rdim\},\label{eq:twohit}\\
 \int\ind_{\rm hit}(1+|x-y|^{-\alpha})\omega^2
 &\le C r^\rdim(r+\tau)^{-\alpha}.\label{eq:weighted}
\end{align}
Here $x$ is the integrated position at $t$, $y$ is arbitrary,
and the two hits use the same shifts. For~\eqref{eq:vel} first
change $v$ to $v-\zeta U$, a global diffeomorphism with Jacobian
comparable to one by~\eqref{eq:UD}. This preserves the weight up
to a constant. In fact $x$ does not change, $|\zeta U|\le C$,
and $\|\zeta\partial_v U\|=o(1)$. This reduces~\eqref{eq:vel}
to the unshifted case since both shifts omit the other label.
For~\eqref{eq:pos}, orient the difference so the integrated endpoint
$(x,v)$ comes first, and denote the resulting map by $Y(u)$.
The other path is independent of $(x,v)$. By~\eqref{eq:ED},
\begin{align}
 \partial_xY(u)&=\mathrm{Id}+O(\tau^2)+o(1),&
 \partial_vY(u)&=-\tau\mathrm{Id}+O(\tau^3)+\tau o(1),\notag\\
 \partial_x\partial_uY(u)&=O(h)+h^{-1}o(1),&
 \partial_v\partial_uY(u)&=\mathrm{Id}+O(h^2)+o(1).
\end{align}
The same bounds hold without a shift. Changing $x$ to $Y(u)$
at fixed $v$ and using~\eqref{eq:envelope} proves the first estimate.
For $u\ne u'$ the derivative of the two outputs is
\begin{equation}
 \frac{\partial}{\partial(x,v)}
 \left(Y(u'),\frac{Y(u)-Y(u')}{u-u'}\right)
 =\begin{pmatrix}
 \mathrm{Id}+o(1)&O(h)\\
 O(h)+h^{-1}o(1)&\mathrm{Id}+o(1)
 \end{pmatrix},
\end{equation}
by averaging the second line over the intervening times. In the
norm $|x|+C_0 h|v|$ the difference from the identity is bounded
by $C/C_0+O(C_0h^2)+(1+C_0)o(1)<1/2$, taking $C_0$ large first.
Contraction gives a global change of variables. The two hits
then restrict the outputs to balls of radii $2r,4r/|u-u'|$.
Using boundedness of $\omega^2$ and taking the minimum with the
first estimate gives~\eqref{eq:twohit}.

For~\eqref{eq:weighted} and $\tau\le r$, at fixed $v$ the
preimage in $x$ has volume $O(r^\rdim)$. Splitting at $|x-y|=r$
gives a bound $C r^\rho$ after integrating in $v$.
If $\tau>r$, the part with $|x-y|\ge\tau$ costs at most
$Cr^\rdim\tau^{-\alpha}$ by the first estimate. For the other part,
changing $v$ to $Y(u)/\tau$ at fixed $x$ yields
\begin{equation}
 \int_{|x-y|<\tau}\int \ind_{\rm hit}|x-y|^{-\alpha}\omega^2\dd v\dd x
 \le C(r/\tau)^\rdim\int_{|x-y|<\tau}|x-y|^{-\alpha}\dd x
 \le Cr^\rdim\tau^{-\alpha}.
\end{equation}

We also use up to three constraints on at most four points whose
edges form a forest. These may include unshifted hits at radii
$3L$ and lags at most $H$. Fix one point in each component and
integrate the others against $\omega^2$. The bound is the product
of $C r^\rdim$ and $C L^\rdim$ over the edges. In the position case use
position increments along the edges, oriented away from the fixed
roots, and~\eqref{eq:ED}. The derivative differs from the identity
by $o(1)$. For the velocity case, divide all position increments
by $H$. For each edge of lag at most $H$ select its position
increment, using as output its oriented difference divided by $H$.
For a shifted edge of lag $\tau>H$ with $\tau\ge r$ select the
child's velocity, using the difference divided by $\tau$.
For $H<\tau<r$ select no variable and omit that constraint for
the change of variables. To check invertibility, denote the
child and parent by $l,m$, respectively, and put
$y=(x_l-x_m)/H$. The free part of the selected output is
\begin{equation}
 \begin{cases}
 y-(\tau/H)(v_l-v_m),&\tau\le H,\\
 (H/\tau)y-(v_l-v_m),&\tau>H,\quad \tau\ge r.
 \end{cases}
\end{equation}
In the first row $v_l$ is fixed, and in the second $y$ is fixed.
The only other selected variable in either row can be $v_m$.
In order of descent the free derivative is therefore triangular
with diagonal blocks $\pm\mathrm{Id}$ and uniformly bounded
inverse, since there are at most three edges.
For a shifted path of lag $\tau$ the error in position relative
to free motion is
\begin{equation}
 \tau\zeta U_l^{lm}+
 \int_0^\tau(\tau-s)F_{t-s}(\widetilde X_l(t-s))\dd s ,
\end{equation}
and likewise for $m$. The derivative of $U_l^{lm}$ in the selected
variables is $o(1)$ by~\eqref{eq:UD}, since each selected position
increment was divided by $H$. The derivative of the integral is
$O(\tau^2)$ by the first variation bound. After dividing by
$\max(H,\tau)$ the perturbation has Lipschitz constant $o(1)$.
The same estimate holds on the unshifted edges with the first
term absent.
To check the unused volumes, first restrict every integrated
velocity to a unit cube. Since the accelerations and $U$ are
bounded, any unused position increment lies within $C(r+\tau)$
of the free displacement formed from the cube centers and the
prescribed velocities. In the selected velocity case this costs
$C\tau^\rdim$ and the velocity change of variables costs $C(r/\tau)^\rdim$.
In the omitted case the cost is $Cr^\rdim$. A selected position
increment gives the asserted volume directly upon restoring its
Jacobian. Each unused velocity has volume at most one. Finally
sum the suprema of $\sup_x w_t(x,v)$ over the velocity cubes
independently at each vertex.

\smallskip
\noindent\phantomsection\label{sec:der}\emph{Differentiating the field of the other particles.}\enspace We give a common estimate for both displacements.
Write $I=\ind_{\{|Y_{ij}(u)|\le2r\}}$ for any hit in
Section~\ref{sec:geometry}, and use $S_i$ here for either $1$
or $\sigma_t[b](z_i)$, with the same convention for $j$.
We allow a weight $S_i^{l_i} S_j^{l_j}$ with $0\le l_i,l_j\le2$,
denoted by $S_{ij}$. In these estimates we can replace $f_t$ by
$C\omega^2$ at either endpoint to absorb its weight. Put
\begin{equation}
 \A=N r^\rho,\qquad
 \eta_*=\begin{cases}.39&\rdim=3,\\1/2&\rdim=4,5.\end{cases}
\end{equation}
An error $O_D(N^{-D})$ for arbitrary $D$ will be understood in
estimates using the good event.

For fixed target $z$ the expected absolute value of the normalized
sum of $L_t(z,z_k)$ over any subset of independent sources is at
most $C N^{-\eta}$. Indeed, put $s=N^{-1/\rdim}$, split $K$ at
distance $s$ and center the two pieces separately in the source.
For any fixed set of source labels $J$, the triangle inequality for
the inner piece and independence for the outer piece give
\begin{align}
 \nn{\frac1{N-1}\sum_{k\in J}L_t(z,z_k)}_1
 &\le C\int_0^s l^{\rdim-1-\alpha}\dd l+
 \frac{C}{\sqrt N}\left(1+\int_s^1 l^{\rdim-1-2\alpha}\dd l\right)^{1/2}
 \notag\\
 &\le C(s^\rho+N^{-1/2}s^{-e})=C' N^{-\eta}.
\end{align}
In $\Delta_i-B_i^{ij}(t)$ each source other than $j$ contributes
the centered difference $K-\Kp$, divided by $N-1$.
Its conditional first moment is bounded by $CM^\rho/(N-1)$
by~\eqref{eq:J}. In either case, if $Q$ denotes the sum excluding
$j$, first restrict to the good event $\mathcal G$ for
sources other than $i,j$. Uniformity in $j$ gives
\begin{equation}
 \E_t\left[\ind_{\mathcal G} S_i^{l_i}|Q|\int I S_j^{l_j}f_t(z_j)\dd z_j\right]
 \le C r^\rdim\E_i[S_i^{l_i}\E(|Q|\mid z_i)] .
\end{equation}
For $L_t(z_i,z_j)/(N-1)$ use~\eqref{eq:weighted} with $y=x_i$.
Thus
\begin{align}
 \E_t I S_{ij}|\Delta_i|
 &\le C r^\rdim\big(N^{-\eta}+N^{-1}(r+\tau)^{-\alpha}\big),\notag\\
 \E_t I S_{ij}|\Delta_i-B_i^{ij}(t)|
 &\le C r^\rdim\big(M^\rho+N^{-1}(r+\tau)^{-\alpha}\big).
 \label{eq:omit}
\end{align}
For the second bound use~\eqref{eq:J} for each omitted part.
Only the interaction with $j$ needs the extra weight in
\eqref{eq:weighted}.

\begin{lemma}\label{lem:fieldder}
Take $P_i=U_i^{ij}$ in the second range and $P_i=E_i^{ij}(u)/\tau$
in the third, with $\tau>0$. Then
\begin{equation}\label{eq:fieldder}
 \E_t I S_{ij}\left|\sum_k(\partial_{v_k}P_i)\Delta_k\right|
 \le C r^\rdim\left(H^2 N^{-\eta_*}+
 \frac{H^2}N(r+\tau)^{-\alpha}+\frac1N\right).
\end{equation}
\end{lemma}
\begin{proof}
Write $P_i=(N-1)^{-1}\sum_{k\ne i,j}P_{ik}$, including the
centering in each summand. Each $P_{ik}$ is an integral on a
subinterval of $[t_0,t]$ of $\Lp_w$ times a bounded matrix
depending only on $z_i,w$. In the position case this is
$-\partial_vX_{u,w}(z_i(w))/\tau$, whose first derivatives in the
endpoint are $O(H)$, by the second variation estimate above.
The uncentered derivative is bounded by $C J'_{ik}$, where
$J'_{ik}$ is $J^H_{ik}$ with $H$ changed to $\sigma=t-w$ only
in the term $H L^{-\alpha-1}$, and with the additional integrand
$CH\sum_{L\ge M}L^{-\alpha}\ind_{\{|x_i(w)-x_k(w)|\le3L\}}$
for the derivative of the matrix. This extra term can be taken
with the speed restriction of $g$. For the derivative in $i$
add $CH^2$ for centering. In particular
$\sup_{z_i}\E_k J'_{ik}\le CH^2$.

We first check the interaction between $i$ and $k$ in either
direction. We have
\begin{equation}\label{eq:repeat}
 \sup_{z_i}\int J'_{ik}(1+|x_i-x_k|^{-\alpha}) f_t(z_k)\dd z_k
 \le C .
\end{equation}
Indeed a hit on scale $L$ at lag $\sigma$ costs
$C L^\rdim(L+\sigma)^{-\alpha}$ with this weight by~\eqref{eq:weighted}
without displacement. For the position and matrix derivatives
we obtain respectively
\begin{align}
 C\sum_{L\ge M}L^{\rho-1}\int_0^H\sigma(L+\sigma)^{-\alpha}\dd\sigma
 &\le C\sum_{L\ge M}L^{\rho-1}
 \begin{cases}1,&\alpha<2,\\L^{2-\alpha},&\alpha>2,\end{cases}
 \le C,\notag\\
 C H\sum_{L\ge M}L^\rho\int_0^H(L+\sigma)^{-\alpha}\dd\sigma
 &\le C H\sum_{L\ge M}L^{\rho+1-\alpha}\le C H .
\end{align}
Indeed $\rho>1$ and $\rho+1-\alpha=2x_*>0$.
For the velocity cutoff, use coordinates $(x_k(w),v_k(w))$.
At fixed velocity change position to $x_k(t)$. The image has
volume $O(L^\rdim)$, and the allowed velocities have volume
$O(\delta_L^\rdim)$. Alternatively at fixed position change velocity
to $x_k(t)/\sigma$, with image of volume $O(\delta_L^\rdim)$.
The two Jacobians are bounded away from zero as in
the proof of~\eqref{eq:diagvol}. Integrating the singularity gives
the smaller of $C L^\rho\delta_L^\rdim$ and
$C L^\rdim\sigma^{-\alpha}\delta_L^\rho$.
Thus the contribution on scale $L$ is at most
\begin{equation}
 \frac{C L^{-\alpha}}{\delta_L}
 \left(L^\rho\delta_L^\rdim\int_0^{L/\delta_L}\dd\sigma
 +L^\rdim\delta_L^\rho
 \int_{L/\delta_L}^\infty\sigma^{-\alpha}\dd\sigma\right)
 = C' L^{2x_*}\delta_L^{\rdim-2}.
\end{equation}
This is summable, and the nonsingular part is covered by
$\E_k J'_{ik}\le CH^2$. This proves~\eqref{eq:repeat}.

For clarity, the part of the derivative multiplied by the fields
is exactly
\begin{equation}
 \sum_l(\partial_{v_l}P_i)\Delta_l
 =\frac1{(N-1)^2}\sum_{k\ne i,j}
 \sum_{l\in\{i,k\}}\sum_{n\ne l}
 (\partial_{v_l}P_{ik}) L_t(z_l,z_n).
\end{equation}
For $n\in\{i,k\}$, integrate in $j$ first, using the first
hit bound, and then apply~\eqref{eq:repeat}. For $n=j$, use
\eqref{eq:weighted} in $j$ with $y=x_l$, then integrate in $k$.
The respective contributions to the left of~\eqref{eq:fieldder}
are at most
\begin{equation}
 C\frac{N-2}{(N-1)^2} r^\rdim,
 \qquad C\frac{N-2}{(N-1)^2}r^\rdim(r+\tau)^{-\alpha} H^2 .
\end{equation}

It remains to estimate the sum with source $n$ outside $\{i,j,k\}$.
Integrate out $j$ first, retaining the absolute value \emph{outside}
the sum in $k,n$. The good event for all other sources is uniform
in $j$ and its indicator can then be discarded. Color the $k,n$
indices by two colors as in Lemma~\ref{lem:stats}. More explicitly,
for disjoint color classes $I_1,I_2$ it suffices to bound the
$L^1$-norm, conditionally on $z_i$, of
\begin{equation}
 \frac1{(N-1)^2}\sum_{k\in I_1,\ n\in I_2}
 \left[(\partial_{v_i}P_{ik})L_t(z_i,z_n)
       +(\partial_{v_k}P_{ik})L_t(z_k,z_n)\right].
\end{equation}
For the first term the centering in $k$ includes the derivative
of the subtracted mean in~\eqref{eq:trunc}.
Take $p_0<\rdim/(\alpha+1)$ sufficiently
close to the endpoint. Uniformly in $z_i$,
\begin{equation}\label{eq:fieldlp}
 \|\partial_{v_i}P_{ik}\|_{L^{p_0}_k}+
 \|\partial_{v_k}P_{ik}\|_{L^{p_0}_k}\le CH^2.
\end{equation}
The same estimate holds using $\omega^2$ in $k$.
Indeed, in time-$w$ coordinates the two sums in~\eqref{eq:g}
have $L^{p_0}$-norms bounded respectively by
\begin{align}
 C H\sum_{L\ge M} L^{\rdim/p_0-\alpha-1}&\le C H,\notag\\
 C\sum_{L\ge M} L^{\rdim/p_0-\alpha}\delta_L^{\rdim/p_0-1}
 &\le C\sum_{M\le L\le H}L^{\rdim/p_0-\alpha}
 +C H^{\rdim/p_0-1}\sum_{L>H} L^{\rdim/p_0-\alpha}\notag\\
 &\le C(H^{\rdim/p_0-\alpha}+H^{\rdim/p_0-1})\le C H.
\end{align}
We used $\rdim/p_0>\alpha+1>2$, $\delta_L\le1$ and, for $L>H$,
$\delta_L\le H$ since $N^{-1+\delta}H^{-\alpha}\le1$.
The matrix derivative is bounded by the same majorant.
Minkowski in $w$ gives~\eqref{eq:fieldlp}.

Since the subtracted mean is evaluated against the transported
source law, $\E_k P_{ik}=0$ identically in the target. Hence
$\E_k\partial_{v_i}P_{ik}=0$. By conditional independence of
the colors given $z_i$ and~\eqref{eq:singlemoment},
\begin{align}
 &\nn{\frac1{N-1}\sum_{k\in I_1}\partial_{v_i}P_{ik}}_{L^{p_0}_{I_1}}
 \nn{\frac1{N-1}\sum_{n\in I_2} L_t(z_i,z_n)}_{L^1_{I_2}}
 \notag\\
 &\qquad\le C\frac{|I_1|^{1/p_0}}{N-1}
 \nn{\partial_{v_i}P_{ik}}_{L_k^{p_0}} N^{-\eta}
 \le C H^2 N^{1/p_0-1-\eta}.
\end{align}
For the term with $\Delta_k$
put $D_{ik}=\partial_{v_k}P_{ik}$ and, with the second color
denoted by $J$, define $W_k=(N-1)^{-1}\sum_{n\in J}L_t(z_k,z_n)$.
Condition on the second color and $i$. The centered variables in
the first color are then independent. For $p_0<p<\rdim/\alpha$,
\eqref{eq:singlemoment} applied first to the second color at fixed
$z_k$ gives
\begin{align}
 \E_{k,J}|D_{ik}W_k|^{p_0}
 &\le \E_k\left[|D_{ik}|^{p_0}
 \left(\frac{C_p |J|}{(N-1)^p}\E_n|L_t(z_k,z_n)|^p\right)^{p_0/p}
 \right]\notag\\
 &\le C_p H^{2p_0}N^{(1/p-1)p_0}.
\end{align}
Applying~\eqref{eq:singlemoment} to the first color conditionally
and then averaging gives
\begin{align}
 \nn{\frac1{N-1}\sum_{k\in I_1}
 (D_{ik}W_k-\E_k[D_{ik}W_k])}_1
 &\le C N^{1/p_0-1}\left(\E_{k,J}|D_{ik}W_k|^{p_0}\right)^{1/p_0}
 \notag\\
 &\le C_p H^2 N^{1/p_0+1/p-2}.
\end{align}
Both bounds are $O(H^2N^{-\eta_*})$ by choosing $p,p_0$
sufficiently close to their upper endpoints, since
\begin{equation}\label{eq:young}
 (2\alpha+1)/\rdim<2-\eta_* .
\end{equation}
In particular the left side is $4.804/3$ in dimension three.

Finally the mean in $k$ is a centered sum in $n$. Set
$p_2=1/(1-\eta_*)\le2$. Each kernel
$\E_k D_{ik} L_t(z_k,z_n)$ has $p_2$-th norm in $n$ at most $CH^2$.
Indeed, writing $d(x)=\int |D_{ik}|f_t(x,v)\dd v$, we obtain
by H\"older and~\eqref{eq:fieldlp}
\begin{equation}
 \int d(x)^{p_0}\dd x
 \le\int\rho_{f_t}(x)^{p_0-1}\int |D_{ik}|^{p_0}f_t(x,v)\dd v\dd x
 \le C H^{2p_0},\qquad \|d\|_1\le CH^2 .
\end{equation}
Choose $1/p_1=1+1/p_2-1/p_0$. By~\eqref{eq:young},
$\alpha/\rdim<1/p_1<1$ for $p_0$ as above. Young's convolution
inequality, boundedness of $\rho_{f_t}$ and its unit mass imply
\begin{align}
 \nn{\E_k D_{ik}L_t(z_k,z_n)}_{L^{p_2}_n}
 &\le C\nn{d*(\ind_{\{|\cdot|\le1\}}|\cdot|^{-\alpha})}_{L^{p_2}(\R^\rdim)}
 +C\|d\|_1\notag\\
 &\le C\|d\|_{p_0}
 \left(\int_0^1 s^{\rdim-1-\alpha p_1}\dd s\right)^{1/p_1}
 +C\|d\|_1\le CH^2.
\end{align}
Since $\E_n L_t(z_k,z_n)=0$, the remaining sum satisfies
\begin{equation}
 \nn{\frac{|I_1|}{(N-1)^2}\sum_{n\in J}
 \E_k D_{ik}L_t(z_k,z_n)}_{L^{p_2}_J}
 \le C\frac{|I_1|\,|J|^{1/p_2}}{(N-1)^2}H^2
 \le CH^2N^{-\eta_*}
\end{equation}
by~\eqref{eq:singlemoment}. This bound is uniform in $z_i$.
Integrating in $i$ and restoring the factor $Cr^\rdim$ from
the $j$ integral proves~\eqref{eq:fieldder}.
\end{proof}

Here is how these estimates will be used. When a derivative lands
on $K_r$, a factor bounded by $C\tau$ times the field difference in
the second line of~\eqref{eq:omit} or the sum in~\eqref{eq:fieldder}
costs, after summation and time integration, at most
\begin{align}
 &C\frac{N(N-1)}{N-1}r^{-\alpha-1}
 \int_0^h\tau r^\rdim\left(M^\rho+H^2N^{-\eta_*}
 +\frac1N+\frac{1+H^2}N(r+\tau)^{-\alpha}\right)\dd\tau\notag\\
 &\quad\le
 C\frac{\A h^2}{r}\left(M^\rho+H^2N^{-\eta_*}+N^{-1}\right)
 +C r^{\rho-1}\int_0^h \tau(r+\tau)^{-\alpha}\dd\tau
 \le C N^{-\gamma}.
\label{eq:cost}
\end{align}
The last integral with its prefactor is covered by~\eqref{eq:samepair}.

\subsection{Integration along shifted characteristics}\label{sec:gradient}

In the second range we will need the gradient of the pair force
times an averaged field. In the third we need the pair force
itself. In both cases we would like to use the centering of the summands as in Section~\ref{sec:statistics}. There is an apparent obstruction. Even two disjoint pairs have common sources in their displacements, and each pair occurs among the sources for the other. We expand the square, remove from each displacement the sources belonging to the other pair and condition on the remaining sources. We will estimate separately the error in making these removals.

We first consider the second range and put
\begin{equation}\label{eq:ZBD}
 Z=N^{-1/2} H^{-e},\qquad
 B=N^{-1/2}H^{3/2} M^{-(1-x_*)},\qquad D=\A h^2 Z/r .
\end{equation}
Here $B$ without time subscript denotes a bound.
For any fixed set $I$ of independent source labels, let
\begin{equation}
 A_I(z)=\frac1{N-1}\sum_{k\in I}\frac1H\int_{t_0}^t
 \xi(w)\Lp_w(Z_{w,t}(z),z_k(w))\dd w,\qquad |\xi|\le1
\end{equation}
with deterministic weights. With $\mathcal H=L^2(\omega^2\dd z)$,
\begin{align}
 \sup_z\|A_I(z)\|_{L^2_I}+\|\|A_I\|_{\mathcal H}\|_{L^4_I}
 &\le C Z,\notag\\
 \|\|H\nabla_v A_I\|_{\mathcal H}\|_{L^4_I}&\le C B .
 \label{eq:hilbert}
\end{align}
To prove this, first take a single source $z'$ and omit the centering.
Write $F_L$ for the average defining $A_I$ with just the piece on
scale $L$ of~\eqref{eq:trunc}, without the factor $1/(N-1)$.
With either point fixed write $\|\cdot\|_2$ for the norm
against $\omega^2$ in the other point, say $y$. Minkowski gives
$\|F_L\|_2\le C L^{\rdim/2-\alpha}=C L^{-e}$. Writing $Y,W$
for the differences along the two characteristics,
\eqref{eq:occupation} and~\eqref{eq:occint} also give
\begin{align}
 \|F_L\|_2^2
 &\le \frac{C L^{1-2\alpha}}{H^2}\int_{t_0}^t
 \int\frac{\ind_{\{|Y(w)|\le 2L\}}}{|W(w)|}\,\omega^2(y)
 \dd y\dd w\notag\\
 &\le C H^{-1} L^{\rdim+1-2\alpha}=C H^{-1} L^{2x_*}.
\end{align}
For $\nabla_v F_L$, differentiating the position argument costs a
factor $CH/L$ in this last norm estimate before squaring.
For the derivative of the speed cutoff use Minkowski and the
velocity volume $C\delta_L^\rdim$ at time $w$. It follows that
\begin{align}
 \sum_{L\ge M}\|F_L\|_2
 &\le C H^{-1/2}\sum_{L\le H}L^{x_*}
       +C\sum_{L>H} L^{-e}\le C H^{-e},\notag\\
 \sum_{L\ge M}\|\nabla_v F_L\|_2
 &\le C\sum_{L\ge M}\left(H^{1/2}L^{x_*-1}
       + L^{-e}\delta_L^{\rdim/2-1}\right)\notag\\
 &\le C\left(H^{1/2}M^{x_*-1}+M^{-e}\right)
 \le C H^{1/2}M^{x_*-1}.
\end{align}
We used $M\le H$ and $\delta_L\le1$. The far part is bounded
together with its derivative. Averaging in the source against
$f_t$ preserves these bounds up to a constant, so they apply
also after centering.

Denote the full centered average for source $k$ by $F_k$.
Independence gives
\begin{equation}
 \E_I |A_I(z)|^2=\frac1{(N-1)^2}\sum_{k\in I}\E_k|F_k(z)|^2
 \le C N^{-1}H^{-2e}.
\end{equation}
For $R_k=F_k$ or $R_k=H\nabla_v F_k$ we have respectively
$\|R_k\|_{\mathcal H}\le C\sqrt N Z$ or $\|R_k\|_{\mathcal H}\le C\sqrt N B$
uniformly in the source. For nonempty $I$ we get
\begin{align}
 \E_I\left\|\sum_{k\in I}R_k\right\|_{\mathcal H}^4
 &=\sum_{i,j,k,l\in I}\E_I
 \langle R_i,R_j\rangle_{\mathcal H}
 \langle R_k,R_l\rangle_{\mathcal H}\notag\\
 &\le C N^2\max_{k\in I}\big\|\|R_k\|_{\mathcal H}\big\|_\infty^4 .
\end{align}
Indeed any index occurring just once gives zero by conditioning on
all other indices. Dividing by $(N-1)^4$ proves~\eqref{eq:hilbert}.
For $|\xi|\le1$ deterministic, in the third range let
\begin{equation}\label{eq:Tfine}
 T_\xi=\frac1{N-1}\sum_{i\ne j}\frac1h\int_{u_0}^t
 \xi(u)\ell_u[b](z_i(u))\cdot K_r(\widehat Y_{ij}(u))\dd u .
\end{equation}
\begin{proposition}\label{prop:gradient}
In the second range let $A_i^{ij}$ be $V_i^{ij}$ or $U_i^{ij}/H$.
Let $l_{ij}(u)$ be the score $\ell_u[b]$ at $z_i(u)$ or $z_j(u)$,
$P(u,z_i)$ a deterministic bounded matrix, and $|\xi|\le1$
deterministic. Uniformly in $\zeta\in[0,1]$, consider
\begin{equation}\label{eq:Qgrad}
 Q=\frac h{N-1}\sum_{i\ne j}\int_{u_0}^t
 \xi(u)l_{ij}(u)\cdot
 \left(\nabla K_r(\widetilde Y_{ij}(u))P(u,z_i) A_i^{ij}\right)\dd u
\end{equation}
with either orientation of the force. With $H=h$ in the third
range, set
\begin{equation}
 \Lambda=\frac1{N r^{(\rdim-1)/2}\sqrt h}+\frac1{\sqrt N}
                       +\sqrt{\frac{hH}{Nr}} .
\end{equation}
Then the respective bounds are
\begin{align}
 \|Q\|_2&\le C D(\Lambda+B+rH^e)\le C N^{-\gamma},\label{eq:Qbound}\\
 \|T_\xi\|_2&\le C\A(\Lambda+h^2+b^{3/2})\le C N^{-\gamma}.
 \label{eq:Tbound}
\end{align}
The estimates persist upon deletion of up to two labels throughout,
keeping the normalizations. In~\eqref{eq:Tbound} one can also retain
these labels as arbitrary fixed sources in the shifts.
\end{proposition}

\begin{proof}
For $Q$ only, color the labels independently with three colors
and restrict $i,j$ and the sources of the displayed $A_i^{ij}$
respectively to the three colors. Leave the shifts unchanged.
Averaging restores $Q/27$. Thus the displayed field is $A_I(z_i)$
for the third color $I$, independent of the pair labels before
evaluation at $z_i$. For a common calculation write
\begin{equation}
 (D_0,G_i)=
 \begin{cases}
 (D,A_I(z_i)/Z),&\text{second range},\\
 (\A,1),&\text{third range}.
 \end{cases}
\end{equation}
Write the resulting sum as $\sum_{i\ne j}\int F_{ij}(u)\dd u/h$,
taking $F_{ij}=0$ for excluded pairs. Denote the hit indicator
by $I_{ij}(u)$ and the endpoint carrying the score by $a$.
Since $D=Nh^2r^{\rho-1}Z$, in either case
\begin{equation}
 |F_{ij}(u)|\le \frac{C D_0}{N^2 r^\rdim}
 I_{ij}(u)|G_i|\sigma_t[b](z_a).
\end{equation}
In the product $F_{ij}(u)F_{kl}(u')$ absorb both scores into
the densities by~\eqref{eq:glaeser}, even if they fall on the
same label. Use $2|G_i||G_k|\le |G_i|^2+|G_k|^2$. For the first
square fix $z_i$ and the exterior sources. For $Q$, the third
color $I$ contains none of the endpoints, so $|G_i|^2$ is
constant in the remaining endpoint integrations. For $T_\xi$
the same holds since $G_i=1$. We can apply
Section~\ref{sec:geometry} on the good event for the exterior,
discard its indicator after these integrations and use
\begin{equation}
 \int\omega_t^2(z_i)\E_I|G_i|^2\dd z_i\le C
\end{equation}
by~\eqref{eq:hilbert}. For the second square fix $z_k$.

With one shared label we obtain $Cr^{2\rdim}$ from the two edges.
For two shared labels the shifts agree up to orientation and
\eqref{eq:twohit} gives
\begin{align}
 \int_{u_0}^t\int_{u_0}^t r^\rdim
 \min\{1,(r/|u-u'|)^\rdim\}\frac{\dd u\dd u'}{h^2}
 &\le \frac{2r^\rdim}{h}
 \left(r+\int_r^\infty (r/s)^\rdim\dd s\right)\notag\\
 &\le C r^{\rdim+1}/h .
\end{align}
Consequently the total contribution of intersecting pairs is bounded by
\begin{equation}
 \frac{C D_0^2}{N^4 r^{2\rdim}}
 \left(N^3r^{2\rdim}+N^2r^{\rdim+1}/h\right)
 =C D_0^2\left(\frac1N+\frac1{N^2r^{\rdim-1}h}\right).
\end{equation}

For two disjoint pairs remove the opposite pair from each shift.
By the mean value theorem and support, the change in the bound
for a summand uses the sum of the hit indicators before and
after removal and the additional factor
\begin{equation}\label{eq:remove}
 \frac{C h}{Nr}\int_{t_0}^t\left(1+\sum_{L\ge M}
 L^{-\alpha}\ind_{\{|x_i(w)-x_k(w)|\le2L\}}\right)\dd w
\end{equation}
summed over $i,k$ in opposite pairs. Indeed both
$\partial_v X_{u,t}$ and the matrix in~\eqref{eq:pos} cost $Ch$.
Write $F_{ij}^-$ for the factor with the opposite sources
removed. In
\begin{equation}
 F_{ij}F_{kl}-F_{ij}^-F_{kl}^-
 =(F_{ij}-F_{ij}^-)F_{kl}+F_{ij}^-(F_{kl}-F_{kl}^-)
\end{equation}
consider, for instance, the edge from $i$ to $k$ in~\eqref{eq:remove}.
With $i$ fixed, for either choice of shifts in the two hits,
\begin{equation}
 \int I_{ij}(u)I_{kl}(u')
 \ind_{\{|x_i(w)-x_k(w)|\le2L\}}
 \prod_{a\in\{j,k,l\}}\omega_t^2(z_a)\dd z_a
 \le C r^{2\rdim} L^\rdim .
\end{equation}
This is the tree estimate of Section~\ref{sec:geometry}, also
valid with any other endpoint fixed. The constant in~\eqref{eq:remove}
leaves two components, for which the bound is $C r^{2\rdim}$
after integrating the second root. Thus the error summed over
disjoint pairs is at most
\begin{equation}
 \frac{C D_0^2 N^4}{N^4 r^{2\rdim}}\frac{h}{Nr}
 \int_{t_0}^t r^{2\rdim}\left(1+\sum_{L\ge M}L^{\rdim-\alpha}\right)\dd w
 \le C D_0^2\frac{hH}{Nr}.
\end{equation}
This accounts for the three terms of $\Lambda$.

Let $\mathcal F$ be generated by the exterior sources. Each
remaining factor depends, besides $\mathcal F$, only on the two
indicated endpoints, independent of the other two. In particular,
\begin{equation}
 \E_t\big[F_{ij}^-(u)F_{kl}^-(u')\mid\mathcal F\big]
 =\E_t\big[F_{ij}^-(u)\mid\mathcal F\big]\,
  \E_t\big[F_{kl}^-(u')\mid\mathcal F\big].
\end{equation}
We estimate the conditional mean of a pair before
the time integral and normalization. In the third range, with
the exterior fixed, in coordinates $(x,v)$ at $u$ the shifted
position is $x+E(x,v)$. By~\eqref{eq:ED} and the flow estimates,
$\sup(|E|+|\partial_x E|)=o(1)$. Moreover
\begin{align}
 \int (|E|+|\partial_xE|)\omega_u^2\dd x\dd v
 &\le C\int_u^t (w-u)\bigg(1+\frac1{h(N-1)}
 \sum_k\int g(Z_{w,u}(z),z_k(w))\omega_u^2(z)\dd z\bigg)\dd w
 \notag\\
 &\le C\int_u^t(w-u)\dd w\le Ch^2 .
\end{align}
Indeed differentiate~\eqref{eq:pos} in the position at $u$,
using $|\partial_vX_{u,w}|+|\nabla\partial_vX_{u,w}|\le C(w-u)$.
The constant includes the centering. Transporting to $w$ we
used~\eqref{eq:J} with $H=h$, valid also for prescribed sources.

For $p=f_u$ or $f_u\ell_u[b]$ denote by $\rho_p^E$ the image
density under $(x,v)\mapsto x+E(x,v)$, and set
$\rho_p^0(x)=\int p(x,v)\dd v$. For each $v$ the change of
position is invertible with Jacobian $J=\det(\mathrm{Id}+\partial_xE)$
satisfying $|1-J|\le C|\partial_xE|=o(1)$.
By~\eqref{eq:envelope} and~\eqref{eq:scorebounds},
$\|\rho_p^E\|_\infty\le C$. Changing back at fixed velocity gives
\begin{align}
 \|\rho_p^E-\rho_p^0\|_1
 &\le \int |p(x,v)-Jp(x+E,v)|\dd x\dd v\notag\\
 &\le C\int (|E|+|\partial_xE|)\omega_u^2\dd x\dd v\le Ch^2.
\end{align}
For the vector density use also
$\int f_u\ell_u\dd v=\int\nabla_v f_u\dd v=0$ to get
\begin{equation}
 \|\rho_{f_u\ell_u[b]}^E\|_1
 \le Ch^2+\int f_u|\ell_u[b]-\ell_u|\dd x\dd v
 \le C(h^2+b^{3/2})
\end{equation}
by~\eqref{eq:scoretail}. The conditional pair integral is therefore
bounded in absolute value by
\begin{equation}
 \left|\int\rho_{f_u\ell_u[b]}^E\cdot(K_r*\rho_{f_u}^E)\right|
 \le \|\rho_{f_u\ell_u[b]}^E\|_1\|K_r\|_1\|\rho_{f_u}^E\|_\infty
 \le C r^\rho(h^2+b^{3/2}).
\end{equation}
After squaring and summing, the disjoint pairs thus contribute
at most $C N^4(N-1)^{-2}r^{2\rho}(h^2+b^{3/2})^2$ in addition
to the removal error. This proves~\eqref{eq:Tbound}.

In the second range we estimate the conditional mean in $L^2$ in the exterior. At
endpoint $j$ the weight is $p=f_t$ or a component of
$f_t(\ell_u[b]\circ Z_{u,t})$ and $|p|+|\nabla_v p|\le C\omega^2$.
Suppress the deleted labels. Let $\Phi_j(x,v)=(x,v-\zeta U_j)$
and denote by $\widetilde p$ the image of $p$ under $\Phi_j$.
With $J_j=\det(\mathrm{Id}-\zeta\partial_v U_j)$ we have
$J_j\ge1/2$ and $|J_j-1|\le C|\partial_v U_j|$
by~\eqref{eq:UD}. Thus
\begin{align}
 \int\frac{|\widetilde p-p|^2}{\omega_t^2}
 &=\int\frac{|p-J_j(p\circ\Phi_j)|^2}
              {J_j(\omega_t^2\circ\Phi_j)}\dd z\notag\\
 &\le C\int (|U_j|^2+|\partial_vU_j|^2)\omega_t^2\dd z .
\end{align}
We used the bound on $\nabla_v p$ and comparison of $\omega_t$
along a segment of length at most $|U_j|\le C$.
Let $R(x)=\int ((\widetilde p-p)\circ Z_{t,u})(x,v)\dd v$.
By Cauchy--Schwarz in velocity and preservation of volume,
\begin{equation}
 \|R\|_2^2
 \le \sup_x\int\omega_u^2(x,v)\dd v
 \int\frac{|(\widetilde p-p)\circ Z_{t,u}|^2}{\omega_u^2}\dd x\dd v
 \le C\int\frac{|\widetilde p-p|^2}{\omega_t^2}.
\end{equation}
Write $\|\cdot\|_{p,\mathrm{ext}}$ for the exterior norm
with the indicator of the good event inside the expectation. Applying~\eqref{eq:hilbert}
to $U_j/H$ gives
\begin{equation}
 \big\|\|R\|_2\big\|_{4,\mathrm{ext}}\le C(HZ+B)\le CB,
 \qquad HZ/B=(M/H)^{1-x_*}.
\end{equation}

At $i$ set $X_i^\zeta=X_{u,t}\circ\Phi_i$. The image of
$\omega_t^2$ under $\Phi_i$ is bounded by $C\omega_t^2$
by the same Jacobian estimate. The image under $X_i^\zeta$
therefore has density bounded by $C\int\omega_u^2(x,v)\dd v\le C$.
Absorbing the possible score at $i$, the contribution of $R$
to the conditional pair integral is at most
\begin{align}
 C\int |A_I(z)|\,|(\nabla K_r*R)(X_i^\zeta(z))|\omega_t^2(z)\dd z
 &\le C\|A_I\|_{\mathcal H}\|\nabla K_r*R\|_2\notag\\
 &\le C r^{\rho-1}\|A_I\|_{\mathcal H}\|R\|_2 .
\end{align}
Taking the second moment in the exterior and applying H\"older to
the last product gives an $L^2$-norm at most $C r^{\rho-1}ZB$.
This step permits dependence of $A_I$ and both shifts on the same
exterior sources.

It remains to use the unshifted density at $j$, say $p_0=\int f_u\dd v$
or $\int f_u\ell_u[b]\dd v$. By~\eqref{eq:scorebounds},
$\|\nabla p_0\|_\infty\le C$. For $F=\nabla K_r*p_0$ transfer
one derivative to $p_0$, obtaining
\begin{align}
 \|F\|_\infty&\le C\|K_r\|_1\|\nabla p_0\|_\infty\le Cr^\rho,
 \notag\\
 \|\nabla F\|_\infty&\le C\|\nabla K_r\|_1\|\nabla p_0\|_\infty
 \le Cr^{\rho-1}.
\end{align}
Since $|X_i^\zeta-X_{u,t}|\le Ch|U_i|$, undoing the remaining shift
costs at most
\begin{equation}
 C\int |A_I|\,|F(X_i^\zeta)-F(X_{u,t})|\,\omega_t^2
 \le C h r^{\rho-1}\|A_I\|_{\mathcal H}\|U_i\|_{\mathcal H}.
\end{equation}
Its exterior $L^2$-norm is bounded by $C h r^{\rho-1}Z(HZ)$,
again sufficient.

Now the factor multiplying $A_I$ is a deterministic weight $a(z)$
with $|a(z)|\le C r^\rho\omega_t^2(z)$. For the centered averages
$F_k$ used in proving~\eqref{eq:hilbert} we have
\begin{equation}
 \int |F_k(z)|\omega_t^2(z)\dd z
 \le \frac{C}{H}\int_{t_0}^t\left(1+\sum_{L\ge M}L^{\rdim-\alpha}\right)\dd w
 \le C .
\end{equation}
Here we integrated the target at $w$. Discarding the good event
before using centering, we thus find
\begin{equation}
 \left\|\int a(z) A_I(z)\dd z\right\|_{2,\mathrm{ext}}^2
 \le \frac1{(N-1)^2}\sum_{k\in I}
 \E_k\left|\int a(z) F_k(z)\dd z\right|^2
 \le C\frac{r^{2\rho}}{N}.
\end{equation}
Since $r^\rho/\sqrt N=r^{\rho-1}Z rH^e$, the conditional pair
integral before time integration and normalization has exterior
$L^2$-norm at most $C r^{\rho-1}Z(B+rH^e)$. For the product of
the two conditional means apply Cauchy--Schwarz in the exterior. Integrating
the two times and summing gives
\begin{equation}
 C N^4\left(\frac{h^2}{N-1} r^{\rho-1}Z(B+rH^e)\right)^2
 \le C D^2(B+rH^e)^2 .
\end{equation}
The bound is uniform in the coloring. Averaging and multiplying
by $27$ proves~\eqref{eq:Qbound}. The counts used only upper bounds
on the number of labels, and~\eqref{eq:J} is uniform in the
prescribed sources in the third range.

\end{proof}

\smallskip
\noindent\phantomsection\label{sec:mid}\emph{The displacement in velocity.}\enspace With~\eqref{eq:W} and~\eqref{eq:vel}, set
\begin{equation}
 Y=\mathcal W(\widetilde Y|_{\zeta=1})-\mathcal W(Y^0),
 \qquad S_r=S+Y .
\end{equation}
We will truncate $S_r$ as a single function. We first prove
\begin{align}
 Y=Y_1+Y_2,\qquad \|Y_1\|_1&\le C H^2 D Z,\qquad
 \|Y_2\|_2\le C H N^{-\gamma},\notag\\
 \|D_NY+\mathcal R\|_1&\le C N^{-\gamma}.\label{eq:mid}
\end{align}
Suppressing the pair superscripts, differentiate~\eqref{eq:W}
in $\zeta$ using
\begin{equation}
 \partial_\zeta\widetilde Y_{ij}
 =-\partial_v X_{u,t}(x_i,v_i-\zeta U_i)U_i
   +\partial_v X_{u,t}(x_j,v_j-\zeta U_j)U_j .
\end{equation}
Interchanging $i,j$ in the second term, the resulting expressions
are, up to sign, $H$ times~\eqref{eq:Qgrad} with $A_i^{ij}=U_i/H$
and matrix $h^{-1}\partial_v X_{u,t}(x_i,v_i-\zeta U_i)$.
To apply Proposition~\ref{prop:gradient} the matrix must depend on
$z_i$ alone. By the second variation bounds, for
$P=h^{-1}\partial_v X_{u,t}$ or $\partial_x X_{u,t}$,
\begin{equation}
 |P(x_i,v_i-\zeta U_i)-P(z_i)|
 \le C h^{-1}(t-u)^2 |U_i|\le C|U_i|.
\end{equation}
Write $I$ for the hit and $a$ for either score endpoint. For
either choice of $A_i^{ij}$, integration in $j$ followed by
Cauchy--Schwarz in the exterior sources, whose expectation we
denote by $\E_{\ne i,j}$, gives
\begin{align}
 \E_t I\sigma_t[b](z_a)|U_i|\,|A_i^{ij}|
 &\le C r^\rdim \int\omega_t^2(z_i)
  \big(\E_{\ne i,j}|U_i|^2\,\E_{\ne i,j}|A_i^{ij}|^2\big)^{1/2}\dd z_i
 \notag\\
 &\le C r^\rdim H Z^2
\end{align}
by~\eqref{eq:hilbert}. Thus the error in~\eqref{eq:Qgrad} has
first moment at most
\begin{equation}
 C N h^2 r^{-\alpha-1}r^\rdim H Z^2=C D H Z .
\end{equation}
Taking $Y_1$ to be the integrated matrix error and $Y_2$ the
term with the unshifted matrix gives
$\|Y_1\|_1\le CH^2DZ$ and $\|Y_2\|_2\le CHN^{-\gamma}$
by~\eqref{eq:Qbound}. The bounds apply equally for a
deterministic time weight of modulus at most one, and if up to
two labels are removed everywhere, leaving all normalizations
unchanged.

In $D_NY$ the upper endpoints cancel. The difference coming from
the triangular weight costs at most $C(H/h)(N^{-\gamma}+D H Z)$
by the preceding argument. For the positions, differentiation at
$\zeta=1$ gives, suppressing the pair superscripts,
\begin{align}
 D_N\widetilde X_i(u)
 ={}&\partial_x X_{u,t}(x_i,v_i-U_i)U_i\notag\\
 &+\partial_v X_{u,t}(x_i,v_i-U_i)
 \left(\Delta_i-B_i(t)+V_i-\sum_k(\partial_{v_k}U_i)\Delta_k\right).
 \label{eq:velder}
\end{align}
Indeed, for fixed $w$ the phases $Z_{w,t}(z_k)$ are constant
along the Vlasov flow. The lower limit is either fixed or has zero weight. Hence
\begin{align}
 \M U_i
 &= B_i(t)-\frac1H\int_{t_0}^t B_i(w)\dd w=B_i(t)-V_i,\notag\\
 D_N(v_i-U_i)
 &=F_t(x_i)+\Delta_i-B_i(t)+V_i-\sum_k(\partial_{v_k}U_i)\Delta_k .
\end{align}
On the other hand, the flow identity gives
\begin{equation}
 \partial_t X_{u,t}(x,v)
 =-\partial_x X_{u,t}(x,v)v-\partial_v X_{u,t}(x,v)F_t(x).
\end{equation}
Evaluating at $(x_i,v_i-U_i)$, the field $F_t(x_i)$ cancels,
leaving $v_i-(v_i-U_i)=U_i$ in the first line of~\eqref{eq:velder}.
The term with $U_i$ yields the factor $H/h$ in front of
\eqref{eq:Qgrad}, and the term with $V_i$ yields the factor one.
Using the preceding matrix replacement and~\eqref{eq:cost} for
the other terms, the first moment of the derivative of the
shifted force contribution is at most
\begin{equation}
 C(1+H/h)(N^{-\gamma}+D H Z)+C N^{-\gamma}\le C N^{-\gamma}.
\end{equation}
The position derivative in $-\mathcal W(Y^0)$ is exactly
$-\mathcal R$.

The remaining derivative falls on the score. Its size is bounded
by $C\sigma_t[b](z_i)^2|\Delta_i|$. Besides $C r^{-\alpha}$ and
the sum of the two hit indicators, the difference of kernels gives
\begin{equation}
 d_{ij}=\min(1,(h/r)(|U_i|+|U_j|)).
\end{equation}
Discarding $d_{ij}$, the source $j$ in $\Delta_i$ costs, by
\eqref{eq:weighted},
\begin{equation}
 C N r^{-\alpha}\int_0^h \frac{r^\rdim}{N}
 (r+\tau)^{-\alpha}\dd\tau
 \le C r^{\rho+1-\alpha}=C r^{2x_*}.
\end{equation}
Let $\Delta_i'$ omit that source. For either hit $I$ let
$\dd\nu=I\sigma_t[b](z_i)^2\dd P_t$ and $p'=p/(p-1)>2$.
Integrating $j$ first and using~\eqref{eq:singlemoment} at fixed $z_i$,
\begin{equation}
 \int |\Delta_i'|^p\dd\nu
 \le \frac{C_p r^\rdim}{(N-1)^p}
 \int\omega_t^2(z_i)\sum_{k\ne i,j}\E_k|L_t(z_i,z_k)|^p\dd z_i
 \le C_p r^\rdim N^{1-p}.
\end{equation}
For each of $U_i,U_j$ integrate the opposite endpoint first,
absorbing the score even when that endpoint is $i$. Since
$d_{ij}\le1$, we have by~\eqref{eq:hilbert}
\begin{equation}
 \int d_{ij}^{p'}\dd\nu
 \le C(h/r)^2\int(|U_i|^2+|U_j|^2)\dd\nu
 \le C r^\rdim (hHZ/r)^2 .
\end{equation}
Thus H\"older gives
\begin{align}
 \E_t I\sigma_t[b](z_i)^2|\Delta_i'|d_{ij}
 &\le \left(\int|\Delta_i'|^p\dd\nu\right)^{1/p}
       \left(\int d_{ij}^{p'}\dd\nu\right)^{1/p'}\notag\\
 &\le C_p r^\rdim N^{t_p-1}(h H Z/r)^{2(1-t_p)}.
\end{align}
Multiplication by $C N h r^{-\alpha}$ gives a negative power by
Appendix~\ref{sec:powers}. This proves~\eqref{eq:mid}.

\smallskip
\noindent\phantomsection\label{sec:fine}\emph{The displacement in position.}\enspace In the third range set $S_r=h T_{1-(t-u)/h}$. Denote the pair
sum in~\eqref{eq:Tfine} evaluated at $u=t$ with $\xi=1$, without
averaging, by $C_r$. Then
\begin{equation}\label{eq:C}
 \|\U(k_r)-C_r\|_1\le C(\sqrt N r^\rho+\A b^{3/2})
 \le C N^{-\gamma}.
\end{equation}
Indeed the displacement vanishes at $t$. Since $\int f_t\ell_t\dd v=0$,
integration in the first endpoint of the true kernel gives zero.
Writing $\rho_{f_t}=\int f_t\dd v$, we obtain
\begin{align}
 \U(k_r)-C_r
 &=\frac1{N-1}\sum_{i\ne j}
 (\ell_t-\ell_t[b])(z_i)\cdot K_r(x_i-x_j)\notag\\
 &\quad-\sum_i\ell_t(z_i)\cdot(K_r*\rho_{f_t})(x_i).
\end{align}
The first sum costs $C N r^\rho b^{3/2}$ in first moment
by~\eqref{eq:scoretail}. The second sum is centered, with
second moment at most
\begin{equation}
 N\|K_r*\rho_{f_t}\|_\infty^2\int f_t|\ell_t|^2
 \le C N r^{2\rho}
\end{equation}
by~\eqref{eq:glaeser}. This proves~\eqref{eq:C} using~\eqref{eq:floorsmall}.
At fixed $u$ differentiation along the Vlasov flow annihilates
all terms inside the integral in~\eqref{eq:pos} at fixed $w$.
Consequently
\begin{equation}
 D_N\widehat X_i(u)
 =\partial_v X_{u,t}(z_i)(\Delta_i-B_i^{ij}(t))
  +\sum_k(\partial_{v_k}E_i^{ij}(u))\Delta_k .
\end{equation}
The minus sign in front of $B_i^{ij}(t)$ comes from the upper
limit in~\eqref{eq:pos}. Applying~\eqref{eq:omit} and
\eqref{eq:fieldder} with $P_i=E_i^{ij}(u)/\tau$ gives
\begin{equation}
 \E_t I S_{ij}|D_N\widehat X_i(u)|
 \le C\tau r^\rdim
 \left(M^\rho+H^2N^{-\eta_*}+\frac1N+\frac{(r+\tau)^{-\alpha}}N\right).
\end{equation}
Multiplying by $C N r^{-\alpha-1}$ and integrating yields
\eqref{eq:cost}. The score derivative costs, by~\eqref{eq:omit},
\begin{equation}
 C N r^\rho\int_0^h\left(N^{-\eta}+\frac{(r+\tau)^{-\alpha}}N\right)
 \dd\tau\le C\A h N^{-\eta}+C r^{2x_*}.
\end{equation}
The upper endpoint contributes $C_r$, the lower endpoint
vanishes when it moves, and differentiating the weight gives
$-T_1$. Hence
\begin{equation}
 \|D_NS_r-C_r\|_1\le \|T_1\|_2+C N^{-\gamma}\le C N^{-\gamma}
\end{equation}
by~\eqref{eq:Tbound}.
This and~\eqref{eq:mid} complete~\eqref{eq:goal} for all three
ranges, taking $a_{r,N}=\mu_{r,N}=0$ in the third.

\subsection{Conclusion of the proof of Theorem~\ref{thm:main}}\label{sec:finish}
It remains to sum the corrections in such a way that the corrected density stays comparable to $P_t$. To this end, we truncate the \emph{sum} of the original primitive and its change under the displacement on each scale, before adding the contributions of the different scales.

For a small fixed $\xi_0>0$ put $l_r^*=m r^{\xi_0}$, $m\ge1$.
We first record a common estimate. Let $S^\circ$ be the centered
pair primitive~\eqref{eq:BA} with the speed cutoff present in both
the first and second ranges. Lemmas~\ref{lem:stats} and~\ref{lem:pair}
give for every fixed even $j$
\begin{equation}\label{eq:allmom}
 \|S^\circ\|_j\le C_j\big(r^{x_*}\sqrt h(1+N^{-1/2}b^{-1})
                   +r^\kappa\big)\le C_j r^{2\xi_0}.
\end{equation}
Indeed the row estimate costs $b^{-1}$ and
$r^{1-\alpha}/(N\lambda)=r^\kappa$. The bounds hold also
upon deleting up to two labels, with the denominator unchanged.

\smallskip
\noindent\emph{The two displacements.}\label{sec:clipmed}
For $c>c_0$ we claim
\begin{equation}\label{eq:midclip}
 \E_t\big[|\U(k_r)|\ind_{\{|S_r|>l_r^*\}}\big]\le C N^{-\gamma}.
\end{equation}
First, with zero or two labels deleted from all sums and fields,
write $S_r'$ for the resulting primitive. We have
\begin{equation}\label{eq:plain}
 \A\,\Pe(|S_r'|>l_r^*/2)\le C N^{-\gamma}.
\end{equation}
Indeed in the third range Chebyshev's inequality and~\eqref{eq:Tbound}
give, with labels deleted as in $S'_r$,
\begin{equation}
 \A\Pe(|S'_r|>l_r^*/2)
 \le 4\A h^2 r^{-2\xi_0}\|T_{1-(t-u)/h}\|_2^2
 \le C\A h^2 r^{-2\xi_0} N^{-2\gamma}.
\end{equation}
Here $\A h^2$ is bounded. In the second range use
$S_r=S^\circ+(S-S^\circ)+Y_1+Y_2$, with the same deletions.
By~\eqref{eq:allmom} and~\eqref{eq:mid},
\begin{align}
 \A\Pe(|S'_r|>l_r^*/2)
 &\le C_j\A r^{j\xi_0}+C\A r^{-2\xi_0}\|S-S^\circ\|_2^2\notag\\
 &\quad+C\A\big(r^{-\xi_0}H^2 D Z+r^{-2\xi_0} H^2 N^{-2\gamma}\big).
\end{align}
Since $\A\le N$ and $r\le N^{-c_0}$, the first term is small
for $j\xi_0 c_0>1$. The last two powers are covered by~\eqref{eq:clippowers}.

For the difference, use the canonical second moment bound,
the contraction of $\Proj$ in $L^2$, and~\eqref{eq:occupation}.
Writing $\Sigma=\sigma_u[b](z_1)$ in coordinates at $u$, we obtain
\begin{align}
 \|S-S^\circ\|_2^2
 &\le C r^{1-2\alpha}\int_{u_0}^t\iint
 \frac{\ind_{\{|x_1-x_2|\le2r,\ |v_1-v_2|\le 2\lambda\Sigma\}}}
 {|v_1-v_2|}\,\Sigma^2 f_u(z_1)f_u(z_2)\dd z_1\dd z_2\dd u
 \notag\\
 &\le C r^{2x_*}\int_{u_0}^t\int
 \Sigma^2\min\{1,(\lambda\Sigma)^{\rdim-1}\}f_u(z_1)\dd z_1\dd u.
\end{align}
Indeed integrating $|v_1-v_2|^{-1}$ over the velocity ball
costs $C(\lambda\Sigma)^{\rdim-1}$, and dropping the velocity
constraint costs a constant by~\eqref{eq:occint}, besides the
spatial volume $Cr^\rdim$. By~\eqref{eq:scorebounds} at $j=\rdim+1$,
$b\ge\lambda^{2/3}$ and $\A\lambda=r^{2x_*-\kappa}$, we get
\begin{align}
 \A\|S-S^\circ\|_2^2
 &\le C\A r^{2x_*}h\lambda^{\rdim-1} b^{-(\rdim-3/2)}\notag\\
 &\le C\A r^{2x_*}h\lambda^{\rdim-1-\frac23(\rdim-3/2)}
 =C\A r^{2x_*}h\lambda^{\rdim/3}
 \le C r^{4x_*-\kappa}h .
 \label{eq:tailS}
\end{align}
Here $\rdim\ge3$. This proves~\eqref{eq:plain}, decreasing $\xi_0$
as needed.

If $\A\ge r^{-2e}$, Cauchy--Schwarz, $\|\U(k_r)\|_2\le C r^{-e}$
and~\eqref{eq:plain} prove~\eqref{eq:midclip} at once. Otherwise
$\sqrt N r^\rho\le r^{\rho/2-e}$, a positive power since
$\rho>1>2e$. The projection of the raw pair sum therefore costs
a negative power of $N$ in $L^2$, as in~\eqref{eq:C}.
By symmetry and absolute summation we need only estimate the
event in~\eqref{eq:midclip} with weight
\begin{equation}\label{eq:tag}
 T_{12}=N r^{-\alpha}\ind_{\{|x_1-x_2|\le2r\}}\sigma_t(z_1),
 \qquad \E_t T_{12}\le C\A .
\end{equation}
Delete labels $1,2$, retaining them only as fixed sources
in the shifts in the third range. In that range the proof
of~\eqref{eq:plain} holds conditionally on $z_1,z_2$ by
\eqref{eq:Tbound}. In the second range $S'_r$ is independent
of the two labels. Thus
\begin{align}
 \E_t T_{12}\ind_{\{|S_r|>l_r^*\}}
 &\le \E_t\left[T_{12}\Pe\left(|S'_r|>l_r^*/2\mid z_1,z_2\right)\right]
 +\frac2{l_r^*}\E_t T_{12}|S_r-S'_r|\notag\\
 &\le C N^{-\gamma}+\frac2{l_r^*}\E_t T_{12}|S_r-S'_r|.
\end{align}

For terms containing neither label, only the change in the
velocity shifts remains, since the projections are unchanged.
Fix $z_1,z_2$. For each removed source, say $1$, the two
edges are the hit on $(i,j)$ and the hit on $(i,1)$ or $(j,1)$
in~\eqref{eq:remove}. Rooting at $1$ gives $C r^\rdim L^\rdim$.
Hence the conditional first moment of this part is bounded by
\begin{equation}
 \frac{C N^2}{N-1}h r^{-\alpha}\frac{h}{Nr}
 \int_{t_0}^t r^\rdim\left(1+\sum_{L\ge M}L^{\rdim-\alpha}\right)\dd w
 \le C h r^\rho(h/r)H.
\end{equation}
Multiplying by $\E_t T_{12}$ gives at most $C\A r^{\rho-1}h^2H$,
a negative power by~\eqref{eq:clippowers}. There is no such
contribution in the third range.

Consider the shifted pair terms containing one or both prescribed
labels. In the first case there are at most $4N$ ordered pairs
and two distinct edges, in the second just two orders of the
same edge. In~\eqref{eq:twohit} the hit at $t$ is unshifted for
either displacement. The two contributions to the weighted
first moment are thus bounded, respectively, by
\begin{align}
 C N r^{-\alpha}\frac{4N}{N-1} r^{-\alpha}
 \int_0^h r^{2\rdim}\dd\tau
 &\le C\A h r^\rho\le C h r^{\rho-2e},\notag\\
 C N r^{-\alpha}\frac2{N-1} r^{-\alpha}
 \int_0^h r^\rdim\min\{1,(r/\tau)^\rdim\}\dd\tau
 &\le C r^{\rdim+1-2\alpha}=C r^{2x_*}.
\end{align}
In these bounds $f\sigma\sigma[b]\le C\omega^2$ absorbs both scores when
necessary. The one-variable averages in $\Proj B_t$ cost at most
$C h r^\rho(1+\sigma_t[b])$ by~\eqref{eq:occint}, so all their
terms touching either label are also bounded in weighted $L^1$-norm by $C\A h r^\rho$. Dividing by $l_r^*/2$ proves
\eqref{eq:midclip}. This use of the ordinary second moment when
$\A$ is large avoids a separate estimate for one common label
at the beginning of the velocity shift.

\smallskip
\noindent\emph{The corrected product.}\enspace Take a smooth function $\Psi$ bounded by two, with $0\le\Psi'\le1$,
equal to the identity on $[-1,1]$. Set $\Psi_l(u)=l\Psi(u/l)$ and
\begin{equation}
 Q_{N,m}=P_t\exp\left(-\sum_{c\le c_2}\Psi_{l_r^*}(S_r)\right).
\end{equation}
Choose $r_0$ so small that $2\sum_{r\le r_0}r^{\xi_0}\le1$.
Then $|\sum_{c\le c_2}\Psi_{l_r^*}(S_r)|\le 2m\sum_{r\le r_0}r^{\xi_0}\le m$,
proving the first line of~\eqref{eq:criterion}.
The comparison functions are locally Lipschitz. Indeed all
regularized factors have bounded phase derivatives at fixed
$N,r$. To take time derivatives one keeps internal times fixed,
using the characteristic equations for the outer endpoints.
The lower endpoint has zero weight when it moves. Integrated
variables in projections are transported by the Vlasov flow.
These operations are justified also for the Lipschitz truncation
\eqref{eq:regscore} by the almost everywhere chain rule, since
the pair maps evaluating the score preserve volume, followed by
Fubini. In particular no time derivative of the score is needed.

For $c\le c_2$ write
$V_r=\U(k_r-a_{r,N})-\mu_{r,N}$, so that $D_NS_r=V_r-E_{r,N}$
by~\eqref{eq:goal}. Set $b_N=k_{\rm far}+\sum_{c\le c_1}a_{r,N}$.
By~\eqref{eq:logP}, almost everywhere for $\dd P_t\dd t$,
\begin{align}
 D_N\log Q_{N,m}
 &=\U(b_N)+\sum_{c\le c_1}\mu_{r,N}+\sum_{c>c_2}\U(k_r)\notag\\
 &\quad+\sum_{c\le c_2}\left[
 \Psi_{l_r^*}'(S_r)E_{r,N}+(1-\Psi_{l_r^*}'(S_r))V_r\right].
\end{align}
The scalar sum is bounded by $C\sum_{r\le r_0}r^\gamma$.
The sum over $c>c_2$ costs $C N^{1-c_2\rho}$ in first moment
and the terms containing $E_{r,N}$ tend to zero in integrated
$L^1$ by~\eqref{eq:goal}. For $c>c_0$ the remaining errors
satisfy, by~\eqref{eq:midclip} and the canonical second moment bound,
\begin{align}
 \sum_{c_0<c\le c_2}\E_t|(1-\Psi_{l_r^*}'(S_r))V_r|
 &\le\sum_{c_0<c\le c_2}
 \left(\E_t|\U(k_r)|\ind_{\{|S_r|>l_r^*\}}+C r^\gamma\right)\notag\\
 &\le C(1+\log N)N^{-\gamma}+C N^{-c_0\gamma}.
\end{align}
By summability in~\eqref{eq:goal}, $b_N$ converges in $L^2$ for
fixed $t$ and $\|b_N\|_2\le L$ uniformly in $N,t$. Denoting by
$C_*$ the constant of~\eqref{eq:tail}, use that estimate with
$q=6m$ and the majorant $\E_t|\U(b_N)|\le2L$ to obtain
\begin{equation}
 \limsup_N\int_0^T\E_t(|\U(b_N)|-6C_* Lm)_+\dd t
 \le C_* T L e^{-6m}.
\end{equation}

For $c\le c_0$, $\|V_r\|_2\le Cr^{-e}$ and $S_r=S^\circ$.
By~\eqref{eq:allmom},
\begin{equation}
 \E_t|V_r|\ind_{\{|S_r|>l_r^*\}}
 \le C r^{-e}\Pe(|S_r|>l_r^*)^{1/2}
 \le C_j r^{-e+j\xi_0/2}.
\end{equation}
This gives a summable majorant for $j>2e/\xi_0$.
For each fixed $r,t$ the kernel $\Proj B_t$ converges in $L^2$
by dominated convergence. Indeed, $b$ is eventually $r^\beta$,
the pair paths converge to the independent paths, and at each
internal time the limiting relative velocity vanishes on a null
set by preservation of volume. By~\eqref{eq:B2} the limiting norm
is at most $L_r=C_1r^{2\xi_0}$ with $C_1$ independent of $r_0$.
Decreasing $r_0$, take $q=l_r^*/(2C_*L_r)\ge1$ in~\eqref{eq:tail}.
Then
\begin{equation}
 \limsup_N\Pe(|S_r|>l_r^*)
 \le \frac{2}{l_r^*}\limsup_N\E_t (|S_r|-l_r^*/2)_+
 \le q^{-1}e^{-q}\le e^{-c'm r^{-\xi_0}},
\end{equation}
where $c'=1/(2C_*C_1)$. Taking the upper limit under the integral
and sum using the preceding majorant, we get
\begin{align}
 \limsup_N\int_0^T\sum_{c\le c_0}
 \E_t|V_r|\ind_{\{|S_r|>l_r^*\}}\dd t
 &\le C T\sum_{r\le r_0} r^{-e}e^{-c'm r^{-\xi_0}/2}\notag\\
 &\le C T e^{-6m}\sum_{r\le r_0} r^{-e}e^{-c' r^{-\xi_0}/4}
 \le C_T e^{-6m}.
\end{align}
Here we decreased $r_0$ so that $c' r_0^{-\xi_0}/4\ge6$.
Taking $A\ge1+6C_*L+\sup_{N,t}|\sum_{c\le c_1}\mu_{r,N}|$
and using $(|x+y|-a)_+\le(|x|-a)_++|y|$ now gives
\eqref{eq:criterion}. Proposition~\ref{prop:criterion} concludes
the proof subject to the inequalities verified in Appendix~\ref{sec:powers}.\unskip\nobreak\hfill$\square$

\subsection{Contiguity of the modulated Gibbs measure and the product}\label{sec:contig}

One may ask whether the hypothesis of contiguity in Theorem~\ref{thm:main} is affected by taking a modulated Gibbs measure as reference. For bounded inverse temperatures the following comparison applies in a larger range of exponents than~\eqref{eq:range}.

Let $0\le\rs<\rdim$, $V=\g_\rs$, $p=V*\rho_0$ and $I=\int p\rho_0$. We suppose that $\rho_0$ is bounded and, in the logarithmic case, compactly supported. Recalling that $P_0=f_0^{\otimes N}$, we set
\begin{align}
 \mathcal D_N&=\frac1N\sum_{i<j}V(x_i-x_j)-\sum_i p(x_i)+\frac{NI}2,\notag\\
 \dd\Gamma_{N,\beta}&=\frac{e^{-\beta\mathcal D_N}}{Z_{N,\beta}}\dd P_0,
 \qquad Z_{N,\beta}=\E_{P_0}e^{-\beta\mathcal D_N}.\label{eq:modG}
\end{align}
Thus we leave unchanged the conditional law of the velocities given the positions.

\begin{corollary}\label{cor:contig}
Let $0\le\rs<\rdim/2$ and $0\le\beta_N\le B<\infty$. Then $(\Gamma_{N,\beta_N})_N$ and $(P_0)_N$ are mutually contiguous. In particular, for any fixed $t$ and any probability measure $f_t$, the laws at time $t$ under~\eqref{eq:ode} are $f_t$-chaotic for one sequence of initial data if and only if they are so for the other.
\end{corollary}

\begin{proof}
Integrating out the velocities gives precisely the spatial partition function of~\cite[(2.3) and (2.6)]{DGR}, with $\mathcal D_N=N F_N(X_N,\rho_0)$ and $X_N=(x_1,\ldots,x_N)$. By~\cite[Theorem~2.2(i)]{DGR} at $2B$, H\"older's inequality and Jensen's inequality,
\begin{equation}\label{eq:partition}
 \frac{\beta I}2=-\beta\E_{P_0}\mathcal D_N
 \le\log Z_{N,\beta}\le C_B,\qquad 0\le\beta\le 2B .
\end{equation}
See also~\cite[Theorem~1.1]{WZ}, where the pair kernel is centered in both variables. Indeed, replacing $V(x-y)$ by $V(x-y)-p(x)-p(y)+I$ in the pair sum in~\eqref{eq:modG} gives $\mathcal D_N+N^{-1}\sum_i p(x_i)-I/2$, differing from $\mathcal D_N$ by a bounded term.

Consequently, for $0\le\beta\le B$,
\begin{align}
 \int\left(\frac{\dd\Gamma_{N,\beta}}{\dd P_0}\right)^2\dd P_0
 &=\frac{Z_{N,2\beta}}{Z_{N,\beta}^2}\le C_B,\notag\\
 \cH(P_0\mid\Gamma_{N,\beta})&=\log Z_{N,\beta}-\frac{\beta I}2\le C_B .
\end{align}
The first bound gives contiguity in one direction by Cauchy--Schwarz. For the converse, apply the second bound to the partition into an event $A$ and its complement to obtain
\begin{equation}
 P_0(A)\log\frac1{\Gamma_{N,\beta}(A)}\le C_B+\log 2 .
\end{equation}
The two bounds apply in particular to the inverse images under the particle flow of events at time $t$. For symmetric laws, chaos is equivalent to convergence in probability of the empirical averages of bounded continuous functions to their integrals against $f_t$. Indeed, one implication follows by expanding the variance and the converse by sampling with replacement as after~\eqref{eq:paths}.
\end{proof}

In particular, in Theorem~\ref{thm:main} we may equivalently assume contiguity to $(\Gamma_{N,\beta_N})_N$ whenever $\rho_0$ satisfies the above hypotheses. For the Coulomb interaction in dimension three, Corollary~\ref{cor:contig} still applies, whereas~\eqref{eq:range} fails. Thus even for a smooth compactly supported $f_0$, proving propagation of chaos for~\eqref{eq:modG} at one fixed positive inverse temperature would settle the same question for i.i.d.\ data.

\section{Fluctuations of the empirical measure and of tagged particles}\label{sec:emp}

There are two natural differences to consider. We may compare the empirical measure to $f_t$, or we may follow a given particle and compare it with the characteristic starting from the very same point. For regular potentials, both questions go back to Braun and Hepp~\cite[Theorem~3.5 and (3.21)]{BH}. In the first case we use the linearization of Duerinckx and Jabin~\cite[Definition~1.3 and Theorem~1.4]{DJ}. In the second, the test function one would like to use in the first result is the force evaluated at the position of the characteristic. It need not even belong to $L^2(f_t)$. The point will be to integrate in time before removing the truncation of the force.

In both arguments we use the assertion of Proposition~\ref{prop:criterion} concerning time integrals. We work with the normalization $1/(N-1)$ and return to $1/N$ at the end of the section.

\subsection{The linearized Vlasov equation and the empirical measure}
Let $Z_{b,a}$ denote the Vlasov flow from $a$ to $b$. For $g\in C_c^\infty(\D)$
set $g_a=U_{a,t}g$, where
\begin{align}
 \partial_a g_a+v\cdot\nabla_xg_a+F_a\cdot\nabla_vg_a+\mathcal B_a g_a&=0,
 \qquad g_t=g,\notag\\
 \mathcal B_a g(z)&=-\int_\D K(x'-x)\cdot\nabla_{v'}f_a(z')g(z')\dd z'.
 \label{eq:backlin}
\end{align}
Set $\zeta_N(t)=N^{-1/2}\sum_i(\delta_{z_i(t)}-f_t)$ on surviving paths,
and set the whole fluctuation path to zero on breakdown. Initial
assumptions always refer to the original points.
\begin{theorem}\label{thm:fluct}
Under the hypotheses of Theorem~\ref{thm:main}, assume in addition
joint convergence in law of the initial fluctuations on every finite
list of smooth compactly supported tests. Then for every $q>\rdim$,
\begin{equation}
 \zeta_N\Longrightarrow\zeta\quad\text{in } C([0,T];H^{-q}(\D)),
 \qquad \langle\zeta_t,g\rangle=\langle\zeta_0,U_{0,t}g\rangle .
\end{equation}
Here the right side uses extension in probability by $L^2(f_0)$
approximation. For i.i.d.\ data the limit is centered Gaussian with covariance
\begin{equation}
 \int_\D (U_{0,t}g)(U_{0,b}k) f_0-
 \left(\int_\D U_{0,t}g\,f_0\right)\left(\int_\D U_{0,b}k\,f_0\right).
\end{equation}
The finite-time joint laws have the same limit for any consistent
multi-time weak duality extension as in~\cite[Definition B.1]{DJ}
of symmetric density solutions with the indicated initial laws.
\end{theorem}

\begin{proof}
By the estimates on the transported weight, we have
\begin{equation}
 \sup_{0\le a\le T}\sum_{j=0}^2\left(
 \|\nabla^j f_a\|_{L^1(\D)}
 +\mathop{\rm ess\,sup}_{x}\int_{\R^\rdim}|\nabla^j f_a(x,v)|\dd v\right)<\infty .
\end{equation}
Let us show that $\mathcal B_a$ is bounded on $C_b^1$, uniformly in $a$. Making the change of variables $x'=x+y$ in~\eqref{eq:backlin}, we find, initially in the sense of distributions,
\begin{align}
 \partial_{x_i}\mathcal B_a g(x)
 &=-\int_\D K(y)\cdot\partial_{x_i}\big(g\nabla_v f_a\big)(x+y,v)\dd y\dd v\notag\\
 &=-\int_\D K(y)\cdot
 \big(\partial_{x_i}g\,\nabla_v f_a+g\,\partial_{x_i}\nabla_v f_a\big)(x+y,v)\dd y\dd v .
\end{align}
For $G=g\nabla_v f_a$ or $G=\partial_{x_i}(g\nabla_v f_a)$ and $0<\epsilon\le1$, we have
\begin{align}
 \int_{|y|<\epsilon}\int_{\R^\rdim}|K(y)||G(x+y,v)|\dd v\dd y
 &\le C\|g\|_{C_b^1}\int_0^\epsilon r^{\rdim-1-\alpha}\dd r
 \le C\epsilon^\rho\|g\|_{C_b^1},\notag\\
 \int_{|y|\ge\epsilon}\int_{\R^\rdim}|K(y)||G(x+y,v)|\dd v\dd y
 &\le C\epsilon^{-\alpha}\|G\|_{L^1(\D)}\le C\epsilon^{-\alpha}\|g\|_{C_b^1}.
\end{align}
Taking $\epsilon=1$ gives the desired bound. For fixed $\epsilon>0$ the integral away from zero is continuous in $x$ by continuity of translations in $L^1(\D)$. Letting $\epsilon\to0$ gives continuity of the derivative, even when the second derivatives of $f_a$ are only weak derivatives.
The same argument, or transport of the weak derivatives by the
flow and local approximation in $L^1$, gives time measurability.
The flow has bounded Lipschitz first derivatives, with $|Z_{b,a}(z)|\le C(1+|z|)$.
For $S_{a,b}g=g\circ Z_{b,a}$, iterate
\begin{equation}
 U_{a,t}g=S_{a,t}g+\int_a^t S_{a,b}\mathcal B_b U_{b,t}g\dd b .
\end{equation}
Since the operators $S_{a,b}$ are uniformly bounded on $C_b^1$, the term containing $n$ factors of $\mathcal B$ is bounded in $C_b^1$ by
\begin{equation}
 C^{n+1}\|g\|_{C_b^1}\int_{a<b_1<\cdots<b_n<t}\dd b_1\cdots\dd b_n
 =C^{n+1}\frac{(t-a)^n}{n!}\|g\|_{C_b^1}.
\end{equation}
This gives existence, uniqueness and the equation along characteristics.
Spatial differentiation under these integrals is justified by the
same bounds. The undifferentiated source is jointly continuous by
transport of the first derivative and truncation. Consequently one
can use the chain rule along a particle path.

Define $\langle B(z,z'),g\rangle=K(x-x')\cdot\nabla_v g(z)$ and
$\mathcal E_N(a)=N^{-1/2}\U(\mathsf P_a B)$, with the conventions
of~\eqref{eq:U} and Section~\ref{sec:setup}. Let us compute the derivative of the fluctuation tested against $g_a$. Set $b(z,z')=\langle B(z,z'),g_a\rangle$. By integration by parts in velocity,
\begin{align}
 \Pi_1 b(z')&=\int_\D K(x-x')\cdot\nabla_v g_a(z) f_a(z)\dd z
             =\mathcal B_a g_a(z'),\notag\\
 \Pi_2 b(z)&= F_a(x)\cdot\nabla_v g_a(z).
\end{align}
Consequently, by the equations of motion and~\eqref{eq:backlin},
\begin{align}
 \frac{\dd}{\dd a}\sum_i g_a(z_i(a))
 &=\frac1{N-1}\sum_{i\ne j} b(z_i,z_j)
 -\sum_i\big(\Pi_1 b(z_i)+\Pi_2 b(z_i)\big),\notag\\
 \frac{\dd}{\dd a}\int_\D g_a f_a
 &=-\int_\D(\mathcal B_a g_a)f_a=-\Pi_1\Pi_2 b .
\end{align}
In the second line we differentiated along the Vlasov flow, which is justified by the first velocity moment. Each label occurs $N-1$ times in each slot of the ordered sum. Thus, subtracting $N$ times the second identity from the first and dividing by $\sqrt N$, we obtain
\begin{align}
 \frac{\dd}{\dd a}\langle\zeta_N(a),g_a\rangle
 &=\frac1{\sqrt N(N-1)}\sum_{i\ne j}
 (b-\Pi_1 b-\Pi_2 b+\Pi_1\Pi_2 b)(z_i,z_j)\notag\\
 &=\langle\mathcal E_N(a),g_a\rangle .\label{eq:linident}
\end{align}

Take $4/3<l<\rdim/\alpha<2$, possible by~\eqref{eq:table}. The kernel
has bounded $l$-moment against $f_a^{\otimes2}$ on the unit ball of
$C_b^1$, also in the Hilbert norm $H^{-\rdim-2}$ by derivative evaluation.
In either case
\begin{equation}\label{eq:linbound}
 \E_a|\langle\mathcal E_N(a),g_a\rangle|^l+
 \E_a\|\mathcal E_N(a)\|_{H^{-\rdim-2}}^l
 \le C_g N^{2-3l/2}=o(1).
\end{equation}
Indeed, take $H=\Proj B$ or $\Proj b$. For the partition into two classes from the proof of Lemma~\ref{lem:mom}, applying~\eqref{eq:singlemoment} first conditionally on the points in $J$, then conditionally on $z_i$, gives
\begin{align}
 \E_a\Big\|\sum_{i\ne j}H(z_i,z_j)\Big\|^l
 &\le 4^l\E_I\E_a\Big\|\sum_{i\in I,j\in J}H(z_i,z_j)\Big\|^l\notag\\
 &\le 8^l\E_I\sum_{i\in I}\E_a\Big\|\sum_{j\in J}H(z_i,z_j)\Big\|^l
 \le 16^l N^2\E_a\|H(z_1,z_2)\|^l .
\end{align}
Dividing by $N^{l/2}(N-1)^l$ proves~\eqref{eq:linbound}. In particular,
\begin{equation}
 \int_0^t \E_a|\langle\mathcal E_N(a),g_a\rangle|\dd a
 \le C_{g,T} N^{2/l-3/2}\xrightarrow[N\to\infty]{}0 .
\end{equation}
By Proposition~\ref{prop:criterion} and~\eqref{eq:linident},
\begin{equation}
 \langle\zeta_N(t),g\rangle-\langle\zeta_N(0),U_{0,t}g\rangle
 =\int_0^t\langle\mathcal E_N(a),g_a\rangle\dd a
 \xrightarrow[N\to\infty]{\PP}0
\end{equation}
on the event of survival, whose probability tends to one.

We have only assumed convergence of the initial fluctuations on smooth compactly supported functions. Let $u=U_{0,t}g$ and choose $u_j\in C_c^\infty(\D)$ tending to $u$ in $L^2(f_0)$. Evaluating at the original initial points, we have for any bounded Borel function $w$ and $\epsilon>0$
\begin{align}
 P_0\big(|\langle\zeta_N(0),w\rangle|>\epsilon\big)
 &\le\frac1{N\epsilon^2}\sum_{i=1}^N
 \E_0\left|w(z_i)-\int w f_0\right|^2
 \le\frac{\|w\|_{L^2(f_0)}^2}{\epsilon^2}.
\end{align}
For any $\eta>0$ there exist $\delta>0$ and $N_0$ such that $P_0(A)<\delta$ implies $Q_N(A)<\eta$ for $N\ge N_0$. Otherwise a subsequence of exceptional sets, extended by the empty set, would contradict contiguity. Hence
\begin{equation}
 \lim_{j\to\infty}\limsup_{N\to\infty}
 Q_N\big(|\langle\zeta_N(0),u-u_j\rangle|>\epsilon\big)=0 .
\end{equation}
By the open-set inequality and the assumed joint convergence,
\begin{align}
 \PP\big(|\langle\zeta_0,u_j-u_k\rangle|>2\epsilon\big)
 &\le\liminf_{N\to\infty} Q_N\big(|\langle\zeta_N(0),u_j-u_k\rangle|>2\epsilon\big)\notag\\
 &\le\sum_{l\in\{j,k\}}\limsup_{N\to\infty}
 Q_N\big(|\langle\zeta_N(0),u-u_l\rangle|>\epsilon\big)
 \xrightarrow[j,k\to\infty]{}0 .
\end{align}
Thus $\langle\zeta_0,u_j\rangle$ converges in probability, and interlacing two approximating sequences shows that the limit depends only on $u$. Applying these estimates to each member of a finite list proves the claimed identification. In the product case the covariance follows from the ordinary central limit theorem.

Let us justify tightness at a fixed time. For this purpose $\zeta_N$ denotes the function of the configuration at time $t$ before composition with the particle flow. If $q>\rdim$, then, up to the Fourier normalization,
\begin{equation}
 \|\delta_z\|_{H^{-q}}^2=\int_{\R^{2\rdim}}(1+|\xi|^2)^{-q}\dd\xi<\infty .
\end{equation}
Let $\pi_j$ be finite rank orthogonal projections increasing strongly to the identity on $H^{-q}$. The cross terms vanish by independence, so that
\begin{align}
 \E_t\|(1-\pi_j)\zeta_N\|_{H^{-q}}^2
 &=\frac1N\sum_i\E_t\|(1-\pi_j)(\delta_{z_i}-f_t)\|_{H^{-q}}^2\notag\\
 &=\int_\D\|(1-\pi_j)(\delta_z-f_t)\|_{H^{-q}}^2 f_t(z)\dd z
 \xrightarrow[j\to\infty]{}0 .
\end{align}
The convergence is uniform in $N$. For $\epsilon>0$ choose $j_k$ so that the expectation is at most $\epsilon 2^{-3k}$, and $R$ so that $\E_t\|\zeta_N\|_{H^{-q}}^2\le\epsilon R^2$. The closed set
\begin{equation}
 \left\{u:\ \|u\|_{H^{-q}}\le R,\quad
 \|(1-\pi_{j_k})u\|_{H^{-q}}\le 2^{-k}\quad\forall k\ge1\right\}
\end{equation}
is compact by finite-dimensional approximation and has probability at least $1-2\epsilon$. This proves tightness under $P_t$ and hence, by contiguity, under $Q_N(t)$. Setting the path to zero on breakdown changes the law by $o(1)$ in total variation. At time zero the argument also constructs the initial field used above, since compactly supported smooth tests determine its law.

It is enough to prove path tightness for $\rdim<q<\rdim+2$. Fix $\rdim<q_0<q$
and abbreviate the $H^{-b}$ norm by $\|\cdot\|_{-b}$. Under $P_t$,
\begin{equation}\label{eq:twonorm}
 \sup_{N,t}\E_t\big[\|\zeta_N\|_{-q_0}^{2m}
          +\|D_N\zeta_N\|_{-\rdim-2}^{l}\big]<\infty,\qquad m\in\mathbb N .
\end{equation}
For the first term expand the $m$-th power of the squared norm.
Each surviving label occurs at least twice, leaving $O_m(N^m)$
bounded terms before division by $N^m$.

For the derivative, with~$g$ a smooth test, put
\begin{equation}
 \langle D(z),g\rangle=v\cdot\nabla_x g(z)
\end{equation}
and use~$B$ from~the linearization above. Since~$\rdim+2>\rdim+1$, their norms in~$H^{-\rdim-2}$ are bounded by~$C|v|$ and~$C|K(x-x')|$, respectively. On centering the two variables in the force sum and using the Vlasov equation we have
\begin{align*}
 D_N\zeta_N
 &=N^{-1/2}\sum_i (D_t^{(1)}(z_i)-\E_t D_t^{(1)})
       +\mathcal E_N(t),\\
 D_t^{(1)}(z)&=D(z)+\int_\D(B(z,y)+B(y,z))f_t(y)\dd y.
\end{align*}
The normalized sum has bounded second moment by the bounded first moments of the force in each variable with the other fixed, and the velocity moment. Use~\eqref{eq:linbound} in $H^{-\rdim-2}$ for the other term. This proves~\eqref{eq:twonorm}.

Both time integrals of the quantities in~\eqref{eq:twonorm} are bounded in probability on surviving trajectories. Indeed, apply Proposition~\ref{prop:criterion} after division by any deterministic sequence tending to infinity. If boundedness in probability failed we could choose thresholds tending to infinity along a subsequence with exceedance probability bounded below and extend these thresholds to such a sequence. On a surviving path the formula for~$D_N\zeta_N$ gives almost everywhere the strong derivative of an absolutely continuous function in~$H^{-\rdim-2}$ by Fourier inversion for point masses and the equation for~$f$. H\"older's inequality now gives a bound in probability for the~$1-1/l$-H\"older seminorm in~$H^{-\rdim-2}$. The paths set to zero need no estimates.

Here are the details for passing to~$H^{-q}$. Write~$\theta=(q-q_0)/(\rdim+2-q_0)$ and choose~$m$ large enough that~$\gamma=\theta(1-1/l)-(1-\theta)/(2m)>0$. On paths for which the two norms
\begin{equation}
 \|\zeta_N\|_{L^{2m}(0,T;H^{-q_0})},\qquad
 [\zeta_N]_{C^{1-1/l}([0,T];H^{-\rdim-2})}
\end{equation}
are bounded by~$R$, denote the mean on a dyadic subinterval~$I$ of~$[0,T]$ by~$a_I$. For two adjacent intervals of length~$u$, or one and its parent with the smaller length~$u$, we have
\begin{equation}
 \|a_I-a_J\|_{-q_0}\le2R u^{-1/(2m)},\qquad
 \|a_I-a_J\|_{-\rdim-2}\le C R u^{1-1/l}.
\end{equation}
H\"older's inequality on the Fourier side gives
\begin{align}
 \|a_I-a_J\|_{-q}
 &\le\|a_I-a_J\|_{-q_0}^{1-\theta}
      \|a_I-a_J\|_{-\rdim-2}^{\theta}\notag\\
 &\le CRu^{-(1-\theta)/(2m)+\theta(1-1/l)}=CRu^\gamma .
\end{align}
Given $s<t$, take $u=T2^{-j}$ with $t-s\le u<2(t-s)$. For $x=s,t$ let $I_k(x)$ be nested dyadic intervals of length $2^{-k}u$ containing $x$. We may take $I_0(s)$ and $I_0(t)$ equal or adjacent. The dyadic means converge to $\zeta_N(x)$ in $H^{-q}$ by continuity of point masses in this space and of $f_t$. Thus
\begin{align}
 \|\zeta_N(t)-\zeta_N(s)\|_{-q}
 &\le\|a_{I_0(t)}-a_{I_0(s)}\|_{-q}
 +\sum_{x=s,t}\sum_{k\ge0}\|a_{I_{k+1}(x)}-a_{I_k(x)}\|_{-q}\notag\\
 &\le CR u^\gamma\left(1+2\sum_{k\ge1}2^{-k\gamma}\right)
 \le C_\gamma R(t-s)^\gamma .
\end{align}

Finally, impose compact containment at a countable dense set of
times with summably small failure probabilities. Together with
the preceding equicontinuity this gives relative compactness by
Arzel\`a--Ascoli. The finite-dimensional laws determine the limit.

For the duality assertion use the backward equation successively
as in~\cite[Definition B.1(iv)]{DJ}. A product of symmetric
continuous observables bounded by one has integral on the extension
differing from its expectation on surviving paths by at most the
initial probability of breakdown. Indeed the pullback identity in
the remark after Proposition~\ref{prop:criterion} applies at every
step. The finite union of exceptional sets is null by volume
preservation and the initial density. This gives the mass assertion
by taking all tests one. Tightness follows from domination of the
one-time projections by the respective duality solutions. Products
of sines and cosines of fluctuation evaluations identify all limits.
\end{proof}

\begin{remark}\label{rem:weight}

We also have a weighted version of the convergence under the additional moment assumption
$\int(1+|z|^2)^{2\rdim+3} f_0(z)\dd z<\infty$. For
$W=(1+|z|^2)^{-\rdim-1}$ one has convergence of $W^{-1}\zeta_N$
in $C([0,T];H^{-q})$ for $q>\rdim+1$. Indeed the moment propagates by
bounded acceleration. For the derivative bound work directly in
$H^{-q}$, with tests $g/W$. The norms of streaming and force
kernels cost $C|v|/W(z)$ and $C|K(x-x')|/W(z)$ by Fourier inversion.
The latter has finite $l$-moment by integration first in $z'$.
Both projections have bounded second moment, since
\begin{equation}
 \int\left(\int |K(x-x')| W(z)^{-1} f_t(z)\dd z\right)^2 f_t(z')\dd z'
 \le C\iint |K(x-x')| W(z)^{-2} f_t(z) f_t(z')\dd z\dd z'
 \le C' .
\end{equation}
Here we used the uniform first moment of $K$ in either argument.
Thus the derivative bound gives equicontinuity directly and the
one-time projection argument applies with $W^{-1}\delta_z$.

Testing on compact sets identifies the limit.

\end{remark}

\subsection{Deviations from a Vlasov characteristic}\label{sec:oneparticle}
We now take i.i.d.\ initial data. For a finite list of times
$t_1,\ldots,t_m$ in $[0,T]$ use
\begin{equation}
 \|J\|_*=\int_0^T |J(t)|\dd t+\sum_{\nu=1}^m |J(t_\nu)|.
\end{equation}
We keep the point values as separate components of the product
space with $L^1$. Write $(X_i,V_i)(t)=Z_{t,0}(z_i(0))$.
For dyadic $\lambda\le r_0$ truncate to $K_{\rm far}+\sum_{r>\lambda} K_r$
and approximate the result uniformly within $\lambda$ by a smooth
function $K^{(\lambda)}$ with bounded derivatives of all orders,
by convolution. Fix a smooth cutoff $\psi$ on phase space with
$0\le\psi\le1$, equal to one on the unit ball and supported in
the ball of radius two.

\begin{theorem}\label{thm:tagged}
Under the hypotheses of Theorem~\ref{thm:main} with i.i.d.\ data, for
any fixed number of labels,
\begin{equation}
 \big(\sqrt N(x_i-X_i),\sqrt N(v_i-V_i)\big)_i
 \Longrightarrow (a_i,b_i)_i
\end{equation}
jointly with the initial tagged points and the field of
Theorem~\ref{thm:fluct}, using the uniform norm on position
deviations and $\|\cdot\|_*$ on velocity deviations. Use zero deviations on
breakdown. The limiting field is independent of the initial tagged
points. With $z=(x,v)$ denoting the test variable, set
\begin{equation}\label{eq:imptag}
 J_i(t)=\lim_{\lambda\downarrow0}\lim_{R\to\infty}
 \int_0^t\left\langle\zeta_u,\psi(z/R)
                K^{(\lambda)}(X_i(u)-x)\right\rangle\dd u .
\end{equation}
Both limits exist in probability for $\|\cdot\|_*$. The limiting
deviations are centered Gaussian conditionally on the tagged
points, with
\begin{equation}\label{eq:tagresponse}
 a_i(t)=\int_0^t b_i(u)\dd u,\qquad
 b_i(t)=J_i(t)+\int_0^t\nabla F_u(X_i(u))a_i(u)\dd u .
\end{equation}
The second equality holds in $L^1$ and at the designated times.
\end{theorem}

\begin{proof}
We first estimate the impulse from short distances. For the target
$i$, put $L_{r,t}(z,z')=K_r(x-x')-(K_r*\rho_t)(x)$ with $\rho_t$
the spatial density, and use a bar for the average over $j\ne i$,
with $z=z_i,z'=z_j$. Let $L_t$ denote the same difference for $K$.
Take
\begin{equation}
 r_*=N^{-(1+\epsilon)/(2\rho)},\qquad
 h=h_0 r^\beta,\qquad \beta<1-2e\ \text{close to }1-2e .
\end{equation}
Here $\rho=\rdim-\alpha$, $e=\alpha-\rdim/2$ as in Section~\ref{sec:setup}.
The scales $r<r_*$ cost at most
$C\sqrt N\sum_{r<r_*}r^\rho\le C N^{-\epsilon/2}$ in $L^1(P_t)$
after multiplication by $\sqrt N$. For the remaining scales take
\eqref{eq:BA} on two independent Vlasov characteristics with
$G=K_r(x-x')$, and center only in the second variable. Denote the
results by $b_r,a_r$. We have
\begin{align}
 \overline L_{r,t}&=D_N\overline b_r+\overline a_r
                      -(D_N-\M)\overline b_r,\notag\\
 \sqrt N\big(\|\overline b_r\|_2+h\|\overline a_r\|_2\big)
 &\le C m_r,\qquad m_r=r^{x_*}\sqrt h .\label{eq:tagpair}
\end{align}
Indeed, if $c=b_r$ or $h a_r$, then by centering in the second variable
\begin{equation}
 N\E_t|\overline c|^2=\frac N{(N-1)^2}\sum_{j\ne i}\E_t|c(z_i,z_j)|^2
 \le 2\|c\|_2^2.
\end{equation}
The second norm in either variable with the other fixed is bounded by $C m_r$. The proof of Lemma~\ref{lem:pair}
with the score omitted gives this and
\begin{equation}
 \|\nabla_{v,v'} b_r\|_p\le C_p r^{(\rdim-1)/p-\alpha}h^{1+1/p},
 \qquad 1<p<2.
\end{equation}
Explicitly, for the $p$-th power the time integral costs at most
$C h r^{\rdim-p\alpha} r^{p-1}$ by the visit bound~\eqref{eq:geo},
integrating $|v-v'|^{1-p}$ against the velocity envelope. For
the derivative insert $(C h/r)^p$ by the variation of position.
These arguments also give the undifferentiated estimate at $p=2$.

We claim, for $4/3<p<\rdim/\alpha$,
\begin{align}
 \sqrt N\|(D_N-\M)\overline b_r\|_1
 &\le C_p\Big(N^{-1/2}(1+|\log r|)(r^{1-2e}
      +\ind_{\{\alpha<2\}}r^{\rho-1}h^{2-\alpha})+m_r\notag\\
 &\hspace{65pt}+ N^{2/p-3/2} r^{(\rdim-1)/p-\alpha} h^{1+1/p}\Big).
 \label{eq:tagerror}
\end{align}
Expand the products
$\nabla_{v_\nu} b_r(z_i,z_j)\,L_t(z_\nu,z_k)$, with $\nu=i,j$,
$j\ne i$, $k\ne\nu$, and divisor $(N-1)^2$.
For repeated labels integrate as in~\eqref{eq:diagvol}, here with
no mutual force in the pair flow. At time lag $\tau$ the integral
of $1+|K|$ over the visit at the earlier time is at most
$C r^\rdim(r+\tau)^{-\alpha}$ in every $\rdim\ge2$. The derivative contributes
$C r^{-\alpha}\tau/r$. The term from centering has the same bound
after integration in the absent label, since its force has bounded
first moment. Thus, using $r\le C h$, the contribution of the repeated labels is bounded by
\begin{align}
 \frac{C\sqrt N}{N-1}r^{\rdim-\alpha-1}\int_0^h\frac{\tau}{(r+\tau)^\alpha}\dd\tau
 &\le \frac{C}{\sqrt N}r^{\rho-1}
 \left(r^{2-\alpha}+\int_{r}^{h\vee r}\tau^{1-\alpha}\dd\tau\right)\notag\\
 &\le \frac{C(1+|\log r|)}{\sqrt N}
 \big(r^{1-2e}+\ind_{\{\alpha<2\}}r^{\rho-1}h^{2-\alpha}\big),
\end{align}
where we used $\rho-1+2-\alpha=1-2e$. This is the first term in~\eqref{eq:tagerror}.

For three distinct labels keep $i$ fixed. Each product is centered
in $k$. For $\nu=i$ it is already centered in $j$. For $\nu=j$
the mean in $j$ equals
\begin{equation}
 -\int b_r(z_i,y)\big(L_t(y,z_k)\cdot\nabla_{v_y} f_t(y)\big)\dd y
\end{equation}
by integration by parts. Denote this mean by $M(z_i,z_k)$. Since $L_t$ is centered in $k$, the same is true of $M$. Moreover, uniformly in $z_k$,
\begin{equation}
 \|M(\cdot,z_k)\|_2
 \le\int\|b_r(\cdot,y)\|_2 |L_t(y,z_k)|\,|\nabla_{v_y} f_t(y)|\dd y
 \le C m_r .
\end{equation}
For each $k\ne i$ there are $N-2$ choices of $j$. Thus the part lost by centering in $j$ is bounded by
\begin{equation}
 \frac{\sqrt N(N-2)}{(N-1)^2}
 \left\|\sum_{k\ne i} M(z_i,z_k)\right\|_2
 =\frac{\sqrt{N(N-1)}(N-2)}{(N-1)^2}\|M\|_2\le C m_r .
\end{equation}
For either $\nu$, write $H_{ijk}=(1-\Pi_j)(\nabla_{v_\nu}b_r(z_i,z_j)L_t(z_\nu,z_k))$. The argument of~\eqref{eq:linbound} conditionally on $z_i$, followed by integration in $z_i$, gives
\begin{align}
 \frac{\sqrt N}{(N-1)^2}\left\|\sum_{\substack{j,k\ne i\\ j\ne k}} H_{ijk}\right\|_p
 &\le C N^{2/p-3/2}\|H_{ijk}\|_p\notag\\
 &\le C_p N^{2/p-3/2}\|\nabla_{v_\nu} b_r\|_p
 \le C_p N^{2/p-3/2} r^{(\rdim-1)/p-\alpha}h^{1+1/p}.
\end{align}
For the second inequality we integrated first in $z_k$, using the uniform conditional $p$-moment of $L_t$. This proves~\eqref{eq:tagerror}.

Here the extra factor $N^{-1/2}$ on the repeated indices matters.
For $\alpha<2$ we have $2\rho-1+\beta(2-\alpha)>0$ since $\rho>1/2$.
Thus even a negative power $\rho-1+\beta(2-\alpha)$ is harmless
down to $r_*$ for small $\epsilon>0$. For the last term the exponent
of $N$ is affine in $-\log r/\log N$ and strictly negative at zero.
At $p=\rdim/\alpha$, $\beta=1-2e$, $\epsilon=0$, the negative of its value
at the other endpoint, multiplied by $2\rho$, equals
\begin{align}
 (3-4\alpha/\rdim)\rho-\alpha/\rdim+(1-2e)(1+\alpha/\rdim)
 &=1+\rdim/2-6e+2e^2/\rdim>0 .
\end{align}
For $\rdim=2,3,4$ substitute respectively $e\le .31,.402,.455$.
For $\rdim\ge5$ use $e<1/2$. We can therefore take all parameters
strictly inside the asserted ranges. The first and last terms of
\eqref{eq:tagerror} sum to $o(1)$ over $r\ge r_*$. Also
$\sum_{r\le r_0}m_r/h<\infty$.

Let $J_{N,i}$ be the time integral of $\sqrt N\,\overline L_t$,
and $J_{N,i}^\lambda$ the same expression with $K^{(\lambda)}$ in
both terms. We have, for every $\delta>0$,
\begin{equation}\label{eq:tagtail}
 \lim_{\lambda\downarrow0}\limsup_N
 \mathbb P(\|J_{N,i}-J_{N,i}^\lambda\|_*>\delta)=0 .
\end{equation}
Indeed take any sequence $\lambda_N\downarrow0$. Under $P_t$
the smooth approximation error on the centered average costs
$C\lambda_N$ in second norm after multiplication by $\sqrt N$,
by conditional independence. For $r_*\le r\le\lambda_N$ integrate~\eqref{eq:tagpair} along the actual particle flow to get
\begin{equation}
 \int_0^t\overline L_{r,u}\dd u=\overline b_r(t)
 +\int_0^t\big(\overline a_r-(D_N-\M)\overline b_r\big)(u)\dd u ,
\end{equation}
since $\overline b_r(0)=0$. With all sums below over these scales, we have uniformly in $t$
\begin{align}
 \sqrt N\sum_r\E_t|\overline b_r|
 &\le C\sum_r m_r\le C\lambda_N^{x_*+\beta/2},\notag\\
 \sqrt N\sum_r\E_t\big[|\overline a_r|+|(D_N-\M)\overline b_r|\big]
 &\le C\sum_r(m_r/h+m_r)+o(1)
 \le C\lambda_N^{x_*-\beta/2}+o(1).
\end{align}
Here we used~\eqref{eq:tagerror} and $x_*>\beta/2$. Apply one-time contiguity to the first line at the designated times and Proposition~\ref{prop:criterion} to the time integrals in both lines, including the approximation error and the scales below $r_*$. Since
\begin{equation}
 \left\|\int_0^\cdot H(u)\dd u\right\|_*
 \le \int_0^T (T-u)|H(u)|\dd u+\sum_{\nu=1}^m\int_0^{t_\nu}|H(u)|\dd u
 \le (T+m)\|H\|_{L^1},
\end{equation}
we obtain~\eqref{eq:tagtail} by the subsequence criterion.

At fixed $\lambda$, multiply the truncated force by $\psi(z_j/R)$
and center this product in $j$. The change in the scaled average
has product second norm bounded by
$C_\lambda(\int_{|z|>R} f_t(z)\dd z)^{1/2}$ by conditional centering.
This tends to zero in time integral, so the same argument applies
as $R\to\infty$. For fixed $\lambda,R$ the resulting impulse is
\begin{equation}
 \int_0^t\langle\zeta_N(u),\psi(z/R)K^{(\lambda)}(x_i(u)-x)\rangle
 \dd u+O_\lambda(N^{-1/2}).
\end{equation}
This follows by restoring the self term and changing the divisor.
The tests are bounded and Lipschitz in the translation in any fixed
$H^q$. Theorem~\ref{thm:main}, exchangeability and bounded
truncation imply $\sup_{t\le T}|x_i(t)-X_i(t)|\to0$ in probability.
Indeed average the errors capped at one, then take expectations.
Thus we can replace $x_i$ by $X_i$ by tightness in Theorem~\ref{thm:fluct}.

The latter theorem holds jointly with the initial tagged points,
with independent limits. Remove the finitely many tagged summands
from the initial fluctuations for the finite-dimensional calculation.
They cost $o(1)$ on bounded tests, and the remaining sum is
independent of the tagged points. Joint tightness finishes the
argument. At finitely many fixed cutoffs the continuous mapping
theorem now applies. The limiting integrals are Cauchy in probability,
first in $R$ and then in $\lambda$, by the open-set inequality for
the norm of a difference and the two uniform approximation estimates.
Completeness gives~\eqref{eq:imptag}. Testing against bounded Lipschitz
functions gives joint convergence of the actual impulses. The same
argument with two choices of approximation gives independence of
these choices.

It remains to pass from the impulse to the deviations. With
\begin{equation}
 A_N(u)=\int_0^1\nabla F_u(X_i(u)+\tau(x_i(u)-X_i(u)))\dd\tau,\qquad
 A(u)=\nabla F_u(X_i(u)),
\end{equation}
we have $\|A_N-A\|_\infty\le C_T\|x_i-X_i\|_\infty=o_{\PP}(1)$. The scaled deviations solve~\eqref{eq:tagresponse} with $J_{N,i},A_N$ in place of $J_i,A$. For a general input $(J,A)$, dropping the label, we have
\begin{align}
 a(t)&=\int_0^t J(u)\dd u+\int_0^t(t-u)A(u)a(u)\dd u,\notag\\
 b(t)&=J(t)+\int_0^t A(u)a(u)\dd u .
\end{align}
The $k$-th iterate of the integral operator in the first line has uniform norm at most $(T^2\|A\|_\infty)^k/k!$. Thus the solution exists uniquely, and for two inputs with coefficient norms bounded by $M$,
\begin{align}
 \|a-\widetilde a\|_\infty
 &\le e^{T^2 M}\big(\|J-\widetilde J\|_{L^1}
    +T^2\|A-\widetilde A\|_\infty\|\widetilde a\|_\infty\big),\notag\\
 \|b-\widetilde b\|_*&\le\|J-\widetilde J\|_*
 +T(T+m)\big(M\|a-\widetilde a\|_\infty+
 \|A-\widetilde A\|_\infty\|\widetilde a\|_\infty\big).
\end{align}
This proves continuity in the asserted topologies and hence convergence in law. A subsequence of the
limiting approximants converges almost surely, hence almost surely
conditionally for almost every choice of the tagged points. The
approximants are then linear images of a centered Gaussian field,
which proves conditional Gaussianity, including possible degeneracy.
\end{proof}

\begin{remark}[Normalization]
Both theorems hold for the factor $1/N$ as well. Use the change
$D_b$ at the end of Proposition~\ref{prop:criterion}. The rescaled
initial law is contiguous to $P_0$, and its initial fluctuations
on compact smooth tests differ by $o(1)$ in probability by the
mean velocity bound and $\sqrt N|b-1|=O(N^{-1/2})$. For i.i.d.\
data the rescaled product even has vanishing total variation
distance from $P_0$. In $H^{-q}$ the deterministic centering error
$\sqrt N((D_b)_\# f_{bt}-f_t)$ is $o(1)$ uniformly, by the
one-particle square-root bounds there and $q>\rdim$. The operators
$(D_b)_\#$ are uniformly bounded and converge strongly to the
identity in $H^{-q}$ by Fourier change of variables and density.
This and path tightness justify the time and velocity changes for
the field.

For the tagged deviations the reference errors are
$O_T(\sqrt N|1-b|(1+|v|))$ by the same proposition. Time dilation
is strongly continuous on $L^1(0,T)$ and on continuous position
paths. For the finitely many velocity evaluations use the preceding
proof at the moving times $bt_\nu$. The boundary estimates use
contiguity at arbitrary time sequences, all other errors are
estimated by integrals over $[0,T]$, and the cutoff primitives are
continuous with convergence in the uniform topology. In the
Volterra equation the integral term is continuous as well.
This gives the claimed assertion.
\end{remark}

\section{Propagation of chaos by averaging over rotations}\label{sec:grids}
In the proof of Theorem~\ref{thm:main} the singularity of the force determined how much we had to exploit averaging in time. For Theorem~\ref{th:main} we have another possibility. Since we are free to introduce correlations between the initial points, we use these correlations to average the force in space. We distribute the particles on finitely many orbits of rotations and sample one representative of each orbit. The number of independent variables in the comparison is now the number of orbits.

We first work with a smooth density on whose support the angular momentum in each of the chosen planes is bounded away from zero. In this case Theorem~\ref{th:class} gives a sufficient condition directly on the sampling law. We then perturb the orbits, prescribe the first marginal exactly and pass to the densities of Theorem~\ref{th:main} by approximation from below. We use the normalization $1/N$ of~\eqref{eq:ode} throughout.

\subsection{The initial configurations}
We fix $T<T_{\max}$. For each rotation plane let
$\ell_j=x_{2j-1}v_{2j}-x_{2j}v_{2j-1}$. We take
\begin{equation}\label{eq:bump}
 f_0=c\ind_{\{h>0\}}e^{-1/h},\qquad h\in C^\infty,\qquad
 \varnothing\ne\{h>0\}\Subset\bigcap_{j=1}^q\{\ell_j\ne0\}.
\end{equation}
For $q=0$ we require only that the positivity set have compact closure.
The function $h$ is invariant and $c$ normalizes the mass.
For $q>0$ use the rectangular grids $G_i\subset\TT^q$ constructed in
Section~\ref{sec:choice}. There are $n$ grids with $M_i=|G_i|$,
$\sum_i M_i=N$, $M_i\sim N/n$ uniformly and $n$ comparable to a
positive power of $N$. For $q=0$ set $n=N$ and $G_i=\{0\}$.
Sample $n$ phases $Z_i$ according to a law $R_n$, form the array
\begin{equation}\label{eq:data}
 O_\alpha\big(Z_i+(y_i(\alpha),w_i(\alpha))\big),
 \qquad 1\le i\le n,\quad \alpha\in G_i ,
\end{equation}
and permute the labels uniformly and independently. If $q=0$ set
$y=w=0$. Otherwise allow arbitrary dependence of the deformations
on the representatives and one another, subject to
\begin{equation}\label{eq:noise}
 \max_i\sum_k e^{|k|_1}
 \left((1+|k|_1)|\widehat y_i(k)|+|\widehat w_i(k)|\right)
 \le \exp(-n^\theta)
\end{equation}
with probability tending to one. The Fourier coefficients use normalized
counting measure and shortest coordinate representatives of frequencies.
The number $\theta<1$ is specified in Section~\ref{sec:choice}.

\begin{theorem}\label{th:class}
Under~\eqref{eq:bump} and~\eqref{eq:orbits}, with~\eqref{eq:extra}
required only if $q>0$ and $p\ge4$, there is $\delta>0$ depending
on the fixed parameters, $f_0$ and $T$, with the following property.
Assume that positions in~\eqref{eq:data} are pairwise distinct almost
surely and that there is a subprobability $R_n'\le R_n$ such that
\begin{equation}\label{eq:like}
 R_n'((\R^{2\rdim})^n)=1-o(1),\qquad R_n'\le n^\delta f_0^{\otimes n}.
\end{equation}
Then~\eqref{eq:paths} holds. In particular, one can take
$\cH(R_n\mid f_0^{\otimes n})=o(\log n)$.
For $q=0$ this applies to i.i.d.\ data for
$0\le \rs<\rdim/2-3/4$, and in this case for every $k=o(N/\log N)$
\begin{equation}
 \sup_{0\le t\le T}\|Q_{N,k}(t)-f_t^{\otimes k}\|_{\TV}\longrightarrow0 .\label{eq:tv}
\end{equation}
Here $Q_{N,k}(t)$ denotes the marginal after evolution by~\eqref{eq:ode},
with the convention of Section~\ref{sec:problem}. Convergence~\eqref{eq:tv}
also holds under~\eqref{eq:like} for $q=0$.
\end{theorem}

The entropy assertion follows by discarding the set on which the
likelihood ratio exceeds $n^\delta$. Its product probability is
at most $n^{-\delta}$, so its $R_n$-probability is at most
$(\cH(R_n\mid f_0^{\otimes n})+\log2)/(\delta\log n)$ by Jensen's
inequality on the set and its complement.

\subsection{Angular grids and the dynamics of their representatives}\label{sec:choice}

For $q>0$ denote by $r_j(x)$ the Euclidean norm of the $j$th
two-dimensional component of $x$, and set
\begin{equation}
 Y(x)=(r_1(x),\ldots,r_q(x),x_{2q+1},\ldots,x_\rdim),\qquad
 D(x,x')=|Y(x)-Y(x')|.
\end{equation}
For $q=0$ take $Y(x)=x$. Throughout the proof let
\begin{equation}\label{eq:a}
 a=p/2+e,\qquad \Delta=p-a,\qquad \kappa=1/4-e>0.
\end{equation}
In particular $a\ge \rs+1-q$. The following choice of powers
will be useful. We specify it for the given $\rdim,q,\rs$ once and for
all, independently of $f_0$ and $T$.

\begin{lemma}\label{lem:powers}
For $q>0$ there are numbers $\beta>0$, $0\le\eta<1$,
$0<\lambda\le\beta/2$, $A>A'\ge A''>0$ and $0<R<\theta<1$ such that
\begin{align}
 &\beta(\rs-q)_+<1,\quad A>2/(p-1),\quad A'>(1+\eta)/(p-1),
 \quad A''>1/(p-1),\notag\\
 &\beta>A,\quad \beta-\lambda>A',\quad \beta/2>A'',
 \quad \beta-A'>\theta, \notag\\
 &R>
 \begin{cases}
 (1+Ae)/2 & p=2,\\
 (1+e)/p & p\ge3.
 \end{cases}\label{eq:powers}
\end{align}
We can choose $n$ and an integer $m\sim n^\beta$ such that
there are $n$ rectangular product grids of total cardinality $N$.
Each side consists of equally spaced angles starting at zero.
Except for $O(n^\eta)$ grids, the grids are cubes with all side
lengths $m$. Among the exceptions, $O(1)$ grids may have side
lengths $m+O(\sqrt m)$, and all the others have lengths
$m+O(n^\lambda)$. We call the former grids special.
\end{lemma}
\begin{proof}
For $p=2$ take $\beta>4$ sufficiently close to $4$ and $\eta=0$.
For $p=3$ take $\beta>4/3$ sufficiently close to $4/3$ and
$\eta=1-\beta/2$. In both cases take $\lambda=\beta/2$.
For $p=2$, $\beta(\rs-q)_+\le\beta e<1$ and the limiting lower
bound for $R$ as $A\downarrow2$ is $1/2+e<1$. For $p=3$,
$\beta(\rs-q)_+\le\beta(1/2+e)<1$. In particular,
\begin{align}
 \beta-\lambda-\frac{1+\eta}{p-1}
 &=\begin{cases}
 \beta/2-1 &p=2,\\
 3\beta/4-1 &p=3
 \end{cases}
 >0,\notag\\
 \beta-\frac{1+\eta}{p-1}
 &>\beta/2>\begin{cases}
 1/2+e&p=2,\\
 (1+e)/3&p=3 .
 \end{cases}
\end{align}
For $p\ge4$ take $\beta$ slightly below $2/(p-2+2e)$, $\eta$
slightly above $1/(p-2)$, and $\lambda=\beta-\eta$. Indeed
$\beta(\rs-q)_+\le\beta(p-2+2e)/2<1$.
Then $\beta>\eta>\beta/2$, $\beta>2/(p-1)$, and
$\eta>(1+\eta)/(p-1)$. The condition that
$\beta-(1+\eta)/(p-1)>(1+e)/p$ is possible precisely because
at the indicated limiting choices the left-hand side is
\begin{equation}
 \frac{2}{p-2+2e}-\frac{1+1/(p-2)}{p-1}
 =\frac{1-2e/(p-2)}{p-2+2e}.
\end{equation}
This is strictly larger than $(1+e)/p$ by~\eqref{eq:extra}.
In each case take $A,A',A''$ just above their lower bounds,
and then $R,\theta$ just above the lower bound for $R$.

For $p\le3$ choose $n=\lfloor N^{1/(1+q\beta)}\rfloor$ and
$m=\lfloor(N/n)^{1/q}\rfloor$. Then $0\le N-nm^q\lesssim n m^{q-1}$.
For $p\ge4$ take $m=\lfloor N^{\beta/(1+q\beta)}\rfloor$ and
$n=\lfloor N/m^q\rfloor$. Then $0\le N-nm^q<m^q$.
In either case, starting from $n$ cubes we must add
$O(n^{\eta+\lambda}m^{q-1})$ points.

Here is a way of realizing the exact integer remainder. Write
$L=\lceil\sqrt m\rceil$. For each $k=1,\ldots,q-1$ reserve two
collections of $2^k$ boxes. In a collection use all possible choices
of the first $k$ sides $m$ or $m+h_j$, where the increments $h_j$
are all $1$ in the first collection and $L,1,\ldots,1$ in the second.
All other sides start at $m$. This changes the total by
$O_q(Lm^{q-1})$. By changing the last side by
$(-1)^{k-|S|}c$ in the box using the increments indexed by $S$,
we change the total by
\begin{equation}
 c\,m^{q-1-k}\sum_{S\subset\{1,\ldots,k\}}
 (-1)^{k-|S|}\prod_{j\in S}(m+h_j)m^{k-|S|}
 =c\,m^{q-1-k}\prod_{j=1}^k h_j .
\end{equation}
Thus, modulo $m^{q-1}$, we realize every remainder by writing
each base-$m$ digit as $c_1+Lc_2$ with $0\le c_i\le L$.
These are the special boxes. The remaining multiple of $m^{q-1}$
has coefficient of size $O(n^{\eta+\lambda}+L)=O(n^{\eta+\lambda})$.
We distribute it by changing the last sides of $O(n^\eta)$
other cubes by integers of size $O(n^\lambda)$. This also covers
$q=1$, when there are no special boxes. All lengths are positive
and the requisite number of boxes is available for large $n$.
\end{proof}

\smallskip
\noindent\emph{The reference dynamics.}\enspace Write $\omega_i=M_i/N$ and denote by $J$ the angular average
\begin{equation}
 J(x,x')=\int_{\TT^q}\Force_\rs(x-O_\alpha x')\frac{\dd\alpha}{(2\pi)^q}.
\end{equation}
For $q=0$ this is simply $\Force_\rs(x-x')$. The representatives have
initial phases $Z_i$. Their auxiliary equations in Cartesian coordinates
are
\begin{equation}\label{eq:reps}
 \dot X_i=V_i,\qquad
 \dot V_i=S_i(X_i)+\sum_{j\ne i}\omega_j J_{ij}(X_i,X_j),
 \qquad
 S_i(x)=\frac1N\sum_{\alpha\in G_i\setminus\{0\}}
                     \Force_\rs(x-O_\alpha x).
\end{equation}
Use $J_{ij}=J$ unless both grids are ordinary cubes of side $m$,
in which case use the normalized sum over that cube. For $q=0$,
$S_i=0$ and $J_{ij}=J$. The equations are smooth and preserve phase
volume where $D(X_i,X_j)>0$ and the radii are positive. We need
them only on this open set.

On a fixed compact set with all radii bounded below, one has
\begin{align}
 |J(x,x')|&\lesssim D(x,x')^{-a},&
 |\nabla_{x,x'}J(x,x')|&\lesssim D(x,x')^{-a-1},\label{eq:gridJ}\\
 \|S_i\|_{C^k}&\lesssim_k \frac{(1+\log m)m^{(\rs-q)_+}}n
 =:\varepsilon_n^2=o(1) \qquad(q>0). \label{eq:self}
\end{align}
Indeed, after a translation of the angles, the squared distance is
$D^2+2\sum_j r_j(x)r_j(x')(1-\cos\alpha_j)$.
Thus, for $j=0,1$, after differentiating under the integral
away from $D=0$, we have for $0<D\le1$ and $q>0$,
\begin{align}
 |\nabla_{x,x'}^j J(x,x')|
 &\lesssim\int_0^{C_q}(D^2+s^2)^{-(\rs+1+j)/2}s^{q-1}\dd s\notag\\
 &\lesssim D^{q-\rs-1-j}+\int_D^{C_q}s^{q-\rs-2-j}\dd s
 \lesssim D^{-a-j}.
\end{align}
This proves~\eqref{eq:gridJ}, since $a\ge\rs+1-q$ and $a\ge1$
absorbs a possible logarithm. For~\eqref{eq:self}, write
$x^{(j)}$ for the component in plane $j$. Pairing $\alpha$ and
$-\alpha$ cancels the tangential components, giving
\begin{equation}
 S_i(x)^{(j)}
 =\frac1N\sum_{\alpha\in G_i\setminus\{0\}}
 \frac{(1-\cos\alpha_j)x^{(j)}}
 {(2\sum_{\ell=1}^q r_\ell(x)^2(1-\cos\alpha_\ell))^{(\rs+2)/2}}.
\end{equation}
The other $\rdim-2q$ coordinates vanish. For angles represented
in $[-\pi,\pi]^q$, factor $|\alpha|^2$ from the numerator and
from the sum inside the denominator. The remaining sum is bounded
away from zero, with all derivatives bounded. Thus each summand
before multiplication by $1/N$ costs $C_k|\alpha|^{-\rs}$ in $C^k$.
At distances comparable to $2^h/m$ there are $O(2^{hq})$ angles
since every side length is comparable to $m$. Hence
\begin{align}
 \frac1N\sum_{\alpha\in G_i\setminus\{0\}}|\alpha|^{-\rs}
 &\lesssim\frac{m^{\rs-q}}{n}
      \sum_{0\le h\le\log_2(C_qm)}2^{h(q-\rs)}\notag\\
 &\lesssim\frac{(1+\log m)m^{(\rs-q)_+}}n.
\end{align}
In particular $S_i$ is radial in each plane. For $D\ge n^{-A}$
the difference between the cube
average and $J$ is $O(n^{-K})$ for every fixed $K$. To see this,
the kernel is holomorphic in a complex angular strip of width $cD$,
where it is bounded by $CD^{-\rs-1}$. The complex bilinear square
of the argument differs from the real squared length by at most
half that length squared for small $c$. Contour displacement gives
Fourier decay $\exp(-cD|k|_1)$, and only nonzero multiples of $m$
in the frequency lattice contribute to the error. Thus for the
ordinary cube $G$,
\begin{align}
 \left|\frac1{m^q}\sum_{\alpha\in G}\Force_\rs(x-O_\alpha x')-J(x,x')\right|
 &\lesssim D^{-\rs-1}\sum_{h\in\Z^q\setminus\{0\}}e^{-cmD|h|_1}\notag\\
 &\lesssim n^{A(\rs+1)}e^{-cn^{\beta-A}}=O(n^{-K}),
\end{align}
since $\beta>A$ by~\eqref{eq:powers}.

\smallskip
\noindent\phantomsection\label{sec:transport}\emph{The comparison flow.}\enspace Work first under~\eqref{eq:bump}. On a slightly larger interval
$[0,T_*]$, $T_*>T$, the limiting characteristics on the initial
support remain away from the axes. Indeed the density and field are
invariant and equivariant, respectively, and the field is radial
in each plane. Thus each $\ell_j$ is conserved, while speeds remain
bounded. Extend each $S_i$ using a smooth rotation invariant cutoff
equal to one on a compact neighborhood of these spatial supports and
zero near the axes and outside a sufficiently large ball. Denote the
extension by the same symbol. Let $\mu_{i,t}$ be the solution with
initial density $f_0$ and force
\begin{equation}\label{eq:multi}
 S_i+F_t,\qquad F_t=\sum_j\omega_j\Force_\rs*\rho_{\mu_{j,t}}.
\end{equation}
All $\mu_{i,t}$ are invariant. Hence the integral of $J(x,x')$
against $\mu_{j,t}(\dd x'\dd v')$ equals
$\Force_\rs*\rho_{\mu_{j,t}}(x)$. Write $\Psi_{i,t,u}$ for the
flow from time $t$ to $u$ in~\eqref{eq:multi}.

We give the needed justification of this comparison. For densities
supported in a fixed phase ball and $\rs+1<\rdim$, moving derivatives onto
the density gives
\begin{equation}\label{eq:gridconv}
 \|\Force_\rs*\rho_g\|_{C^k}\le C_k\|g\|_{C^k}.
\end{equation}
The constants apply also to signed differences. To obtain local
solutions iterate linear transport, using the preceding fields.
With initial $C^2$ norm at most $B/2$ and the supports strictly
inside the ball, the bound $B$ is preserved on a common short
interval. Indeed velocities and positions change by $O_B(t)$, and
differentiating the transport equations up to order two gives the
bound $(B/2)\exp(C_B t)$. Consecutive differences in supremum
norm are bounded by $C_B$ times the integral of the preceding
differences by~\eqref{eq:gridconv}. This yields a uniformly converging
sequence. The third derivatives are bounded on a possibly shorter
interval by the same argument and interpolation gives $C^2$
convergence. Uniqueness follows by the difference estimate. Higher
derivatives persist as long as the support and $C^2$ bounds persist,
since the highest derivatives occur linearly once the lower ones
are bounded. All estimates use the maximum over the species and
$\sum_i\omega_i=1$.

For continuation near the smooth solution $f$ put
$g_{i,t}=\mu_{i,t}-f_t$ and $E(t)=\max_i\|g_{i,t}\|_{C^2}$.
Until $E$ reaches one or a support exits the enlarged ball, we have
\begin{align}
 (\partial_t+v\cdot\nabla_x+(S_i+F_t)\cdot\nabla_v)g_{i,t}
 &=-\left(S_i+\sum_j\omega_j\Force_\rs*\rho_{g_{j,t}}\right)
                      \cdot\nabla_v f_t,\notag\\
 \left\|S_i+\sum_j\omega_j\Force_\rs*\rho_{g_{j,t}}\right\|_{C^2}
 &\lesssim\varepsilon_n^2+\sum_j\omega_j\|g_{j,t}\|_{C^2}
 \lesssim\varepsilon_n^2+E(t)
\end{align}
by~\eqref{eq:self} and~\eqref{eq:gridconv}. Differentiate up to order
two and integrate on the characteristics. In each commutator term
a derivative falls on the transport field, so at most two
derivatives fall on $g_{i,t}$. The field derivatives are bounded
and $f$ is bounded in $C^3$, whence
\begin{equation}
 E(t)\le C\int_0^t\big(E(u)+\varepsilon_n^2\big)\dd u
 \le C_{T_*}\varepsilon_n^2
\end{equation}
by Gronwall and $g_{i,0}=0$. For $z\in\supp f_0$, subtracting
the characteristic equations now gives
\begin{align}
 |\Psi_{i,0,t}(z)-\Phi_t(z)|
 &\lesssim\int_0^t\left(|\Psi_{i,0,u}(z)-\Phi_u(z)|
                           +E(u)+\varepsilon_n^2\right)\dd u\notag\\
 &\lesssim\varepsilon_n^2
\end{align}
by the same inequality. This excludes both exits for large $n$
and ensures the cutoff is inactive. For $q=0$ take
$\mu_{i,t}=f_t$. Thus the product $\nu_t=\bigotimes_i\mu_{i,t}$ has
uniformly controlled factors. The functions
$h_{i,t}=h\circ\Psi_{i,t,0}$ have uniformly bounded derivatives
through order two on the supports and
$\mu_{i,t}=c\ind_{\{h_{i,t}>0\}}e^{-1/h_{i,t}}$.
All statements in the sequel involving $t+u$ use $u<T_*-T$.

\subsection{Comparison with a product of nonidentical factors}\label{sec:comparison}

We show that the law of the motion~\eqref{eq:reps} started at independent
phases remains comparable to $\nu_t$ outside an event of
polynomially small probability. No independence under the interacting
flow will be used.

We use $\mathcal U$ with $n$ independent, possibly nonidentically distributed factors as in Section~\ref{sec:statistics}. In this subsection all norms at a fixed time refer to the appropriate factors of $\nu_t$. As in the proof of Theorem~\ref{thm:main}, our task is to write the logarithmic derivative as a derivative along the trajectories up to an integrable error. The effective dimension $p$ and force exponent $a$ now allow us to dispense with both shifts. We need, however, a quantitative bound on the probability of leaving the region where the comparison is valid.

\smallskip
\noindent\emph{Time averages.}\enspace Choose a constant $B_0$ such that
\begin{equation}\label{eq:bmin}
 B_0 \Delta>1,\qquad B_0(a-1/2)<1,\qquad B_0 e<1/2 .
\end{equation}
This is possible since $a-1/2<\Delta$ and $2e<\Delta$.
Use a smooth dyadic partition of the kernel $J$ in $D$, with
annuli $b/2\le D\le2b$ for $b=b_*,b_*/2,\ldots$ and a smooth
remainder supported away from $D=0$. Take $b_*$ small, fixed
independently of $n$. Denote the pieces by $J_b$ and $J_{\rm far}$.
Their bounds on the annuli are $Cb^{-a}$ and $Cb^{-a-1}$ for
the first derivatives. We use $b\ge n^{-B_0}$ for the correction.
Write
\begin{align}
 k_{ij,b}(z,z')&=n\omega_j
 \left(J_b(x,x')-\int J_b(x,y)\dd\mu_{j,t}(y,w)\right),\notag\\
 A_i(z)&=\chi(H\log n\, h_{i,t}(z))\nabla_v\log\mu_{i,t}(z),\notag\\
 H_{ij,b}(z,z')&=A_i(z)\cdot k_{ij,b}(z,z')
                 +A_j(z')\cdot k_{ji,b}(z',z).\label{eq:pair}
\end{align}
Here $\chi$ is smooth, zero on $(-\infty,1/2]$ and one on
$[1,\infty)$, the score is extended by zero, and $H$ is a large
fixed constant. We use analogous notation for the far piece
and write $k_{ij}$ for the full centered force. The kernels
$H_{ij,b}$ are centered. Indeed $A_i\mu_{i,t}$ is the $v$-gradient
of a function of $h_{i,t}$ vanishing for $h_{i,t}\le0$, by taking
the primitive of $c\chi(H\log n\,r)e^{-1/r}r^{-2}$ from zero.
In particular its integral over velocity is zero at each position.

For $u\ge0$ let $H_{ij,b}[u]$ denote the kernel at time $t+u$
evaluated at the two phases transported from $t$ to $t+u$ by
their respective flows $\Psi$. Define
\begin{align}
 \tau_b&=\sqrt b,\quad
 U_{ij,b}=\int_0^{\tau_b}(1-u/\tau_b)H_{ij,b}[u]\dd u,\notag\\
 V_{ij,b}&=\tau_b^{-1}\int_0^{\tau_b} H_{ij,b}[u]\dd u,
 \qquad L_{ij,b}=\nabla_v U_{ij,b} .\label{eq:correct}
\end{align}
The gradient acts on the first phase and we reverse arguments
for the reverse ordering. Centering commutes with this transport.
In particular $L_{ij,b}$ has zero integral in its second argument.
Denote by $\mathcal T$ the material derivative along the independent
flows~\eqref{eq:multi}. The flow property gives
\begin{align}
 \mathcal T U_{ij,b}
 &=\left.\frac{\dd}{\dd s}\right|_{s=0}
 \int_s^{s+\tau_b}\left(1-\frac{u-s}{\tau_b}\right)H_{ij,b}[u]\dd u
 \notag\\
 &=-H_{ij,b}[0]+\frac1{\tau_b}\int_0^{\tau_b}H_{ij,b}[u]\dd u
 =V_{ij,b}-H_{ij,b}.\label{eq:identity}
\end{align}

\begin{lemma}\label{lem:est}
Uniformly on the reference supports, with the indices suppressed,
\begin{align}
 \|V_b\|_2+\|L_b\|_2&\lesssim b^\kappa,\qquad
 \|U_b\|_2\lesssim b^{1/2+\kappa},\label{eq:avg}\\
 \|U_b\|_\infty&\le C_n b^{1/2-a},\qquad
 \|L_b\|_\infty\le C_n b^{-a},\label{eq:linfty}\\
 \iint |k_{ij}|\,|L_{ij,b}|\dd\mu_{i,t}\dd\mu_{j,t}
 &\lesssim b^{1/2-2e}.\label{eq:same}
\end{align}
Here $C_n=C(1+\log n)^C$, with possibly different constants at
different occurrences. The bounds~\eqref{eq:avg} hold also with one
argument fixed at cost $C_n$.
\end{lemma}
\begin{proof}
Let $D_u$ denote the distance of the projected positions at time
$t+u$. On the support the scores and their first derivatives are
bounded by $C_n$, and also by $C(1+h_{i,t}^{-4})$ along each
characteristic. The latter follows by differentiating the cutoff on
its transition region, where $H\log n\le 1/h_{i,t}$, and using
the uniform flow bounds. A fixed power of this weight times
$\mu_{i,t}$ remains bounded with compact support, also after
transport. We can therefore absorb the weights into bounded phase densities
in the integral estimates. If one phase is fixed we use $C_n$
for its weight.

For $0\le u,u'\le\tau_b$, with $r=|u-u'|$, the two constraints
$D_u,D_{u'}\le 2b$ have joint measure at most
\begin{equation}\label{eq:gridtwo}
 C b^p\min(1,(b/r)^p)
\end{equation}
even for one fixed trajectory. Indeed change variables to the earlier
time, using preservation of phase volume. Denote the phase being integrated at
this time by $(x,v)$, and its position $r$ units later by $X(r;x,v)$.
Writing $F$ for its acceleration field in~\eqref{eq:multi}, with
time translated, we have
\begin{align}
 \nabla_v X(r;x,v)
 &=rI+\int_0^r(r-s)\nabla F_s(X(s;x,v))\nabla_vX(s;x,v)\dd s
 \notag\\
 &=rI+O(r^3).
\end{align}
Indeed the supremum of $|\nabla_v X|$ up to time $r$ is bounded by
$r$ plus $Cr^2$ times this supremum. On the fixed velocity ball
the error is uniform, so integration on segments gives
\begin{equation}
 |X(r;x,v)-X(r;x,w)|\ge (r-Cr^3)|v-w|\ge\tfrac r2|v-w|
\end{equation}
for $b_*$ sufficiently small. Let $x'_0,x'_r$ be the two positions
of the fixed trajectory. For $r\ge b$, changing variables from
$v$ to $y=X(r;x,v)$ on the ball gives
\begin{align}
 \int_{|v|\le C}\ind_{\{D(X(r;x,v),x'_r)\le2b\}}\dd v
 &\lesssim r^{-\rdim}\int_{|y-x|\le Cr}
       \ind_{\{D(y,x'_r)\le2b\}}\dd y\notag\\
 &\lesssim r^{-\rdim}r^qb^p=(b/r)^p .
\end{align}
Indeed each angle ranges over an arc of length $O(r)$ away from
the axes and the $p$ remaining coordinates range over a ball of
radius $2b$. For $r<b$ use the volume of the velocity ball.
Integrating in $x$ under the restriction $D(x,x'_0)\le2b$
costs another $Cb^p$, proving~\eqref{eq:gridtwo}.

Write $I_u=\ind_{\{D_u\le2b\}}$ and
$W=1+h_{i,t}^{-4}+h_{j,t}^{-4}$ on the positivity sets.
The two subtracted means and their position derivatives cost
respectively $Cb^{p-a}$ and $Cb^{p-a-1}$ by integration over the
annulus. Hence, since $|\nabla_v X(u)|\lesssim u$,
\begin{align}
 |H_{ij,b}[u]|&\lesssim W b^{-a}(I_u+b^p),\notag\\
 |\nabla_v H_{ij,b}[u]|&\lesssim W b^{-a}(1+u/b)(I_u+b^p).
\end{align}
By~\eqref{eq:gridtwo} with the weights absorbed into the densities,
\begin{align}
 \E_{\nu_t}\big[W^2(I_u+b^p)(I_{u'}+b^p)\big]
 &\lesssim b^p\min(1,(b/r)^p)+b^{2p}\notag\\
 &\lesssim b^p\min(1,(b/r)^p).
\end{align}
Here $r\le\sqrt b\le1$. Consequently
\begin{align}
 \left\|\frac{b^{-a}}{\tau_b}\int_0^{\tau_b} W(I_u+b^p)\dd u\right\|_2^2
 &\lesssim \frac{b^{p-2a}}{\tau_b^2}
  \int_0^{\tau_b}\int_0^{\tau_b}\min\left(1,\frac{b^p}{|u-u'|^p}\right)
  \dd u'\dd u\notag\\
 &\lesssim \frac{b^{p-2a}}{\tau_b}\left(b+b^p\int_b^\infty r^{-p}\dd r\right)
 \lesssim b^{1/2-2e}=b^{2\kappa}.
\end{align}
This bounds $\|V_b\|_2^2$ up to a constant. Before squaring,
$U_b$ costs an additional factor $\tau_b$ and $L_b$ at most
$\tau_b(1+\tau_b/b)\le2$. With one phase fixed use its cutoff
bound $C_n$ in place of its weight throughout.
Using both cutoff bounds and $I_u\le1$ gives~\eqref{eq:linfty}.

Finally $|k_{ij}|\lesssim 1+D(x,x')^{-a}$. For the subset
$D_u\le2b$ the density of the initial projected position of the
moving particle, relative to a fixed other trajectory, is bounded
by $C\min(1,(b/u)^p)$. This is the velocity estimate just proved,
integrated also over the initial angles. It is supported at initial
distance at most $C(b+u)$, since both speeds are bounded. Hence
\begin{align}
 \E_{\nu_t}\big[W |k_{ij}|I_u\big]
 &\lesssim \min(1,(b/u)^p)
    \int_0^{C(b+u)}(1+s^{-a})s^{p-1}\dd s\notag\\
 &\lesssim \left(\frac b{b+u}\right)^p(b+u)^{p-a}
 =b^p(b+u)^{-a},
\end{align}
since $p>a$. Also $\E_{\nu_t}[W|k_{ij}|]\lesssim1$. Thus
\begin{align}
 \E_{\nu_t}\big[|k_{ij}|\,|L_{ij,b}|\big]
 &\lesssim b^{-a}\int_0^{\sqrt b}(1+u/b)
           \E_{\nu_t}\big[W|k_{ij}|(I_u+b^p)\big]\dd u\notag\\
 &\lesssim b^{p-a-1}\int_0^{\sqrt b}(b+u)^{1-a}\dd u\notag\\
 &\le b^{p-a-1}b^{1-a}\sqrt b=b^{1/2-2e},
\end{align}
where we used $a\ge1$. This proves the lemma.
\end{proof}

\smallskip
\noindent\emph{Derivative of the corrected product.}\enspace Set $U=\sum_{b\ge n^{-B_0}}U_b$, $L=\sum_{b\ge n^{-B_0}}L_b$,
$Q=\mathcal U(U)$ and $G_t=\prod_i\mu_{i,t}(Z_i)$.
In sums involving $b$ the upper scale is $b_*$.
Let $\mathcal D$ denote the material derivative
along~\eqref{eq:reps}. For $q=0$ choose any $A>2/(p-1)$.
Consider the region
\begin{equation}\label{eq:region}
 h_{i,t}(Z_i)\ge(H\log n)^{-1},\qquad
 D(x_i,x_j)\ge n^{-A}\quad (i\ne j).
\end{equation}
We claim that on this region
\begin{align}
 |\mathcal D(\log G_t+Q)|&\le C+P_t+E_t,\quad P_t,E_t\ge0,
 \label{eq:res}\\
 \int \exp(cP_t)\dd\nu_t&\le C,\qquad
 \int E_t\dd\nu_t\le C n^{-\xi}\label{eq:err}
\end{align}
for some $\xi,c>0$. Moreover, given any fixed $K>0$, we may
take $b_*$ sufficiently small that
\begin{equation}\label{eq:gridtail}
 \nu_t(|Q|>u)\le C_K e^{-K u},\qquad 1\le u\le(\log n)^2.
\end{equation}
The exponents $\xi$ and the polynomial powers in the pointwise
bounds below can be chosen independently of $b_*$ and $H$.
Indeed, for~\eqref{eq:gridtail} the $L^2$ norm of the pair kernel
of $Q$ is $O(b_*^{1/2+\kappa})$ by~\eqref{eq:avg}. The row and
column norms are at most $C_n$. Its supremum is at most
$C_n n^{B_0(a-1/2)}$ by~\eqref{eq:linfty}. Apply
Lemma~\ref{lem:mom} and~\eqref{eq:bmin}.

We prove~\eqref{eq:res}. The difference of the two accelerations
for label $i$ is
\begin{equation}
 \frac1n\sum_{j\ne i}k_{ij}+b_i(x_i)+O(n^{-K_1}),\qquad
 b_i=-\omega_i\Force_\rs*\rho_{\mu_{i,t}},
\end{equation}
where $K_1$ is arbitrarily large by the cube estimate.
Here and below $k_{ij}$ and $L_{ij}$ are evaluated at $(Z_i,Z_j)$.
The score agrees with $A_i$ on~\eqref{eq:region}.
Denote the displayed acceleration difference by $d_i$. Since
$\mathcal T\log G_t=0$ and $U_{ij}(Z_i,Z_j)=U_{ji}(Z_j,Z_i)$,
\begin{align}
 \mathcal D(\log G_t+Q)
 &=\sum_i d_i\cdot\left(A_i+\frac1n\sum_{k\ne i}L_{ik}\right)
 +\mathcal U\left(\sum_{b\ge n^{-B_0}}(V_b-H_b)\right),\notag\\
 \frac1n\sum_{i\ne j} A_i\cdot k_{ij}
 &=\mathcal U\left(H_{\rm far}+\sum_b H_b\right).
\end{align}
Here we used~\eqref{eq:identity} in the first line and paired
the two orders of each pair in the second. Substitution gives
\begin{align}
 \mathcal D(\log G_t+Q)
 &=\mathcal U\left(H_{\rm far}+\sum_{b\ge n^{-B_0}} V_b\right)
  +\sum_i b_i\cdot A_i+\frac1n\sum_{i\ne j} b_i\cdot L_{ij}
 \notag\\
 &\quad+\frac1{n^2}\sum_{i,j,k:\, j,k\ne i} k_{ij}\cdot L_{ik}
   +\mathcal E_t .\label{eq:expand}
\end{align}
The contribution of the omitted scales and the quadrature error satisfies
\begin{align}
 \|\mathcal E_t\|_1
 &\lesssim \frac{C_n}n\sum_{i\ne j}\sum_{b<n^{-B_0}}b^{p-a}
   + C_n n^{1-K_1}\left(1+\sum_{b\ge n^{-B_0}} b^{-a}\right)\notag\\
 &\lesssim C_n\big(n^{1-B_0\Delta}+n^{1-K_1+B_0a}\big)
\end{align}
by~\eqref{eq:linfty}, defining $\mathcal E_t$ to be zero off the
region if necessary. The zero velocity integral of $A_i\mu_{i,t}$
and independence yield
\begin{equation}
 \left\|\sum_i b_i\cdot A_i\right\|_2^2
 =\sum_i\|b_i\cdot A_i\|_2^2
 \lesssim n^{-2}\sum_i\|A_i\|_2^2\lesssim n^{-1}.
\end{equation}
For the other term condition on $Z_i$. Since $L_{ij}$ is centered
in $Z_j$ and $\sum_b b^\kappa<\infty$, we have
\begin{equation}
 \left\|\frac1n\sum_{i\ne j} b_i\cdot L_{ij}\right\|_2
 \le\frac1n\sum_i\|b_i\|_\infty
    \left(\sum_{j\ne i}\|L_{ij}\|_2^2\right)^{1/2}
 \lesssim n^{-1/2}
\end{equation}
by~\eqref{eq:avg}.

Here are the details for the last sum of~\eqref{eq:expand}.
They are useful since the law of each representative is different.
In what follows, removing all annuli below a scale includes removing
their centering terms. Write $k^{\ge r}$ for the force with this
removal, retaining the far part. The far term and dyadic bounds give
\begin{align}
 \|k^{\ge r}\|_2&\lesssim (1+|\log r|)r^{-e},\qquad
 \|k^{\ge r}\|_\infty\lesssim r^{-a},\notag\\
 \sup_z\int |k^{<r}(z,z')|\dd\mu_j(z')+
 \sup_{z'}\int |k^{<r}(z,z')|\dd\mu_i(z)&\lesssim r^{\Delta}.
 \label{eq:cutk}
\end{align}
The first bound holds also with either argument fixed. The same
one-variable $L^1$ estimates for the whole kernel hold with a
constant. We suppress $t$ in measure subscripts.

For $j=k$ take $r=n^{-\zeta}$ with $\zeta>0$ small and
$J>a/\Delta$ fixed. Put
$T_{ij}=k^{\ge r^J}_{ij}\cdot L^{\ge r}_{ij}$, the superscript
on $L$ denoting the same restriction on its scales. Then
\begin{align}
 \|k_{ij}\cdot L_{ij}-T_{ij}\|_1
 &\le\sum_{b<r}\E_{\nu_t}[|k_{ij}|\,|L_{ij,b}|]
   +\|k_{ij}^{<r^J}\|_1\|L_{ij}^{\ge r}\|_\infty\notag\\
 &\lesssim r^{1/2-2e}+C_n r^{J\Delta-a}
\end{align}
by~\eqref{eq:same},~\eqref{eq:cutk} and~\eqref{eq:linfty}.
Summing~\eqref{eq:same} also gives $|\E_{\nu_t}T_{ij}|\lesssim1$.
Only pairs with a common index contribute to the variance, so
\begin{align}
 \operatorname{Var}_{\nu_t}\left(\frac1{n^2}\sum_{i\ne j}T_{ij}\right)
 &\le\frac1{n^4}
 \sum_{\substack{i\ne j,\ k\ne h\\\{i,j\}\cap\{k,h\}\ne\varnothing}}
 |\Cov_{\nu_t}(T_{ij},T_{kh})|\notag\\
 &\lesssim n^{-1}\max_{i\ne j}\|T_{ij}\|_\infty^2
 \le C_n n^{-1+2\zeta(J+1)a}.
\end{align}
Choose $2\zeta(J+1)a<1$.

For distinct indices condition on $Z_i$ and use~\eqref{eq:cutk}
and the conditional bound in~\eqref{eq:avg}. Writing a prime for
the restriction to distinct indices, we obtain
\begin{align}
 \frac1{n^2}\sideset{}{'}\sum_{i,j,k}
 \E_{\nu_t}\big[|k_{ij}^{<n^{-B_0}}|\,|L_{ik}|\big]
 &\le n\max_{i,j,k\ \mathrm{distinct}}\sup_z\bigg(
 \int|k_{ij}^{<n^{-B_0}}(z,z')|\dd\mu_j(z')\notag\\
 &\hspace{62pt}\times\int|L_{ik}(z,z'')|\dd\mu_k(z'')\bigg)
 \le C_n n^{1-B_0\Delta}.
\end{align}
Denote the remaining force by $\widetilde k$. For each ordered
triple subtract
\begin{equation}
 B_{i;jk}(Z_j,Z_k)=
 \int\widetilde k_{ij}(z,Z_j)\cdot L_{ik}(z,Z_k)\dd\mu_i(z).
\end{equation}
Integrating first in $Z_j$ or $Z_k$ shows that $B_{i;jk}$
is centered in both variables. Thus
$T_{ijk}=\widetilde k_{ij}\cdot L_{ik}-B_{i;jk}$ is centered in
each of its three variables. Orthogonal projection and conditional
independence give
\begin{align}
 \|T_{ijk}\|_2^2
 &\le\int \left(\int|\widetilde k_{ij}(z,z')|^2\dd\mu_j(z')\right)
          \left(\int|L_{ik}(z,z'')|^2\dd\mu_k(z'')\right)\dd\mu_i(z)
 \notag\\
 &\le C_n n^{2B_0 e}\|L_{ik}\|_2^2\le C_n n^{2B_0 e}
\end{align}
by~\eqref{eq:cutk} and~\eqref{eq:avg}. In the second moment of the
sum, integrating in a label appearing just once gives zero. Thus
\begin{equation}
 \left\|\frac1{n^2}\sideset{}{'}\sum_{i,j,k} T_{ijk}\right\|_2^2
 \le\frac6{n^4}\sideset{}{'}\sum_{i,j,k}\|T_{ijk}\|_2^2
 \le C_n n^{-1+2B_0 e},
\end{equation}
which tends to zero by a power since $2B_0e<1$ by~\eqref{eq:bmin}.

The remaining term has the form $\mathcal U(B)$ with pair kernels
$n^{-1}\sum_{i\notin\{j,k\}}(B_{i;jk}+B_{i;kj})$, with arguments
in the corresponding order. To bound them, fix $z''$ and apply
Cauchy--Schwarz with weight $|\widetilde k_{ij}(z,z')|$. This gives
\begin{align}
 \int|B_{i;jk}(z',z'')|^2\dd\mu_j(z')
 &\lesssim \iint |\widetilde k_{ij}(z,z')|\,|L_{ik}(z,z'')|^2
                \dd\mu_i(z)\dd\mu_j(z')\notag\\
 &\lesssim\int |L_{ik}(z,z'')|^2\dd\mu_i(z).
\end{align}
We used successively the bounds for the integrals of
$|\widetilde k_{ij}|$ in $z$ and $z'$. In particular the left side
is at most $C_n$, and integration in $z''$ gives the uniform bound
$\|B_{i;jk}\|_2\lesssim\|L_{ik}\|_2\lesssim1$.
Replacing $L_{ik}$ by $L_{ik}^{<r}$ gives a bound $Cr^\kappa$
for the latter norm by~\eqref{eq:avg}. For the other conditional
norm, Minkowski's inequality gives
\begin{equation}
 \|B_{i;jk}(z',\cdot)\|_{L^2(\mu_k)}
 \le \int |\widetilde k_{ij}(z,z')|
           \|L_{ik}(z,\cdot)\|_{L^2(\mu_k)}\dd\mu_i(z)\le C_n .
\end{equation}
Both conditional bounds persist with $L_{ik}^{\ge r}$, in which
case the supremum norm is at most $C\|L_{ik}^{\ge r}\|_\infty
\le C_n r^{-a}$.

Finally discard scales below $r$ also in the sum of $V_b$ at cost
$O(r^\kappa)$ in $L^2$ for the kernel. For centered pair kernels
the $L^2$ norm of $\mathcal U$ is bounded by the maximum kernel
$L^2$ norm, by orthogonality. Write $S$ for $\mathcal U$ applied
to the retained sum, including the projection and the far part.
For the retained $V_b$ the pointwise estimate in the proof of
Lemma~\ref{lem:est} gives $\sum_{b\ge r}\|V_b\|_\infty\le C_n r^{-a}$.
Thus the three bounds of Lemma~\ref{lem:mom} are $C,C_n,C_n n^{\zeta a}$,
respectively, with $\zeta a<1$. Set $P_t=\min(|S|,(\log n)^2)$.
For sufficiently small $c>0$,~\eqref{eq:tailgrid} gives
\begin{align}
 \E_{\nu_t}e^{cP_t}
 &=1+c\int_0^{(\log n)^2} e^{cu}\nu_t(|S|>u)\dd u\lesssim1,\notag\\
 \E_{\nu_t}(|S|-P_t)
 &\le\|S\|_2\,\nu_t(|S|>(\log n)^2)^{1/2}
 \lesssim e^{-c(\log n)^2}.
\end{align}
Include this excess and the absolute values of the preceding
errors in $E_t$. This proves~\eqref{eq:res}--\eqref{eq:err}.

\smallskip
\noindent\emph{The probability of leaving the comparison region.}\enspace When $q>0$, impose in addition the lower bound $n^{-A'}$ on
distances of pairs involving a nonordinary grid and $n^{-A''}$
on pairs involving a special grid. In case of overlap use the
larger lower bound. Let $\sigma$ be the first failure of the
strict versions of any of these conditions or~\eqref{eq:region},
or the first time either of the following inequalities holds,
\begin{equation}
 |Q|\ge l\log n,\qquad
 I(t):=\int_0^t|\mathcal D(\log G_u+Q)(\bZ(u))|\dd u\ge l\log n .
\end{equation}
Here $l>0$ is small and $\bZ$ denotes the representative trajectory.
An initial failure means $\sigma=0$. Freeze the integral when
stopped. On the image of trajectories with $\sigma>t$, the density
ratio with respect to $\nu_t$ is bounded by $n^{3l}$. Indeed this is precisely~\eqref{eq:change}, since each of $|Q(t)|,|Q(0)|,I(t)$ is bounded by $l\log n$.

For a pair threshold $n^{-a_0}$ use a time mesh of spacing
$c n^{-a_0}$. Since speeds are bounded up to stopping, an exit
requires a distance at most $2n^{-a_0}$ on the preceding mesh
point, or an initial failure. Sum over the $O(n^\gamma)$ relevant
pairs and the mesh points $t_j$ strictly before stopping. Using
the density bound and treating the initial time separately gives
\begin{align}
 &\PP_{\nu_0}(\text{exit at threshold }n^{-a_0}\text{ by }T)\notag\\
 &\qquad\le Cn^{\gamma-a_0p}
   +Cn^\gamma\sum_{t_j<T} n^{3l}
   \max_{i\ne k}\nu_{t_j}(D(x_i,x_k)\le2n^{-a_0})\notag\\
 &\qquad\lesssim n^{3l+\gamma+a_0}\int_0^{2n^{-a_0}}s^{p-1}\dd s
 \lesssim n^{3l+\gamma-a_0(p-1)}.
\end{align}
Here $(a_0,\gamma)=(A,2),(A',1+\eta),(A'',1)$ by
Lemma~\ref{lem:powers}. All powers are negative for
$l$ sufficiently small by~\eqref{eq:powers}. For $q=0$ use
only the first pair of exponents.

On~\eqref{eq:region} the derivatives along~\eqref{eq:reps} of
$h_{i,t}$ and $Q$ are bounded by $n^{C_1}$ for some fixed $C_1$.
Indeed accelerations cost at most $C(1+n^{Aa})$ there, the
velocity gradients in~\eqref{eq:linfty} cost $C_n n^{B_0a}$
after summation over scales, and the independent derivative of
$Q$ is given by~\eqref{eq:identity}. Thus one may use a mesh of
spacing $n^{-C_1-2}$ for these two exits. The respective product
probabilities at one mesh point are at most $Cn^{1-H/2}$ for
some $0<h_{i,t}\le2/(H\log n)$, and $C_K n^{-Kl/2}$ for
$|Q|\ge(l/2)\log n$. Choose $3l<\xi/2$, then $H,K$ sufficiently
large, and finally $b_*$ small in~\eqref{eq:gridtail}. These exits
also have polynomially small probability.

We include the estimate for the integral exit, since a bound on
its expectation alone would lose a logarithm. Suppose the probability
$P$ of reaching $l\log n$ in the integral at or before any other
exit by $T$ is at least $n^{-\gamma_0}$. Condition the initial
product on this event. Let $\eta_t$ be the image subprobability
of the surviving trajectories under this conditioning and
$d(t)$ the conditional expectation of the frozen integral.
By~\eqref{eq:change} its density ratio $\rho_t$ is bounded by
$n^{3l+\gamma_0}$. Set $J_t=\int\rho_t\log\rho_t\dd\nu_t$.
For any nonnegative $W$,
\begin{equation}
 \int W\dd\eta_t\le J_t+\int e^W\dd\nu_t
\end{equation}
by $uW\le u\log u+e^W$. Let $\E_*$ denote expectation conditional
on the integral exit event. On this event $|Q(0)|\le l\log n$.
Taking $K>2$ in~\eqref{eq:gridtail} gives
\begin{align}
 \sup_{t\le T}\int_{|Q|\le l\log n} e^{2|Q|}\dd\nu_t
 &\le e^2+2C_K\int_1^\infty e^{(2-K)u}\dd u\lesssim1,\notag\\
 \E_*|Q(0)|&\le\tfrac12\log\E_* e^{2|Q(0)|}
 \le C+\tfrac12\log(1/P).
\end{align}
On the surviving trajectories $\rho_t=G_0(\bZ(0))/(P G_t(\bZ(t)))$
by volume preservation. By~\eqref{eq:change} and the preceding
entropy inequality,
\begin{align}
 J_t
 &\le \log(1/P)+\E_*|Q(0)|+d(t)+\int |Q|\dd\eta_t\notag\\
 &\le C+\tfrac32\log(1/P)+d(t)+\tfrac12 J_t
         +\tfrac12\int_{|Q|\le l\log n}e^{2|Q|}\dd\nu_t.
\end{align}
It follows that $J_t\le C(1+\log(1/P))+2d(t)$. Since the integral
is frozen at stopping, Fubini and~\eqref{eq:res}--\eqref{eq:err}
give for almost every $t$,
\begin{align}
 d'(t)
 &=\int |\mathcal D(\log G_t+Q)|\dd\eta_t\notag\\
 &\le C+\frac1c\left(J_t+\int e^{cP_t}\dd\nu_t\right)
      +\|\rho_t\|_\infty\int E_t\dd\nu_t\notag\\
 &\le C\big(1+\log(1/P)+d(t)+n^{3l+\gamma_0-\xi}\big).
\end{align}
For $\gamma_0<\xi/2$ the last power is negative. Since $d(0)=0$,
Gronwall gives
\begin{equation}
 l\log n=d(T)\le C_T(1+\gamma_0\log n)
\end{equation}
with $C_T$ independent of $\gamma_0$. Taking $C_T\gamma_0<l/2$
gives a contradiction for large $n$. We have proved, for some $c_1>0$,
\begin{equation}\label{eq:stop}
 \PP_{\nu_0}(\sigma\le T)\le C n^{-c_1},\qquad
 \Law_{\nu_0}(\bZ(t),\ \sigma>t)\le n^{3l}\nu_t ,
\end{equation}
where the latter denotes restriction before taking the image.
Here and below $l$ can be chosen arbitrarily small at the start
of the proof.

\subsection{Stability of the configurations under perturbations}\label{sec:stability}
So far we have only followed the representatives. We need to compare their motion with that of the $N$ particles, allowing for the deformations in~\eqref{eq:noise}. Let us first record two consequences of the preceding comparison which will be used for this purpose.

For $1<r<\min(2,p/a)$,~\eqref{eq:gridJ} and~\eqref{eq:singlemoment}
give, conditionally on $Z_i$ under $\nu_t$,
\begin{align}
 \E_{\nu_t}\left[\left|\frac1n\sum_{j\ne i}k_{ij}\right|^r
             \biggm| Z_i\right]
 &\le\frac{2^r}{n^r}\sum_{j\ne i}
       \E_{\nu_t}\left[|k_{ij}|^r\mid Z_i\right]\notag\\
 &\lesssim n^{1-r}\left(1+\int_0^1 s^{p-1-ar}\dd s\right)
 \lesssim n^{1-r}.
\end{align}
Subtract the characteristic equation of~\eqref{eq:multi}
from~\eqref{eq:reps}. Since the reference field is uniformly
Lipschitz, Gronwall and the acceleration difference computed
above give on $\{\sigma>T\}$,
\begin{align}
 &\sup_{t\le T}|(X_i(t),V_i(t))-\Psi_{i,0,t}(Z_i)|\notag\\
 &\qquad\lesssim n^{-1}+
 \int_0^T\left|\frac1n\sum_{j\ne i}k_{ij}(Z_i(u),Z_j(u))\right|\dd u .
\end{align}
By~\eqref{eq:stop}, the expectation of the integral restricted
to this event is bounded by
\begin{equation}
 n^{3l}\int_0^T\left\|\frac1n\sum_{j\ne i}k_{ij}\right\|_{L^r(\nu_u)}
 \dd u\lesssim n^{3l+1/r-1}.
\end{equation}
Replacing $\Psi_{i,0,t}$ by $\Phi_t$ costs $O(\varepsilon_n^2)$
by Section~\ref{sec:transport}, with $\varepsilon_n=0$ for $q=0$.
Averaging gives
\begin{align}
 \E_{\nu_0}\left[\ind_{\{\sigma>T\}}\frac1n
 \sum_i\sup_{t\le T}|(X_i(t),V_i(t))-\Phi_t(Z_i)|\right]
 \lesssim n^{3l+1/r-1}+n^{-1}+\varepsilon_n^2 . \label{eq:close}
\end{align}
We take $3l<1-1/r$ so that the right-hand side tends to zero
by a power.

For $q>0$ a second estimate is needed. Write $D_{ij}=D(X_i,X_j)$
and set
\begin{equation}
 \Lambda(t)=1+\max_i\frac1n\sum_{j\ne i}D_{ij}^{-a-1}.
\end{equation}
Then for some $c_2>0$,
\begin{equation}\label{eq:lambda}
 \PP_{\nu_0}\left(\sigma>T,\ \int_0^T\Lambda(t)\dd t> n^{2R}\right)
 \le C n^{-c_2}.
\end{equation}
Under $\nu_t$ replace each $D_{ij}$ in $\Lambda$ by
$D_{ij}\vee n^{-A}$, denoting the result by $\Lambda_A$.
For $p=2$ bound the maximum by the sum. Since $a=1+e$,
\begin{align}
 \E_{\nu_t}\Lambda_A
 &\lesssim 1+n\left(1+n^{A(2+e)}\int_0^{n^{-A}}s\dd s
                      +\int_{n^{-A}}^1 s^{-1-e}\dd s\right)\notag\\
 &\lesssim n^{1+Ae}(1+\log n).
\end{align}
For $p\ge3$, $a+1<p$. Choose $1<r<p/(a+1)<2$ with $2/r-1<2R$,
possible since $2(a+1)/p-1=2(1+e)/p<2R$ by~\eqref{eq:powers}.
Put $U_{ij}^*=(D_{ij}\vee n^{-A})^{-a-1}$. Its conditional
$r$th moment is bounded as above. Thus
\begin{align}
 \E_{\nu_t}\Lambda_A
 &\le C+\left(\sum_i\E_{\nu_t}\left|
 \frac1n\sum_{j\ne i}\big(U_{ij}^*-\E_{\nu_t}[U_{ij}^*\mid Z_i]\big)
 \right|^r\right)^{1/r}\notag\\
 &\lesssim 1+(n\cdot n^{1-r})^{1/r}=1+n^{2/r-1}
\end{align}
by~\eqref{eq:singlemoment}. In both cases~\eqref{eq:stop} gives
\begin{align}
 \PP_{\nu_0}\left(\sigma>T,\ \int_0^T\Lambda(t)\dd t>n^{2R}\right)
 &\le n^{3l-2R}\int_0^T\E_{\nu_t}\Lambda_A\dd t\notag\\
 &\lesssim n^{3l-2R}
 \begin{cases}
 n^{1+Ae}(1+\log n)&p=2,\\
 1+n^{2/r-1}&p\ge3 .
 \end{cases}
\end{align}
This proves~\eqref{eq:lambda} upon choosing $l$ sufficiently small.

\smallskip
\noindent\emph{Stability under deformations.}\enspace Suppose $q>0$, $\sigma>T$ and $\int_0^T\Lambda\le n^{2R}$.
We compare with the exact solution of~\eqref{eq:ode} before
permutation, writing
\begin{equation}
 x_{i,\alpha}=O_\alpha(X_i+y_i(\alpha)),\qquad
 v_{i,\alpha}=O_\alpha(V_i+w_i(\alpha)).
\end{equation}
Here the arrays now depend on time and $\dot y_i=w_i$. On
each grid write
\begin{equation}
 |u|_{\rho,j}=\sum_k e^{\rho|k|_1}(1+|k|_1)^j|\widehat u(k)|,
 \qquad Y_j=\sum_i |y_i|_{\rho,j},\qquad W_j=\sum_i|w_i|_{\rho,j}.
\end{equation}
These norms are submultiplicative for scalar functions, since
reduction of a frequency to a shortest representative decreases
its length. For $\rho\in[0,1]$, as long as $Y_1\le n^{-A-2}$,
we claim
\begin{equation}\label{eq:forcebound}
 \sum_i|\dot w_i|_{\rho,0}\le
 C\Lambda(t)Y_0+C\varepsilon_n^2Y_2+\exp(-c n^{\beta-A'}).
\end{equation}

For $i\ne j$, rotate the force on the particle $(i,\alpha)$
back by $O_{-\alpha}$. Before multiplication by $\omega_j$, its
change relative to~\eqref{eq:reps} is
\begin{equation}
 \frac1{M_j}\sum_{\alpha'\in G_j}
 \Force_\rs\big(X_i+y_i(\alpha)
       -O_{\alpha'-\alpha}(X_j+y_j(\alpha'))\big)-J_{ij}(X_i,X_j).
\end{equation}
To estimate it, expand
\begin{equation}
 \Force_\rs(X_i-O_\alpha X_j+u-O_\alpha v)
 =\sum_{\gamma,\delta} B_{\gamma\delta}(\alpha)u^\gamma v^\delta .
\end{equation}
For $b=D_{ij}$, $j_0=|\gamma|+|\delta|$ the continuous Fourier
coefficients satisfy
\begin{equation}\label{eq:strip}
 |\widehat B_{\gamma\delta}(k)|
 \le C^{j_0+1} b^{-a-j_0}\exp(-cb|k|_1).
\end{equation}
Indeed at each real angle put $D_*=|X_i-O_\alpha X_j|$.
A complex angular displacement of size $cb$ and complex $u,v$
of size $cD_*$ keep the complex bilinear square in the disk
centered at $D_*^2$ of radius $D_*^2/2$. Writing $z$
for the real separation and $w$ for its complex increment gives
$|w|\le CcD_*$ and
\begin{equation}
 |(z+w)\cdot(z+w)-D_*^2|
 \le2D_*|w|+|w|^2\le(2Cc+C^2c^2)D_*^2 .
\end{equation}
Cauchy's inequalities on the polydisc in $u,v$ therefore give
$|B_{\gamma\delta}(\alpha+i\eta)|\le
 C^{j_0+1}D_*^{-\rs-1-j_0}$ for $|\eta|_\infty\le cb$.
Taking $\eta_\ell=-cb\operatorname{sgn}(k_\ell)$ and shifting the
contours by periodicity, we find
\begin{align}
 |\widehat B_{\gamma\delta}(k)|
 &=e^{-cb|k|_1}\left|\int_{\TT^q}B_{\gamma\delta}(\alpha+i\eta)
 e^{-ik\cdot\alpha}\frac{\dd\alpha}{(2\pi)^q}\right|\notag\\
 &\le C^{j_0+1} e^{-cb|k|_1} b^{-j_0}
     \int_{\TT^q}|X_i-O_\alpha X_j|^{-\rs-1}\frac{\dd\alpha}{(2\pi)^q}
 \notag\\
 &\le C^{j_0+1} e^{-cb|k|_1}b^{-a-j_0}
\end{align}
as in~\eqref{eq:gridJ}. This proves~\eqref{eq:strip}.

Let $m_{i,\ell}$ be the side lengths, and let $m_i h$ denote
componentwise multiplication of this vector by $h\in\Z^q$.
Consider the operator
\begin{equation}
 (\mathcal B u)(\alpha)=\frac1{M_j}
 \sum_{\alpha'\in G_j}B_{\gamma\delta}(\alpha'-\alpha)u(\alpha'),
 \qquad \alpha\in G_i .
\end{equation}
By orthogonality on $G_j$, for a shortest source frequency $k$,
\begin{align}
 (\mathcal B e^{ik\cdot(\cdot)})(\alpha)
 &=\sum_{\nu\in\Z^q}\widehat B_{\gamma\delta}(\nu)e^{-i\nu\cdot\alpha}
       \frac1{M_j}\sum_{\alpha'\in G_j}e^{i(k+\nu)\cdot\alpha'}\notag\\
 &=\sum_{h\in\Z^q}\widehat B_{\gamma\delta}(-k+m_j h)
       e^{i(k-m_jh)\cdot\alpha}.
\end{align}
Write $[\cdot]_i$ for reduction to a shortest representative on
$G_i$. Since $|k_\ell|\le m_{j,\ell}/2$,
\begin{align}
 |[k-m_jh]_i|_1&=|[k+(m_i-m_j)h]_i|_1
 \le |k|_1+\|m_i-m_j\|_\infty|h|_1,\notag\\
 |-k+m_jh|_1&\ge\tfrac12\sum_\ell m_{j,\ell}|h_\ell|
 \ge c m|h|_1.
\end{align}
The loss in the first line is controlled uniformly since
\begin{equation}
 \frac{\|m_i-m_j\|_\infty}{mb}\lesssim
 \begin{cases}
 0&\text{for two ordinary cubes},\\
 n^{\lambda+A'-\beta}&\text{for a nonordinary pair without a special grid},\\
 n^{A''-\beta/2}&\text{for a pair involving a special grid}
 \end{cases}
\end{equation}
tends to zero by~\eqref{eq:powers}. Thus for $0\le\rho\le1$,
\begin{align}
 |\mathcal B u|_{\rho,0}
 &\le\sum_k |\widehat u(k)|\sum_h e^{\rho|[k-m_jh]_i|_1}
                         |\widehat B_{\gamma\delta}(-k+m_jh)|\notag\\
 &\le C^{j_0+1} b^{-a-j_0}|u|_{\rho,0}
            \sum_{h\in\Z^q} e^{-cmb|h|_1}\notag\\
 &\le C^{j_0+1} b^{-a-j_0}|u|_{\rho,0}.
\end{align}
In the last step we used $mb\gtrsim n^{\beta-A}$ and
\begin{equation}
 \sum_{h\ne0}e^{-cmb|h|_1}
 =\left(1+\frac{2e^{-cmb}}{1-e^{-cmb}}\right)^q-1
 \lesssim e^{-cmb}.
\end{equation}
For constant input one and $j_0=0$, the term $h=0$ is the integral
$J$. When a grid is exceptional, the remaining terms in norm
are at most $Cb^{-a}e^{-cmb}$. For two ordinary grids,
the whole sum for constant input is precisely the discrete force
in~\eqref{eq:reps}, with no error. In particular no factor of
the form $\exp(C n^R)$ will be applied to a quadrature error
at the smaller distance $n^{-A}$.

For positive degrees write $\mathcal B_{\gamma\delta}$ for the
operator just estimated. By submultiplicativity, summing over
at most $(2\rdim)^d$ monomials of degree $d\ge1$ gives
\begin{align}
 \sum_{|\gamma|+|\delta|\ge1}
 |y_i^\gamma\mathcal B_{\gamma\delta}(y_j^\delta)|_{\rho,0}
 &\le Cb^{-a}\sum_{d\ge1}
 \left(\frac{C(|y_i|_{\rho,0}+|y_j|_{\rho,0})}{b}\right)^d\notag\\
 &\lesssim b^{-a-1}(|y_i|_{\rho,0}+|y_j|_{\rho,0}),
\end{align}
since $Y_0/b\le n^{-2}$. By $\omega_j\lesssim1/n$ and symmetry,
\begin{align}
 \sum_{i\ne j}\omega_jD_{ij}^{-a-1}(|y_i|_{\rho,0}+|y_j|_{\rho,0})
 &\lesssim \sum_i|y_i|_{\rho,0}\frac2n\sum_{j\ne i}D_{ij}^{-a-1}\notag\\
 &\lesssim \Lambda(t)Y_0.
\end{align}
The total quadrature error from the exceptional pairs is bounded
by $Cn^{1+aA'}\exp(-cn^{\beta-A'})$, giving the last term
of~\eqref{eq:forcebound} after decreasing $c$.

It remains to estimate the interaction within each grid.
For a nonzero offset $\alpha\in G_i$, represented in $[-\pi,\pi]^q$,
put $r=|\alpha|$ and
\begin{equation}
 D_\pm y(\gamma)=y(\gamma)-O_{\pm\alpha}y(\gamma\pm\alpha).
\end{equation}
On mode $k$ put $U=O_\alpha e^{ik\cdot\alpha}$. The multipliers
of $D_+,D_-$ are $I-U,I-U^{-1}$, respectively, with
\begin{align}
 \|I-U^{\pm1}\|&\le\|I-O_{\pm\alpha}\|+|1-e^{\pm ik\cdot\alpha}|
 \lesssim r(1+|k|_1),\notag\\
 (I-U)+(I-U^{-1})&=(I-U)(I-U^{-1}).
\end{align}
Multiplying by $e^{\rho|k|_1}|\widehat y(k)|$ and summing gives
\begin{equation}\label{eq:diff}
 |D_\pm y|_{\rho,0}\le Cr|y|_{\rho,1},\qquad
 |(D_++D_-)y|_{\rho,0}\le Cr^2 |y|_{\rho,2}.
\end{equation}
Write $P=(X_i-O_\alpha X_i)/r$, $P'=-(X_i-O_{-\alpha}X_i)/r$,
$u=D_+y_i/r$, $u'=-D_-y_i/r$. The lengths of $P,P'$ are bounded
above and below, and $|P-P'|\le Cr$. By oddness and homogeneity
the change in the paired forces is
\begin{equation}
 r^{-\rs-1}\big(\Force_\rs(P+u)-\Force_\rs(P)
             -\Force_\rs(P'+u')+\Force_\rs(P')\big).
\end{equation}
Denote the Taylor coefficient of $u^\gamma$ at $P$ by $c_\gamma(P)$.
For $|\gamma|=j$, Cauchy's inequalities on uniform balls give
\begin{equation}
 |c_\gamma(P)|\le C^{j+1},\qquad
 |c_\gamma(P)-c_\gamma(P')|\le C^{j+1}|P-P'| .
\end{equation}
For the second estimate bound the derivative on the segment if the
points are close, and otherwise use the first estimate at both
points. Put $M=\max(|u|_{\rho,0},|u'|_{\rho,0})$. By~\eqref{eq:diff},
\begin{equation}
 M\lesssim |y_i|_{\rho,1},\qquad
 |u-u'|_{\rho,0}=r^{-1}|(D_++D_-)y_i|_{\rho,0}
 \lesssim r|y_i|_{\rho,2}.
\end{equation}
For $j\ge1$, telescoping the $j$ factors gives
$|u^\gamma-(u')^\gamma|_{\rho,0}\le j M^{j-1}|u-u'|_{\rho,0}$.
Consequently the norm of the quantity in parentheses is bounded by
\begin{align}
 &\sum_{j\ge1} C^{j+1}\left(j M^{j-1}|u-u'|_{\rho,0}
                                  +M^j|P-P'|\right)\notag\\
 &\qquad\lesssim |u-u'|_{\rho,0}+M|P-P'|
 \lesssim r|y_i|_{\rho,2},
\end{align}
since $CM\le1/2$ for large $n$.
Multiply by $r^{-\rs-1}$ and sum the paired terms with weight
$1/(2N)$, which counts self-inverse offsets correctly. The sum
over all grids is bounded by
\begin{align}
 \frac C{2N}\sum_i |y_i|_{\rho,2}
    \sum_{\alpha\in G_i\setminus\{0\}}|\alpha|^{-\rs}
 &\lesssim\frac{(1+\log m)m^{(\rs-q)_+}}nY_2
 =\varepsilon_n^2Y_2
\end{align}
by the sum in~\eqref{eq:self}. This proves~\eqref{eq:forcebound}.

Choose $\rho(t)=1-C_0\varepsilon_n t$ and
$\mathcal A=n^R Y_0+\varepsilon_n Y_1+W_0$.
For large $n$, $\rho\ge1/2$. Since
$|k|_1(1+|k|_1)^j=(1+|k|_1)^{j+1}-(1+|k|_1)^j$,
upper differentiation of each finite sum gives
\begin{equation}
 \frac{\dd^+}{\dd t}|u|_{\rho,j}
 \le |\dot u|_{\rho,j}-C_0\varepsilon_n
       (|u|_{\rho,j+1}-|u|_{\rho,j})
\end{equation}
also at vanishing Fourier coefficients, by the triangle inequality.
Using $\dot y_i=w_i$ and~\eqref{eq:forcebound}, we obtain
\begin{align}
 \mathcal A'_{+}
 &\le n^R W_0+\varepsilon_n W_1+C\Lambda Y_0
       +C\varepsilon_n^2Y_2+e^{-c n^{\beta-A'}}\notag\\
 &\quad-C_0\varepsilon_n\left(n^R(Y_1-Y_0)
       +\varepsilon_n(Y_2-Y_1)+(W_1-W_0)\right)\notag\\
 &\le C(n^R+n^{-R}\Lambda+\varepsilon_n)\mathcal A+
          e^{-c n^{\beta-A'}} .
\end{align}
Indeed, for $C_0>C+2$ the terms in $W_1$ and $Y_2$ have
nonpositive total coefficients. The positive contributions from
differentiating the weights sum to $C_0\varepsilon_n\mathcal A$.
Since $\int_0^T(n^R+n^{-R}\Lambda+\varepsilon_n)\dd t\le C_Tn^R$,
Gronwall and~\eqref{eq:noise} give, up to the first exit,
\begin{equation}
 \sup_{t\le T}\mathcal A(t)
 \le (3n^{1+R}e^{-n^\theta}+T e^{-c n^{\beta-A'}})
       \exp(C_T n^R)\le e^{-n^\theta/2}.
\end{equation}
Here $R<\theta<\beta-A'$ by~\eqref{eq:powers}. Thus
$Y_1\le\varepsilon_n^{-1}e^{-n^\theta/2}\le n^{1/2}e^{-n^\theta/2}
<n^{-A-2}$, precluding a first exit. For distinct grids and
then for distinct particles of a single grid we have
\begin{align}
 |x_{i,\alpha}-x_{j,\alpha'}|
 &\ge D_{ij}-Y_0\ge D_{ij}/2,\notag\\
 |x_{i,\gamma}-x_{i,\gamma+\alpha}|
 &\ge |X_i-O_\alpha X_i|-|D_+y_i|_{\rho,0}
 \ge(c-CY_1)|\alpha|
\end{align}
by the radius bounds and~\eqref{eq:diff}.

\smallskip
\noindent\emph{Proof of Theorem~\ref{th:class}.}\enspace
For a path test $\varphi$ in the bounded Lipschitz unit ball set
\begin{equation}
 g_i(z)=\frac1{M_i}\sum_{\alpha\in G_i}
       \varphi(O_\alpha\Phi_\cdot(z)).
\end{equation}
On $\{\sigma>T\}$, assuming also~\eqref{eq:noise} and
$\int_0^T\Lambda\le n^{2R}$ for $q>0$, we have
\begin{align}
 &\left|\frac1N\sum_{i,\alpha}\varphi(x_{i,\alpha},v_{i,\alpha})
                -\sum_i\omega_i g_i(Z_i)\right|\notag\\
 &\qquad\le\sum_i\omega_i\sup_{t\le T}
 |(X_i(t),V_i(t))-\Phi_t(Z_i)|+2e^{-n^\theta/2}.
\end{align}
For $q=0$ omit the last term. Since $\omega_i\lesssim1/n$,
by~\eqref{eq:stop},~\eqref{eq:close},~\eqref{eq:lambda} and
Markov's inequality, for each fixed tolerance the comparison holds
within that tolerance outside a set of representatives of
$\nu_0$-probability $O(n^{-c_3})$ for some $c_3>0$, simultaneously
for all admitted deformations. For $q=0$ we use only~\eqref{eq:stop}
and~\eqref{eq:close}. By equivariance, invariance and independence,
\begin{align}
 \E_{\nu_0}g_i(Z_i)
 &=\frac1{M_i}\sum_{\alpha\in G_i}\int
   \varphi(\Phi_\cdot(O_\alpha z))f_0(z)\dd z
 =\int\varphi(\Phi_\cdot(z)) f_0(z)\dd z,\notag\\
 \operatorname{Var}_{\nu_0}\left(\sum_i\omega_i g_i(Z_i)\right)
 &=\sum_i\omega_i^2\operatorname{Var}_{f_0}(g_i)
 \le\sum_i\omega_i^2\lesssim n^{-1}.
\end{align}
All powers are independent of $\varphi$. For the union $E$ of
the exceptional sets of representatives in the comparison and
in Chebyshev's inequality,~\eqref{eq:like} gives
\begin{equation}
 R_n(E)\le 1-R_n'((\R^{2\rdim})^n)+n^\delta\nu_0(E)
 \le o(1)+C(n^{\delta-c_3}+n^{\delta-1})=o(1)
\end{equation}
upon taking $0<\delta<\min(c_1,c_3,1)$. The probability of failure
of~\eqref{eq:noise} is $o(1)$. A countable convergence-determining
class gives~\eqref{eq:paths}.

For $q=0$ the surviving sublaw starting from $R_n'$ has density
at most $n^{\delta+3l}$ with respect to $f_t^{\otimes n}$ and
mass $1-o(1)$ uniformly in $t$, by~\eqref{eq:stop}. This bound
persists after symmetrization. Normalize this sublaw to mass one.
Its relative entropy with respect to the product is $O(\log n)$.

We recall that for a symmetric law $P$ of $n$ variables and $k\le n$,
\begin{equation}\label{eq:blocks}
 \lfloor n/k\rfloor\,\cH(P_k\mid f^{\otimes k})\le\cH(P\mid f^{\otimes n}).
\end{equation}
Indeed let $b=\lfloor n/k\rfloor$ and retain the first $bk$
variables. Conditional Jensen's inequality and the decomposition
of the log density give
\begin{align}
 \cH(P\mid f^{\otimes n})
 &\ge\cH(P_{bk}\mid f^{\otimes bk})\notag\\
 &=\cH(P_{bk}\mid P_k^{\otimes b})
    +\sum_{j=1}^b\int\log\frac{\dd P_k}{\dd f^{\otimes k}}\dd P_k
 \ge b\,\cH(P_k\mid f^{\otimes k}),
\end{align}
since each block has law $P_k$ by symmetry. Denoting the normalized
surviving law by $P$ and its mass before normalization by $m_t$,
Pinsker's inequality and~\eqref{eq:blocks} give
\begin{align}
 \|Q_{N,k}(t)-f_t^{\otimes k}\|_{\TV}
 &\le 2(1-m_t)+\|P_k-f_t^{\otimes k}\|_{\TV}\notag\\
 &\le 2(1-m_t)+
  \left(\frac{2((\delta+3l)\log n-\log m_t)}{\lfloor n/k\rfloor}\right)^{1/2}.
\end{align}
This tends to zero uniformly in $t$ for $k=o(n/\log n)$, proving~\eqref{eq:tv}.
\unskip\nobreak\hfill$\square$

\subsection{Prescribing the first marginal}\label{sec:correct}
For Theorem~\ref{th:main} we need a density on the full phase space with first marginal exactly $f_0$. The perturbation of the orbits will give us a density, but it also changes the first marginal. We encounter the same difficulty in Section~\ref{sec:compare}. Correcting each of the $N$ particles separately would require an estimate on the rate of approximation. The following observation allows us to make a single correction, irrespective of $N$.

\begin{lemma}\label{lem:restore}
Let $f$ be a probability density with bounded spatial density and finite kinetic energy, and let $P$ be a symmetric subprobability on $\D^N$ of mass $1-\gamma$, $0<\gamma<1$, with $P_1\le f$. Then
\begin{equation}\label{eq:restore}
 Q=P+\gamma r^{\otimes N},\qquad r=\frac{f-P_1}{\gamma},
\end{equation}
has first marginal $f$. Writing $\bar P=P/(1-\gamma)$, we have, for $1\le k\le N$,
\begin{align}
 -h(\gamma)&\le \cH(Q_k\mid f^{\otimes k})-(1-\gamma)\cH(\bar P_k\mid f^{\otimes k})
 \le k\gamma\log(1/\gamma),\label{eq:correctentropy}
\end{align}
provided the second entropy is finite, where $h(u)=-u\log u-(1-u)\log(1-u)$. As $\gamma\to0$, uniformly in $N$ and $P$,
\begin{equation}
 \gamma\E_{r^{\otimes N}}|H_N-H(f)|\longrightarrow0
\end{equation}
if $H(f)$ is finite. For $\rs=0$ this last assertion holds without any spatial moment assumption if we truncate the potential from below at any fixed level.
\end{lemma}
\begin{proof}
Since $\int(f-P_1)=\gamma$, $r$ is a probability density and $Q_1=P_1+\gamma r=f$. Write $\pi=f^{\otimes k}$. By convexity and the inequality $r\le f/\gamma$,
\begin{align}
 \cH(Q_k\mid\pi)&\le (1-\gamma)\cH(\bar P_k\mid\pi)+k\gamma\cH(r\mid f)\notag\\
 &\le (1-\gamma)\cH(\bar P_k\mid\pi)+k\gamma\log(1/\gamma).
\end{align}
For the converse bound we use a different lower bound for the logarithm in each of the two integrals. Namely,
\begin{align}
 \cH(Q_k\mid\pi)
 &=(1-\gamma)\int\log\frac{\dd Q_k}{\dd\pi}\dd\bar P_k
   +\gamma\int\log\frac{\dd Q_k}{\dd\pi}\dd r^{\otimes k}\notag\\
 &\ge (1-\gamma)\int\log\left((1-\gamma)\frac{\dd\bar P_k}{\dd\pi}\right)\dd\bar P_k
  +\gamma\int\log\left(\gamma\frac{\dd r^{\otimes k}}{\dd\pi}\right)\dd r^{\otimes k}\notag\\
 &=(1-\gamma)\cH(\bar P_k\mid\pi)+k\gamma\cH(r\mid f)-h(\gamma).
\end{align}
Dropping the second term gives~\eqref{eq:correctentropy}.

Next set $R=\gamma^{1/\rdim}$. Since $\|\rho_r\|_\infty\le\|\rho_f\|_\infty/\gamma$ and $\|\rho_r\|_1=1$, for $\rs>0$ we find
\begin{align}
 \int\g_\rs(x-y)\rho_r(y)\dd y
 &\le \frac{C\|\rho_f\|_\infty}{\gamma}\int_0^R t^{\rdim-\rs-1}\dd t
       +\frac{R^{-\rs}}\rs
 \le C\gamma^{-\rs/\rdim}.
\end{align}
For $\rs=0$ we use instead
\begin{equation}
 \frac1\gamma\int_0^R|\log t|t^{\rdim-1}\dd t
 =\frac{R^\rdim}{\rdim\gamma}\left(|\log R|+\frac1\rdim\right).
\end{equation}
Thus in both cases
\begin{equation}\label{eq:residual}
 \sup_x\int(\g_\rs(x-y))_+\rho_r(y)\dd y\le C
 \begin{cases}
 \gamma^{-\rs/\rdim}&\rs>0,\\
 1+|\log\gamma|&\rs=0.
 \end{cases}
\end{equation}
After multiplication by $\gamma$ the right-hand side tends to zero. For every $G\in L^1(f)$,
\begin{equation}
 \gamma\int |G|r\le L\gamma+\int_{\{|G|>L\}}|G|f .
\end{equation}
Letting first $\gamma\to0$ and then $L\to\infty$ and taking $G=|v|^2$ gives the kinetic energy assertion. At the logarithm, use also $G=\log(2+|x|)$ when this is integrable, since $\log^+|x-y|\le\log(2+|x|)+\log(2+|y|)$. For a fixed truncation the assertion is immediate.
\end{proof}

In particular, if the first marginal of a symmetric probability measure is bounded by $(1+o(1))f$, we can multiply the measure by a factor $1-\gamma$ tending to one and apply the lemma. The resulting change in the probability of \emph{any} event is at most $\gamma$. This applies also to events defined in terms of the subsequent evolution, irrespective of any stability property of the flow.

We record also the $L^1$ convergence of $H_N$ to $H(f)$ under $f^{\otimes N}$ whenever the two energy terms are integrable. For example, write $V=\g_\rs$, truncate $V$ to $[-L,L]$ to obtain $V_L$, and set $V_{ij}=V_L(x_i-x_j)$. Since the covariance is zero for disjoint pairs,
\begin{align}
 \operatorname{Var}\left(\frac1{N^2}\sum_{i<j} V_{ij}\right)
 &=\frac1{N^4}\sum_{\substack{i<j,\ k<l\\\{i,j\}\cap\{k,l\}\ne\varnothing}}
       \Cov(V_{ij},V_{kl})
 \le\frac{C N^3 L^2}{N^4}.
\end{align}
Consequently,
\begin{align}
 \E\left|\frac1{N^2}\sum_{i<j} V(x_i-x_j)-\frac12\iint V(x-y)\rho_f(x)\rho_f(y)\dd x\dd y\right|
 &\le \frac{CL}{\sqrt N}+\frac L{2N}\notag\\
 &\quad+\E|(V-V_L)(x_1-x_2)|.
\end{align}
Let $N\to\infty$ and then $L\to\infty$. The kinetic term follows from the $L^1$ law of large numbers.

\smallskip
\noindent\phantomsection\label{sec:smooth}We first work with a fixed smooth density $\mu=f_0$ of the
form~\eqref{eq:bump}, with $q>0$, on a closed interval of smooth
existence. The following result will allow us to vary both the
profile and the sampling law of the representatives. Write $n$
for the number of grids furnished by Lemma~\ref{lem:powers}.

\begin{proposition}\label{pr:many}
Let $b(n)\ge0$ be $o(\log n)$ and $\eta_n\ge0$ tend to zero.
For each $N$ take any symmetric
probability law $R_n$ of the representatives satisfying
\begin{equation}\label{eq:repchoice}
 \cH(R_n\mid\mu^{\otimes n})\le b(n),\qquad
 R_{n,1}\le (1+\eta_n)\mu .
\end{equation}
The procedure below gives smooth compactly supported symmetric
densities with~\eqref{eq:init}, \eqref{eq:energy} and~\eqref{eq:paths} for the datum $\mu$,
uniformly in these choices. With probability tending to one the
sample is obtained by deforming the orbits of the representatives
and permuting the labels. The representative law on this branch
differs from $R_n$ by $o(1)$ in total variation.
\end{proposition}

\begin{proof}
We first note that if $\mu^{\otimes n}(A)\le C n^{-c}$ for some $c>0$, then
\begin{equation}
 R_n(A)\le\frac{\cH(R_n\mid\mu^{\otimes n})+\log 2}{\log(1/\mu^{\otimes n}(A))}
 \le\frac{b(n)+\log2}{c\log n-\log C}\xrightarrow[n\to\infty]{}0.
\end{equation}
The same bound applies to events involving auxiliary randomness. Indeed, attaching the same conditional law to both measures leaves the likelihood ratio unchanged.

\smallskip
\noindent\emph{Smoothing the orbits.} Simply convolving each point with very small independent noise
can be expensive in relative entropy when two observed labels
come from the same grid. We use random Fourier coefficients.

Set $u_n=e^{-2n^\theta}$. Independently in each grid take independent
vectors $\xi_k\in\mathbb C^{2\rdim}$ with the same smooth radial
probability density supported in the unit ball, indexed by the
shortest representatives of the frequencies on that grid. Set
\begin{equation}
 U_i(\alpha)=c_q u_n\Re\sum_k e^{-2|k|_1}\xi_k e^{i k\cdot\alpha}.
\end{equation}
Choose $c_q$ so that $|U_i|\le u_n$. The joint position and
velocity perturbation satisfies~\eqref{eq:noise}, since the weighted
sum is at most $C_q u_n\sum_{k\in\Z^q}(1+|k|_1)e^{-|k|_1}$.
The law at a single angle is independent of that angle and invariant
under real orthogonal transformations.

Given a representative $z$, use the vertices $O_\alpha(z+U_i(\alpha))$.
Use independent noises in distinct grids. We first describe
the unmodified experiment, with a final uniform random permutation.

\smallskip
\noindent\emph{Energy before correction.} For independent representatives a single vertex has density
bounded by $\|\mu\|_\infty$, supported in a common compact set
and within $C u_n$ of $\mu$ in $L^1$, by translation and invariance.
For distinct grids the vertices are independent. Within one grid
the separation at a nonzero angular offset $\alpha$ is at least
$c|\alpha|$ since all radii on the original support are bounded
below and $m u_n\to0$. Here the angles are in $[-\pi,\pi]^q$.
By the sum in~\eqref{eq:self}, the intragrid contribution to
the absolute interaction energy is bounded deterministically by
\begin{equation}
 C n^{-1}(1+\log m)m^{(\rs-q)_+}=O(n^{-c})
\end{equation}
for some $c>0$. This uses $\beta(\rs-q)_+<1$.

Let $H_N^{\rm tr}$ consist of the kinetic energy and the interactions between different grids, with potential truncated from above at $L=n^{1/8}$. Choose $\eta>0$ with $(1+\eta)\rs<\rdim$. For vertices $a,b$ on different grids the joint density is uniformly bounded on a fixed compact set, whence
\begin{equation}
 \E(\g_\rs(x_a-x_b)-L)_+
 \le L^{-\eta}\E(\g_\rs(x_a-x_b))_+^{1+\eta}\le C L^{-\eta}.
\end{equation}
The same estimate holds for two independent samples from $\mu$. The total weight of the omitted pairs is at most $\sum_i\omega_i^2$. Using the $L^1$ estimate for a single vertex twice in each remaining pair, we obtain
\begin{align}
 \E|H_N-H_N^{\rm tr}|&\le C(n^{-c}+L^{-\eta}),\notag\\
 |\E H_N^{\rm tr}-H(\mu)|&\le C\left(L^{-\eta}+L\sum_i\omega_i^2+L u_n\right)
 \le C(n^{-\eta/8}+n^{-7/8}+n^{1/8}u_n).
\end{align}
Resampling grid $i$ changes $H_N^{\rm tr}$ by at most $CL\omega_i$. Let $\mathcal F_i$ be generated by the first $i$ grids, including their noises. By orthogonality of the martingale differences,
\begin{align}
 \operatorname{Var}(H_N^{\rm tr})
 &=\sum_i\E\big|\E[H_N^{\rm tr}\mid\mathcal F_i]-\E[H_N^{\rm tr}\mid\mathcal F_{i-1}]\big|^2\notag\\
 &\le C L^2\sum_i\omega_i^2\le C n^{-3/4}.
\end{align}
Thus, for $n$ large and some $c'>0$,
\begin{align}
 \PP_{\mu^{\otimes n}}\left(|H_N-H(\mu)|>1/\log n\right)
 &\le 3\log n\,\E|H_N-H_N^{\rm tr}|+9(\log n)^2\operatorname{Var}(H_N^{\rm tr})\notag\\
 &\le C n^{-c'} .\label{eq:energytail}
\end{align}
The energy event thus has probability $o(1)$ under $R_n$.

\smallskip
\noindent\emph{Restoring the first marginal.} Put
\begin{equation}
 p_n(z)=\inf_{|z'-z|\le u_n}\mu(z'),\qquad
 a_n(z)=p_n(z)/\mu(z)\quad(\mu(z)>0),
\end{equation}
and put $a_n=0$ elsewhere. For an input of density $\mu$,
retaining the output of grid $i$ with probability $a_n(z)$
gives at each vertex a subdensity bounded by $\mu$. Indeed for
each value $U$ of its noise,
\begin{equation}
 p_n(O_{-\alpha}Z-U)\le\mu(O_{-\alpha}Z)=\mu(Z).
\end{equation}
Take a smooth function $0\le\chi\le1$ equal to one on $[-1,1]$
and zero off $[-2,2]$. Retain the \emph{whole} configuration
with probability
\begin{equation}\label{eq:retain}
 \frac{\chi((H_N-H(\mu))\log n)}{1+\eta_n}
 \prod_{i=1}^n a_n(Z_i).
\end{equation}
Write $P$ for the sublaw so obtained and $1-\gamma$ for its mass.
Since $0\le a_n\le1$, we have $1-\prod_i a_n(Z_i)\le\sum_i(1-a_n(Z_i))$. Consequently, including the auxiliary variables in the probability on the right,
\begin{align}
 \gamma&\le \eta_n+\PP_{R_n}\big(|H_N-H(\mu)|>1/\log n\big)
      +n\int(1-a_n)\dd R_{n,1}\notag\\
 &\le\eta_n+o(1)+n(1+\eta_n)\int(\mu-p_n)
 \le\eta_n+o(1)+Cn(1+\eta_n)u_n=o(1),
\end{align}
where we used~\eqref{eq:energytail} and the Lipschitz bound and compact support of $\mu$. Conversely, to estimate the law of a vertex $\alpha$ of grid $i$, discard all factors in the numerator of~\eqref{eq:retain} except $a_n(Z_i)$. Writing $P_{i,\alpha}$ for its retained sublaw, we obtain for $\varphi\ge0$
\begin{align}
 \int\varphi\dd P_{i,\alpha}
 &\le \frac1{1+\eta_n}\int a_n(z)\E[\varphi(O_\alpha(z+U_i(\alpha)))]\dd R_{n,1}(z)\notag\\
 &\le \int\varphi(Z)\E[p_n(O_{-\alpha}Z-U_i(\alpha))]\dd Z
 \le \int \varphi\mu .
\end{align}
In particular $P_1\le\mu$ after permuting, and the same bound holds
at each vertex even before permuting. Apply Lemma~\ref{lem:restore} with $f=\mu$, using $Q_N=P$ if $\gamma=0$. We may use the product for the finitely many small sizes. Conditioning on retention changes the probability of any event concerning the representatives by at most $\gamma$. The unmodified experiment satisfies~\eqref{eq:paths} by Theorem~\ref{th:class}, and the correction changes probabilities by at most $\gamma$. On the retained part the energy error is at most $2/\log n$, so the energy assertion follows from the same lemma.

\smallskip
\noindent\emph{Densities of selected vertices.} For a list of $j$ distinct vertices in a single grid, consider the complex evaluation map
from the unweighted scalar Fourier coefficients to values at their
angles $\alpha_1,\ldots,\alpha_j$. For each ordered pair $a\ne b$
choose a coordinate $l(a,b)$ in which the two angles differ. Their
chordal separation in this coordinate is at least $c/m$.
The trigonometric polynomial
\begin{equation}
 P_a(\alpha)=\prod_{b\ne a}
 \frac{e^{i\alpha_{l(a,b)}}-e^{i(\alpha_b)_{l(a,b)}}}
 {e^{i(\alpha_a)_{l(a,b)}}-e^{i(\alpha_b)_{l(a,b)}}}
\end{equation}
takes values $\delta_{ab}$ at the selected angles. Its coefficients
have sum of absolute values at most $(Cm)^{j-1}$, and its
frequencies have length at most $j-1$, also after reduction.
Denote the evaluation matrix restricted to these frequencies by $D$. The coefficient vectors of the $P_a$ form a right inverse $R$ of $D$, with $\|R\|\le C_jm^{j-1}$. Thus for any $y\in\mathbb C^j$,
\begin{equation}
 |y|=|R^*D^*y|\le C_jm^{j-1}|D^*y|,\qquad DD^*\ge c_jm^{-2(j-1)}\mathrm{Id}.
\end{equation}
Writing $D_S$ for the minor on a set $S$ of $j$ columns, Cauchy--Binet gives
\begin{equation}
 c_j m^{-2j(j-1)}\le\det(DD^*)=\sum_{|S|=j}|\det D_S|^2
 \le C_{j,q}\max_{|S|=j}|\det D_S|^2 .
\end{equation}
Indeed, the number of frequencies under consideration is at most $(2j-1)^q$. Since each weight on these columns is bounded below by $c_{q,j}u_n$, the corresponding weighted minor has absolute determinant at least $c_{q,j}u_n^j m^{-j(j-1)}$.

Let $D_S^w$ be this weighted minor. Condition on the center and on the coefficients outside $S$. Before taking real parts, the linear part of the map on the remaining coefficients is the direct sum of $2\rdim$ copies of $D_S^w$. Its real Jacobian satisfies
\begin{equation}
 \left|\det_{\R}\bigoplus_{l=1}^{2\rdim}D_S^w\right|
 =|\det_{\mathbb C} D_S^w|^{4\rdim}
 \ge c_{j,q,\rdim}u_n^{4\rdim j}m^{-4\rdim j(j-1)} .
\end{equation}
The joint density of the $j$ coefficients is bounded by $C^j$ and the imaginary parts of their images lie in a fixed box. Thus, integrating out the latter, we obtain for the density of the real parts the upper bound
\begin{equation}
 C_j u_n^{-4\rdim j}m^{4\rdim j(j-1)}
 = C_j\exp\big(8\rdim j n^\theta+4\rdim j(j-1)\log m\big).
\end{equation} Translations
and rotations preserve the estimate. For the full array at fixed
$n$ the complex evaluation matrix is invertible by finite Fourier
inversion, and all its weights are positive. The same argument
gives a smooth compactly supported joint density, with all derivatives
bounded at fixed $n$ before averaging the center.
The factors $a_n$ are functions only of the centers. The energy
cutoff is smooth in the vertices and extends by zero across
collisions on the compact set in question, since $H_N\to+\infty$
there. Thus $P$, $P_1$ and~\eqref{eq:restore} are smooth and
compactly supported, without any regularity requirement on $R_n$.

\smallskip
\noindent\emph{Entropy of the marginals.} Fix $k$ and first specify the ordered list of distinct vertices
observed before the permutation. Let $P^*$ be their retained sublaw,
of mass $1-\gamma$, and $\pi=\mu^{\otimes k}$. Use the notation
$D(P^*)=\int\log(\dd P^*/\dd\pi)\dd P^*$ also for this subprobability.

If the vertices are from distinct grids, the retention and observation
can be effected by a kernel on the $k$ corresponding representatives
with an additional cemetery state for rejection. Indeed, sample the
remaining representatives from their conditional law under $R_n$
and apply the same procedure. Extend the conditional law arbitrarily
on any exceptional set. Starting instead from $\mu^{\otimes k}$,
this kernel gives a sublaw $P^0\le\pi$ on the noncemetery states.
For this bound keep only the $k$ observed retention factors and
use independence of their noises. Thus data processing, including
the cemetery state, gives
\begin{align}
 D(P^*)&\le\int\log(\dd P^*/\dd P^0)\dd P^*
 \le\cH(R_{n,k}\mid\mu^{\otimes k})+\gamma\log(1/\gamma)
 \notag\\
 &\le \frac{b(n)}{\lfloor n/k\rfloor}+\gamma\log(1/\gamma).
\end{align}
The first inequality uses domination by $\pi$. For the second,
apply Jensen to the conditional expectation of the likelihood
ratio. The rejected state contributes at least $\gamma\log\gamma$. In the last
step use symmetry and superadditivity on disjoint blocks, as in
\eqref{eq:blocks}.

For a list with repeated grids, the conditional density bound above
and independence of the noises between grids give a Lebesgue density
at most $\exp(C_k(1+n^\theta+\log m))$, even after retention.
Each one-point subdensity is bounded by $\mu$. Hence
\begin{equation}
 D(P^*)\le C_k(1+n^\theta+\log m)+k\int\mu|\log\mu|.
\end{equation}
By a union bound the fraction of lists with a repeated grid is at most
\begin{equation}
 \binom k2\sum_i\frac{M_i(M_i-1)}{N(N-1)}
 \le \binom k2\frac{\max_i M_i}{N-1}\le C_k/n.
\end{equation}
Averaging over lists by convexity, then normalizing, we find
\begin{align}
 (1-\gamma)\cH(\bar P_k\mid\pi)
 &=D(P_k)-(1-\gamma)\log(1-\gamma)\notag\\
 &\le\frac{b(n)}{\lfloor n/k\rfloor}+h(\gamma)
 +C_k\frac{1+n^\theta+\log m}{n} .
\end{align}
In view of~\eqref{eq:correctentropy}, it follows that
\begin{equation}
 \cH(Q_{N,k}\mid\pi)
 \le\frac{b(n)}{\lfloor n/k\rfloor}+h(\gamma)
 +C_k\frac{1+n^\theta+\log m}{n}+k\gamma\log(1/\gamma)
 \xrightarrow[n\to\infty]{}0 ,
\end{equation}
since $\theta<1$. This proves~\eqref{eq:init}. Uniformity
of the path assertion follows also by contradiction, since any
sequence of choices in~\eqref{eq:repchoice} satisfies the hypotheses
of Theorem~\ref{th:class}.
\end{proof}

\subsection{Approximation of the one-particle density}\label{sec:approx}

We need a one-sided approximation, since we will prescribe the
first marginal exactly. The following proposition contains all
the continuum results needed for the construction.
\begin{proposition}\label{pr:continuum}
Under the hypotheses on $f_0$ in Section~\ref{sec:rotstatement} and $0\le \rs<\rdim-1$, the
characteristic solution exists and is unique in the stated class
up to $T_{\max}$, with~\eqref{eq:life}. In the range~\eqref{eq:orbits}
there are invariant smooth compactly supported subdensities
$0\le g_j\le f_0$ of masses $a_j\to1$ such that $\mu_j=g_j/a_j$
satisfies~\eqref{eq:bump}. For each $T<T_{\max}$ the corresponding
solutions $\mu_{j,t}$ are smooth with compact support on $[0,T]$
for $j$ large and
\begin{align}
 (Z\mapsto\Phi^j_\cdot(Z))_\#\mu_j&\sweak
 (Z\mapsto\Phi_\cdot(Z))_\# f_0
 \quad\text{on }C([0,T],\R^{2\rdim}),\notag\\
 \sup_{t\le T}\|\mu_{j,t}-f_t\|_1&\longrightarrow0 .
 \label{eq:applimit}
\end{align}
Here $\Phi^j$ is the characteristic flow of $\mu_{j,t}$.
\end{proposition}

\noindent\emph{Proof.} The first assertion and the approximation by smooth invariant subdensities $u_j$, prior to imposing~\eqref{eq:bump}, are proved in Section~\ref{sec:rough}. In particular, with $\alpha=\rs+1$, the normalized approximations converge in the two senses of~\eqref{eq:applimit} on each compact existence interval. We now deal with the additional difficulty of the axes.

It remains to put the normalized subdensities in the
form~\eqref{eq:bump}. In the case $\alpha\le \rdim-1$ one may just
multiply $u_j$ by smooth cutoffs of the $|\ell_k|$ vanishing
near zero and tending to one off zero, and then use the scalar
profile at the end of this subsection. The mass loss tends to zero
since each $\{\ell_k=0\}$ is null. Domination gives all the
uniform bounds used in~\eqref{eq:osgood}. If $q=0$ the scalar
profile alone suffices. For $\alpha>\rdim-1$ and $q>0$ we will work
at each fixed smooth approximation before taking a diagonal
sequence. We give the details since the uniform Lipschitz
bound in~\eqref{eq:slabs} can be lost at this step.

The difficulty in the preceding approximation is that cutting off
small angular momenta changes the spatial density by order one
on the axes. In particular uniform convergence of the fields
does not by itself give the derivative bounds necessary to
continue smooth approximate solutions. Put
\begin{equation}
 \gamma=(\alpha+1-\rdim)_+ .
\end{equation}
In the range of the theorems, $\gamma<1/4$ since
$\alpha\le q+p/2+e$ and $p\ge2$.

All approximations below start with a smooth compactly supported
invariant probability density $F_0$ whose solution $F$ is smooth on
a prescribed closed interval $[0,T]$ inside its lifespan. For an
invariant smooth factor $0\le B\le1$, write $m_B=\int BF_0$ and
let $F^B$ denote the solution from $BF_0/m_B$. We compare the
fields $E^B,E$ and the flows on a fixed enlarged ball, initially
up to the time when a transported point of $\supp F_0$ exits the
ball. Choose the ball to leave a fixed margin around all reference
paths. The transport by $E^B$ of the \emph{uncut} $F_0$ is denoted by
$U$. If $B_t$ denotes transport of $B$, then
\begin{equation}\label{eq:cuttransport}
 F^B=m_B^{-1}B_t U .
\end{equation}
All the flows are volume preserving. By transporting $U-F$ under
$E^B$ we have
\begin{equation}\label{eq:cutU}
 \|U_t-F_t\|_\infty
 \le C_T\int_0^t\|E^B_u-E_u\|_\infty\dd u .
\end{equation}
The force of the omitted density $(1-B_t)U$ has supremum at most
$C(r^{\rdim-\alpha}+r^{-\alpha}(1-m_B))$, by splitting at distance
$r$ and using the uniform phase bound. Thus~\eqref{eq:gridconv},
\eqref{eq:cuttransport},~\eqref{eq:cutU} and Gronwall give
\begin{equation}\label{eq:unif}
 \sup_{t\le T}(\|E^B_t-E_t\|_\infty+\|U_t-F_t\|_\infty)=o(1)
 \quad\text{as }m_B\to1
\end{equation}
up to the stated stopping time. The characteristic maps starting
on $\supp F_0$ are uniformly close by the Lipschitz bound for $E$.
This excludes the support exit. We still have to rule out a loss
of smooth existence before $T$.

We will use the following continuation observation. As long as the
support stays in the ball, boundedness of the $C^1$ norm of $F^B$
for fixed $B$ suffices. Indeed by~\eqref{eq:gridconv} the equation
differentiated twice gives a linear Gronwall bound for its second
derivatives once the first derivatives are bounded. The local
construction of Section~\ref{sec:transport} then applies. In
particular a bound on the time integral of $\|\nabla E^B\|$ along
each trajectory from $\supp F_0$, uniform over these trajectories,
suffices by the differentiated transport equation, allowing the
initial $C^1$ norm to depend on $B$.

\smallskip
\noindent\emph{Exclusion of small transverse positions and velocities.}\enspace Take $q>0$ and denote by $(x^{(k)},v^{(k)})$ the components in
the $k$th plane. For $0<\delta<1$ first use
\begin{equation}
 B(Z)=\prod_{k=1}^q
 \psi\big((|x^{(k)}|^2+|v^{(k)}|^2)/\delta^2\big),
\end{equation}
where $\psi$ is smooth, between zero and one, vanishes up to one
and equals one from two onwards. We claim the field derivatives
converge uniformly in this step. Work up to the first time
$\|\nabla(E^B-E)\|_\infty$ reaches one. The initial value tends
to zero by the estimates below at time zero. The flow and inverse
flow have uniformly bounded first derivatives on this interval.
Invariance makes the subspace $x^{(k)}=v^{(k)}=0$ invariant under
the flow in both time directions. By comparison with this subspace
the support of $(1-B_t)U$ lies in the union of
$|(x^{(k)},v^{(k)})|\le C_T\delta$. Its phase gradient is
$O_T(1/\delta)$. At fixed position the restriction on the two
velocity components costs $O(\delta^2)$ in volume, so its spatial
density has $C^1$ norm $O_T(\delta)$. The corresponding field
therefore has $C^1$ norm $O_T(\delta)$ by moving the derivative
onto the spatial density.

Differentiating the difference transport in~\eqref{eq:cutU} gives
$\|U_t-F_t\|_{C^1}\le C_T\int_0^t\|E^B_u-E_u\|_{C^1}\dd u$ under
the bootstrap bound. Since $1-m_B=O(\delta^4)$,~\eqref{eq:cuttransport}
and Gronwall give $\|E^B-E\|_{C^1}=O_T(\delta)$.
This closes the bootstrap and ensures continuation. The resulting
normalized density now has the property that on its entire transported
support
\begin{equation}\label{eq:transverse}
 |(x^{(k)},v^{(k)})|\ge c_\delta>0\qquad (1\le k\le q).
\end{equation}
This follows by the inverse Lipschitz bound and invariance of the
same subspaces.

\smallskip
\noindent\emph{Exclusion of small angular momenta.}\enspace Fix $\delta$ and relabel the normalized density just obtained as
$F_0$. Constants in this step may depend on $\delta$. Now take
\begin{equation}
 B(Z)=\prod_{k=1}^q\psi(\ell_k^2/\epsilon^2).
\end{equation}
The omitted mass tends to zero, and $B_t=B$ by conservation of
the angular momenta in each of the invariant solutions.
By~\eqref{eq:unif}, the paths from $\supp F_0$ under $E^B$ satisfy
\eqref{eq:transverse} with half the constant. Their accelerations
are bounded independently of $\epsilon$. Consequently, for each
such path and $r$ sufficiently small,
\begin{equation}\label{eq:visit}
 |\{t\in[0,T]: |x^{(k)}(t)|<r\}|\le C_\delta r
\end{equation}
on the interval of existence. Indeed, subdivide $[0,T]$ into a
fixed number of intervals so short that the change of velocity
is at most $c_\delta/8$ on each. If the disk is visited then
at some visit the transverse speed is at least $c_\delta/4$.
Projection onto that direction of motion has derivative at least
$c_\delta/8$ on the interval, proving~\eqref{eq:visit}.

Bootstrap the bound
\begin{equation}\label{eq:intgrad}
 \sup_{Z\in\supp F_0}\int_0^t
 |\nabla E^B_u(X^B_u(Z))|\dd u
 \le 1+T\sup_{u\le T}\|\nabla E_u\|_\infty ,
\end{equation}
where $X^B$ is the spatial part of the flow. It gives a uniform
$C^1$ bound on $U$. The field of $U-F$ has gradient $o(1)$
uniformly. To see this, split the kernel smoothly at a radius
$r$, integrate the derivative on the density in the inner part,
and on the kernel in the outer part. We obtain
$C r^{\rdim-\alpha}+C_r\|U-F\|_\infty$, and use~\eqref{eq:unif}
followed by $r\downarrow0$.

It remains to estimate the gradient of the field of the omitted
density. Let $w$ denote its spatial density. For $r_k=|x^{(k)}|$,
\begin{equation}\label{eq:gridomit}
 |w(x)|\le C\sum_k \min(1,\epsilon/r_k),\qquad
 |\nabla w(x)|\le C\epsilon^{-1}\sum_k \min(1,\epsilon/r_k).
\end{equation}
Indeed the velocity strip $|\ell_k|\le\sqrt2\epsilon$ has width
$O(\epsilon/r_k)$ in the tangential velocity, and differentiation
of $B$ costs at most $C/\epsilon$ on the support.
Fix $\gamma<\gamma'<1/2$. Globally we have
\begin{equation}
 \|\nabla(\Force_\rs*w)\|_\infty\le C\epsilon^{-\gamma'}.
\end{equation}
Split smoothly at $\epsilon$. In the inner ball the derivative
on $w$ costs $C\epsilon^{\rdim-\alpha-1}$, and outside the ball
the derivative on the kernel costs
$C(1+|\log\epsilon|)\epsilon^{-\gamma}$. The derivative of the
splitting function is included in the latter bound.

If all $r_k\ge R_0=\sqrt\epsilon$, the same inner and outer
estimates up to distance $R_0/2$ gain a factor $C\epsilon/R_0$
by~\eqref{eq:gridomit}. On the remaining dyadic annuli use
\begin{equation}
 \int_{|x-y|\le b}|w(y)|\dd y\le C\epsilon b^{\rdim-1},
 \qquad b\ge R_0/2 .
\end{equation}
Indeed the integral of $|y^{(k)}|^{-1}$ on a disk of radius $b$
in two dimensions is at most $Cb$ uniformly in its center.
Since $\alpha+1\le\rdim+\gamma'$, the outer contribution at such an $x$ is bounded by
\begin{align}
 \int_{|x-y|\ge R_0/2}|\nabla\Force_\rs(x-y)|\,|w(y)|\dd y
 &\le C\epsilon+C\sum_{\substack{R_0/2\le b\le 2\\ b=2^jR_0}}
 b^{-\alpha-1}\epsilon b^{\rdim-1}\notag\\
 &\le C\epsilon(1+R_0^{-1-\gamma'}).
\end{align}
For a trajectory $X^B_u(Z)$ as in~\eqref{eq:intgrad}, denote by $I_Z$ the set of times at which some $r_k<R_0$. By~\eqref{eq:visit}, $|I_Z|\le C_\delta R_0$. Therefore
\begin{align}
 &\int_0^t|\nabla(\Force_\rs*w_u)(X^B_u(Z))|\dd u \notag\\
 &\qquad\le C\epsilon^{-\gamma'}|I_Z|
 +C_T\left(\frac{\epsilon}{R_0}\epsilon^{-\gamma'}+\epsilon R_0^{-1-\gamma'}\right)\notag\\
 &\qquad\le C_{\delta,T}\left(\epsilon^{1/2-\gamma'}+\epsilon^{(1-\gamma')/2}\right)=o(1).
\end{align}
Combining this estimate with~\eqref{eq:cuttransport}, the estimate for $U-F$ and $m_B\to1$, we improve~\eqref{eq:intgrad} by replacing $1$ on its right by $o(1)$ uniformly in $Z$. Continuation follows, since for fixed $\epsilon$ the initial derivative bound is finite. This completes the angular momentum cutoff.

\smallskip
\noindent\emph{Approximation by the prescribed profiles.}\enspace The two preceding steps only multiplied the initial density by
factors in $[0,1]$ before normalization. For $q=0$ omit both
steps. Let $g$ be the resulting unnormalized subdensity of $f_0$.
To put it in the form~\eqref{eq:bump}, take a smooth nonnegative
function $b$ zero up to one, positive above one and equal to the
identity from two onwards. Replace $g$ by
\begin{equation}
 g^{(m)}=g\ind_{\{b(mg)>0\}}\exp(-1/b(mg)).
\end{equation}
This converges to $g$ in $C^1$. Indeed the scalar maps
$u\mapsto u\ind_{\{b(mu)>0\}}e^{-1/b(mu)}$ have uniformly bounded
derivatives on $u\ge0$, converging to one uniformly away from
zero. Also $\nabla g$ vanishes on $\{g=0\}$ and is uniformly small
on $\{g\le r\}$ as $r\downarrow0$ by compactness. For
$C>\|g\|_\infty$ the profile function on $\{g>1/m\}$ is
\begin{equation}
 h=\frac{b(mg)}{1+b(mg)\log(C/g)}.
\end{equation}
It extends smoothly by zero and $C e^{-1/h}=g^{(m)}$ on its
positivity set. For fixed preceding cutoffs, normalization preserves
$C^1$ convergence. Comparison by differentiated transport as in
the first step gives $C^1$ stability on the chosen interval.
For a fixed smooth datum these steps multiply it by factors in
$[0,1]$ before normalization and give convergence in the two senses
of~\eqref{eq:applimit} on the chosen interval. For the $L^1$ assertion
at the angular cutoffs use~\eqref{eq:unif} on the common compact set,
\eqref{eq:cuttransport} and the omitted mass. For paths use the
uniform displacement on the preceding support and convergence in
total variation of the initial densities.

Take $T_j\uparrow T_{\max}$. On $[0,T_j]$ first choose a smooth
approximation so that its mass loss, the uniform $L^1$ error and
the bounded Lipschitz distance of path laws are at most $1/j$.
At this fixed approximation make each further error at most $1/j$
in the successive steps above. The triangle inequality applies
since at each step the next support is contained in the preceding
one. The product of all subdensity factors with the original
unnormalized approximation gives $g_j\le f_0$. This proves
Proposition~\ref{pr:continuum}.\unskip\nobreak\hfill$\square$

\subsection{Conclusion of the proof of Theorem~\ref{th:main}}
We specify how much freedom there is in choosing the laws. Fix any
$b(n)=o(\log n)$ and $\eta_n=o(1)$ as in Proposition~\ref{pr:many}
and take $g_j,a_j,\mu_j$
as in Proposition~\ref{pr:continuum}. Pass to a subsequence so that
the solutions for $\mu_j$ are smooth on $[0,T_j]$ and the errors
in~\eqref{eq:applimit} there are at most $1/j$, using the bounded
Lipschitz distance for path laws. For fixed $j$ apply
Proposition~\ref{pr:many} with \emph{any} representative law
in~\eqref{eq:repchoice} for $\mu=\mu_j$, writing $P_N^j$ for the
resulting probability law. When $q=0$ take simply
$P_N^j=\mu_j^{\otimes N}$. In this case Theorem~\ref{th:class}
gives the path and fixed marginal conclusions, and the energy convergence follows from the product estimate in Section~\ref{sec:correct}.

For either choice set, with $a=a_j$,
\begin{equation}\label{eq:finalmix}
 Q_N=a P_N^j+(1-a)r_j^{\otimes N},\qquad
 r_j=\frac{f_0-g_j}{1-a}.
\end{equation}
Omit the second term if $a=1$. The first marginal is exactly
$f_0$. The regularity assertions follow from the smoothness of
$P_N^j$ and $g_j$, and nonnegativity of $f_0-g_j$. In particular
the difference of a lower semicontinuous function and a continuous
one is lower semicontinuous, as is a finite product of nonnegative
lower semicontinuous functions.

Convexity and the bounds $\mu_j\le f_0/a$,
$r_j\le f_0/(1-a)$ give
\begin{align}
 \cH(Q_{N,k}\mid f_0^{\otimes k})
 &\le a\,\cH(P^j_{N,k}\mid f_0^{\otimes k})+k(1-a)\cH(r_j\mid f_0)\notag\\
 &=a\,\cH(P^j_{N,k}\mid\mu_j^{\otimes k})
 +ka\int\log(\mu_j/f_0)\dd\mu_j +k(1-a)\cH(r_j\mid f_0)\notag\\
 &\le a\,\cH(P^j_{N,k}\mid\mu_j^{\otimes k})\notag\\
 &\quad + k\big(a\log(1/a)+(1-a)\log(1/(1-a))\big).
 \label{eq:entpass}
\end{align}
For $q=0$ the first term is zero even for $k=N$.

Let us check the convergence of the energy without assuming a common compact support. For $l=1,2$, $\mu_j^{\otimes l}\le 2^l f_0^{\otimes l}$ for large $j$, so for $G\in L^1(f_0^{\otimes l})$ we have
\begin{align}
 \left|\int G\dd(\mu_j^{\otimes l}-f_0^{\otimes l})\right|
 &\le L\|\mu_j^{\otimes l}-f_0^{\otimes l}\|_{L^1}
 +(1+2^l)\int_{|G|>L}|G|\dd f_0^{\otimes l}\notag\\
 &\le lL\|\mu_j-f_0\|_{L^1}
 +(1+2^l)\int_{|G|>L}|G|\dd f_0^{\otimes l}.
\end{align}
Letting $j\to\infty$, then $L\to\infty$, with $G=|v|^2$ and $G=\g_\rs(x_1-x_2)$, respectively, gives $H(\mu_j)\to H(f_0)$ whenever the latter is finite.

For the second summand of~\eqref{eq:finalmix}, Lemma~\ref{lem:restore} applies, also at the logarithm after any fixed truncation from below. At fixed $j$, convergence in mean of the truncated energy for the first summand follows from that of the full energy, since the difference of the two potentials is bounded and continuous on the compact spatial support, and the first four marginals converge to the product.

Choose increasing thresholds $N_j$ such that for every $N\ge N_j$
the main branch entropy errors for $k\le j$, the mean energy error
relative to $\mu_j$, and the probability of a bounded Lipschitz
path error larger than $1/j$ relative to the characteristic law
of $\mu_j$ on $[0,T_j]$ are at most $1/j$. For the logarithm
include the first $j$ members of an enumeration of nonnegative
rational truncations. All truncations then follow by Lipschitz
dependence on $L$. For $q=0$ include the uniform total variation
errors for $k\le j$ relative to $\mu_{j,t}^{\otimes k}$.
These choices are uniform over~\eqref{eq:repchoice} by
Proposition~\ref{pr:many}. Take index $j$ for $N_j\le N<N_{j+1}$
and the product of $f_0$ for $N<N_1$.
For $N_j\le N<N_{j+1}$ and $k\le j$ the preceding estimates give the following bounds. If the logarithmic moment is infinite, we use the potential $\max(\g_0,-L)$ throughout the second line, for any one of the first $j$ truncations.
\begin{align}
 \cH(Q_{N,k}\mid f_0^{\otimes k})&\le j^{-1}+k h(a_j),\notag\\
 \E_{Q_N}|H_N-H(f_0)|
 &\le j^{-1}+|H(\mu_j)-H(f_0)|
     +(1-a_j)\E_{r_j^{\otimes N}}|H_N-H(f_0)|.
\end{align}
This proves~\eqref{eq:init} and~\eqref{eq:energy}, with the same argument for each fixed lower truncation in the logarithmic case. Write $\Pi_N$ for the empirical path measure and $\Pi^j,\Pi$ for the characteristic laws of $\mu_j,f_0$, respectively. For $T\le T_j$, restriction to $[0,T]$ is $1$-Lipschitz. Hence, with $d_{\rm BL}$ the bounded Lipschitz distance on this shorter interval, for all sufficiently large $j$,
\begin{align}
 Q_N\big(d_{\rm BL}(\Pi_N,\Pi)>2/j\big)
 &\le 1-a_j+a_jP_N^j\big(d_{\rm BL}(\Pi_N,\Pi^j)>1/j\big)
 \le 1-a_j+1/j .
\end{align}
When $q=0$, telescoping the product and using~\eqref{eq:applimit} gives for fixed $k$
\begin{align}
 \sup_{t\le T}\|Q_{N,k}(t)-f_t^{\otimes k}\|_{\TV}
 &\le 2(1-a_j)+j^{-1}+k\sup_{t\le T}\|\mu_{j,t}-f_t\|_{L^1}
 \xrightarrow[j\to\infty]{}0 .
\end{align}
It remains to prove~\eqref{eq:tracking}.

\begin{remark}\label{rem:triangular}
For the path conclusion alone the correction is unnecessary.
For any prescribed $b(n)=o(\log n)$ one may sample representatives
with $\cH(R_n\mid\mu_j^{\otimes n})\le b(n)$ and use the grids
with any deformations as in~\eqref{eq:noise}, including zero.
There is no symmetry or first marginal requirement on $R_n$
in this assertion. Indeed apply Theorem~\ref{th:class} for each
fixed $j$, and choose thresholds as above for the path errors
only. Uniformity holds for deformations obeying the deterministic
bound, since a contrary sequence would itself contradict that
theorem. On an event of probability $o(1)$ one can replace larger
deformations by zero. We assume distinct initial positions almost
surely. The reference for the representatives in this assertion
is $\mu_j^{\otimes n}$. No comparison to $f_0^{\otimes n}$ on
a growing number of representatives is implicit.
\end{remark}

\smallskip
\noindent\emph{Mean-square convergence.}\enspace We prove~\eqref{eq:tracking}. For $\rs>0$ put $U=\g_\rs$ and $W=0$.
For $\rs=0$ set $U(x)=\log^+(1/|x|)$ and $W(x)=\log^+|x|$.
Thus $\g_\rs=U-W$ and $W$ is $1$-Lipschitz, including at zero.
Define
\begin{align}
 A_N(t)&=\frac1{2N}\sum_i |v_i(t)|^2
       +\frac1{N^2}\sum_{i<j}U(x_i(t)-x_j(t)),\notag\\
 A(t)&=\frac12\int |v|^2 f_t\dd Z
       +\frac12\iint U(x-y)\rho_{f_t}(x)\rho_{f_t}(y)\dd x\dd y .
\end{align}
The preceding proof gives $A_N(0)\to A(0)$ in $L^1$, including
when the logarithmic moment is infinite. Write $\Pi_N$ for the
empirical path measure in~\eqref{eq:paths}, $\Pi$ for its limit
and $X_t$ for evaluation of the position of a path at $t$. Set
\begin{equation}
 B_t(\Lambda)=\frac12\iint
 \big[ W(X_t-X'_t)-W(X_0-X'_0)\big]\dd\Lambda\dd\Lambda' ,
\end{equation}
where the prime denotes the second copy. By conservation of energy,
\begin{equation}\label{eq:modified}
 A_N(t)=A_N(0)+B_t(\Pi_N),\qquad
 A(t)=A(0)+B_t(\Pi).
\end{equation}
For the continuum identity the velocities along $\Pi$ are bounded
by the initial speed plus a constant depending on $T$. Thus
$\int\sup_{t\le T}|v(t)|^2\dd\Pi<\infty$. First replace $\g_\rs$
by a smooth truncation constant inside the ball of radius $r$,
unchanged outside $2r$, with gradient bounded by
$C |x|^{-\rs-1}$. Such a truncation is obtained by cutting off its
radial derivative. Differentiate the potential \emph{difference}
from time zero along two paths. It is integrable even in the
logarithmic case since the truncated potential is Lipschitz.
After averaging, the error in the derivative from removing
the cutoff is bounded by
\begin{equation}
 C \int |v| f_t\dd Z\,\|\rho_{f_t}\|_\infty
      \int_{|x|\le2r}|x|^{-\rs-1}\dd x=o(1).
\end{equation}
The endpoint errors tend to zero by the same spatial bound and local integrability. Writing $X_t,V_t$ for the path coordinates and using the oddness of $\Force_\rs$, we conclude that
\begin{align}
 &\frac12\iint\big[\g_\rs(X_t-X'_t)-\g_\rs(X_0-X'_0)\big]\dd\Pi\dd\Pi'\notag\\
 &\qquad=-\frac12\int_0^t\iint (V_u-V'_u)\cdot\Force_\rs(X_u-X'_u)\dd\Pi\dd\Pi'\dd u\notag\\
 &\qquad=-\int_0^t\int v\cdot E_u(x) f_u(Z)\dd Z\dd u
 =-\frac12\int (|V_t|^2-|V_0|^2)\dd\Pi .
\end{align}
Substituting $\g_\rs=U-W$ gives~\eqref{eq:modified} without having to integrate $W$ separately at the two endpoints.

The absolute value of $B_t(\Pi_N)$ is bounded by the empirical
mean of the displacements, hence by $T\sqrt{2\sup_{u\le T} A_N(u)}$.
It follows that
\begin{equation}
 \sup_{t\le T} A_N(t)\le 2 A_N(0)+2T^2 .
\end{equation}
In particular the left side is uniformly integrable. We use the
following consequence of~\eqref{eq:paths}. The integrals of any bounded
jointly continuous function of time and one or two paths converge
in probability uniformly in $t\in[0,T]$ against $\Pi_N$ or
$\Pi_N^{\otimes 2}$. Indeed pass on each subsequence to almost
sure weak convergence, use tightness and uniform continuity on
compact sets, and approximate time by a finite mesh. Boundedness
also gives convergence in $L^1$ of the supremum of the error.
Apply this to the integrand of $B_t$ clipped at height $L$ in
absolute value. The remaining error in mean, uniformly in time,
is $O_T(1/L)$ since the empirical mean of the squares of the
maximal displacements is bounded by $2T^2\sup_{t\le T}A_N(t)$,
and likewise in the limit. Thus
\begin{equation}
 \E\sup_{t\le T}|A_N(t)-A(t)|\longrightarrow0 .
\end{equation}

In both expressions for $A$ now replace $|v|^2$ by $|v|^2\wedge L$
and $U$ by $U\wedge L$, extended by $L$ at zero. The resulting
quantities, denoted by $A_N^L$ and $A^L$, converge in the same sense for fixed $L$, the diagonal correction being $L/(2N)$. By positivity of the two discarded terms,
\begin{align}
 \frac1{2N}\sum_i (|v_i(t)|^2-L)_+
 &\le A_N(t)-A_N^L(t)\notag\\
 &\le |A_N(t)-A(t)|+|A_N^L(t)-A^L(t)|+A(t)-A^L(t).
\end{align}
On the other hand,
\begin{align}
 2\sup_{t\le T}(A(t)-A^L(t))
 &\le\int\left(\sup_{t\le T}|V_t|^2-L\right)_+\dd\Pi
 +\sup_{t\le T}\|\rho_{f_t}\|_\infty\int_{\R^\rdim}(U-L)_+\notag\\
 &\xrightarrow[L\to\infty]{}0
\end{align}
by dominated convergence. Taking first $N\to\infty$, then $L\to\infty$, we obtain
\begin{equation}
 \lim_{L\to\infty}\limsup_{N\to\infty}
 \E\sup_{t\le T}\frac1N\sum_i (|v_i(t)|^2-L)_+=0.
\end{equation}
For the comparison velocities the same conclusion follows directly
from $Q_{N,1}=f_0$ and the uniform bound on velocity increments
of the Vlasov flow. Project both velocities onto the closed ball
of radius $\sqrt L$. The squared difference of the projections
is a bounded continuous function of $t$ and the path, since the
comparison trajectory is obtained from its initial point. Its
integral under $\Pi$ is zero. The squared projection errors are
bounded by the two tails just estimated. This proves the velocity
assertion of~\eqref{eq:tracking}. For the positions write $\bar x_i,\bar v_i$
for the components of $\Phi_t(Z_i(0))$. Since the initial positions
agree, Cauchy--Schwarz gives the slightly stronger estimate
\begin{equation}
 \frac1N\sum_i\sup_{t\le T}|x_i(t)-\bar x_i(t)|^2
 \le T^2\sup_{t\le T}\frac1N\sum_i|v_i(t)-\bar v_i(t)|^2.
\end{equation}
This completes the proof of Theorem~\ref{th:main}.\unskip\nobreak\hfill$\square$

\subsection{Restrictions on the exponents and the case of equal grids}

Let us return to the restrictions in~\eqref{eq:orbits} and~\eqref{eq:extra}. The strict inequality $e<1/4$ enters twice. For a time average of
length $b^{1-\delta}$ with $0<\delta<1$, the two bounds in
\eqref{eq:avg} for $V_b$ and $L_b$ have respective powers
$\delta/2-e$ and $1-3\delta/2-e$. Their minimum is largest
at $\delta=1/2$. The strict inequalities in~\eqref{eq:bmin}
also require $a-1/2<p-a$. These are restrictions on the estimates.
They do not give necessary conditions for the construction to work.

There is a second restriction peculiar to the construction by grids.
For $q\ge1$ and $\rs>q$, on a fixed compact set with the radii bounded below,
the contribution to the potential energy within the undeformed
grids is comparable to $m^{\rs-q}/n$. Indeed, the same summation in angular annuli as in the proof of~\eqref{eq:self} gives, for each vertex, at most
\begin{equation}
 \frac{C}{nm^q}\sum_{1\le j\le C m} j^{q-1}(m/j)^\rs
 \le C'\frac{m^{\rs-q}}n .
\end{equation}
Nearest neighbors give the lower bound.
Thus taking more points on each grid has a cost even at time zero.
At the Coulomb exponent, $e=(p/2-1)_+$. Since $q\le\lfloor \rdim/2\rfloor$,
we have $p\ge3$ in dimensions $\rdim\ge5$. Neither the Coulomb result
there nor the full range $0\le \rs<\rdim$ follows from our argument.

The role of~\eqref{eq:extra} is different. If we allow ourselves to choose the number of particles so that all the grids are identical, we need only balance the preceding energy cost against the error in replacing an angular integral by a sum.

\begin{corollary}\label{cor:equal}
Suppose $q\ge1$. For the sequence of sizes $N=n\lceil n^\beta\rceil^q$
with
\begin{equation}
 \beta>2/(p-1),\qquad \beta(\rs-q)_+<1,
\end{equation}
Theorems~\ref{th:main} and~\ref{th:class} hold under~\eqref{eq:orbits} without
the additional inequality~\eqref{eq:extra}.
\end{corollary}
\begin{proof}
Such a $\beta$ exists since $(\rs-q)_+\le p/2-1+e<(p-1)/2$.
Take all grids to be cubes with side $\lceil n^\beta\rceil$,
and take $2/(p-1)<A<\beta$ sufficiently close to $2/(p-1)$.
Use the same lower bound on $R$ as in~\eqref{eq:powers} and
take $R<\theta<1$, possible also when $p=2$ since $e<1/4$.
In the proof of~\eqref{eq:stop} there are only ordinary pairs. For the threshold $n^{-A}$ the probability bound is $Cn^{3l+2-A(p-1)}$, which tends to zero for $l$ sufficiently small.

In~\eqref{eq:forcebound} the last term can be omitted. Indeed, for constant input the force in~\eqref{eq:reps} is already the exact sum on the common grid. For a source mode $k$, the target mode is $k$ modulo $\lceil n^\beta\rceil$ in each coordinate, so its shortest representative has length at most $|k|_1$. Thus we no longer need $\beta-A'>\theta$. In~\eqref{eq:expand} the quadrature error is exponentially small in $n^{\beta-A}$, which only requires $\beta>A$. The rest of the proof is unchanged.
\end{proof}

\section{Failure of propagation of chaos at a fixed time}\label{sec:compare}

We now use correlations to arrange for a large number of close encounters. There are two different time scales in the argument. On a short interval about an encounter we need precise information on the trajectories. On the remaining interval, whose length is of order one, we will only use conservation of energy and the symmetries of the equations of motion. The comparison below is what makes this distinction possible.

\subsection{Comparison of two initial times}
Let us explain how one may deduce the assertion of Theorem~\ref{th:failure} at time one from information at two times which are arbitrarily close to one another.

Write $S$ for the interchange of $e_1,e_\rdim$ if $\rdim\ge2$, and $S=-1$
on the line. We let it act simultaneously on position and velocity.
Use temporarily a coupling $\lambda>0$ in both equations, multiplying
the potential and force. Denote the resulting energy by $H_N^\lambda$.
For any random configuration at time zero, follow its exact trajectory
to times $-h$ and $h$. Use as initial data with equal probabilities
\begin{equation}\label{eq:two}
 \bZ(-h)\quad\text{or}\quad S\bZ(h)
\end{equation}
and permute labels uniformly. For a Lipschitz test $\phi$ with
$\phi+\phi\circ S\le1$, the expectation at time $T$ for this law
is bounded above by
\begin{equation}\label{eq:time}
 \frac12+h\|\nabla\phi\|_\infty
 \E\left[\sup_{|t-T|\le h}
                \left(\frac1N\sum_i|v_i(t)|^2\right)^{1/2}\right].
\end{equation}
Indeed, on each trajectory the average over the two choices and
the label permutation satisfies
\begin{align}
 &\frac1{2N}\sum_i\big(\phi(x_i(T-h))+\phi(Sx_i(T+h))\big)\notag\\
 &\qquad=\frac1{2N}\sum_i (\phi+\phi\circ S)(x_i(T-h))\notag\\
 &\qquad\quad+\frac1{2N}\sum_i
       \big(\phi(Sx_i(T+h))-\phi(Sx_i(T-h))\big)\notag\\
 &\qquad\le\frac12+\frac{\|\nabla\phi\|_\infty}2
       \int_{T-h}^{T+h}\left(\frac1N\sum_i|v_i(t)|^2\right)^{1/2}\dd t .
\end{align}
If $\phi$ is odd under $S$, the first sum on the right vanishes
and we can bound the absolute value by the integral term.
The argument works also for a smooth continuum trajectory
by integration in its initial points. Energy bounds suffice for the
error, with a bound on the initial second spatial moment in the
logarithmic case.

To pass from coupling $\lambda$ and time $T$ to coupling one and time
one set
\begin{equation}\label{eq:scale}
 X(t)=a x(Tt),\qquad V(t)=aT v(Tt),\qquad
 a=(\lambda T^2)^{-1/(\rs+2)} .
\end{equation}
In fact, $\lambda T^2 a^{\rs+2}=1$, so that $\dot X_i=V_i$ and
\begin{align}
 \dot V_i(t)
 &=\frac{\lambda aT^2}N\sum_{j\ne i}\Force_\rs\left(\frac{X_i(t)-X_j(t)}a\right)
 =\frac{\lambda T^2a^{\rs+2}}N\sum_{j\ne i}\Force_\rs(X_i(t)-X_j(t)) .
\end{align}
The same computation along the continuum characteristics uses the image of the spatial law by $x\mapsto ax$. Denote by $D$ the map $(x,v)\mapsto(ax,aTv)$, acting componentwise on configurations. Under simultaneous changes of variables the likelihood ratio is composed with $D^{-1}$, whence $\cH(D_\#Q\mid D_\#P)=\cH(Q\mid P)$. Since $\g_\rs(ax)=\lambda(aT)^2\g_\rs(x)-\ind_{\{\rs=0\}}\log a$, we have
\begin{align}
 H_N(D\bZ)&=(aT)^2H_N^\lambda(\bZ)-\ind_{\{\rs=0\}}\frac{N-1}{2N}\log a,\notag\\
 H(D_\# f)&=(aT)^2H^\lambda(f)-\ind_{\{\rs=0\}}\frac12\log a.
\end{align}
Here $H^\lambda$ denotes the continuum energy with coupling $\lambda$.
The position test becomes $\phi(\cdot/a)$. For a phase test use
$\phi(\cdot/a,\cdot/(aT))$.

\subsection{Scattering of isolated pairs and triples}\label{sec:isolated}
We first describe the law of one group at the central time zero.
Its center and mean velocity $(C,P)$ have independent smooth radial
densities positive in a small ball about zero and vanishing outside.
They are independent of the relative phases. We will use the law
of a uniformly chosen member of the group. All compact restrictions
below have nonempty interior relative to the indicated spaces.

\smallskip
\noindent\emph{Pairs in dimensions at least two.}\enspace Write the two positions as $C+tP\pm y(t)$. The equation without
the other groups is
\begin{equation}
 y''=\kappa\,\Force_\rs(y),\qquad
 \kappa=2^{-\rs-1}\lambda/N .
\end{equation}
Take $p$ in a small interval about one and independent unit vectors
$n_-,n_+$ in small caps about $e_\rdim,e_1$, respectively. Use smooth
densities, rotationally symmetric in the caps, interchanged by $S$.
Write
\begin{equation}
 n_\pm=\pm\cos\theta\, A+\sin\theta\,B,\qquad
 A=\frac{n_+-n_-}{|n_+-n_-|},\quad B=\frac{n_++n_-}{|n_++n_-|}.
\end{equation}
Thus $A,B$ are orthonormal and $\theta$ is near $\pi/4$.
Let $u_0$ have an independent smooth density on a small interval
about zero.

For $\rs>0$, start at closest approach with position $r_0A$ and
velocity $p\sqrt{1-\eta}\,B$, where
$r_0=(2\kappa/(\rs p^2\eta))^{1/\rs}$ and $0<\eta<1$.
Use the phase at time $r_0 u_0/p$ as the central phase. The limiting
velocities are $p n_\pm$ if
\begin{equation}\label{eq:angle}
 \theta=\int_0^1\left(\frac{1-\eta u^\rs}{1-\eta}-u^2\right)^{-1/2}\dd u .
\end{equation}
Indeed, measuring time from closest approach and writing the
position as $r(\cos\alpha\, A+\sin\alpha\, B)$, we have
\begin{align}
 r^2\alpha'&=p r_0\sqrt{1-\eta},\notag\\
 (r')^2&=p^2-\frac{2\kappa}{\rs r^\rs}-r^2(\alpha')^2
 =p^2\big(1-\eta(r_0/r)^\rs-(1-\eta)(r_0/r)^2\big).
\end{align}
Since $r''=r(\alpha')^2+\kappa r^{-\rs-1}>0$, we can use $r$
as variable for positive times. We obtain
\begin{align}
 \alpha(+\infty)
 &=\int_{r_0}^\infty
 \frac{r_0\sqrt{1-\eta}\dd r}
 {r^2\sqrt{1-\eta(r_0/r)^\rs-(1-\eta)(r_0/r)^2}}\notag\\
 &=\sqrt{1-\eta}\int_0^1
 \frac{\dd u}{\sqrt{1-\eta u^\rs-(1-\eta)u^2}}=\theta .
\end{align}
As $r$ is even and $\alpha$ odd, $r'\to\pm p$, $r\alpha'\to0$
and $\alpha\to\pm\theta$ on the two ends. This gives precisely
the velocities $p n_\pm$. The integral decreases from $\pi/2$
to zero by dominated convergence. Its derivative is strictly
negative since the derivative of the quantity in parentheses is
$(1-u^\rs)/(1-\eta)^2$. On compact subintervals differentiation at
any order costs at most $C(1-u)^{-1/2}$ near one.
Consequently the selected parameters stay in a compact regular
part of this parametrization.

When $\rs=0$, put
\begin{equation}\label{eq:logorbit}
 r_0=\exp(-p^2/(2\kappa)),\qquad
 y(t)=r_0 Y(u_0+t\sqrt\kappa/r_0),\quad
 Y''=\Force_0(Y),\quad Y(0)=A,\quad Y'(0)=b B .
\end{equation}
Choose $b>0$ by
\begin{equation}
 \theta=\int_0^1\frac{b\dd u}{\sqrt{b^2(1-u^2)-2\log u}} .
\end{equation}
In fact, with $R=|Y|$ and the same polar angle now in scaled time,
$R^2\alpha'=b$ and
$(R')^2=b^2(1-R^{-2})+2\log R$. Thus, setting $u=1/R$,
\begin{align}
 \alpha(+\infty)
 &=\int_1^\infty\frac{b\dd R}
 {R^2\sqrt{b^2(1-R^{-2})+2\log R}}=\theta,\notag\\
 \frac{\dd\theta}{\dd b}
 &=\int_0^1\frac{-2\log u}{(b^2(1-u^2)-2\log u)^{3/2}}\dd u>0 .
\end{align}
The derivative integrand is bounded by $(-2\log u)^{-1/2}$.
The angle increases from zero to $\pi/2$ by dominated convergence
with majorant $(1-u^2)^{-1/2}$. As $R\alpha'=b/R\to0$,
$n_\pm$ are the limiting directions of velocity.

We record bounds in the parameters just introduced. Put $h=N^{-H}$
for fixed $H>0$, with $H<1/\rs$ for positive powers. Uniformly,
\begin{align}
 &\sup_{|t|\le h}|y'(t)|\le C,\qquad
 y'(\pm h)\to p n_\pm,\qquad h^{-1}y(\pm h)\to\pm p n_\pm .
 \label{eq:tails}
\end{align}
For $\rs>0$ the distance is comparable to $N^{-1/\rs}+|t|$.
This follows by scaling space and time by $N^{-1/\rs}$, using the
radial speed formula, which is bounded away from zero beyond twice
the turning radius. For the logarithm, with $R(u)=|Y(u)|$,
\begin{equation}\label{eq:logbounds}
 R(u)\asymp (1+|u|)\sqrt{\log(2+|u|)},\quad
 \frac{R(u)}{|u|\sqrt{2\log|u|}}\longrightarrow1 .
\end{equation}
Indeed, uniformly on the chosen compact interval of $b$,
\begin{align}
 |u|&=\int_1^{R(u)}
   \frac{\dd v}{\sqrt{b^2(1-v^{-2})+2\log v}}
   \sim\frac{R(u)}{\sqrt{2\log R(u)}},\notag\\
 \log |u|&=\log R(u)-\tfrac12\log(2\log R(u))+o(1).
\end{align}
For the equivalence, the integral over $[1,2]$ is bounded, and the
ratio of the integrand to the derivative of $v/\sqrt{2\log v}$
tends uniformly to one. The second line then gives
$\log R(u)\sim\log |u|$, proving~\eqref{eq:logbounds}.
For $R\ge2$ the remaining angle in absolute value is bounded by
$C\int_R^\infty v^{-2}\dd v=C/R$. At $u=u_0+t\sqrt\kappa/r_0$,
$h/N^2\le |t|\le h$, we have
\begin{align}
 2\kappa\log|u|&=p^2+2\kappa\log(|t|\sqrt\kappa)+o(\kappa)
               =p^2+O(\kappa\log N),\notag\\
 |y'(t)|^2&=\kappa(b^2+2\log R(u))=p^2+o(1),\notag\\
 \frac{|y(t)|}{|t|}&=\frac{r_0|u|}{|t|}\sqrt{2\log|u|}(1+o(1))
               =p+o(1).
\end{align}
This proves the limits in~\eqref{eq:tails}. The speed bound on the
whole interval follows by monotonicity of $R$ in $|u|$.

We shall need one derivative of the logarithmic orbit in the variables
$p$ and the orientation of the frame at fixed $\theta,u_0$.
For $0<c\le |t|/h\le1$ the limits in~\eqref{eq:tails}, with
$y(t)/t$ replacing $y(\pm h)/(\pm h)$, hold in $C^1$ in those
variables, uniformly for each fixed $c>0$. Rotation derivatives
are immediate. For $t>0$, writing $u=u_0+t\sqrt\kappa/r_0$, we have
\begin{equation}
 \partial_p y'(t)=\frac p{\sqrt\kappa}(u-u_0)\frac{Y(u)}{|Y(u)|^2}
 \longrightarrow n_+ .
\end{equation}
For $t<0$ the limit is $n_-$. For all $|t|\le h$ this derivative
is $O(\kappa^{-1/2})$, and for $|t|\ge h/N^2$ it is uniformly
bounded by~\eqref{eq:logbounds}. Integration gives the position
assertion, since $|\partial_p y(0)|\le C r_0/\kappa$.
These same formulas give, through order two in the indicated
parameters, the crude bounds
\begin{equation}\label{eq:logcrude}
 |\partial^j y(t)|\le C N^2 |y(t)|,\qquad
 |\partial^j y'(t)|\le C N^2,\qquad 0\le j\le2 .
\end{equation}
For instance use $|u-u_0||Y'|\le C R$ and
$|u-u_0|^2|Y''|\le C R$ in the position derivatives, and
$|Y'''|\le C|Y'|/R^2$ in the velocity derivatives.

The central relative phase has a density. For $\rs>0$ in the variables
$(N^{1/\rs}y(0),y'(0))$ it is smooth and bounded independently of $N$.
For $\rs=0$ its density in unscaled variables is bounded by $\exp(CN)$.
To compute the Jacobian write $y=rA$, $y'=qA+vB$ with $v>0$.
Taking polar coordinates first in $y$ and then in the component
of $y'$ orthogonal to $A$, we find
\begin{align}
 \dd y\dd y'&=r^{\rdim-1}v^{\rdim-2}\dd r\dd q\dd v\dd A\dd B,\notag\\
 \frac{\dd q}{\dd t}
 &=\frac{|y'|^2+\kappa r^{-\rs}}r
   -\frac{(y\cdot y')^2}{r^3}
 =\frac{v^2+\kappa r^{-\rs}}r .
\end{align}
Here $\dd B$ is surface measure on the unit sphere in $A^\perp$,
counting measure if $\rdim=2$. The section $q=0$ is crossed just
once. Parametrize it by $r_0,v,A,B$, then follow the flow for time
$\tau$. Its Jacobian in these variables and $\tau$ equals
\begin{equation}
 r_0^{\rdim-2}v^{\rdim-2}(v^2+\kappa r_0^{-\rs}).
\end{equation}
Indeed at $\tau=0$ only the time column contributes in the $q$
row. For general $\tau$ all columns, including the velocity of the
flow, are transported by the differential of a volume preserving
map. The dependence of $\tau$ on the section variables adds multiples
of this last column. For $\rs>0$ we have
\begin{align}
 \left|\frac{\partial(r_0,v)}{\partial(p,\eta)}\right|
 &=\left|\det\begin{pmatrix}
 -2r_0/(\rs p)&-r_0/(\rs\eta)\\
 \sqrt{1-\eta}&-p/(2\sqrt{1-\eta})
 \end{pmatrix}\right|\notag\\
 &=\frac{r_0}{\rs\sqrt{1-\eta}}
   +\frac{r_0\sqrt{1-\eta}}{\rs\eta}
 =\frac{r_0}{\rs\eta\sqrt{1-\eta}} .
\end{align}
Multiplying by $\partial_{u_0}\tau=r_0/p$ and the section Jacobian gives a quantity comparable to
$r_0^\rdim\asymp N^{-\rdim/\rs}$. In the rescaled variables the
map itself is independent of $N$. For $\rs=0$ the full Jacobian
with respect to $p,b,A,B,u_0$ is
\begin{align}
 &r_0^{\rdim-2}(\sqrt\kappa b)^{\rdim-2}\kappa(1+b^2)
 \frac{p r_0}{\kappa}\sqrt\kappa\frac{r_0}{\sqrt\kappa}\notag\\
 &\qquad=p(1+b^2)r_0^\rdim(\sqrt\kappa b)^{\rdim-2}\ge e^{-CN}.
\end{align}
The changes from $n_-,n_+$ to the frame and $\theta$, and from
$\theta$ to $\eta$ or $b$, are smooth with smooth inverses on
finitely many charts covering the chosen compact sets. This proves
the asserted density bounds.

\smallskip
\noindent\phantomsection\label{sec:triple}\emph{Three particles on the line.}\enspace Suppose $\rdim=1$ and $0<\rs<1$. For this computation the internal length
and time are both measured in units $(\lambda/N)^{1/\rs}$.
The equations are then
\begin{equation}
 X_i''=\sum_{j\ne i}\Force_\rs(X_i-X_j),\qquad 1\le i\le3 .
\end{equation}
The positions and velocities have sum zero. Starting at $(-1,0,1)$
with zero velocities gives $(-r,0,r)$, where
\begin{equation}
 r''=c r^{-\rs-1},\quad c=1+2^{-\rs-1},\quad
 r(0)=1,\quad r'(0)=0,\quad (r')^2=2c(1-r^{-\rs})/\rs .
\end{equation}
In a neighborhood of this phase all pair distances are comparable
to $1+|t|$ and the limiting velocity vectors $U_\pm$ exist and
depend differentiably on the phase. Indeed, fix $a_0>0$ smaller
than a quarter of $\sqrt{2c/\rs}$. At sufficiently large fixed $T$
both consecutive position gaps divided by $T$ and both consecutive
velocity gaps exceed $2a_0$ on the reference solution. This persists
on shrinking the neighborhood, by continuous dependence up to $T$.
While the velocity gaps exceed $a_0$ we have, for $t\ge T$,
\begin{align}
 X_{i+1}(t)-X_i(t)&\ge2a_0T+a_0(t-T)\ge a_0t,\notag\\
 |X_i'(t)-X_i'(T)|&\le2\int_T^t(a_0v)^{-\rs-1}\dd v
 \le\frac{2T^{-\rs}}{\rs a_0^{\rs+1}} .
\end{align}
Choosing $T$ so that the last bound is less than $a_0/2$ rules out
a first time of equality. Apply also time reversal. The velocities
are bounded and converge, uniformly in this neighborhood.
For a variation $Z$ of the positions in a unit direction of the
initial phase, $Z''=L(t)Z$ with $|L(t)|\le C(1+t)^{-\rs-2}$ on
the positive half-line. Consequently
\begin{align}
 \frac{|Z(t)|}{1+t}
 &\le 1+C\int_0^t\frac{t-v}{1+t}(1+v)^{-\rs-1}
          \frac{|Z(v)|}{1+v}\dd v
 \le \exp\left(C\int_0^t(1+v)^{-\rs-1}\dd v\right),\notag\\
 \sup_{u\ge t}|Z'(u)-Z'(t)|
 &\le C\int_t^\infty(1+v)^{-\rs-1}\dd v\le C(1+t)^{-\rs}.
\end{align}
We used Gronwall's inequality after bounding $(t-v)/(1+t)$ by one.
Uniform convergence of these derivatives proves the assertion on
both half-lines.

Vary the initial positions in the direction $(1,-2,1)$. The
variation at time $t$ is $a(t)(1,-2,1)$ with
\begin{equation}\label{eq:mode}
 a''=-k r^{-\rs-2}a,\qquad k=3(\rs+1),\qquad a(0)=1,\quad a'(0)=0 .
\end{equation}
Indeed the derivative of the force on the line is
$-(\rs+1)|x|^{-\rs-2}$. For $\xi=(1,-2,1)$ the two outside
positions have equal variations, and thus
\begin{equation}
 \left(\sum_{j\ne i}|X_i-X_j|^{-\rs-2}(\xi_i-\xi_j)\right)_{i=1}^3
 =r^{-\rs-2}(3,-6,3)=3r^{-\rs-2}\xi .
\end{equation}
We claim $a'(+\infty)\ne0$. The solution with $k$ replaced by
$k_*=(3\rs+2)c$ and the same initial conditions is
\begin{equation}
 b(t)=\frac{(3\rs+2)r^{-\rs}-2(\rs+1)}\rs .
\end{equation}
Indeed $(r^{-\rs})''=2c(\rs+1)r^{-\rs-2}-c(3\rs+2)r^{-2\rs-2}$.
Moreover $k<k_*$ is equivalent to $2^{\rs+1}<3\rs+2$, which follows
by convexity on $[0,1]$. The function $b$ has exactly one zero.
By Sturm comparison $a$ has at most one positive zero. Explicitly,
if $a$ had a first zero, $b$ must have vanished strictly before it,
since $(ab'-a'b)'=(k-k_*)r^{-\rs-2}ab$ is negative while both are
positive. Between two successive zeros of $a$ the same Wronskian
identity forces a zero of $b$.

If $a'(+\infty)=0$, then $a$ is bounded. Indeed on a sufficiently
late half-line the integral equation
\begin{equation}
 u(t)=1-k\int_t^\infty(v-t)r(v)^{-\rs-2}u(v)\dd v
\end{equation}
is a contraction on bounded functions. Indeed
\begin{align}
 k\int_t^\infty(v-t)r(v)^{-\rs-2}\dd v
 &\le C\int_t^\infty v^{-\rs-1}\dd v\le Ct^{-\rs},\notag\\
 |u'(t)|&\le k\|u\|_\infty\int_t^\infty r(v)^{-\rs-2}\dd v
 \le Ct^{-\rs-1}.
\end{align}
In particular $u\to1$. For $T$ so large that $u>1/2$ on $[T,\infty)$
the solution $v(t)=u(t)\int_T^t u(\tau)^{-2}\dd\tau$ satisfies
\begin{equation}
 uv'-u'v=1,\qquad v'=u'\int_T^t u(\tau)^{-2}\dd\tau+1/u
 \longrightarrow1.
\end{equation}
Hence $a'(+\infty)=0$ would force $a$ to be a multiple of $u$
on this interval. In particular $ab'-a'b$ would vanish at infinity
as well as at zero. Integrating~\eqref{eq:mode} and the Wronskian
identity would give
\begin{equation}
 \int_0^\infty r^{-\rs-2}a\dd t=0,\qquad
 \int_0^\infty r^{-\rs-2}a b\dd t=0 .
\end{equation}
The first equality forces a sign change at some $t_0>0$.
Since $b$ is strictly decreasing and there is no other positive
zero of $a$, the two equalities imply
\begin{equation}
 0=\int_0^\infty r^{-\rs-2}a(t)(b(t)-b(t_0))\dd t>0,
\end{equation}
a contradiction. This proves the claim.

A small nonzero displacement therefore gives three nonzero limiting
velocities at $+\infty$. Their sum is zero, so no two are opposites.
At $-\infty$ the velocities are their negatives by time reversal.
Take a smooth law on a sufficiently small neighborhood of this
displaced phase in the mean-zero subspace, invariant under reversing
velocities. Thus for a uniformly chosen member the laws of $U_-$
and $-U_+$ agree and the support of $U_-$ is disjoint from its
negative. In physical units the analogue of~\eqref{eq:tails} holds
with the corresponding limiting velocities by the preceding estimates.

\subsection{The interaction between the groups}\label{sec:many}
Take $N=mn$, and $n$ independent groups as above. In what follows
$U_-$ denotes the limiting incoming velocity of a randomly selected
member in the center frame, thus $\pm p n_-$ with equal probabilities
for pairs. By construction $S U_+$ has the same law. Set
\begin{equation}\label{eq:fixed}
 f^\circ=\operatorname{law}(C,P+U_-).
\end{equation}
This law is independent of $\lambda$, smooth and compactly supported.
For pairs it has the asserted rotational invariance. For pairs as
well as triples choose the radii of the center and boost laws small
enough that the support of $C+P+U_-$ is disjoint from its image under
$S$. For pairs this follows from the two narrow caps, for triples
from Section~\ref{sec:triple}. Fix a small $\lambda>0$. By the local
existence argument in Section~\ref{sec:local}, for sufficiently small
$\lambda$ the continuum solution from~\eqref{eq:fixed} at time one
is supported in position in a fixed small neighborhood of the first
set, still disjoint from its image. Choose $\phi\in C_c^\infty$ with
values in $[0,1]$, equal to one there and with support disjoint from
its image. We use~\eqref{eq:two} with $T=1$.

\smallskip
\noindent\emph{Choosing the centers.}\enspace First restrict each group's parameters to compact subsets of their
positivity sets, with probability tending to one as the compact
sets increase. Use the same restrictions in each group. In particular
keep $C,P$ in concentric closed balls strictly inside their supports.
We take limits first with the restrictions fixed. For $\rs>0$ choose
\begin{equation}
 h=N^{-H},\qquad B=N^{-D},\qquad 1/\rdim<D<H<1/\rs .
\end{equation}
For $\rs=0$ take $D=3,H=1000$. Condition on all center distances
being greater than $8B$. This costs at most $(1-C N B^\rdim)^{-n}$
in density by inserting one group at a time. More generally, on
deleting any fixed $j$ groups, the ratio of the separation
probabilities for the reduced and full samples is at most
$(1-C N B^\rdim)^{-j}=1+o(1)$. For $\rs=0$ require in addition that each of two fixed small balls
about $\pm r e_1$ and of two about $\pm r e_\rdim$, strictly inside the
center ball, contain at least $c n$ centers. Choose $r>0$ fixed
and $c>0$ smaller than half the least of the four probabilities.
This costs a factor $1+o(1)$ by the law of large numbers and
$N^2B^\rdim=o(1)$. For $\rs>0$ impose also
\begin{equation}\label{eq:count}
 \#\{l\ne i: |C_l-C_i|\le R\}\le C_0(NR^\rdim+\log N)
 \quad(B\le R\le R_0)
\end{equation}
for all $i$, with $R_0$ greater than the diameter. The additional
conditional probability tends to one. Indeed for any fixed subset
of $j+1$ indices, now allowing $j<n$ to vary, deletion bounds its
density relative to independent restricted centers by
$(1-CNB^\rdim)^{-j-1}$. The probability of at least $j$ neighbors of
a given center is at most
$2(C' N R^\rdim/j)^j$ by a union bound and $\binom nj\le(en/j)^j$.
Take $j$ a sufficiently large multiple of $NR^\rdim+\log N$ and sum
over centers and dyadic radii. Doubling the radius treats all radii.

On $[-h,h]$ compare the exact motion to the isolated motions
$\widehat x_{i,a}(t)=C_i+tP_i+y_{i,a}(t)$, with $a$ the member of
the group and $y_{i,a}$ its relative position. Up to a displacement
$O(h)$ from each center the external accelerations have bound $A_N$
and their spatial derivatives have row sum bounded by $L_N$, where
for $\rs>0$ we can take
\begin{equation}
 A_N=C(1+\log N)^2
       (1+B^{\rdim-\rs-1}+N^{-1} B^{-\rs-1}),\qquad L_N=C A_N/B .
\end{equation}
Indeed $h=o(B)$, so the distance of members of distinct groups
is comparable to the corresponding center distance. Summing over
annuli of radii $R=2^j B$ up to the diameter and using~\eqref{eq:count},
we bound each external acceleration in modulus by
\begin{equation}
 \frac CN\sum_{l\ne i}|C_i-C_l|^{-\rs-1}
 \le C\sum_R\left(R^{\rdim-\rs-1}+\frac{\log N}{NR^{\rs+1}}\right)
 \le A_N .
\end{equation}
Differentiation costs at most $C/B$ in row sum, including the
derivative in the position of the particle experiencing the force.
Thus
\begin{equation}
 hA_N+h^2L_N
 \le C(1+\log N)^2(1+h/B)
 \left(h+\frac hB B^{\rdim-\rs}+\frac{h/B}{NB^\rs}\right)=o(1),
\end{equation}
since $h/B=N^{D-H}$ and $NB^\rs=N^{1-D\rs}$.
For the logarithm the derivative of order $0\le j\le4$ has row sum
at most $C_j B^{-1-j}\le C_j N^{15}$. Take $A_N=L_N=N^{20}$.
Here and below an external acceleration includes all other groups.

\begin{lemma}\label{lem:perturb}
For $|t|\le h$ the exact trajectories starting from the same central
phases satisfy
\begin{equation}\label{eq:motion}
 |x_{i,a}(t)-\widehat x_{i,a}(t)|\le C t^2 A_N,\qquad
 |v_{i,a}(t)-\widehat v_{i,a}(t)|\le C |t| A_N .
\end{equation}
At fixed internal phases the errors in $(x/h,v)$ have Lipschitz
constant $O(h^2 L_N)$ in all the $(C_i/h,P_i)$ with the maximum norm,
on the allowed set.
\end{lemma}
\begin{proof}
It suffices to work for $t\ge0$. The derivative of the internal
acceleration is bounded up to small relative errors in the distances
by
\begin{equation}
 M(t)=
 \begin{cases}
 C\ell^\rs/(\ell+t)^{\rs+2},&\rs>0,\quad\ell=N^{-1/\rs},\\
 C\kappa/(r_0^2(1+u)^2\log(2+u)),&\rs=0,\quad u=t\sqrt\kappa/r_0 .
 \end{cases}
\end{equation}
Use the individual $r_0$ of each pair. In one group let $E(t)$
be the maximum position error over its members. Up to a first exit
from small relative errors in the internal distances and from
a sufficiently large fixed multiple of $h$ about the center,
integration twice gives
\begin{align}
 E(t)&\le\int_0^t(t-v)(A_N+M(v)E(v))\dd v,\notag\\
 \frac{E(t)}{t^2}&\le\frac{A_N}2+
 \int_0^t\frac{(t-v)v^2M(v)}{t^2}\frac{E(v)}{v^2}\dd v .
\end{align}
The quotient is bounded near zero for fixed $N$ since the initial
error and its derivative vanish. The kernel is bounded by $vM(v)$.
For $\rs>0$ Gronwall's inequality applies uniformly since
\begin{equation}
 \int_0^h vM(v)\dd v
 \le C\int_0^\infty\frac{u\dd u}{(1+u)^{\rs+2}}
 =\frac C{\rs(1+\rs)} .
\end{equation}
For $\rs=0$, put $t_*=U r_0/\sqrt\kappa$. We use separately
\begin{align}
 \int_0^{t_*}vM(v)\dd v
 &\le C\int_0^U\frac{u\dd u}{(1+u)^2\log(2+u)}=:C_U,\notag\\
 \int_{t_*}^t\frac{(t-v)v^2M(v)}{t^2}\dd v
 &\le\frac C{\log(2+U)}\int_{t_*}^t\frac{t-v}{t^2}\dd v
 \le\frac{C}{2\log(2+U)}\quad(t\ge t_*).
\end{align}
Fix $U$ so that the last bound is at most $1/2$. On $t\le t_*$
Gronwall gives $E(t)/t^2\le A_N e^{C_U}/2$. Splitting the integral
at $t_*$ for larger times, we obtain, up to the exit time,
\begin{equation}
 \sup_{0<v\le t}\frac{E(v)}{v^2}
 \le (1+C_U)e^{C_U}A_N+\frac12\sup_{0<v\le t}\frac{E(v)}{v^2}.
\end{equation}
Thus in either case $E(t)\le C A_N t^2$, and for each member
\begin{equation}
 |v_{i,a}(t)-\widehat v_{i,a}(t)|
 \le A_N t+C A_N\int_0^t v^2 M(v)\dd v\le C A_N t.
\end{equation}
The bound on $E$ is $o(h)$, while the isolated displacements are
$O(h)$. Relative to the least internal distance the bound is at
most $C h A_N$ for positive powers and $C h A_N/\sqrt\kappa$ for
the logarithm, by the lower bounds $c(\ell+t)$ and
$c(r_0+t\sqrt\kappa)$, respectively. Both tend to zero.
This excludes a first exit and proves~\eqref{eq:motion}.

For differences with the same internal phases the isolated relative
positions agree. The forcing difference is bounded by $C L_N$ times
the maximum position difference. This estimate holds even between
two allowed configurations whose segment is not allowed, since
\begin{equation}
 |\Force_\rs(x)-\Force_\rs(y)|
 \le C|x-y|(|x|^{-\rs-2}+|y|^{-\rs-2})
\end{equation}
by splitting at $|x-y|=\min(|x|,|y|)/2$. Write $\Delta$ for
the difference of two samples. Put $e=x-\widehat x$ and
$D_0=\max_i(|\Delta C_i|/h+|\Delta P_i|)$.
The internal force differences involve only $\Delta e$, since
$\Delta\widehat x_{i,a}=\Delta C_i+t\Delta P_i$ is independent
of $a$. With $\|\cdot\|_\infty$ taken over all members and
$0\le t\le h$, the preceding estimates with source
$C L_N\|\Delta x\|_\infty$ give
\begin{align}
 \|\Delta e\|_\infty+h\|\Delta e'\|_\infty
 &\le C h^2 L_N\|\Delta x\|_\infty\notag\\
 &\le C h^2 L_N(hD_0+\|\Delta e\|_\infty).
\end{align}
Absorb the last term since $h^2 L_N=o(1)$ and divide by $h$.
Time reversal gives the other half.
\end{proof}

\smallskip
\noindent\emph{The marginal of one particle from each of several groups.}\enspace Let $Q_N^\circ$ denote the law~\eqref{eq:two} after conditioning
and permuting. For a fixed $k$, condition further on the $k$
sampled labels being from different groups. Write $\nu_{N,k}$ for
their joint law, including the fair choice of branch. For suitable
restrictions increasing sufficiently slowly we have
\begin{equation}\label{eq:dom}
 \nu_{N,k}\le(1+o(1))(f^\circ)^{\otimes k}
 \quad\text{for every fixed }k .
\end{equation}
To prove this keep the $k$ selected internal phases and member indices
fixed and vary the $k$ center and boost variables only. Reflect these
variables as well on the second branch. Write $w$ for the limiting
velocity of the member relative to its center, using $S U_+$ on
the second branch. At the endpoint replace each selected center
and boost by $(C_*,P_*)=(x,v-w)$. In unscaled variables the change
is $o(1)$ by~\eqref{eq:tails} and~\eqref{eq:motion}. In variables
$(C/h,P)$ it is a translation followed, up to an error of Lipschitz
constant $o(1)$, by the shear $(c,p)\mapsto(c\pm p,p)$, by
Lemma~\ref{lem:perturb}. More precisely, let $F$ be this map
in the scaled variables $z$, and $L$ the product of the $k$ shears.
On each allowed section
\begin{align}
 |F(z)-F(\tilde z)|&\ge(\|L^{-1}\|^{-1}-C_k h^2L_N)|z-\tilde z|,\notag\\
 |\det DF(z)|&=|\det L|\,|\det(I+L^{-1}(DF(z)-L))|
                 =1+O_k(h^2 L_N)
\end{align}
almost everywhere. In the second line we may work at density points
of the section, where the Lipschitz bound controls the differential
of the smooth flow map in every direction. Thus we can change
variables on the section. Rescaling the centers cancels from the
Jacobian. Write $g$ for the unrestricted joint density of $C,P$,
$\mu$ for the law of $U_-$, $a$ for the probability of the compact
restriction in one group, and $p_j$ for the separation probability
of $j$ independent restricted groups, keeping $B$ fixed. On the
selected compact sets $g(C,P)/g(C_*,P_*)=1+o(1)$ by positivity.
Estimating both branches in the same way, we find that for any
nonnegative bounded test $\Psi$,
\begin{align}
 \int\Psi\dd\nu_{N,k}
 &\le \frac{(1+o(1))p_{n-k}}{a^k p_n}
 \int\Psi((x_i,v_i)_{i=1}^k)
 \prod_{i=1}^k g(x_i,v_i-w_i)\dd x_i\dd v_i\dd\mu(w_i)\notag\\
 &\le \frac{1+o(1)}{a^k}\int\Psi\dd(f^\circ)^{\otimes k}.
\end{align}
Indeed we retained separation only among the unselected centers
after the change of variables. The count restriction costs $1+o(1)$
in the normalization. We dropped the compact restrictions on the
selected groups, retaining their normalizations $a^{-k}$, before
averaging the internal parameters and the member indices. The law
of $w_i$ is then $\mu$ on either branch. The last line follows by
deletion and~\eqref{eq:fixed}.
This proves~\eqref{eq:dom} by diagonal choice, for example imposing
the first $j$ inequalities to accuracy $1/j$ at the $j$-th step.
All endpoint phases lie in a fixed compact subset of
$\{f^\circ>0\}$ at each stage for large $N$. Indeed the support of
the relative limiting velocity convolved with the interior boost
ball is contained in the positivity set, and the restricted displacements
stay strictly inside this ball. We can and do take the logarithm of
the reciprocal minimum of $f^\circ$ on these compact sets to be
$o(\log N)$ for $\rs>0$ and $o(N)$ for $\rs=0$.

The probability of any repetition of groups is at most
$\binom{k}{2}(m-1)/(N-1)$. Thus~\eqref{eq:dom} gives convergence in
total variation of all fixed marginals. Velocities are bounded.
At either endpoint, distances within groups are comparable to $h$
by~\eqref{eq:tails}, its analogue for triples,~\eqref{eq:motion}
and the lower bound on limiting velocity gaps. Their total energy
contribution is $O(N^{-1}h^{-\rs})=o(1)$ for positive powers and
$O(N^{-1}|\log h|)$ for the logarithm.
For the other groups use comparability with center distances.
For $\rs>0$ and fixed $\epsilon>0$, summing~\eqref{eq:count} on
dyadic annuli as before yields
\begin{equation}
 \frac1N\sum_{l\ne i}
 \frac{\ind_{|C_i-C_l|\le 2\epsilon}}{|C_i-C_l|^\rs}
 \le C\sum_{B\le R\le 2\epsilon}
 \left(R^{\rdim-\rs}+\frac{\log N}{N R^\rs}\right)
 \le C\left(\epsilon^{\rdim-\rs}+\frac{\log N}{N B^\rs}\right).
\end{equation}
For $\rs=0$ the expected contribution below distance $\epsilon$
is at most
\begin{equation}
 C\int_0^{2\epsilon}(1+|\log r|)r^{\rdim-1}\dd r
 \le C\epsilon^\rdim(1+|\log\epsilon|)
\end{equation}
by deletion of two centers. To handle the truncated energy put
$G_{ij}=\g_\rs(x_i-x_j)$ with the radius replaced by
$\max\{|x_i-x_j|,\epsilon\}$. On the common compact support this
is bounded. By symmetry
\begin{align}
 \E\left[\frac1{N^2}\sum_{i<j}G_{ij}\right]
 &=\frac{N-1}{2N}\E G_{12},\notag\\
 \E\left[\left(\frac1{N^2}\sum_{i<j}G_{ij}\right)^2\right]
 &=\frac{\binom N2\binom{N-2}2}{N^4}\E[G_{12}G_{34}]
     +O_\epsilon(N^{-1}).
\end{align}
Here at most $C N^3$ terms have repeated indices. Four-label
convergence makes the variance tend to zero, and the same argument
with two labels applies to the kinetic energy. Letting $N\to\infty$
and then $\epsilon\downarrow0$ gives convergence of energy in mean
by the preceding bounds and local integrability of $\g_\rs$.
The second spatial moments are bounded at both endpoints. Hence
energy conservation and, in the logarithmic case, the moment
estimate following~\eqref{eq:vp} give
\begin{equation}
 \E\left[\sup_{|t-1|\le h}\frac1N\sum_i |v_i(t)|^2\right]
 \le C\big(1+\E|H_N^\lambda|\big)\le C .
\end{equation}
The error in~\eqref{eq:time} thus tends to zero.

\subsection{The entropy of the full law and of its marginals}\label{sec:jointentropy}
We have already seen why two uniformly chosen labels typically do not belong to the same group. In estimating the entropy it is important to distinguish the two effects of forgetting the grouping. For the full law, it reduces the entropy by an amount of order $N\log N$. For a fixed marginal, we have to estimate the contribution of the exceptional choices of labels which sample a group more than once.
For $\rs>0$ the joint density at the central time before permutation
is at most
\begin{equation}
 \exp(O(N))\,N^{\rdim(m-1)n/\rs} .
\end{equation}
Indeed each group has $m-1$ relative positions at scale $N^{-1/\rs}$
and the remaining density and the linear changes of variables
cost bounded factors per group. Conditioning costs $\exp(O(N))$.
For $\rs=0$ use $\exp(CN^2)$ instead. For a given partition into
groups, the central law and its relative density under the full
permutation average are understood with a uniform ordering within
each group. Different partitions have disjoint supports at the
central time, since within-group diameters are $o(B)$ and center
distances exceed $8B$. There are
\begin{equation}
 M_N=\frac{N!}{n!(m!)^n},\qquad
 \log M_N=\frac{m-1}{m}N\log N+O(N)
\end{equation}
partitions. The upper density bound after permutation is therefore
divided by $M_N$. Volume preservation transfers it to either endpoint
and hence to the mixture. Conversely the total volume of the central
support is at most
$C^N M_N N^{-\rdim(m-1)n/\rs}$ for $\rs>0$, and $C^N M_N\exp(-cN^2)$
for $\rs=0$, by the position constraints. The two images have at most
twice that volume. Write $V$ for the volume of the endpoint union,
$M$ for the upper density bound after permutation, and $b_N$ for
the positive minimum of $f^\circ$ on the compact sets chosen above.
By Jensen's inequality on the union,
\begin{equation}
 -\log V-N\log\|f^\circ\|_\infty
 \le \cH(Q_N^\circ\mid(f^\circ)^{\otimes N})
 \le \log M+N\log(1/b_N).
\end{equation}
Consequently for $\rs>0$
\begin{align}
 \cH(Q_N^\circ\mid(f^\circ)^{\otimes N})
 &=\frac{\rdim(m-1)n}{\rs}\log N-\log M_N+o(N\log N)\notag\\
 &=\frac{m-1}{m}\left(\frac{\rdim}{\rs}-1\right)N\log N+o(N\log N).
\end{align}
For $\rs=0$ the lower and upper bounds are respectively at least
$cN^2-O(N\log N)$ and at most $CN^2+o(N^2)$. This proves
\eqref{eq:paircost} and its logarithmic counterpart for $Q_N^\circ$.

We will also use the following bound before permuting the groups.
For a fixed number $j$ of whole groups the relative entropy of their
law with respect to $(f^\circ)^{\otimes mj}$ is $O_j(\log N)$ if
$\rs>0$, and $O_j(N)$ if $\rs=0$. Indeed write $P$ for the
unpermuted endpoint law, $P^{(j)}$ for its marginal on $j$ groups,
$J=\lfloor n/j\rfloor$ and $P_*$ for its marginal on the first
$jJ$ groups. By projection and exchangeability of groups,
\begin{align}
 \cH(P\mid(f^\circ)^{\otimes N})
 &\ge \cH(P_*\mid(f^\circ)^{\otimes mjJ})\notag\\
 &=\cH(P_*\mid(P^{(j)})^{\otimes J})
    +J\cH(P^{(j)}\mid(f^\circ)^{\otimes mj}).
\end{align}
The left side is $O(N\log N)$ or $O(N^2)$ by the unpermuted upper
bounds. Discard the nonnegative first term and divide by $J$.
Projection to any prescribed members decreases entropy, so by
convexity over the choices of labels, for $\rs>0$,
\begin{align}
 \cH(Q_{N,k}^\circ\mid(f^\circ)^{\otimes k})
 &\le \cH(\nu_{N,k}\mid(f^\circ)^{\otimes k})
       +C_k\frac{\log N}N\notag\\
 &\le \log(1+o(1))+C_k\frac{\log N}N=o(1)
\end{align}
by~\eqref{eq:dom}. For $\rs=0$ we need one further estimate.

\smallskip
\noindent\phantomsection\label{sec:logpair}\emph{The two-particle marginal for the logarithmic potential.}\enspace Suppose $\rdim\ge2$, $\rs=0$. The probability of sampling two different
complete pairs among $k$ labels is $O_k(N^{-2})$, so the preceding
entropy bound suffices in that case. We show that the law of a
complete pair and one member of each of $k-2$ other prescribed
pairs has relative entropy $o(N)$. This is where the interaction
between pairs is useful. The relative position and velocity of an
isolated pair are almost collinear to exponential accuracy. The
variation of the force of one additional pair across the observed
pair suffices to resolve this degeneracy.

Work at $h$. Reversal of time and orthogonal changes give the other
case. Denote the complete pair by $i$, an unobserved pair by $l$,
and put $D=C_i-C_l$. Write $y$ for the isolated half difference
of the first pair, $Y$ for its actual half difference and $w=p n_+$.
At fixed $\theta$ use $n_+$ and a perpendicular unit vector to
parametrize the frame, in smooth coordinate patches. Explicitly
$n_- =-(\cos 2\theta)n_+ +(\sin 2\theta)\omega$ with
$\omega\perp n_+$, $|\omega|=1$. Use a smooth orthonormal basis of
$n_+^\perp$ on the cap. The coordinates of $\omega$ in that basis
are held fixed. The transformation from $(n_+,n_-)$ has bounded
density in these charts since $\sin 2\theta$ is bounded below.
Use as variables
\begin{equation}\label{eq:vars}
 (C_j,P_j)_{j\ {\rm observed}},\qquad w,\qquad C_l .
\end{equation}
There are $2dk$ real variables. The remaining parameters are
integrated out at the end. Replace $w$ locally by $W=y'(h)$.
This is a change with derivative tending uniformly to the identity
by~\eqref{eq:tails} and the derivative estimates following it.
Use finitely many convex patches in a slightly larger shell and
cap. For fixed remaining parameters denote the isolated position
$y(h)$ in these coordinates by $G(W)$. We have
\begin{equation}\label{eq:Glog}
 DG=h(I+o(1)),\qquad |D^2G|\le C N^{10} h .
\end{equation}
This follows from~\eqref{eq:logcrude}, $|y(h)|\le Ch$ and the
inverse derivative formula.

We give the estimates needed for the Jacobian, including their
uniformity at the exponentially small turning radius. In the
following bounds derivatives are in the variables~\eqref{eq:vars}
before replacing $w$. They hold on slightly enlarged parameter
sets with separations $>4B$. For each pair the position and velocity
errors of~\eqref{eq:motion} and their first two derivatives are
bounded by $C N^{200}t^2$ and $C N^{200}t$, respectively, for
$0\le t\le h$. Here are details. Each internal difference of forces
has the form $I=\kappa(\Force_0(y+e)-\Force_0(y))$ with $e$ a
relative error. Write $K=\Force_0$, $Y=y+e$, and use a unit
directional derivative $\partial$ in the selected variables.
Subtracting the two chain rules gives
\begin{align}
 \kappa^{-1}\partial I
 &=DK(Y)\partial e+(DK(Y)-DK(y))\partial y,\notag\\
 \kappa^{-1}\partial^2 I
 &=DK(Y)\partial^2 e+(DK(Y)-DK(y))\partial^2 y\notag\\
 &\quad+(D^2K(Y)-D^2K(y))[\partial y,\partial y]\notag\\
 &\quad+2D^2K(Y)[\partial y,\partial e]+D^2K(Y)[\partial e,\partial e].
\end{align}
Use $|D^j K(y)|\le C_j |y|^{-1-j}$, $|e|=o(|y|)$, and
$\kappa |y|^{-2}\le C M$ with $M$ from Lemma~\ref{lem:perturb}.
By~\eqref{eq:logcrude} it follows that
\begin{align}
 |\partial I-\kappa DK(Y)\partial e|
 &\le C M N^2|e|,\notag\\
 |\partial^2 I-\kappa DK(Y)\partial^2 e|
 &\le C M\big(N^4 |e|+N^2|\partial e|+|\partial e|^2/|y|\big).
\end{align}
The external derivatives are bounded by $N^{20}$ times the sums
of the maximum position variations and, at second order, the square
of the first ones. For $j=1,2$ set
\begin{equation}
 E_j=\max_{i,a}\sup_{0<t\le h}
 t^{-2}|\partial^j(x_{i,a}(t)-\widehat x_{i,a}(t))|.
\end{equation}
The isolated position derivatives are bounded by $C(1+N^2h)$.
Using $M(t)t^2\le C$ and $|e|\le CN^{20}t^2$, the integral
estimate in Lemma~\ref{lem:perturb} first gives
\begin{equation}
 E_1\le C N^{22}+C N^{20}(1+N^2h+h^2 E_1)\le C N^{50},
\end{equation}
where we absorbed the last term since $N^{20}h^2=o(1)$.
Use now $|y|\ge ct/\sqrt N$ to estimate
\begin{align}
 M\big(N^4|e|+N^2|\partial e|+|\partial e|^2/|y|\big)
 &\le C M t^2\big(N^{24}+N^{52}+N^{101}t\big)
 \le C N^{101},\notag\\
 E_2&\le C N^{101}+C N^{20}(1+h^2 E_2)
 \le C N^{200}.
\end{align}
Here the first position derivatives are bounded since $h^2E_1=o(1)$.
Integration of the same bounds for the accelerations gives the
asserted velocity estimates.

Fix a small $\delta>0$ and restrict to
\begin{equation}\label{eq:anglelog}
 |D|>\delta,\qquad |D\cdot w|>\delta .
\end{equation}
The derivative in $C_l$ of the external relative acceleration of
pair $i$ is, uniformly on $[0,h]$,
\begin{equation}\label{eq:tide}
 -\frac{2\lambda}N D^2\Force_0(D)[\,\cdot\,,y(t)]
       +O_\delta(N^{250}h^2).
\end{equation}
Indeed, write $X_i$ for the actual center of pair $i$, and
$D_a=X_i-x_{l,a}$ for $a=1,2$. Each $D_a=D+O(h)$.
Differentiating the isolated translation of pair $l$ in the
direction $\xi$, $|\xi|=1$, contributes
\begin{align}
 &-\frac{\lambda}{2N}\sum_{a=1}^2
 \big(DK(D_a+Y)-DK(D_a-Y)\big)\xi\notag\\
 &\quad=-\frac{\lambda}{2N}\sum_{a=1}^2
 \int_{-1}^1 D^2K(D_a+uY)[\xi,Y]\dd u\notag\\
 &\quad=-\frac{2\lambda}N D^2K(D)[\xi,y]
       +O_\delta\left(\frac{h|Y|+|Y-y|}N\right).
\end{align}
We used $|D|>\delta$ and $|Y|\le Ch$. Since
$|Y-y|\le C N^{20}h^2$, the displayed error is admissible.
All derivatives through the position errors, including those of
other groups, cost at most $CN^{20}N^{200}h^2$ by the row bound.

The derivative of the internal acceleration with respect to $C_l$
is a matrix times $\partial_{C_l}Y$, with bound $M$ on the matrix.
By~\eqref{eq:tide} and the integral estimate in the proof of Lemma~\ref{lem:perturb}, applied with source bounded by $C_\delta h/N$, the derivative of
$Y$ is bounded by $C_\delta t^2 h/N$. Its contribution through
the internal force to the velocity derivative is $o_\delta(h^2/N)$,
since
\begin{equation}
 \frac1h\int_0^h t^2 M(t)\dd t
 \le C\int_0^1\frac{\dd u}{\log(2+hu\sqrt\kappa/r_0)}=o(1)
\end{equation}
by~\eqref{eq:logbounds} and dominated convergence. Integration
once more costs at most $h$. To integrate the leading term
in~\eqref{eq:tide}, use~\eqref{eq:tails} and the uniform bound
$|y(hu)|\le Ch$ to obtain
\begin{align}
 \frac1{h^2}\int_0^h y(t)\dd t
 &\longrightarrow w\int_0^1 u\dd u=\frac w2,\notag\\
 \frac1{h^3}\int_0^h(h-t)y(t)\dd t
 &\longrightarrow w\int_0^1 (1-u)u\dd u=\frac w6 .
\end{align}
Since $N^{250}h^2=o(h/N)$ the result is
\begin{align}
 \partial_{C_l}Y'(h)&=-\lambda h^2 N^{-1}D^2\Force_0(D)[\,\cdot\,,w]
                  +o_\delta(h^2/N),\notag\\
 \partial_{C_l}Y(h)&=-\lambda h^3(3N)^{-1}D^2\Force_0(D)[\,\cdot\,,w]
                  +o_\delta(h^3/N).
\end{align}

As outputs take the phase of the center of $i$, the observed
single phases, $Y'(h)$ and $Y(h)$. The derivative in the first
$2dk-\rdim$ inputs of all but the last output is a boundedly invertible
block shear plus an $O_k(N^{210}h)$ error. The derivative of these
outputs in $C_l$ is $O_k(N^{210}h)$, by the error estimates. For the
last output subtract $G(Y'(h))$ in taking the derivative. This is a
determinant-one row operation, well defined in slightly enlarged
patches. By~\eqref{eq:Glog} the derivative of this difference in
all the first inputs is $O_k(N^{230}h^2)$, since the isolated
difference vanishes identically. We improve the last estimate by using
the cancellation in the relative acceleration. For all the first inputs its external
part and its first derivatives are $O(N^{30}h)$. Indeed, take a half
difference across pair $i$ and use the second derivative row bound,
$|Y|\le Ch$ and $|\partial Y|\le C N^2 h+C N^{200}h^2$.
The undifferentiated relative error consequently satisfies
$|e(t)|\le CN^{30}h t^2$ by the integral estimate in the proof
of Lemma~\ref{lem:perturb}. Integrating the acceleration once gives
$|e'(t)|\le CN^{30}h t$. Upon differentiation the additional
internal source is bounded by $C N^2 M |e|\le C N^{32}h$,
so another application of the estimate gives
$|\partial e(t)|\le C N^{40}h t^2$ and
$|\partial e'(t)|\le C N^{40}h t$.
Write $R=Y(h)-G(Y'(h))$, so $y(h)=G(W)$ and $Y'(h)=W+e'(h)$.
In any of the first input directions,
\begin{align}
 \partial R
 &=\partial e(h)-DG(Y'(h))\partial e'(h)
      +(DG(W)-DG(Y'(h)))\partial W,\notag\\
 |\partial R|
 &\le C_k\big(N^{40}h^3+h N^{40}h^2
             +N^{10}h\,N^{30}h^2\big)\le C_k N^{60}h^3 .
\end{align}
Denote by $A,B_1$ the derivatives of the preceding outputs in the
first inputs and in $C_l$, respectively, and by $R_1$ the derivative
of $R$ in the first inputs. Eliminating the first columns leaves
\begin{align}
 \partial_{C_l}R-R_1 A^{-1}B_1
 &=\partial_{C_l}Y(h)-DG(Y'(h))\partial_{C_l}Y'(h)
    +O_k(N^{60}h^3 N^{210}h)\notag\\
 &=\frac{2\lambda h^3}{3N}D^2\Force_0(D)[\,\cdot\,,w]+o_\delta(h^3/N).
\end{align}
Indeed the elimination error divided by $h^3/N$ is $O_k(N^{271}h)$
and $DG(Y'(h))=h(I+o(1))$ by~\eqref{eq:Glog}.
It is invertible. In coordinates $D=r e_1$, the matrix in the
leading term, apart from $2r^{-3}$, is
\begin{equation}
 \begin{pmatrix} w_1&-w_\perp^{\mathsf T}\\-w_\perp&-w_1 I\end{pmatrix}.
\end{equation}
Its square, without the scalar factor, is block diagonal with
blocks $|w|^2$ and $w_1^2 I+w_\perp w_\perp^{\mathsf T}$.
Since $|w_1|=|D\cdot w|/|D|$ and $|D|$ is bounded above, this
gives a uniform positive lower bound for the smallest singular
value on~\eqref{eq:anglelog}.

The original output map therefore has inverse derivative bounded
by a fixed power of $N$ on the restricted set. Its second derivatives
are polynomially bounded on the enlarged patches by the preceding
estimates. More precisely, if the inverse derivative and second
derivative of the original map $F$ have the respective bounds
$N^a,N^b$, choose $J>\max\{3,a+b\}+1$. A cube of side $N^{-J}$
meeting the restricted set at $z_0$ stays in the enlarged patch
since $B=N^{-3}$. For $z,\tilde z$ in the cube,
\begin{align}
 |F(z)-F(\tilde z)|
 &\ge |DF(z_0)(z-\tilde z)|-C_k N^{b-J}|z-\tilde z|\notag\\
 &\ge\tfrac12 N^{-a}|z-\tilde z| .
\end{align}
Thus we have injectivity and the inverse Jacobian is at most
$(2N^a)^{2\rdim k}$ on each of $O_k(N^{2\rdim kJ})$ cubes.
The unconditioned selected parameters have bounded joint densities
in these charts. Dropping the restrictions on the remaining parameters
after the change of variables costs at most the reciprocal of the
conditioning probability for the center exclusions, bounded here
since $N^2B^\rdim=o(1)$. Equivalently one may first use the independent
laws with compact restrictions, whose normalizations on any fixed
number of groups are bounded. Integrating in the unused parameters
therefore gives a polynomial upper bound on the output subdensity.
Passing from half differences to individual phases has fixed
Jacobian cost.

It remains to choose $l$. For $w$ in the cap about $e_1$, one of
the two balls about $\pm r e_1$ satisfies~\eqref{eq:anglelog}
throughout the ball for a fixed small $\delta$, independently of
$C_i$. Use the balls about $\pm r e_\rdim$ at the incoming endpoint.
The center count ensures that we can choose an unobserved $l$ in
the indicated ball. Summing the upper bounds over its at most $n$
choices costs only one more power of $N$. Thus there is no exceptional
part. The polynomial density bound and the choice of compact subsets
in Section~\ref{sec:many} give entropy $O_k(\log N)+o(N)=o(N)$.
Multiplication by the probability $O_k(N^{-1})$ of one repeated pair
finishes the fixed marginal estimate.

\subsection{Smooth initial laws with the prescribed first marginal}\label{sec:smoothing}
We have so far used restrictions of the sampling law to measurable sets. We explain how to remove the resulting lack of smoothness without altering the first marginal or the conclusions at time one. Suppose that the law is symmetric, that its first marginal $f$ is smooth and compactly supported, and that, for each fixed $N$, the relative density with respect to $f^{\otimes N}$ is bounded.

We smooth the law by applying to each phase independently the kernel
\begin{equation}\label{eq:smoothing}
 L_\epsilon(z,z')=f(z')\sum_j
 \frac{\psi_j(z)\psi_j(z')}{\int \psi_j f},
\end{equation}
where the $\psi_j$ form a nonnegative smooth finite partition of
unity on the support of $f$, with support diameters at most $\epsilon$.
We omit terms with zero denominator. For $f$-almost every $z$,
\begin{align}
 \int L_\epsilon(z,z')\dd z'&=\sum_j\psi_j(z)=1,\notag\\
 f(z)L_\epsilon(z,z')&=f(z')L_\epsilon(z',z).
\end{align}
The kernel moves points by at most $\epsilon$. Writing $g$ for
the original density relative to $f^{\otimes N}$, reversibility
gives the new relative density
\begin{equation}
 g_\epsilon(\bZ)=
 \int g(\bZ')\prod_{i=1}^N L_\epsilon(Z_i,Z_i')\dd\bZ'.
\end{equation}
The finite sum in~\eqref{eq:smoothing} gives smoothness on expansion.
The first marginal remains $f$ by reversibility and symmetry is
preserved. In particular $0\le g_\epsilon\le\|g\|_\infty$ almost
everywhere. For any continuous $u$ on the compact product support,
using $L^1(f^{\otimes N})$ norms and its modulus of continuity
$\omega_u$ in the maximum norm, we have
\begin{align}
 \|g_\epsilon-g\|_1
 &\le\|(g-u)_\epsilon\|_1+\|u_\epsilon-u\|_1+\|u-g\|_1\notag\\
 &\le 2\|g-u\|_1+\omega_u(\epsilon).
\end{align}
Density of continuous functions gives convergence in $L^1$,
hence also for every marginal by integration. All marginal relative
densities satisfy the same supremum bound, so uniform continuity
of $v\log v$ on $[0,\|g\|_\infty]$ gives convergence of their
entropies. For the energy, for any $M>0$,
\begin{equation}
 \int |H_N|\,|g_\epsilon-g|\dd f^{\otimes N}
 \le M\|g_\epsilon-g\|_1
 +2\|g\|_\infty\int_{|H_N|>M}|H_N|\dd f^{\otimes N}.
\end{equation}
Let $\epsilon\downarrow0$ and then $M\to\infty$, using product
integrability. Total variation controls every bounded terminal
test. Thus for each fixed $N$ we can make the errors in the
entropies, energy and probabilities of events at most $1/N$.

\smallskip
\noindent\emph{Proof of Theorem~\ref{th:failure}.}\enspace
By~\eqref{eq:dom} with $k=1$ choose $\gamma=o(1)$ so that
$(1-\gamma)Q^\circ_{N,1}\le f^\circ$. Apply Lemma~\ref{lem:restore}
with $P=(1-\gamma)Q_N^\circ$ and $f=f^\circ$. In~\eqref{eq:correctentropy}
the two errors tend to zero for fixed $k$, and for $k=N$ they are
$o(N)$, preserving both full entropy estimates. The lemma also
preserves the energy convergence, with the fixed factor $\lambda$
on the interaction term. The relative density is bounded for each
fixed $N$ since the original one is bounded and $r\le f^\circ/\gamma$.
Smooth by~\eqref{eq:smoothing} as above. For the resulting law
$\widetilde Q_N$, the change in the terminal expectation is at most
$\gamma+1/N$. Thus by~\eqref{eq:time}
\begin{equation}
 \E_{\widetilde Q_N}[\phi(x_1(1))]
 \le\E_{Q_N^\circ}[\phi(x_1(1))]+\gamma+1/N
 \le\tfrac12+O(h)+\gamma+1/N .
\end{equation}
Rescale by~\eqref{eq:scale} with $T=1$, taking
$f_0(x,v)=a^{-2\rdim} f^\circ(x/a,v/a)$ and
$\varphi(x)=\phi(x/a)$. The continuum expectation is one by the
choice following~\eqref{eq:fixed}. The logarithmic constants in the
two energies differ by only $\log(a)/(2N)$. Use the product for
particle numbers not divisible by $m$. This proves
Theorem~\ref{th:failure}, subject to Lemma~\ref{lem:local} below.\unskip\nobreak\hfill$\square$

\begin{proof}[Proof of Corollary~\ref{cor:cov} and Theorem~\ref{th:contrast}]
We first construct the two pure laws. Suppose that~\eqref{eq:range} holds. For $Q_N^-$ we use the law of Theorem~\ref{th:failure} and for $Q_N^+$ we take the product. The solution constructed in Section~\ref{sec:local} is smooth with uniformly compact support on an interval containing $[0,1]$. It therefore belongs to the class in Theorem~\ref{thm:main} (use, for instance, an exponentially decreasing weight). Theorem~\ref{thm:main} gives the conclusion for $Q_N^+$. If we use Theorem~\ref{th:main} and $2q<\rdim$, we take the $q$ rotation planes perpendicular to $e_\rdim$. The invariance of~\eqref{eq:fixed} is then precisely what we need to apply that theorem.

It remains to treat the case $2q=\rdim\ge4$ outside~\eqref{eq:range}. In particular $\rs>0$. Let $E$ and $E'$ be the last and first coordinate two-planes and let $S$ exchange these planes by interchanging their respective coordinate vectors and fixing the orthogonal complement. In the construction of Section~\ref{sec:isolated}, replace the law of $n_-$ by the smooth probability density on the unit sphere proportional to
\begin{equation}
 \chi\big(|\operatorname{proj}_{E^\perp}n_-|^2/\epsilon^2\big),
\end{equation}
where $\chi$ is a nonnegative smooth function supported in $(-1,1)$, positive near zero. Take $n_+$ independent with the image law by $S$. Here $\epsilon>0$ is fixed sufficiently small. Since $E'\subset E^\perp$, we have
\begin{align}
 |\cos(2\theta)|=|n_-\cdot n_+|
 &\le |\operatorname{proj}_{E^\perp} n_-|+
       |\operatorname{proj}_{E} n_+|\le 2\epsilon .
\end{align}
In particular, $\theta$ remains in a compact subinterval of $(0,\pi/2)$. The estimates for the inverse parametrization in~\eqref{eq:angle} and for the central density therefore hold uniformly, using finitely many charts. Moreover, for any two speeds $p,p'$ in the chosen interval and either choice of sign,
\begin{equation}
 |p n_-\pm p'n_+|^2\ge p^2+(p')^2-4\epsilon pp'
 \ge (1-2\epsilon)\big(p^2+(p')^2\big).
\end{equation}
Taking the supports of the centers and boosts sufficiently small, we obtain the separation of the two position supports used after~\eqref{eq:fixed}. The law of $n_-$ is invariant under all orthogonal maps preserving $E$, including the independent rotations in all $q$ planes. The center and boost laws are radial, so $f^\circ$ and its rescaling have the required invariance.

Let us check also the estimates which involve more than one group. For the comparison in Lemma~\ref{lem:perturb} we used only the uniform bounds for the isolated groups and the separations of their centers. The change of variables proving~\eqref{eq:dom} holds with the directions fixed and the same constants on these compact sets. The entropy calculation for $\rs>0$ uses only the upper bound on the central relative density, the volume of its support and the separation of velocity pairs. These estimates are unchanged. We do not need the additional choice of balls for $\rs=0$ or the construction involving rounded coordinates. Thus we obtain~\eqref{eq:gap} for the modified datum as well. Applying Theorem~\ref{th:main} gives the second sequence.

It remains to turn the discrepancy for one label into a failure of independence for two labels. Consider the mixture $Q_N=(Q_N^++Q_N^-)/2$. By convexity of relative entropy and linearity of expectation it satisfies~\eqref{eq:init} and~\eqref{eq:energy}. Set $Y_N=N^{-1}\sum_i\varphi(x_i(1))$. By the law of total variance for the choice of initial law and, on the other hand, by symmetry, we have
\begin{align}
 \operatorname{Var}_{Q_N}(Y_N)
 &\ge \frac14\big(\E_{Q_N^+}Y_N-\E_{Q_N^-}Y_N\big)^2,\notag\\
 \operatorname{Var}_{Q_N}(Y_N)
 &=\label{eq:variance}\frac1N\operatorname{Var}_{Q_N}(\varphi(x_1(1)))
   +\frac{N-1}{N}\Cov_{Q_N}(\varphi(x_1(1)),\varphi(x_2(1))).
\end{align}
By path convergence and~\eqref{eq:gap}, the difference of means
has lower limit at least $1/2$ along the even integers. Since
$0\le\varphi\le1$, the one-label variance is bounded by $1/4$.
Solving~\eqref{eq:variance} for the covariance gives
\begin{align}
 &\Cov_{Q_N}(\varphi(x_1(1)),\varphi(x_2(1)))\notag\\
 &\qquad\ge\frac N{4(N-1)}\big(\E_{Q_N^+}Y_N-\E_{Q_N^-}Y_N\big)^2
             -\frac1{4(N-1)} .
\end{align}
This gives the lower limit $1/16$, proving the corollary. Taking
$(\rdim,q)=(3,1)$ and $(4,2)$ gives $p=2$ and $e=0$ at Coulomb.
The global assertion follows from~\eqref{eq:life}, completing the
proof of Theorem~\ref{th:contrast}.
\end{proof}

\subsection{Order preservation on the line}

The use of triples for $\rdim=1$ concerns the law at a \emph{single} time. For convergence in law of paths there is already an obstruction involving just two labels. Let us spell out the distinction.

For $0\le \rs<1$ the magnitude $|y|^{-1-\rs}$ fails local integrability.
Suppose the continuum equation, with force
understood as $-\g_\rs*\partial_x\rho_f$ for
$\g_\rs(y)=|y|^{-\rs}/\rs$ or $\g_0(y)=-\log|y|$, has smooth characteristics
with bounded acceleration on a positive interval. Choose an open
rectangle of strict positivity of $f_0$, and two smaller velocity
intervals in it with a positive gap $b$. For a sufficiently short
fixed time $t>0$ the velocity difference stays at least $b/2$. Let $\Pi$ be the continuum characteristic law. On the set of pairs of initial points in these rectangles, with the first faster and $0<x_2-x_1<bt/2$, we have
\begin{equation}
 X_1(t)-X_2(t)=x_1-x_2+\int_0^t(V_1(u)-V_2(u))\dd u
 \ge x_1-x_2+bt/2>0 .
\end{equation}
This set has positive product probability. Define the open set of pairs of continuous paths
\begin{equation}
 A=\{(X_1(0)-X_2(0))(X_1(t)-X_2(t))<0\}.
\end{equation}
For the particle paths absence of collisions implies that $A$ has probability zero. Convergence in law to independent paths would imply
$0<\Pi^{\otimes2}(A)\le\liminf_N\PP_N(A)=0$. This obstruction applies even to i.i.d.\ data. Since $A$ involves two times, it gives no counterexample to weak convergence at a single prescribed time.

The proof on the line for positive powers uses a strict inequality
between two coefficients of the variational equation. At the
logarithm they coincide. Moreover, the logarithmic pair cannot
change the unordered incoming velocities on the line. We have no
fixed-time example here for $\rdim=1$, $\rs=0$. We do not address
negative powers, for which the potential has no infinite barrier
at the origin and the specification of the dynamics at a crossing
matters.

\section{Relative entropy of the counterexamples}\label{sec:entropy}

For the pairs of Section~\ref{sec:compare} and $\rs>0$, the relative entropy per particle grows like $(\rdim/\rs-1)(\log N)/2$. We ask how much information about the initial configuration is needed to detect the correlations and how much of this entropy is needed to change the limiting evolution. These are different questions. For the first, we retain the pairs and vary the precision with which we observe the initial data. For the second, we observe the entire configuration and replace each pair by a group containing an increasing number of particles.

\subsection{Rounding transverse coordinates}\label{sec:round}
In the construction of Theorem~\ref{th:failure} the members of a
pair at the initial time are much closer than the mean distance.
We now arrange for them to start farther apart than this distance.
We give the argument for positive powers in dimensions $\rdim\ge2$.
We use the two caps about $e_\rdim$ and $e_1$ of Section~\ref{sec:isolated}.
We keep the same $f_0,\varphi$ and use a different sequence of laws.

Partition the transverse indices $\{1,\ldots,\rdim-1\}$ into two
sets $I_+,I_-$, possibly empty. For a phase $(x,v)$ and a
positive number $u$, let $D_u^x$ report every scalar exactly
except that, for $j\in I_{\operatorname{sgn} v_\rdim}$, it reports
the interval $[nu,(n+1)u)$ containing $x_j$ instead of $x_j$.
Assign either sign at zero. Define $D_u^v$ by rounding the same
velocity coordinates instead. Write $D^N$ for the coordinatewise
observation on $N$ phases.

\begin{theorem}\label{th:round}
For $\rdim\ge2$, $0<\rs<\rdim$ choose $a<1/\rdim$ sufficiently close to $1/\rdim$.
For any $1/\rdim<b<(1-a)/(\rdim-1)$ there are smooth symmetric initial
laws satisfying~\eqref{eq:init}, \eqref{eq:energy} and~\eqref{eq:gap} along the even
sizes, with $\cH(Q_N\mid f_0^{\otimes N})=O(N\log N)$, such that
\begin{equation}\label{eq:round}
 \frac1N\cH\big((D^N)_\#Q_N\mid (D_\# f_0)^{\otimes N}\big)\longrightarrow0
 \quad\text{for } D=D^x_{N^{-b}}\ \text{and } D=D^v_{N^{a-b}} .
\end{equation}
The same sequence works for every partition of the transverse
indices. In particular, in the second observation one knows
\emph{every position exactly}.
\end{theorem}
\begin{proof}
We use $h=N^{-a}$ and $B=N^{-c}$, with
\begin{equation}
 1/\rdim<b<(1-a)/(\rdim-1)<c<1/\rs .
\end{equation}
Let $\ell=N^{-1/\rs}$, $\sigma=\min(1,\rs)$, and let $A_N,L_N$ be
the bounds of Section~\ref{sec:many} with this $B$. Put
\begin{equation}\label{eq:resolution}
 E_N=h A_N+(\ell/h)^\sigma(1+\log N).
\end{equation}
Require $h E_N=o(B)$, hence $h^2 L_N=o(1)$ and $E_N=o(1)$.
These hold by taking $a,c$ sufficiently close to $1/\rdim$ on the
indicated sides. Indeed at $a=c=1/\rdim$ the exponents of $N$ in
$h^2 A_N/B$, apart from logarithms, are bounded above by
$\max(-1/\rdim,\rs/\rdim-1)<0$ and the other exponent in $h E_N/B$ is
$-\sigma(1/\rs-1/\rdim)<0$. In $\rdim=3$, $\rs=1$ one can also use any
$1/5<a<1/3$, taking $(1-a)/2<c<\min(1/2,2a)$.

\emph{Step 1. Prescribing different times of closest approach.}
In the pair parametrization of Section~\ref{sec:isolated} replace
the microscopic shift $u_0$ by a time $s_i$ with smooth density
in $s_i/h$ compactly supported in $(-1/3,1/3)$, independent for
each pair. At this time impose closest approach as in~\eqref{eq:angle},
with center $C_i$ and boost $P_i$. Compare with the two broken lines
\begin{equation}
 C_i+(t-s_i)(P_i\pm w_i(t)),\quad
 w_i(t)=p_i n_{i,\operatorname{sgn}(t-s_i)},\qquad |t|\le h .
\end{equation}
We use the reflected coordinates at the outgoing endpoint.
In particular the two signs of the last velocity coordinate agree
with the member signs in both observations. In the original units
use meshes $D_x=C_x N^{-b}$ and $D_v=C_v N^{a-b}$ with fixed
positive constants chosen for the final rescaling.

As before restrict the parameters to slowly exhausting compact
subsets. Exclude broken endpoints within $C_* h E_N$ or $C_* E_N$
of the position or velocity grid faces, respectively, in any
transverse coordinate. Here $C_*$ is a sufficiently large fixed
constant. For a scalar of bounded density on a compact interval, the probability of being within $r$ of a grid face is at most $Cr/D$ for mesh $D\le1$, by counting faces. Summing over the finitely many scalars in a pair gives a bound
\begin{equation}
 C\left(\frac{h E_N}{D_x}+\frac{E_N}{D_v}\right)
 \le C\frac{h E_N}{B}\frac B{D_x}=o(1),
\end{equation}
since $hD_v\asymp D_x$. Next require all four distances between distinct pairs to exceed $8B$ at all times on the broken lines. The speeds are bounded. Thus a violation for two pairs requires a separation less than $9B$ at one of $O(1+h/B)$ mesh points. Integrating in the center of the new pair and summing over previously inserted pairs bounds this additional exclusion probability by
\begin{equation}
 C N(1+h/B)B^\rdim\le C N h B^{\rdim-1}
 = C N^{1-a-c(\rdim-1)}=o(1).
\end{equation}
Denote the total bound per insertion, including compact exhaustion, by $\delta_N=o(1)$.
Deleting $j$ pairs bounds the ratio as before by
$(1-\delta_N)^{-j}$. Require the count bound~\eqref{eq:count}
for the broken positions in every ball at every time. This further
condition has probability $1-o(1)$ under the preceding conditioning. Indeed, for a fixed ball of radius $R$ the probability of $j$ specified
pairs meeting it is at most $(C R^\rdim)^j(1-\delta_N)^{-j}$. Use
the binomial bound of Section~\ref{sec:many} on dyadic radii and
spatial and time grids of spacing $B$, enlarging radii by a
constant factor. The number of tests is polynomial. Denote the
resulting event by $\mathcal A$. We have $\PP(\mathcal A)\ge\exp(-o(N))$.

The isolated relative orbit $y(u)$ in elapsed time $u=t-s_i$
satisfies $|y(u)|\asymp\ell+|u|$, and, for $|u|\le2h$,
\begin{align}
 |y(u)-u w_i(t)|&\le C h(\ell/h)^\sigma(1+\log N),\notag\\
 |y'(u)-w_i(t)|&\le C(\ell/(\ell+|u|))^\rs\qquad(u\ne0).
 \label{eq:roundtail}
\end{align}
The same bounds hold after a derivative in speed or either cap
parameter. Indeed, in the scaled variables a variation $Z$ in one of these parameters satisfies, for $t\ge0$,
\begin{align}
 \frac{|Z(t)|}{1+t}
 &\le C+C\int_0^t\frac{t-v}{1+t}(1+v)^{-\rs-2}|Z(v)|\dd v\notag\\
 &\le C+C\int_0^t (1+v)^{-\rs-1}\frac{|Z(v)|}{1+v}\dd v .
\end{align}
Since $\rs>0$, Gronwall's inequality gives $|Z(t)|\le C(1+t)$, and likewise backwards in time. Returning to the original variables, both the acceleration and its variation are bounded by $C\ell^\rs(\ell+|u|)^{-\rs-1}$. This majorant justifies differentiation of the limiting velocities. Integrating, we find
\begin{align}
 |y'(u)-w_i(t)|&\le C\int_{|u|}^\infty\frac{\ell^\rs}{(\ell+v)^{\rs+1}}\dd v
 \le C\left(\frac{\ell}{\ell+|u|}\right)^\rs,\notag\\
 |y(u)-u w_i(t)|&\le C\ell+C\int_0^{2h}\left(\frac{\ell}{\ell+v}\right)^\rs\dd v\notag\\
 &\le C\begin{cases}
  \ell^\rs h^{1-\rs}&0<\rs<1,\\
  \ell(1+\log(h/\ell))&\rs=1,\\
  \ell&\rs>1 ,
 \end{cases}
\end{align}
and the same inequalities for the variations. This proves~\eqref{eq:roundtail}.

For trial position paths within $B$ of the broken lines evaluate
the external accelerations on those paths. Solve each pair with
these prescribed accelerations from its own $s_i$, retaining its
exact mutual force. The proof of Lemma~\ref{lem:perturb} applies
on either side, with elapsed time in place of $t$. The position
correction is $O(u^2 A_N)$ and the velocity correction $O(|u| A_N)$.
By~\eqref{eq:roundtail} the new paths belong to the tube. Differences
for two trials cost at most $C h^2L_N$ times the supremum difference.
The contraction theorem gives a unique array in the tube, measurable
by iteration. This is an exact trajectory with the imposed data.

\emph{Step 2. Variation in the parameters.}
On each of the two caps fix smooth coordinates. We compare all
the parameters simultaneously by taking the maximum norm of the
differences of $(C_i/h,P_i,s_i/h,p_i,n_{i,-},n_{i,+})$. For two allowed lists let $\Delta$ be their distance and
$D$ the supremum distance of the resulting positions at common
absolute times. At common elapsed times within the shared interval
the external accelerations differ by at most $C L_N(D+h\Delta)$,
by bounded speeds and the two-point estimate of
Lemma~\ref{lem:perturb}. The isolated relative positions differ by
at most $C(\ell+|u|)\Delta$ by the preceding variation estimate.
If $e(u)$ is the relative position correction and $\delta e$ its
change, subtraction gives
\begin{equation}
 |\delta e''|\le C\ell^\rs(\ell+|u|)^{-\rs-2}
 (|\delta e|+u^2 A_N\Delta)+C L_N(D+h\Delta).
\end{equation}
To see this, write $K$ for the relative internal force, and compare the two corrections using
\begin{align}
 &K(y+e)-K(y)-K(\widetilde y+\widetilde e)+K(\widetilde y)\notag\\
 &\quad=\int_0^1 \nabla K(y+\theta e)(e-\widetilde e)\dd\theta
   +\int_0^1\big(\nabla K(y+\theta e)-\nabla K(\widetilde y+\theta\widetilde e)\big)\widetilde e\dd\theta .
\end{align}
If $r=\ell+|u|$, both arguments have modulus comparable to $r$, since $|e|+|\widetilde e|\le Cu^2 A_N=o(r)$. By the two-point bound for $\nabla K$, the last integral is bounded by
\begin{equation}
 C\ell^\rs r^{-\rs-3}\big(r\Delta+|\delta e|\big)u^2 A_N
 \le C\ell^\rs r^{-\rs-2}\big(u^2 A_N\Delta+|\delta e|\big).
\end{equation}
Set $M=A_N\Delta+L_N(D+h\Delta)$. Since $\delta e(0)=\delta e'(0)=0$, for $u>0$ we get
\begin{align}
 \frac{|\delta e(u)|}u
 &\le C uM+C\int_0^u\frac{v\ell^\rs}{(\ell+v)^{\rs+2}}\frac{|\delta e(v)|}v\dd v, \notag\\
 \int_0^\infty\frac{v\ell^\rs}{(\ell+v)^{\rs+2}}\dd v
 &=\int_0^\infty\frac{v}{(1+v)^{\rs+2}}\dd v<\infty .
\end{align}
Gronwall's inequality and one more use of the acceleration bound give
$|\delta e(u)|+|u||\delta e'(u)|\le C u^2M$ on either side of zero. The same estimate for the centers follows by integrating just the external term. At common absolute times the elapsed times differ by at most $h\Delta$, costing $C h\Delta$ in position by bounded speeds. Hence
\begin{equation}
 D\le Ch\Delta+Ch^2M
 \le Ch(1+h A_N+h^2 L_N)\Delta+Ch^2L_N D .
\end{equation}
Since $h A_N+h^2 L_N=o(1)$, we may absorb the last term to obtain $D\le C'h\Delta$.

At an endpoint $t=\pm h$ the elapsed times have the same sign
and magnitude comparable to $h$. The position and velocity
corrections change from this time difference by at most
$C h^2 A_N\Delta$ and $C h A_N\Delta$ by their equations. The
isolated errors obey~\eqref{eq:roundtail}, with the elapsed time
variation bounded by the velocity tail and the acceleration
estimate. Consequently the exact endpoints have the form
\begin{align}
 x^\pm=C+(t-s_i)(P\pm w)+h E^\pm,\qquad
 v^\pm=P\pm w+F^\pm,\label{eq:broken}
\end{align}
with $w$ the relevant limiting velocity and all coordinates
reflected at the outgoing endpoint. The errors $E^\pm,F^\pm$ are
$O(E_N)$ and their variations bounded by $C(E_N+h^2 L_N)\Delta$.
These estimates concern arbitrary pairs of allowed lists, so they
imply global injectivity for the near-identity changes below.

\emph{Step 3. The full law.}
The parameters are uniquely recovered from a labeled endpoint on
the image. Indeed for the true half difference $Y$ the derivative
of $Y\cdot Y'$ is strictly positive, since the isolated speed is
bounded below by $p\sqrt{1-\eta}$, the velocity error tends to zero,
the internal radial force is positive and $|Y| A_N=o(1)$. At its
unique zero recover the center, boost and closest approach data.
The inverse formulas from energy, the frame and~\eqref{eq:angle}
have derivatives bounded by powers of $N$. This recovery is locally
smooth by the implicit function theorem. We bound its Jacobian
to justify use of entropy on the full phases.

First evaluate the linearized solution from the endpoint at each
fixed $s_i$ for its own pair, without varying these times. Use
variables $(\delta x/r_i,\delta v)$ with $r_i=\ell+|t-s_i|$ on
that pair. The sum of absolute matrix entries of the generator
is bounded almost everywhere by
\begin{equation}
 C\sum_i r_i^{-1}+C N h L_N .
\end{equation}
The weight derivative and streaming cost $C/r_i$, the mutual
derivative costs $C\ell^\rs r_i^{-\rs-1}$ and the external derivative
row sums cost $C h L_N$. Append a frozen copy of the coordinates
of each pair when its time is reached. Let $U$ be the matrix whose columns are the transported variations, including all copies already frozen. Between successive evaluation times write $\dot U=\mathcal L U$. With $G=U^{\mathsf T}U$, we have
\begin{align}
 \frac{\dd}{\dd t}\log\sqrt{\det G}
 &=\frac12\operatorname{Tr}\left(G^{-1}U^{\mathsf T}(\mathcal L+\mathcal L^{\mathsf T})U\right)
 =\operatorname{Tr}\left(\mathcal L U G^{-1}U^{\mathsf T}\right).
\end{align}
The last three factors form an orthogonal projection, so each entry is bounded by one in absolute value. Appending the copy of a pair replaces $G$ by $G+U^{\mathsf T}\mathcal P U$, where $\mathcal P$ is the coordinate projection of rank $4\rdim$ for this pair. Since $UG^{-1/2}$ is an isometry, the volume ratio satisfies
\begin{equation}
 \det\left(\mathrm{Id}+G^{-1/2}U^{\mathsf T}\mathcal P UG^{-1/2}\right)^{1/2}
 \le 2^{2\rdim}.
\end{equation}
Projecting finally onto the stored variables can only decrease volume. Combining the preceding bounds, we obtain for the logarithm of the volume ratio in the weighted variables the upper bound
\begin{align}
 C N+C\sum_i\int_{-h}^h\frac{\dd t}{\ell+|t-s_i|}+C N h^2L_N
 &\le C N(1+\log(1+2h/\ell)+h^2L_N)\notag\\
 &\le C N\log N .
\end{align}
The changes of weights cost at most $O(N\log N)$ in this logarithm. To pass to the moving evaluation, differentiate the identity $Y(s_i)\cdot Y'(s_i)=0$. With variations on the right taken at fixed time, this gives
\begin{equation}
 \delta s_i=-\frac{\delta Y\cdot Y'+Y\cdot\delta Y'}{|Y'|^2+Y\cdot Y''}(s_i),
 \qquad
 \delta[Z(s_i)]=(\delta Z)(s_i)+\dot Z(s_i)\,\delta s_i
\end{equation}
for the phase $Z$ of this pair. The denominator is bounded below as shown above. These operations and the remaining recovery formulas are blocks of fixed size with entries bounded by powers of $N$, so the same upper bound $\exp(C N\log N)$ holds for the absolute recovery determinant. To see local invertibility, observe that the fixed point depends differentiably on the data locally by the
contraction with smooth right side on the collision-free tube
(or by the implicit function theorem for the integral equations).
For the latter formulation the external fields are evaluated at
absolute times and integration starts at $s_i$. Differentiating a
moving lower limit needs only continuity of the integrand. The
recovery composed with this map is the identity. Equivalently the
ordinary area formula on the recovery charts alone gives the
upper density bound by integrating the parameter density over the
image of each endpoint set. Thus the endpoint density is at most
$\exp(C N\log N)$ including the cost of conditioning.

The proof of~\eqref{eq:dom} applies unchanged with the shear
coefficient $(t-s_i)/h$ on each selected member, using
\eqref{eq:broken}. Deleting the selected pairs costs $1+o(1)$.
The argument for the marginals in Sections~\ref{sec:many} and~\ref{sec:jointentropy} applies
since the full entropy is $O(N\log N)$, before permutation as well.
The potential estimate uses the count bound, $N B^\rs\to\infty$
at a polynomial rate and within-pair distances comparable to $h$.
Thus~\eqref{eq:init} and~\eqref{eq:energy} follow after correction. The terminal
discrepancy follows again from~\eqref{eq:time}.

\emph{Step 4. The observed law.}
At a fixed endpoint use as pair parameters $(C,P,s_i,w)$ and
the opposite cap direction, left unchanged. Put bars and superscript
$r$ for the mean and half difference of a pair. The exact axial
coordinates determine parameters for a broken line matching these
coordinates,
\begin{equation}
 P_\rdim^*=\bar v_\rdim,\quad w_\rdim^*=v_\rdim^r,\quad \tau^*=x_\rdim^r/v_\rdim^r,\quad
 s_i^*=t-\tau^*,\quad C_\rdim^*=\bar x_\rdim-\tau^* P_\rdim^* .
\end{equation}
The denominator is bounded away from zero and $|\tau^*|\asymp h$.
In transverse direction $j$ exactly one member, say $\epsilon_j$,
has a rounded scalar. If position is rounded put
\begin{equation}
 P_j^*=\bar v_j,\qquad w_j^*=v_j^r,\qquad
 C_j^*=x_j^{-\epsilon_j}-\tau^*v_j^{-\epsilon_j}.
\end{equation}
If velocity is rounded put
\begin{equation}
 w_j^*=x_j^r/\tau^*,\qquad P_j^*=v_j^{-\epsilon_j}+\epsilon_j w_j^*,
 \qquad C_j^*=\bar x_j-\tau^*P_j^* .
\end{equation}
These formulas match every exact scalar. To estimate the change of parameters put $\tau=t-s_i$, and use the same convention for the means and half differences of $E^\pm,F^\pm$ in~\eqref{eq:broken}. In the axial direction,
\begin{align}
 \frac{\tau^*-\tau}{h}
 &=\frac{E_\rdim^r-(\tau/h)F_\rdim^r}{w_\rdim+F_\rdim^r},\notag\\
 \frac{C_\rdim^*-C_\rdim}{h}
 &=\overline E_\rdim-\frac{\tau^*-\tau}{h}P_\rdim
 -\frac{\tau^*}{h}\overline F_\rdim .
\end{align}
In a transverse direction, if the position is rounded, then
\begin{align}
 \frac{C_j^*-C_j}{h}
 &= E_j^{-\epsilon_j}-\frac{\tau^*-\tau}{h}(P_j-\epsilon_j w_j)
 -\frac{\tau^*}h F_j^{-\epsilon_j}.
\end{align}
If the velocity is rounded, then
\begin{align}
 w_j^*-w_j&=\frac{E_j^r-((\tau^*-\tau)/h)w_j}{\tau^*/h},\notag\\
 P_j^*-P_j&=F_j^{-\epsilon_j}+\epsilon_j(w_j^*-w_j),\notag\\
 \frac{C_j^*-C_j}{h}
 &=\overline E_j-\frac{\tau^*-\tau}{h}P_j-\frac{\tau^*}{h}(P_j^*-P_j).
\end{align}
Both denominators are bounded away from zero. Since every term contains an error from~\eqref{eq:broken}, the displacement $R$ in the scaled parameters of Step 2 satisfies
\begin{equation}
 \|R\|_\infty\le C E_N,\qquad
 \operatorname{Lip}_\infty(R)\le C(E_N+h^2 L_N)=:\delta'_N=o(1).
\end{equation}
Here we used that the change between $w$ and its speed and direction has bounded derivatives through order two on the sets in question. The position and velocity changes at a broken endpoint are thus at most $C h E_N$ and $C E_N$, respectively. The exclusions imposed in Step 1 with $C_*$ sufficiently large ensure that the rounded entries agree.

Extend each scalar component of $R$ with the same Lipschitz constant by the infimum formula. For the resulting map $\Psi=\mathrm{Id}+R$ on the space of scaled parameters of dimension $m_N=O(N)$, we have
\begin{align}
 \|\Psi(z)-\Psi(z')\|_\infty&\ge(1-\delta'_N)\|z-z'\|_\infty,\notag\\
 |\det D\Psi(z)|^{-1}&\le(1-\delta'_N)^{-m_N}=\exp(o(N))
 \quad\text{a.e.}
\end{align}
Indeed, every eigenvalue of $DR$ has modulus at most $\delta'_N$. The area formula therefore bounds the cost in volume on all pairs by $\exp(o(N))$. The density cost is also $\exp(o(N))$
by smoothness and slow exhaustion, using slightly enlarged compact
subsets still in the positivity sets. Consequently the observed
law before permutation is dominated by $\exp(o(N))$ times the
product of the observed isolated broken pair subprobabilities
on these enlarged subsets.

Randomize the order within a broken pair and denote its observed
subprobability by $J$, with one-point reference $P=D_\# f^\circ$.
The marginal is bounded by $(1+o(1))P$. Indeed, before observation the
only difference from the unrestricted one-point model is the
translation of the center by $(t-s_i)v$, which is $O(h)$ on the
enlarged compact sets. Compare the center density there and then
remove the restrictions. Choose the exhaustion slowly enough that
the infimum of $f^\circ$ on the cells used is at least $N^{-o(1)}$.
We compute the density with respect to Lebesgue measure on the exact entries and counting measure on the cells. Suppose $j$ of the $\rdim-1$ rounded entries are velocities. We can drop the cell restrictions for this upper bound. Write $\tau=t-s_i$. Up to the constant Jacobian for the mean and half difference, the axial map is
\begin{equation}
 (C_\rdim,P_\rdim,\tau,w_\rdim)\mapsto
 (C_\rdim+\tau P_\rdim,P_\rdim,\tau w_\rdim,w_\rdim).
\end{equation}
Its absolute Jacobian is $|w_\rdim|\ge c$, and the density of $\tau$ is bounded by $C/h$. With $\tau$ fixed the maps of $(C_l,P_l,w_l)$ to the three exact scalars have respective absolute Jacobians
\begin{equation}
 \left|\det\begin{pmatrix}1&\tau&-\epsilon_l\tau\\0&1&0\\0&0&1\end{pmatrix}\right|=1,\qquad
 \left|\det\begin{pmatrix}1&\tau&0\\0&0&\tau\\0&1&-\epsilon_l\end{pmatrix}\right|
 =|\tau|\asymp h
\end{equation}
for position and velocity rounding. The opposite direction integrates at bounded cost. Thus the density is at most $Ch^{-1-j}$, whereas the product reference has density at least $N^{-o(1)}D_x^{\rdim-1-j}D_v^j$ on the cells in question. Since $hD_v\asymp D_x$,
\begin{equation}
 \left\|\frac{\dd J}{\dd P^{\otimes2}}\right\|_\infty
 \le\frac{N^{o(1)}h^{-1-j}}{D_x^{\rdim-1-j}D_v^j}
 \le\frac{N^{o(1)}}{h D_x^{\rdim-1}}=N^{a+(\rdim-1)b+o(1)} .
\end{equation}

It remains to quantify the gain from forgetting the pairing. Write $k=\dd J/\dd P^{\otimes2}$ and denote by $T_J$ the integral operator with kernel $k$ on $L^2(P)$. By symmetry and the marginal bound,
\begin{align}
 \|T_J g\|_2^2
 &\le \int \left(\int k(x,y)\dd P(y)\right)
 \left(\int k(x,y)|g(y)|^2\dd P(y)\right)\dd P(x)
 \le (1+o(1))^2\|g\|_2^2,\notag\\
 \|T_J\|_{\mathrm{HS}}^2&=\iint k^2\dd P^{\otimes2}
 \le\|k\|_\infty\iint\dd J\le N^{a+(\rdim-1)b+o(1)} .
\end{align}
Let $M=\max(1,\|T_J\|_{\mathrm{HS}}^2)$, and let $\mathfrak m,\mathfrak m'$ be independent uniform perfect matchings of the labels. The symmetrized product of the $J$'s has density
\begin{equation}
 L(y_1,\ldots,y_N)=\E_{\mathfrak m}\prod_{\{i,j\}\in\mathfrak m} k(y_i,y_j)
\end{equation}
relative to $P^{\otimes N}$. In expanding the square, each label occurs once in each matching. Thus the union consists of alternating cycles, counting a common edge twice. On a cycle of length $2j$, integrating out the interior variables of the two paths of length $j$ joining opposite vertices gives
\begin{equation}
 \int\prod_{i=1}^{2j} k(y_i,y_{i+1})\dd P^{\otimes 2j}
 =\|T_J^j\|_{\mathrm{HS}}^2\le \|T_J\|^{2j-2}M,
 \qquad y_{2j+1}=y_1 .
\end{equation}
Fix the first matching and expose the second one edge at a time. With $2j$ endpoints left, precisely one of the $2j-1$ possible partners of a chosen endpoint closes its path. Hence, if $C$ denotes the number of cycles, successive conditioning gives
\begin{align}
 \int L^2\dd P^{\otimes N}
 &\le (1+o(1))^N\E_{\mathfrak m,\mathfrak m'} M^C
 \le \exp(o(N))\prod_{j=1}^{N/2}\left(1+\frac{M-1}{2j-1}\right)\notag\\
 &\le \exp(o(N)+C' M\log N)=\exp(o(N)),
\end{align}
where the last equality uses $a+(\rdim-1)b<1$. The domination before symmetrization implies that the observed density $L_{\rm obs}$ after permutation satisfies $L_{\rm obs}\le\exp(o(N))L$. Jensen's inequality gives
\begin{align}
 0\le\int L_{\rm obs}\log L_{\rm obs}\dd P^{\otimes N}
 &\le\log\int L_{\rm obs}^2\dd P^{\otimes N}\notag\\
 &\le o(N)+\log\int L^2\dd P^{\otimes N}
 \le o(N)+C'M\log N=o(N).
\end{align}
Convexity gives the same estimate for the two branches together.
The procedures of Sections~\ref{sec:correct} and~\ref{sec:smoothing} preserve these finitely many estimates. Indeed,
the correction costs at most $\gamma\log(1/\gamma)$ per particle
by data processing. At fixed $N$ the observed ratios after smoothing
are conditional expectations of the full ratios, hence bounded
and converging in $L^1$, which gives entropy convergence.
Finally choose $C_x,C_v$ by pulling the indicated meshes back
under~\eqref{eq:scale}. This proves~\eqref{eq:round}.
\end{proof}

\subsection{Scattering for a dispersing solution of the Vlasov equation}\label{sec:scatter}
We now turn to Theorem~\ref{th:slow}. Our starting point is the identity in law between the incoming velocities and the transformed outgoing velocities in the proof of Theorem~\ref{th:failure}. Can we realize this identity for a solution of the Vlasov equation? In this way we could prescribe the statistics of a whole group of particles without specifying which particles encounter one another.

We now assume $\rdim\ge2$, $0<\rs<\rdim$. From now until the end of the proof of Theorem~\ref{th:slow} we let $S$ interchange the first
two coordinates. We use both signs of time.
\begin{lemma}\label{lem:packet}
There is a solution $G_t$ of~\eqref{eq:vp} with smooth compact
initial data, defined for all real times, whose spatial density
satisfies $\|\rho_{G_t}\|_\infty\le C(1+|t|)^{-\rdim}$. Velocities on
the initial support are bounded and have uniform limits $U_\pm$
at $\pm\infty$. For a phase sampled from $G_0$,
\begin{equation}\label{eq:anis}
 U_-\stackrel{\rm law}= S U_+,\qquad \E U_-=0,\qquad
 \E (U_-)_1^2\ne\E (U_-)_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
We first work with small coupling $\lambda$ and any fixed smooth
compact datum. For $t\ge0$ write
\begin{equation}
 \tau=\frac t{1+t},\qquad Y=\frac X{1+t},\qquad
 Y'=(1+t)V-X ,
\end{equation}
where prime denotes $\tau$ differentiation. Denote by $F_t$ the
unmultiplied field in original variables and by $\rho_\tau$ the law
of $Y$. With $E_\tau=-\nabla\g_\rs*\rho_\tau$ we have
\begin{align}
 F_t((1+t)y)
 &=-\frac1{1+t}\int\g_\rs((1+t)(y-z))\nabla\rho_\tau(z)\dd z
   =(1+t)^{-1-\rs}E_\tau(y),\notag\\
 Y''&=(1+t)^2\frac{\dd}{\dd t}\big((1+t)V-X\big)
       =\lambda(1+t)^3 F_t(X).
\end{align}
Thus the equation becomes
\begin{equation}\label{eq:conformal}
 Y''=\lambda (1-\tau)^{\rs-2}E_\tau(Y),\qquad
 (Y(0),Y'(0))=(\xi,w)=(X(0),V(0)-X(0)).
\end{equation}
Write $a(u)=(1-u)^{\rs-2}$ and $Y_u=Y(u,\xi,w)$.
The initial phase density in these variables is a fixed smooth
compactly supported function $G(\xi,w)$. We prove, for a fixed
integer $m\ge8$ and $0<\delta<\min(\rs,1)/2$,
\begin{equation}\label{eq:bootstrap}
 \|\rho_u\|_{C^m}\le M(1-u)^{-\delta}\quad(0\le u<1).
\end{equation}
It is enough to prove a strict improvement up to any time where
this holds. On any compact subinterval of $[0,1)$ the low norms
then permit smooth continuation. In fact the field is bounded through order
$m-1$, the velocity support is bounded by integration, and the position support is bounded as well. Returning to the original time and phase variables on this subinterval changes the bounds by finite factors, since $1-u$ is bounded below. The continuation assertion of Lemma~\ref{lem:local} therefore applies. All estimates below have constants
independent of the endpoint of this subinterval.

On the bootstrap interval let $\chi$ be a smooth cutoff equal to
one on the unit ball and vanishing outside the ball of radius two.
Putting the derivatives on the density near the origin gives
\begin{equation}
 \|E_u\|_{C^{m-1}}
 \le C\|\chi\g_\rs\|_{L^1}\|\rho_u\|_{C^m}
   +C\|\nabla((1-\chi)\g_\rs)\|_{C^{m-1}}\|\rho_u\|_{L^1}
 \le CM(1-u)^{-\delta}.
\end{equation}
This is the decomposition of Lemma~\ref{lem:local}. In particular,
\begin{align}
 Y_u-\xi-uw
 &=\lambda\int_0^u (u-v)a(v) E_v(Y_v)\dd v,\notag\\
 |Y_u-\xi-uw|
 &\le C\lambda M\int_0^u(1-v)a(v)(1-v)^{-\delta}\dd v
 \le \frac{C\lambda M}{\rs-\delta},
\end{align}
so the spatial support stays in a fixed ball. Here we have used
\begin{equation}\label{eq:integrability}
 \int_0^1(1-u)a(u)(1-u)^{-\delta}\dd u=\frac1{\rs-\delta}.
\end{equation}
Write $D$ for differentiation of $Y_v$ in $(\xi,w)$ and of $E_v$
in space. For $1\le k\le m-1$,
\begin{align}
 D^k(Y_u-\xi-uw)
 &=\lambda\int_0^u(u-v)a(v)\left(DE_v(Y_v)D^kY_v+R_{k,v}\right)\dd v,\notag\\
 |R_{k,v}|
 &\le C_k\sum_{j=2}^k |D^jE_v(Y_v)|
       \sum_{\substack{i_1+\cdots+i_j=k\\i_1,\ldots,i_j\ge1}}
       \prod_{l=1}^j |D^{i_l}Y_v|.
\end{align}
In the sum $i_l\le k-1$. Thus, assuming the lower variations bounded
by two in each component, and writing $b_k$ for the supremum of
$|D^k(Y_u-\xi-uw)|$ up to any time in the bootstrap interval, we get
\begin{equation}
 b_k\le \frac{C_k\lambda M}{\rs-\delta}(1+b_k).
\end{equation}
Taking $\lambda$ small depending on $M$ and inducting gives
\begin{equation}\label{eq:Ysmall}
 \sup_{u<1}\|Y_u-(\xi+u w)\|_{C^{m-1}}\le C_M\lambda .
\end{equation}
The supremum is taken on the bootstrap interval and over all
initial phases. Up to $\tau=1/2$ all the
necessary density bounds follow from Lemma~\ref{lem:local} on
$0\le t\le1$, uniformly for small $\lambda$.

Fix $1/2\le\tau<1$ and solve $Y_\tau(\xi,w)=y$ for
$w=W(\xi,y)$. The map is a small Lipschitz perturbation of
$w\mapsto \xi+\tau w$, hence has a global inverse by contraction.
Its derivatives of positive orders through $m-1$ are uniformly
bounded by~\eqref{eq:Ysmall}. We have
\begin{equation}\label{eq:Yrho}
 \rho_\tau(y)=\int\frac{G(\xi,W(\xi,y))}
                {\det D_wY_\tau(\xi,W(\xi,y))}\dd\xi .
\end{equation}
In particular the $C^{m-2}$ norm is bounded independently of $M$
once $C_M\lambda$ is sufficiently small. We explain the two extra
derivatives, since taking an absolute value before integration
in~\eqref{eq:Yrho} would lose derivatives of the field.

\emph{Step 1. The map with the final position fixed.}
Put $Z_u(\xi)=Y_u(\xi,W(\xi,y))$. Uniformly for $0\le u<\tau$,
\begin{align}
 D_\xi Z_u&=(1-u/\tau)(I+O_M(\lambda)),\notag\\
 |D_\xi^2 Z_u|+|D_\xi^3 Z_u|&\le C_M\lambda(\tau-u).
 \label{eq:boundarymap}
\end{align}
Indeed $Z_0=\xi$, $Z_\tau=y$. Subtracting the affine interpolation
and using the Dirichlet Green function, we obtain
\begin{align}
 Z_u&=(1-u/\tau)\xi+(u/\tau)y
      -\lambda\int_0^\tau G_\tau(u,v)a(v)E_v(Z_v)\dd v,\notag\\
 G_\tau(u,v)&=\frac{\min(u,v)(\tau-\max(u,v))}{\tau}\le\tau-u .
\end{align}
Let $b_k^*=\sup_{u<\tau}|D_\xi^k Z_u|/(\tau-u)$ for $1\le k\le3$,
at fixed $\xi,y$. These numbers are finite for each $\tau<1$ by
smoothness and $D_\xi^kZ_\tau=0$. Differentiating once gives
\begin{align}
 \frac{|D_\xi Z_u-(1-u/\tau)I|}{\tau-u}
 &\le\lambda\int_0^\tau a(v)|DE_v(Z_v)|\,|D_\xi Z_v|\dd v\notag\\
 &\le C\lambda M b_1^*\int_0^\tau
              (\tau-v)a(v)(1-v)^{-\delta}\dd v
 \le \frac{C\lambda M}{\rs-\delta}b_1^*.
\end{align}
Since $1/\tau\le2$, we deduce $b_1^*\le C$. For the next two
derivatives the terms besides $DE_v(Z_v)D_\xi^k Z_v$ are bounded
by $CM(1-v)^{-\delta}$ times $|D_\xi Z_v|^2$ for $k=2$ and
$|D_\xi Z_v|^3+|D_\xi Z_v|\,|D_\xi^2 Z_v|$ for $k=3$. Hence
\begin{align}
 b_2^*&\le \frac{C\lambda M}{\rs-\delta}
       \big(b_2^*+(b_1^*)^2\big),\notag\\
 b_3^*&\le \frac{C\lambda M}{\rs-\delta}
       \big(b_3^*+(b_1^*)^3+b_1^*b_2^*\big).
\end{align}
Absorbing successively yields~\eqref{eq:boundarymap}.

\emph{Step 2. Identifying the highest derivatives.}
In differentiating~\eqref{eq:Yrho} up to $m$ times, all terms
except those linear in $D^m Y_\tau$ or $D^{m+1}Y_\tau$ are bounded
by a constant independent of $M$ for $C_M\lambda$ small. Here
$D$ is the full initial phase derivative. The coefficients on
these two highest derivatives, evaluated at $(\xi,W)$, are bounded
with two $\xi$ derivatives and supported on a fixed compact set
in $\xi$. To see this, let $J=D_wY_\tau$, $B=J^{-1}$ prior to
substitution of $W$. For a smooth function $H$ we have
\begin{align}
 \partial_{y_i}\big(H(\xi,W)\big)
 &=\sum_l (B_{li}\partial_{w_l} H)(\xi,W),\notag\\
 \partial_{w_l} B&=-B(\partial_{w_l} J)B,\qquad
 \partial_{w_l}(\det J)^{-1}
 =-\frac{\operatorname{tr}(B\partial_{w_l}J)}{\det J}.
\end{align}
Starting with $H=G/\det J$ and iterating $k$ times, we get products
of bounded inverse factors, $D_w^qG$ and factors $D_w^{i_l}Y_\tau$,
$i_l\ge2$, with
\begin{equation}
 q+\sum_l(i_l-1)=k\le m .
\end{equation}
Indeed each differentiation either adds one to an existing order
or produces a new second derivative of $Y_\tau$. Thus $i_l\ge m$
leaves at most one differentiation on the remaining factors.
The resulting coefficient uses at most $D_w^2Y_\tau$ and $D_wG$
besides undifferentiated $G$ and inverse factors. Taking two
$\xi$ derivatives after substitution requires at most four
derivatives of $Y_\tau$, controlled by~\eqref{eq:Ysmall}.

Set $P_u=(D^mY_u,D^{m+1}Y_u)$, prior to substitution of $W$.
To identify the terms in their equations, fix an initial direction
$e$, write $Y^{(k)}=D^kY_u[e,\ldots,e]$ and evaluate all field
derivatives at $Y_u$. Repeated arguments in brackets are indicated
by tensor powers. Then
\begin{align}
 D_e^m(E_u\circ Y_u)
 &=DE_u\,Y^{(m)}+D^mE_u[(Y^{(1)})^{\otimes m}]+R^{(m)},\notag\\
 D_e^{m+1}(E_u\circ Y_u)
 &=DE_u\,Y^{(m+1)}+(m+1)D^2E_u[Y^{(m)},Y^{(1)}]\notag\\
 &\quad+\binom{m+1}{2}D^mE_u[Y^{(2)},(Y^{(1)})^{\otimes(m-1)}]\notag\\
 &\quad+D^{m+1}E_u[(Y^{(1)})^{\otimes(m+1)}]+R^{(m+1)} .
\end{align}
Indeed to have a factor $Y^{(m)}$ at order $m+1$ one chooses
the one derivative acting on the other factor, and to have
$D^mE_u$ one chooses the pair acting on the same factor. In the
remainders both the field and the position have order at most
$m-1$. By polarization these formulas determine the full tensors.
Since the initial conditions in~\eqref{eq:conformal} are affine,
$P_0=P'_0=0$, and we obtain the system
\begin{equation}
 P''_u=\lambda a(u)\left(L_u P_u+R_u+
       \sum_{j=m}^{m+1} A_{j,u}(D^j E_u)(Y_u)\right).
\end{equation}
The products denote finite contractions of tensors.
Here $|R_u|\le C_M(1-u)^{-\delta}$, and $L_u$ has this bound with
two initial derivatives. The $A_{j,u}$ are bounded with two initial
derivatives. Indeed the coefficients in $L$ involve at most
$D^2 E$ and $DY$, and those in $A$ at most $D^2Y$.
Every other term uses at most $m-1$ derivatives of $E$ and of $Y$.
Let $\Gamma(\tau,u)$ be the matrix propagating a unit velocity
variation at $u$ to a position variation at $\tau$ for the linear
system with coefficient $\lambda a L$. Then
\begin{equation}
 \|\Gamma(\tau,u)\|_{C^2_{\xi,w}}\le C_M(\tau-u).
\end{equation}
Indeed the integral equation reads
\begin{equation}
 \Gamma(\tau,u)=(\tau-u)I+\lambda\int_u^\tau
      (\tau-v)a(v)L_v\Gamma(v,u)\dd v .
\end{equation}
Let $b$ be the supremum of $\|\Gamma(t,u)\|_{C^2_{\xi,w}}/(t-u)$
for $u<t\le\tau$. By the product rule,
\begin{align}
 \frac{\|\Gamma(t,u)\|_{C^2_{\xi,w}}}{t-u}
 &\le C+C_M\lambda b\int_u^t
  \frac{(t-v)(v-u)}{t-u}a(v)(1-v)^{-\delta}\dd v\notag\\
 &\le C+C_M\lambda b\int_u^t (1-v)^{\rs-1-\delta}\dd v
 \le C+\frac{C_M\lambda b}{\rs-\delta}.
\end{align}
This gives the asserted bound for small $\lambda$. By variation
of constants,
\begin{equation}
 P_\tau=\lambda\int_0^\tau a(u)\Gamma(\tau,u)
 \left(R_u+\sum_{j=m}^{m+1} A_{j,u}(D^j E_u)(Y_u)\right)\dd u.
\end{equation}
The contribution from $R$ is $O_M(\lambda)$ by~\eqref{eq:integrability}.
Substituting this identity in the differentiated formula~\eqref{eq:Yrho}
we see that every remaining term of concern has the form
\begin{equation}\label{eq:packetavg}
 \lambda\int_0^\tau (\tau-u)a(u)\int
 A(\xi)\,(D^jE_u)(Z_u(\xi))\dd\xi\dd u,\qquad j=m,m+1 .
\end{equation}
The coefficient depends on all the parameters, but has uniformly
bounded $C^2_\xi$ norm and fixed compact support. This follows
from the preceding bounds after substituting $W$.

\emph{Step 3. Averaging the two derivatives.}
Choose $\sigma=\rs$ for $0<\rs<2$. If $\rs\ge2$ take
$\max(0,\rs+2-\rdim)<\sigma<2$, possible since $\rs<\rdim$.
In the first case $\sigma\ge \rs+2-\rdim$, with equality only for $\rdim=2$.
Writing $r=\tau-u$, we claim that the inner integral in
\eqref{eq:packetavg} is bounded by
\begin{equation}
 C_M(1-u)^{-\delta} r^{-\sigma}.
\end{equation}
It suffices to estimate each component. Move $m$ derivatives to
the density and write $b=\partial^\beta\rho_u$, $|\beta|=m$.
Up to sign, the component in question is
$\partial_{i_1}\cdots\partial_{i_k}(\g_\rs*b)$ with
$k=j+1-m\in\{1,2\}$. Set $\chi_r(x)=\chi(x/r)$ and
$H=(\chi_r\g_\rs)*b$. We have
\begin{equation}
 \|H\|_\infty\le CM(1-u)^{-\delta}\int_0^{2r}v^{\rdim-1-\rs}\dd v
 \le CM(1-u)^{-\delta}r^{\rdim-\rs}.
\end{equation}
To exploit this bound, write $B=(D_\xi Z_u)^{-1}$ and
$T_i A=\sum_l\partial_{\xi_l}(B_{li}A)$. By~\eqref{eq:boundarymap},
$r^{-1}D_\xi Z_u$ is bounded with two derivatives and has uniformly
bounded inverse. Therefore $\|B\|_{C^2}\le C_M/r$. Since
$(\partial_i H)(Z_u)=\sum_l B_{li}\partial_{\xi_l}(H(Z_u))$,
we get by integration by parts
\begin{align}
 \int A(\xi)(\partial_{i_1}\cdots\partial_{i_k}H)(Z_u(\xi))\dd\xi
 &=(-1)^k\int(T_{i_k}\cdots T_{i_1}A)(\xi)H(Z_u(\xi))\dd\xi,\notag\\
 \|T_{i_k}\cdots T_{i_1}A\|_{L^1}
 &\le C_M r^{-k}\|A\|_{C^k}.
\end{align}
Here the support of $A$ lies in a fixed compact set. Thus the
absolute value of the integral is at most
$C_M(1-u)^{-\delta}r^{\rdim-\rs-k}$, as desired.

For the outer part, derivatives falling on the cutoff are supported
on $r\le |x|\le 2r$ and each costs at most $C/r$. Consequently
\begin{align}
 \|D^k((1-\chi_r)\g_\rs)*b\|_\infty
 &\le C\|b\|_{L^1}
    +C\|b\|_\infty\left(r^{\rdim-\rs-k}
                     +\int_r^1v^{\rdim-1-\rs-k}\dd v\right)\notag\\
 &\le C M(1-u)^{-\delta}
 \left(1+r^{\rdim-\rs-2}+\int_r^1v^{\rdim-\rs-3}\dd v\right)\notag\\
 &\le C_\sigma M(1-u)^{-\delta}r^{-\sigma}.
\end{align}
In the second line we used the fixed support of $\rho_u$. In the
last line the integral is bounded for $\rdim-\rs>2$, logarithmic for
$\rdim-\rs=2$ and $O(r^{\rdim-\rs-2})$ otherwise. This proves the claim
since $\sigma>0$ and $\sigma\ge\rs+2-\rdim$.

Finally let $q=1-\tau\le\tau$. Since $\sigma\le\rs$ and $\sigma<2$,
\begin{align}
 \int_0^\tau(\tau-u)^{1-\sigma}(1-u)^{\rs-2-\delta}\dd u
 &=\int_0^\tau r^{1-\sigma}(q+r)^{\rs-2-\delta}\dd r\notag\\
 &\le Cq^{\rs-2-\delta}\int_0^q r^{1-\sigma}\dd r
       +C\int_q^\tau r^{\rs-\sigma-1-\delta}\dd r\notag\\
 &\le \frac{Cq^{\rs-\sigma-\delta}}{2-\sigma}
        +\frac{Cq^{-\delta}}{\delta}
 \le C_{\rs,\delta,\sigma}q^{-\delta}.
\end{align}
It follows from~\eqref{eq:packetavg} and the bounds for the lower
derivatives that
$\|\rho_\tau\|_{C^m}\le C_0+C_M\lambda(1-\tau)^{-\delta}$.
First take $M>4C_0$ and then $\lambda$ small. This gives the
strict improvement of~\eqref{eq:bootstrap}.

In original variables the spatial density is therefore bounded
by $C(1+t)^{-\rdim}$ and the unmultiplied force by $C(1+t)^{-1-\rs}$
by scaling and the uniform $C^{m-2}$ bound from~\eqref{eq:Yrho}.
This proves velocity convergence uniformly on the initial support.
Reversing velocities treats negative times.

It remains to choose the datum. Let $\epsilon$ be a fair sign and
take
\begin{equation}
 X(0)=\epsilon(e_1+e_2)+\xi,\qquad
 V(0)=\epsilon(e_1-e_2)+\zeta ,
\end{equation}
with independent smooth radial noises supported in balls of radius
$r$, independent of the sign. The law is invariant under
$(x,v)\mapsto(-x,-v)$ and $(x,v)\mapsto(Sx,-Sv)$, so the first
two assertions of~\eqref{eq:anis} follow from uniqueness and time
reversal. The initial velocity variances agree. The outgoing
difference of second moments divided by $2\lambda$ equals
\begin{equation}
 \int_0^\infty \E[V_1(t)F_{t,1}(X(t))-V_2(t)F_{t,2}(X(t))]\dd t ,
\end{equation}
with the unmultiplied field in original variables. As $\lambda\to0$
the integral converges to its value on free trajectories, by the
integrable force bound and smooth convergence on compact intervals
from Lemma~\ref{lem:local}. For two independent free trajectories
write $z$ for their position difference at time $t$ and $v$ for
the velocity difference. The free integrand is
\begin{equation}
 \frac12\lim_{\eta\downarrow0}
 \E\left[\ind_{\{|z|>\eta\}}\frac{v_1 z_1-v_2 z_2}{|z|^{\rs+2}}\right].
\end{equation}
To justify the formula, put $K_\eta=\ind_{\{|x|>\eta\}}\Force_\rs$.
For a smooth compactly supported test $\psi$, integrating by parts
and subtracting $\psi(0)$ in the boundary term gives
\begin{align}
 \left|\int K_\eta\psi-\int\g_\rs\nabla\psi\right|
 &\le \int_{|x|<\eta}\g_\rs(x)|\nabla\psi(x)|\dd x
  +\g_\rs(\eta e_1)\int_{|x|=\eta}|\psi(x)-\psi(0)|\dd S(x)\notag\\
 &\le C\eta^{\rdim-\rs}\|\nabla\psi\|_\infty.
\end{align}
Thus one may first truncate the field, then exchange the two free
trajectories and average, using oddness of $K_\eta$.

For equal signs the truncated expectation vanishes by rotation
invariance. For opposite signs, up to simultaneous change of sign,
\begin{align}
 z&=2((1+t)e_1+(1-t)e_2)+O(r(1+t)),\notag\\
 v&=2(e_1-e_2)+O(r),\qquad
 v_1z_1-v_2z_2=4(1+t)+4(1-t)+O(r(1+t)).
\end{align}
Hence $|z|\ge c(1+t)$ for small $r$ and the integrand is dominated
by $C(1+t)^{-1-\rs}$. The signs are opposite with probability $1/2$.
By dominated convergence the free integral tends, as $r\to0$, to
\begin{equation}
 \frac14\int_0^\infty\frac{8}{(8(1+t^2))^{(\rs+2)/2}}\dd t>0.
\end{equation}
Thus the outgoing second moments differ for small fixed $r$
and then small fixed $\lambda$, as do the incoming ones by the symmetry.
Finally use~\eqref{eq:scale} with $a=\lambda^{-1/\rs}$ and $T=1/a$
to return to unit coupling with unchanged velocities. This proves
the lemma.
\end{proof}

\subsection{Superposition of concentrated solutions}\label{sec:clouds}
We use the solution of Lemma~\ref{lem:packet} to construct the one-particle density in Theorem~\ref{th:slow}. Let $(Y(t),U(t))$
denote the original-space unit-coupling characteristics from
Lemma~\ref{lem:packet}. Let $C,P$ be independent, radial and
independent of the packet, with densities $c,p$. We take either smooth densities positive on the open unit ball and vanishing outside, or densities proportional to $\exp(-\langle\cdot\rangle)$. Define
\begin{equation}\label{eq:targetslow}
 f^\circ=\operatorname{law}(C,P+U_-).
\end{equation}
In the strictly positive case this is a strictly positive Schwartz density
with $|\log f^\circ(z)|\le C'(1+|z|)$.

Take a smooth compactly supported signed test $\phi(x)$ odd under
$S$ and equal, up to sign, to $x_1^2-x_2^2$ on a large ball, with
a radial cutoff at twice its radius. Write $\mathcal V_t$ for
continuum evolution and $m(t)=\int\phi\,\mathcal V_t f^\circ$.
Then $m(0)=m'(0)=0$ by symmetry and centering, and
\begin{equation}
 m''(0)=\int v^{\mathsf T}D^2\phi(x)v f^\circ(x,v)\dd x\dd v+
         \int\nabla\phi(x)\cdot F_0(x)c(x)\dd x .
\end{equation}
The second term is zero by the reflection. As the radius increases
the first tends up to sign to twice the difference in~\eqref{eq:anis}
by dominated convergence. Choose the radius, the sign and a fixed
small time $T>0$ so that $m(T)>0$.

\smallskip
\noindent\emph{The positions of the components.}\enspace Restrict $C,P$ to the balls of radius $1-\eta$ in the compact case
and $\eta^{-1}$ in the positive case, renormalizing. Use $L$
independent copies $(c_j,p_j)$ of these centers and boosts.
Fix $A>1$ and set
\begin{equation}
 \ell=L^{-1/\rs},\qquad h=A\ell,\qquad
 B=L^{-D},\qquad 1/\rdim<D<1/\rs .
\end{equation}
Impose separation $8B$ and~\eqref{eq:count} with $L$ in place of
$N$, for fixed $\eta$. Denote this conditional distribution of
the parameters by $\pi$. Although the probability of the separation
can tend to zero, its cost in the density of any fixed $k$ centers
is $1+o_L(1)$ by deletion as in Section~\ref{sec:many}. Thus any
fixed number of their laws converge in total variation to the
product of the restricted laws. In particular
\begin{equation}\label{eq:centE}
 L^{-2}\sum_{j\ne i}\g_\rs(c_i-c_j)
 \longrightarrow \iint\g_\rs(x-y)c_\eta(x)c_\eta(y)\dd x\dd y
 \quad\text{in }L^1(\pi),
\end{equation}
where the sum is over ordered pairs and $c_\eta$ is the restricted
density. Indeed set $K_\epsilon(x,y)=\g_\rs(x-y)\ind_{\{|x-y|>\epsilon\}}$
and let $U_\epsilon$ be the average on the left with $K_\epsilon$
in place of the potential. For fixed $\epsilon$ the deletion bound
and convergence in total variation give
\begin{align}
 \E_\pi U_\epsilon
 &=\frac{L(L-1)}{L^2}\E_\pi K_\epsilon(c_1,c_2)
 \longrightarrow \iint K_\epsilon(x,y)c_\eta(x)c_\eta(y)\dd x\dd y,\notag\\
 \E_\pi U_\epsilon^2
 &=\frac{L(L-1)(L-2)(L-3)}{L^4}
 \E_\pi[K_\epsilon(c_1,c_2)K_\epsilon(c_3,c_4)]+O_\epsilon(L^{-1}).
\end{align}
The error comes from $O(L^3)$ choices with at least one repeated
index. The last line tends to the square of the limit in the first.
By the two-center bound the expected error of truncation is at most
\begin{equation}
 C\|c_\eta\|_\infty\int_{|z|\le\epsilon}\g_\rs(z)\dd z
 \le C_\eta\epsilon^{\rdim-\rs},
\end{equation}
as is the error for the limiting integral. This proves~\eqref{eq:centE}.

For a realization of the parameters let $g^0$ be the equally
weighted mixture of the laws of
$(c_j+\ell Y(0),p_j+U(0))$. Evolve this smooth compact density on
$[-h,h]$ by~\eqref{eq:vp}. We claim that in variables $x/\ell,t/\ell$
the $j$-th component, normalized to mass one, is within $o_L(1)$
in supremum norm of the density of
\begin{equation}\label{eq:ideal}
 (c_j/\ell+u p_j+Y(u),p_j+U(u)),\qquad |u|\le A .
\end{equation}
Its support lies in the $o_L(1)$ neighborhood of the indicated
support. Both assertions hold uniformly over the allowed parameters
at fixed $\eta,A$.

Indeed in scaled variables the force due to each component has
coefficient $\ell\ell^{-1-\rs}/L=1$. While the supports in the
moving frames stay inside a fixed large ball, the distance in
scaled variables from that ball for component $i$ to component
$j$ is at least $|c_i-c_j|/(2\ell)$, since $\ell/B\to0$.
Denote by $F_i^{\rm ext}$ the sum of the fields of all the other
components there. Summing over shells of radii $R=2^kB$, $k\ge0$,
up to a fixed radius depending on $\eta$, we have by~\eqref{eq:count}
\begin{align}
 \|F_i^{\rm ext}\|_\infty
 &\le C\ell^{\rs+1}\sum_{j\ne i}|c_i-c_j|^{-\rs-1}
 \le C_{\eta,A}\ell^{\rs+1}\sum_R R^{-\rs-1}(LR^\rdim+\log L)\notag\\
 &\le C_{\eta,A}\ell^{\rs+1}(1+\log L)^2
          (L+LB^{\rdim-\rs-1}+B^{-\rs-1})\notag\\
 &=C_{\eta,A}(1+\log L)^2
 \left(\ell+\frac{\ell}{B} B^{\rdim-\rs}
              +\left(\frac{\ell}{B}\right)^{\rs+1}\right)=o_L(1).
\end{align}
Here $\ell^\rs L=1$ and $\ell/B=L^{D-1/\rs}$. Each spatial
derivative of order $j$ gains a factor $C_j(\ell/B)^j$ in this
bound. The components are separated, so these estimates hold also
when $\rs\ge\rdim-1$.
Apply Remark~\ref{rem:stability} in the moving frames with the
remaining fields as external forces. If uniform convergence or
continuation failed, choose a sequence of offending components
up to first exit, with the same fixed reference in their frames.
The uniform field estimates and the remark exclude such an exit.
For fixed $L$ the smooth components give a solution by summation
and uniqueness. This proves the comparison and gives measurable
dependence on the centers by continuous dependence.

Let $g^-=\mathcal V_{-h}g^0$, $g^+=S_\#\mathcal V_h g^0$.
Choose $g$ uniformly between these two, also averaging the centers.
The limits below are taken by choosing $\eta$ small, then $A$ large
depending on $\eta$, then $L$ large depending on both.
\begin{lemma}\label{lem:gavg}
In these choices
\begin{align}
 \E g&\le(1+o(1)) f^\circ,\qquad
 \sup_g\|g/f^\circ\|_\infty\le C_{\eta,A} L^{\rdim/\rs-1},\label{eq:avgupper}\\
 \cH(\E[g^{\otimes k}]\mid(f^\circ)^{\otimes k})&\to0
               \quad\text{for every fixed }k,\label{eq:blockavg}\\
 \E|H(g)-H(f^\circ)|&\to0 .\label{eq:Eavg}
\end{align}
The supports at each stage lie in a common compact subset of
$\{f^\circ>0\}$.
\end{lemma}
\begin{proof}
Write $D_-$ for the compact support of $U_-$. It is the image
of the initial support by continuity of the uniform velocity limit.
In the compact case all supports lie in
\begin{equation}
 \{|x|\le1-\eta/2,\quad \operatorname{dist}(v,D_-)\le1-\eta/2\}
 \Subset\{f^\circ>0\}
\end{equation}
by~\eqref{eq:anis}, uniform scattering and~\eqref{eq:ideal}.
For the positive case use a sufficiently large ball depending on
$\eta$. The density of a single normalized component in physical
coordinates costs at most $C_{\eta,A}\ell^{-\rdim}$. Spatial disjointness
gives the second bound of~\eqref{eq:avgupper}.

For the mean, let $g_j$ be the normalized physical density of the
$j$-th component for a fixed branch and $g_j^{\rm id}$ the density
given by~\eqref{eq:ideal} after undoing the spatial scaling and
applying the reflection for the positive branch. Denote by $K_\eta$
the compact set just chosen and by $S_u$ the identity for $u=-A$
and $S$ for $u=A$. Uniformly in the allowed parameters,
\begin{equation}
 g_j(x,v)\le\ind_{K_\eta}(x,v)
 \left(g_j^{\rm id}(x,v)+
 \epsilon_L\ell^{-\rdim}\ind_{\{|S_u x-c_j|\le C_{\eta,A}\ell\}}\right),
 \qquad \epsilon_L=o_L(1).
\end{equation}
Indeed the error is needed only on the actual support, which
satisfies the displayed position constraint. The right side uses
only $(c_j,p_j)$ and the fixed branch. Under independent restricted
sampling the error is bounded on average by
\begin{equation}
 \epsilon_L\ell^{-\rdim}
 \int_{|S_u x-y|\le C_{\eta,A}\ell}c_\eta(y)\dd y
 \le C_{\eta,A}\epsilon_L .
\end{equation}
For the ideal part remove both restrictions at the reciprocal
probability cost tending to one as $\eta\downarrow0$. At fixed
packet phase the change of variables
\begin{equation}
 P=S_u v-U(u),\qquad C=S_u x-\ell\big(u(S_u v-U(u))+Y(u)\big)
\end{equation}
has absolute Jacobian one. Hence the unrestricted average is
\begin{equation}
 \E\big[c\big(S_u x-\ell(u(S_u v-U(u))+Y(u))\big)\,p(S_u v-U(u))\big] .
\end{equation}
By radial symmetry and~\eqref{eq:anis},
$c(S_u x)\E p(S_u v-U_\pm)=f^\circ(x,v)$ for $u=\pm A$.
Thus on $K_\eta$ the absolute error of this average is bounded by
\begin{equation}
 C_{\eta,A}\ell+\|c\|_\infty\|\nabla p\|_\infty
           \sup_{\supp G_0}|U(\pm A)-U_\pm|.
\end{equation}
Choose $A$ and then $L$ so that the sum of the absolute errors is
below $\eta\min_{K_\eta} f^\circ$. The deletion estimate for a
single center costs a further factor $1+o_L(1)$. Averaging over
$j$ proves the first assertion of~\eqref{eq:avgupper} for each branch.

For $k$ product samples choose the component indices independently
and uniformly. Write $q$ for the probability that some two coincide
and $D_k,R_k$ for the respective densities conditional on distinct
indices and on a repetition, after averaging all parameters. For
distinct indices multiply the preceding majorants before averaging.
By the $k$-center deletion bound the integral of their product
costs at most $1+o_L(1)$ times the product of their integrals under
independent restricted sampling, for either branch. Thus
\begin{align}
 D_k&\le (1+o(1))(f^\circ)^{\otimes k},\qquad
 q\le\binom{k}{2}L^{-1},\notag\\
 R_k&\le\big(C_{\eta,A} L^{\rdim/\rs}\big)^k(f^\circ)^{\otimes k}.
\end{align}
The last bound uses only the supremum bound on each normalized
component and the minimum on $K_\eta$. By convexity,
\begin{align}
 \cH(\E[g^{\otimes k}]\mid(f^\circ)^{\otimes k})
 &\le(1-q)\cH(D_k\mid(f^\circ)^{\otimes k})
      +q\cH(R_k\mid(f^\circ)^{\otimes k})\notag\\
 &\le o(1)+\frac{k}{L}\binom{k}{2}
    \left(\log C_{\eta,A}+\frac{\rdim}{\rs}\log L\right).
\end{align}
Here and below we omit terms of weight zero. This proves~\eqref{eq:blockavg}.

To prove~\eqref{eq:Eavg}, take $b_R(v)=\min(|v|^2,R)$. By
\eqref{eq:blockavg} for $k=1,2$ and Pinsker's inequality,
\begin{equation}
 \E\left(\int b_R(g-f^\circ)\right)^2
 =\int b_R^{\otimes2}\E[g^{\otimes2}]
 -2\left(\int b_R\E g\right)\left(\int b_R f^\circ\right)
 +\left(\int b_R f^\circ\right)^2\longrightarrow0.
\end{equation}
The expected truncation error is bounded by
$(1+o(1))\int (|v|^2-b_R)f^\circ$ by~\eqref{eq:avgupper}.
This gives the asserted kinetic energy convergence in mean.

For different components the distance differs from $|c_i-c_j|$
by at most $C_{\eta,A}\ell$. By the mean value theorem the error
in the corresponding part of twice the potential energy is at most
\begin{equation}
 C_{\eta,A}\frac{\ell}{B}\frac1{L^2}
     \sum_{i\ne j}\g_\rs(c_i-c_j),
\end{equation}
which tends to zero in mean by~\eqref{eq:centE}. For the same
component let $\rho_j$ be its normalized spatial density in the
scaled moving frame before reflection at $u=\pm A$. Its distance
from $\rho_{G_u}$ in supremum norm is $o_L(1)$ by~\eqref{eq:ideal}
and bounded velocity support. The contribution from equal indices
to twice the potential energy is
\begin{equation}
 \frac{\ell^{-\rs}}{L^2}\sum_{j=1}^L
   \iint\g_\rs(y-y')\rho_j(y)\rho_j(y')\dd y\dd y'
 =\iint\g_\rs(y-y')\rho_{G_u}(y)\rho_{G_u}(y')\dd y\dd y'
 +o_L(1).
\end{equation}
Indeed $\ell^{-\rs}=L$ and on the common support in a fixed ball
of radius $R_{\eta,A}$ the replacement costs at most
$2\sup_j\|\rho_j-\rho_{G_u}\|_\infty
\int_{|z|\le 2R_{\eta,A}}\g_\rs(z)\dd z$. By Lemma~\ref{lem:packet},
\begin{equation}
 \|\g_\rs*\rho_{G_u}\|_\infty
 \le C(1+A)^{-\rdim}\int_0^{1+A}r^{\rdim-1-\rs}\dd r
       +\frac1{\rs}(1+A)^{-\rs}
 \le C(1+A)^{-\rs}.
\end{equation}
Finally $c_\eta\le2c$ for small $\eta$ and $c_\eta\to c$ almost
everywhere, so the limit in~\eqref{eq:centE} tends by domination
to twice the potential energy of $f^\circ$.
\end{proof}

\subsection{Passage from the continuum to the particles}\label{sec:budget}
To finish the proof of Theorem~\ref{th:slow}, we distinguish three ways of passing from
Lemma~\ref{lem:gavg} to particle laws. In all of them the order of
choices in that lemma precedes the limit in $N$. In particular we
only invoke convergence for product data at a \emph{fixed} smooth
density on a fixed time interval.

\smallskip
\noindent\emph{When the continuum solution exists up to the observation time.}\enspace Suppose $\rs>0$ is in the range of~\eqref{eq:life}. By Appendix~\ref{sec:continuum} the smooth solutions with compactly supported initial data exist globally in this range. We may therefore evolve each of the concentrated distributions for the entire time to be considered below.

Take the compact choice of~\eqref{eq:targetslow}. Conditional on
the centers and boosts, autonomy and reflection as in~\eqref{eq:time}
give
\begin{align}
 \frac12\sum_{\pm}\int\phi\,\mathcal V_T g^\pm
 &=\frac12\int\phi\,(\mathcal V_{T-h}g^0-\mathcal V_{T+h}g^0)\notag\\
 &=-\frac12\int_{T-h}^{T+h}\int
       v\cdot\nabla\phi(x)\,(\mathcal V_t g^0)(x,v)\dd x\dd v\dd t .
\end{align}
Averaging and using Cauchy--Schwarz and conservation of energy, we get
\begin{equation}\label{eq:opposite}
 \left|\E\int\phi\,\mathcal V_T g\right|
 \le h\|\nabla\phi\|_\infty \E\sqrt{2H(g^0)}=o(1) .
\end{equation}
Here $H(g^0)=H(g)$ and~\eqref{eq:Eavg} applies. If some fixed
smooth compact datum violates convergence of the expected position
test $\phi$ at this $T$ for product data, the product laws themselves
give the required example. Otherwise use $Q=\E[g^{\otimes N}]$.
The particle expectation of $\phi$ tends to the left-hand average
inside absolute values by bounded convergence at fixed parameters.
The energy error relative to $H(g)$ tends to zero by truncation
and the four-label argument, uniformly at fixed parameters by the
density bound. The first marginal and fixed block assertions are
given by Lemma~\ref{lem:gavg} and the correction in
Section~\ref{sec:correct}. Before correction, convexity,
tensorization and~\eqref{eq:avgupper} give
\begin{align}
 N^{-1}\cH(Q\mid(f^\circ)^{\otimes N})
 &\le \frac1N\E\cH(g^{\otimes N}\mid(f^\circ)^{\otimes N})
 =\E\int g\log\frac{g}{f^\circ}\notag\\
 &\le (\rdim/\rs-1)\log L+\log C_{\eta,A}.
 \label{eq:logbudget}
\end{align}
If $Q_1\le(1+\alpha)f^\circ$ with $\alpha>0$, use
$P=Q/(1+\alpha)$ and $\gamma=\alpha/(1+\alpha)$ in
Lemma~\ref{lem:restore}. By~\eqref{eq:correctentropy} the increase
per particle is at most $\gamma\log(1/\gamma)$. Since the relative
density is bounded for fixed $N$, Section~\ref{sec:smoothing}
allows us to smooth this correction while preserving the first
marginal and changing all the estimates by at most $1/N$.

\smallskip
\noindent\emph{Using the particle dynamics over a short time.}\enspace Here we need no long-time continuation for the concentrated
components. Take the compact choice again and assume~\eqref{eq:range}.
For fixed $\eta,A,L$ draw the centers under $\pi$ and then sample
i.i.d.\ from $g^0$. Use the exact particle evolution in~\eqref{eq:two}.
By~Theorem~\ref{thm:main} in both directions the full endpoint
laws at fixed centers are contiguous to $(g^\pm)^{\otimes N}$,
respectively, and their fixed marginals converge in total variation
to those products of the corresponding order. Negative times use
velocity reversal. All the continuum intervals in question were
constructed in Section~\ref{sec:clouds}. By bounded convergence
the probability of \emph{any} particle at either endpoint being
outside the corresponding support tends to zero, since each such
event has zero product probability. Condition jointly before choosing
the branch on both inclusions. This changes the law by $o_N(1)$
in total variation. The two endpoints still come from the same
particle trajectory. The energy error relative to $H(g^0)$ tends
to zero in mean, by conditioning the corresponding product estimate
at time zero. The expected signed test tends to zero in the successive
choices by~\eqref{eq:time}.

The conditioned law $Q$ after the branch choice satisfies
\begin{equation}
 \frac1N\cH(Q\mid(f^\circ)^{\otimes N})\le C_{\eta,A,L}.
\end{equation}
To see this, let $p_N$ denote the probability of the joint conditioning event, $K$ the endpoint compact set in Lemma~\ref{lem:gavg}, and $c_K=\min_K f^\circ>0$. For fixed centers the density at the central time is bounded by $\|g^0\|_\infty^N$. Volume preservation on each branch, followed by integration over the centers, gives
\begin{align}
 \frac{\dd Q}{\dd(f^\circ)^{\otimes N}}
 &\le \frac1{p_N}\left(\frac{\sup_{\rm centers}\|g^0\|_\infty}{c_K}\right)^N,\notag\\
 \frac1N\cH(Q\mid(f^\circ)^{\otimes N})
 &\le \log\frac{\sup_{\rm centers}\|g^0\|_\infty}{c_K}
        +\frac1N\log\frac1{p_N}.
\end{align}
We used the \emph{joint} probability $p_N\to1$, so no lower bound on the conditional probability at each choice of centers is needed. For the exact marginal correction we additionally
translate all phases by the same smooth random shift $(a,b)$ of
size at most $\epsilon$, independently of the configuration.
This preserves symmetry and the preceding estimate with a slightly
larger compact set. It changes the kinetic energy by $O(\epsilon)$
at fixed parameters and the terminal position test by at most
$(1+T)\epsilon\|\nabla\phi\|_\infty$, since the trajectory translates
by $a+tb$ in position. Distances are unchanged.

At fixed parameters and $\epsilon$, the first marginal now converges
uniformly to the convolution of $\E g$ with the shift density,
since the unshifted convergence was in total variation. The latter
convolution converges uniformly to $\E g$ as $\epsilon\to0$ by
continuity and compact support. Take $\epsilon$ small, then $N$
large, for the error to be less than $\eta$ times the minimum of
$f^\circ$ on the larger compact set. For each fixed $k$ the
unshifted endpoint block densities need not have a uniform bound
from the full density estimate alone. We give the additional
argument needed for their entropies.

Conditionally at fixed centers denote the event of both inclusions
by $E$ and its probability by $p_N$. Then $p_N\to1$ pointwise.
The normalized conditional endpoints have relative densities
bounded by $\|g^0\|_\infty^N/(p_N\min(f^\circ)^N)$ relative to the
target product, using the minimum on the common compact set.
Their entropy per particle relative to $(f^\circ)^{\otimes N}$
converges to $\cH(g^\pm\mid f^\circ)$. In fact the entropy with
respect to Lebesgue measure divided by $N$ is exactly
\begin{equation}
 \E\left[\frac1N\sum_i\log g^0(Z_i(0))\ \middle|\ E\right]
                 -\frac{\log p_N}{N}
 \longrightarrow \int g^0\log g^0=\int g^\pm\log g^\pm .
\end{equation}
To see that the conditioning is harmless, write
$W_N=N^{-1}\sum_i\log g^0(Z_i(0))$. At fixed parameters, uniformly
in the admissible centers, we have
\begin{align}
 \E W_N^2&\le\int g^0\log^2 g^0\le C_{\eta,A,L},\notag\\
 p_N\left|\E[W_N\mid E]-\E W_N\right|
 &=\left|\E[(\ind_E-p_N)W_N]\right|
 \le C_{\eta,A,L}\sqrt{p_N(1-p_N)}.
\end{align}
Here $u\log^2 u$ is bounded on the common range of the densities
and the supports are in a fixed compact set. The equality of the
two limiting integrals follows from volume preservation for the
continuum flow. The cross term uses first marginal convergence
and boundedness of $\log f^\circ$ on the compact set. With
$\bar p_N=\int p_N\dd\pi\to1$, the law of the parameters under
the joint conditioning satisfies
\begin{equation}
 \int\left|\frac{p_N}{\bar p_N}-1\right|\dd\pi
 \le \frac{2(1-\bar p_N)}{\bar p_N}\longrightarrow0 .
\end{equation}
The entropy limits persist after averaging with this weight by
the preceding bounds and $p_N|\log p_N|\le1/e$, taking zero
contribution wherever $p_N=0$. The argument holds unchanged
with the small translation included
as a parameter and $g^\pm$ translated. We next give the general
entropy argument passing from this calculation to the mixture.

\smallskip
\noindent\emph{Entropy of the mixture.}\enspace We give the details because a small full entropy per particle
relative to a moving product does not by itself justify replacing
that product in the denominator. Use a random parameter $\omega$
in a finite-dimensional space with laws $\pi_N\to\pi$ in total
variation. In the application it consists of the centers and
boosts, the branch and, if used, the common translation. Let $R_N^\omega$
be the corresponding symmetric conditional laws, with limiting
one-point density $g_\omega$. Suppose at each fixed parameter,
outside a null set, the first marginal converges narrowly to
$g_\omega$, the conditional specific entropy relative to
$(f^\circ)^{\otimes N}$ tends to $\cH(g_\omega\mid f^\circ)$, and
these entropy limits hold also after averaging. In our applications
the densities $g_\omega$ are uniformly bounded on a common compact
subset of $\{f^\circ>0\}$ for each fixed stage.

For $n=\lfloor N/k\rfloor$ discard the unused labels and
subtract the entropies of $n$ disjoint blocks. By symmetry,
\begin{align}
 \cH(R_N^\omega\mid(f^\circ)^{\otimes N})
 &\ge \cH(R_{N,nk}^\omega\mid(f^\circ)^{\otimes nk})\notag\\
 &= n\cH(R_{N,k}^\omega\mid(f^\circ)^{\otimes k})
   +\cH(R_{N,nk}^\omega\mid(R_{N,k}^\omega)^{\otimes n}).
\end{align}
First marginal convergence implies tightness of each fixed block,
by a union bound. If $R$ is a subsequential limit, each of its
one-point marginals is $g_\omega$. By lower semicontinuity along
that subsequence and $N/n\to k$,
\begin{align}
 \cH(R\mid g_\omega^{\otimes k})
 &=\cH(R\mid(f^\circ)^{\otimes k})
    -k\cH(g_\omega\mid f^\circ)\notag\\
 &\le \limsup_N\frac1n\cH(R_N^\omega\mid(f^\circ)^{\otimes N})
       -k\cH(g_\omega\mid f^\circ)=0.
\end{align}
The subtraction is legitimate since the block entropy relative to
$(f^\circ)^{\otimes k}$ is finite by the preceding bound, and the
integral of each $\log(g_\omega/f^\circ)$ against $R$ is finite
by its marginal. Thus $R=g_\omega^{\otimes k}$.

For a bounded continuous test $\psi$ on parameter and block space,
\begin{align}
 \int\!\int \psi(\omega,z)\dd R_{N,k}^\omega(z)\dd\pi_N(\omega)
 &=\int\!\int \psi(\omega,z)\dd R_{N,k}^\omega(z)\dd\pi(\omega)
         +o_N(1)\notag\\
 &\longrightarrow \int\!\int\psi(\omega,z)\dd g_\omega^{\otimes k}(z)\dd\pi(\omega)
\end{align}
by total variation convergence and then bounded convergence. This
proves narrow convergence of the joint laws.
For a joint law of two random variables denote by $I$ its entropy
relative to the product of its marginals. Set $M_N=\int R_{N,k}^\omega\dd\pi_N$ and
$J_N(\dd\omega,\dd z)=\pi_N(\dd\omega)R_{N,k}^\omega(\dd z)$.
Adding and subtracting the logarithm of the mixture density gives
\begin{align}
 \int\cH(R_{N,k}^\omega\mid(f^\circ)^{\otimes k})\dd\pi_N
 &=\int\log\frac{\dd R_{N,k}^\omega}{\dd M_N}(z)\dd J_N
   +\int\log\frac{\dd M_N}{\dd(f^\circ)^{\otimes k}}(z)\dd M_N\notag\\
 &=\cH(J_N\mid\pi_N\otimes M_N)+\cH(M_N\mid(f^\circ)^{\otimes k}).
\end{align}
The first term on the last line is $I(\omega;Z_1,\ldots,Z_k)$.
Precisely the same identity holds for the limiting joint law $J$
and block marginal $M$. The disjoint block estimate and the averaged
entropy assumption give
\begin{align}
 \limsup_N\int\cH(R_{N,k}^\omega\mid(f^\circ)^{\otimes k})\dd\pi_N
 &\le \limsup_N\frac1n\int\cH(R_N^\omega\mid(f^\circ)^{\otimes N})\dd\pi_N\notag\\
 &=k\int\cH(g_\omega\mid f^\circ)\dd\pi .
\end{align}
Since $\pi_N\otimes M_N$ converges narrowly to $\pi\otimes M$,
the variational formula for relative entropy against bounded
continuous tests gives
\begin{equation}
 \liminf_N\cH(J_N\mid\pi_N\otimes M_N)\ge\cH(J\mid\pi\otimes M).
\end{equation}
Subtracting and using the chain rule for $J$ gives
\begin{equation}\label{eq:mixlim}
 \limsup_N \cH\left(\int R_{N,k}^\omega\dd\pi_N\
           \middle|\ (f^\circ)^{\otimes k}\right)
 \le \cH\left(\int g_\omega^{\otimes k}\dd\pi\
           \middle|\ (f^\circ)^{\otimes k}\right).
\end{equation}
For the preceding translated laws the right side tends as
$\epsilon\downarrow0$ to the entropy in~\eqref{eq:blockavg} at
fixed $\eta,A,L$, by boundedness on a common compact subset and
$L^1$ translation continuity. We can therefore apply the correction
and smoothing in Sections~\ref{sec:correct} and~\ref{sec:smoothing}. This proves the requisite
initial estimates in~\eqref{eq:range}. In this range the limiting
signed test for the constructed laws is zero, whereas $m(T)>0$.
In particular the construction is unconditional here.

\smallskip
\noindent\emph{The remaining positive powers.}\enspace We give an argument which requires only the short smooth evolution
of $g^0$ and uses only weak one-particle convergence in its
alternative. Take the strictly positive choice of~\eqref{eq:targetslow}.
If for some smooth compactly supported initial density and some
positive time of smooth existence the first marginal under product
initial data does not converge weakly to its Vlasov counterpart,
use that datum and those product laws. A smooth compactly supported
phase test detects this discrepancy along a subsequence, since
convergence against all such tests to a probability implies narrow
convergence by compact approximation. Otherwise we have the required
one-point convergence at each fixed short endpoint from $g^0$,
using also velocity reversal.

Take the unconditioned endpoint laws from the preceding construction,
without the common shift. At fixed centers their entropy divided
by $N$ relative to Lebesgue measure is exactly $\int g^0\log g^0$
by Liouville. Their one-point second moments are bounded uniformly
in $N$ and in the allowed centers at this stage. Indeed by symmetry,
energy conservation and Cauchy--Schwarz, for $|t|\le h$,
\begin{align}
 \E|v_1(t)|^2
 &\le 2\E H_N(\bZ(0))\le 2H(g^0)\le C_{\eta,A,L},\notag\\
 \E|x_1(t)|^2
 &\le 2\E|x_1(0)|^2+2h\int_{-h}^h\E|v_1(u)|^2\dd u
 \le C_{\eta,A,L}.
\end{align}
Here the density and support bounds for $g^0$ bound its energy.
Reflection preserves both estimates. Choose the
radial densities in the strictly positive case proportional to
$\exp(-\langle x\rangle)$ and $\exp(-\langle v\rangle)$, respectively.
Then $|\log f^\circ(z)|\le C(1+|z|)$ since $U_-$ is bounded.
In particular for $R\ge1$,
\begin{equation}
 \int_{|z|>R}|\log f^\circ(z)|\dd R_{N,1}^\omega
 \le \frac{2C}R\int|z|^2\dd R_{N,1}^\omega\le\frac{C_{\eta,A,L}}R .
\end{equation}
Thus one-point convergence suffices to pass to the limit in the
cross term, and we obtain
\begin{align}
 \frac1N\cH(R_N^\omega\mid(f^\circ)^{\otimes N})
 &=\int g^0\log g^0-\int\log f^\circ\,\dd R_{N,1}^\omega\notag\\
 &\longrightarrow \int g_\omega\log g_\omega-
               \int g_\omega\log f^\circ=\cH(g_\omega\mid f^\circ).
\end{align}
The averaged assertion follows by dominated convergence. Apply
\eqref{eq:mixlim} and Lemma~\ref{lem:gavg}. The energy convergence
uses only conservation, product sampling at the central time and
\eqref{eq:Eavg}. The signed test tends to zero in the successive
choices by~\eqref{eq:time}. This argument does not give domination
of the first marginal by $(1+o(1))f^\circ$.

For this case we can make the endpoint laws smooth and compactly
supported as follows. At each fixed $N$ condition at the central
time on the minimum distance being at least $\epsilon$, using a
smooth factor between zero and one increasing to one off the
diagonals, and renormalize. For example use the product over pairs
of a smooth nondecreasing cutoff of distance divided by $\epsilon$.
The supports at the endpoints are then compact and avoid collisions
by continuity of the global flow. The density is smooth by volume
preservation and smooth dependence on the support. At fixed stage
all the initial central density derivatives are uniformly bounded
over the center parameters, by the explicit formula for $g^0$.
The new densities and their marginals converge in total variation
and are dominated by twice the original ones for small $\epsilon$.
The energy error converges by integrability. Relative entropies
converge as well. Indeed, for original relative density $r$ the positive
parts are dominated by $2r\log^+(2r)$ and the negative parts by
$1/e$ under the reference probability. Use convergence in measure.
Thus the errors in all required estimates can be taken below $1/N$.

\subsection{Conclusion of the proof of Theorem~\ref{th:slow}}
In each case the choices can be made before specifying the entropy
budget except for the thresholds in $N$. More precisely take
$\eta\downarrow0$ along a sequence indexed by $j$. At each step
choose $A$, then $L$, then the translation radius if used, so that
the limiting errors in energy, test, and block entropies up to
order $j$ tend to zero, using~\eqref{eq:avgupper} for a correction
weight tending to zero whenever the exact marginal is asserted.
At fixed parameters the bounds on the specific entropy are finite,
uniformly for all sufficiently large $N$. Take increasing thresholds
so the additional errors are below $1/j$ and $b_N$ exceeds those
bounds by one above the $j$-th threshold. Use that choice until
the next threshold. In the product alternative the entropy is zero
for every size. At the finitely many unused sizes choose any smooth
compact law satisfying the exact marginal requirement when applicable.

For a signed test change sign, passing to a subsequence if needed, so that the difference between the continuum and particle expectations has lower limit $\delta>0$. In the constructed cases the sign is fixed independently of $(b_N)_N$. Write $\nu,\nu_N$ for the continuum and particle laws at the time of observation, projected onto position if the test is spatial. Choose $0\le\chi\le1$ smooth and compactly supported, equal to one on $\supp\phi$, with $\int(1-\chi)\dd\nu\le\delta/(2\|\phi\|_\infty)$. Then
\begin{align}
 0\le\varphi&=\frac{\phi+\|\phi\|_\infty\chi}{2\|\phi\|_\infty}\le1,\notag\\
 \liminf_N\int\varphi\dd(\nu-\nu_N)
 &\ge\frac{\delta}{2\|\phi\|_\infty}-\frac12\int(1-\chi)\dd\nu
 \ge\frac{\delta}{4\|\phi\|_\infty}
\end{align}
along this subsequence. Rescaling by~\eqref{eq:scale} completes the proof of Theorem~\ref{th:slow}.

\begin{remark}\label{rem:rate}
In each of the constructions using $L$ concentrated components,
we may require
\begin{equation}
 \frac1N\cH(Q_N\mid f_0^{\otimes N})
       =(\rdim/\rs-1+o(1))\log L .
\end{equation}
Indeed the upper bound~\eqref{eq:logbudget} works in the second
construction too, by the central supremum bound
$C_{\eta,A}L^{\rdim/\rs-1}$, volume preservation and the endpoint
minimum on a compact set depending on $\eta$ alone. In the last
construction use convexity, the computed limit of the conditional
specific entropy and~\eqref{eq:avgupper}. Require logarithms of
constants depending on $\eta,A$ to be $o(\log L)$.

Conversely, the positions lie, up to a fraction tending to zero in
probability, in $L$ balls of radius $C_{\eta,A}\ell$ with centers
in a fixed ball at each stage. This follows from the support comparison immediately after~\eqref{eq:ideal}, in the original variables and before correction, taking the translation
radius smaller than $\ell$. For the last construction use conditional
one-point convergence and Markov's inequality, with slightly enlarged
balls. The correction has probability tending to zero, and the
smoothing changes total variation by $o(1)$. Round centers to a
grid of mesh $\ell$ and enlarge radii again. There are at most
$(C_{\eta,A} L^{\rdim/\rs})^L$ candidate unions, each of spatial probability
at most $C_{\eta,A}' L^{1-\rdim/\rs}$. The product probability of at least
$(1-\epsilon)N$ positions in one such union is at most
\begin{equation}
 (C_{\eta,A} L^{\rdim/\rs})^L 2^N
       (C_{\eta,A}'L^{1-\rdim/\rs})^{(1-\epsilon)N}.
\end{equation}
Let $E_N$ denote this event, $p_N=Q_N(E_N)$ and
$q_N=f_0^{\otimes N}(E_N)$ in the corresponding units. Take
$L/N\to0$ by enlarging the thresholds and $\epsilon\downarrow0$
slowly enough that $p_N\to1$. By data processing,
\begin{align}
 \frac1N\cH(Q_N\mid f_0^{\otimes N})
 &\ge\frac1N\left(p_N\log\frac{p_N}{q_N}
       +(1-p_N)\log\frac{1-p_N}{1-q_N}\right)\notag\\
 &\ge\frac{p_N}N\log\frac1{q_N}-\frac{\log2}{N},\notag\\
 \frac1N\log\frac1{q_N}
 &\ge (1-\epsilon)\big((\rdim/\rs-1)\log L-\log C_{\eta,A}'\big)
       -\log2\notag\\
 &\hspace{1em}-\frac LN\left(\frac{\rdim}{\rs}\log L+\log C_{\eta,A}\right).
\end{align}
Dividing by $\log L$ gives the desired lower bound.

In~\eqref{eq:range} one may also require a positive lower limit
of the covariance of the position test of two distinct labels
in Theorem~\ref{th:slow}. Mix the constructed law and the product
with equal probabilities. Before normalizing the signed test, put
$Y_N=N^{-1}\sum_i\phi(x_i(T))$ and denote the mixing variable by $J$,
equal to one for the product and zero for the constructed law. Then
$\E[Y_N\mid J=0]\to0$ by the construction and
$\E[Y_N\mid J=1]\to m(T)>0$ by Theorem~\ref{thm:main}. As
in~\eqref{eq:variance},
\begin{align}
 \frac{N-1}{N}\Cov(\phi(x_1(T)),\phi(x_2(T)))
 &=\operatorname{Var}(Y_N)-\frac1N\operatorname{Var}(\phi(x_1(T)))\notag\\
 &\ge\frac14\big(\E[Y_N\mid J=1]-\E[Y_N\mid J=0]\big)^2
       -\frac{\|\phi\|_\infty^2}N.
\end{align}
This gives a lower limit at least $m(T)^2/4$. The compact cutoff
used to normalize the test can be chosen equal to one on the
continuum support. Its conditional mean tends to one for $J=1$
and is at most one for $J=0$, so the difference of conditional
means has positive lower limit after normalization.
Convexity preserves the budget.
\end{remark}

\subsection{The choice of reference measure}\label{sec:reference}

We conclude by comparing the relative entropies obtained with the two initial laws of Section~\ref{sec:contig}. Whereas Corollary~\ref{cor:contig} uses the square integrability of the potential, the comparison per particle only requires a sublinear bound on the logarithm of the partition function and convergence of the mean interaction energy.

\begin{proposition}\label{pr:gibbs}
For the laws $Q_N$ of Theorems~\ref{th:failure}, \ref{th:slow} and~\ref{th:round}, and every $B<\infty$, we have
\begin{equation}\label{eq:gibbs}
 \sup_{0\le\beta\le B}\frac1N
 \left|\cH(Q_N\mid\Gamma_{N,\beta})-\cH(Q_N\mid P_0)\right|\longrightarrow0 .
\end{equation}
In particular, we may impose the bound in~\eqref{eq:slow} simultaneously for all the references~\eqref{eq:modG} with $0\le\beta\le B$. In~\eqref{eq:round} we may likewise replace $(D_\# f_0)^{\otimes N}$ by $(D^N)_\#\Gamma_{N,\beta}$, uniformly for $0\le\beta\le B$.
\end{proposition}

\begin{proof}
By~\eqref{eq:modG},
\begin{equation}
 \cH(Q_N\mid\Gamma_{N,\beta})-\cH(Q_N\mid P_0)
     =\beta\E_{Q_N}\mathcal D_N+\log Z_{N,\beta}.
\end{equation}
For $\rs<\rdim/2$ the last term is bounded by~\eqref{eq:partition}. For $\rdim/2\le\rs<\rdim$ we still have the lower bound in~\eqref{eq:partition} by Jensen's inequality. For the upper bound set
\begin{equation}
 V_R(x)=\frac1{\rs\Gamma(\rs/2)}
        \int_0^{R^2} e^{-t|x|^2}t^{\rs/2-1}\dd t .
\end{equation}
This is positive definite by the Gaussian Fourier transform, is
bounded by $V$, and satisfies $V_R(0)=C_\rs R^\rs$.
By the Gaussian integral we have
\begin{align}
 \|(V-V_R)*\rho_0\|_\infty
 &\le \frac{\|\rho_0\|_\infty}{\rs\Gamma(\rs/2)}
 \int_{R^2}^\infty t^{\rs/2-1}\int_{\R^\rdim}e^{-t|x|^2}\dd x\dd t\notag\\
 &\le C\int_{R^2}^\infty t^{(\rs-\rdim)/2-1}\dd t=C'R^{\rs-\rdim}.
\end{align}
Writing $\mu_N=N^{-1}\sum_i\delta_{x_i}$, we deduce that
\begin{align}
 \mathcal D_N
 &\ge \frac1N\sum_{i<j} V_R(x_i-x_j)
 -N\int (V_R*\rho_0)\dd\mu_N+\frac N2\int(V_R*\rho_0)\rho_0
 -CN R^{\rs-\rdim}\notag\\
 &=\frac N2\iint V_R(x-y)\dd(\mu_N-\rho_0)(x)\dd(\mu_N-\rho_0)(y)
 -\frac12 V_R(0)-CN R^{\rs-\rdim}\notag\\
 &\ge -C(R^\rs+N R^{\rs-\rdim}).
\end{align}
Taking $R=N^{1/\rdim}$ gives $\log Z_{N,\beta}\le C_B N^{\rs/\rdim}=o(N)$.

To estimate $\E_{Q_N}\mathcal D_N$, write $K_N=(2N)^{-1}\sum_i|v_i|^2$ and $K(f_0)=\frac12\int |v|^2 f_0$. By symmetry,
\begin{align}
 \frac1N\E_{Q_N}\mathcal D_N
 &=\E_{Q_N}(H_N-K_N)-\int p(x)\dd Q_{N,1}(x,v)+\frac I2\notag\\
 &=\E_{Q_N}H_N-H(f_0)-\big(\E_{Q_N}K_N-K(f_0)\big)
   -\int p(x)\dd(Q_{N,1}-f_0)(x,v).
\end{align}
If $Q_{N,1}=f_0$, the last two terms vanish identically. In the remaining case of Theorem~\ref{th:slow} we have $\rs>0$, and $p$ is bounded and continuous. The last integral tends to zero by weak convergence. By lower semicontinuity and convergence of the first two marginals,
\begin{align}
 K(f_0)\le\liminf_N\E_{Q_N} K_N
 &\le\limsup_N\E_{Q_N} K_N\notag\\
 &= H(f_0)-\liminf_N\frac{N-1}{2N}\int V(x_1-x_2)\dd Q_{N,2}
 \le H(f_0)-\frac I2=K(f_0).
\end{align}
This proves~\eqref{eq:gibbs}. To obtain the assertion concerning~\eqref{eq:slow}, start with $b_N/2$ in Theorem~\ref{th:slow}.

Finally, fix one of the observations of Theorem~\ref{th:round}. Sample the record with law $(D^N)_\#Q_N$ and, conditionally on this record, sample the unobserved coordinates independently at each label with their conditional laws under $f_0$. Denote the resulting law by $\widehat Q_N$. Since the record at each label has law $D_\# f_0$, the first marginal of $\widehat Q_N$ is $f_0$. To compute the relative entropy, set
\begin{equation}
 R_N=\frac{\dd (D^N)_\#Q_N}{\dd (D^N)_\#P_0}.
\end{equation}
For every bounded measurable $\Phi$, we have
\begin{align}
 \int\Phi\dd\widehat Q_N
 &=\int\E_{P_0}[\Phi\mid D^N=y]\dd\big((D^N)_\#Q_N\big)(y)\notag\\
 &=\int\E_{P_0}[\Phi\mid D^N=y]\,R_N(y)\dd\big((D^N)_\#P_0\big)(y)
 =\int\Phi\, R_N(D^N)\dd P_0.
\end{align}
Consequently, by~\eqref{eq:round},
\begin{align}
 \cH(\widehat Q_N\mid P_0)
 &=\int (R_N\log R_N)(D^N)\dd P_0\notag\\
 &=\cH\big((D^N)_\#Q_N\mid (D_\#f_0)^{\otimes N}\big)=o(N).
\end{align}

Let us check the convergence of the expected interaction energy. Before correction and smoothing, two labels in distinct
pairs satisfy~\eqref{eq:dom} by the change of center and boost variables in the proof of Theorem~\ref{th:round}. This domination persists under rescaling and under the filling operation
since the transition preserves $f_0$. This gives convergence of
their potential expectation by truncation and domination. Partners
still have axial position separation at least $c h$ by
\eqref{eq:broken}, since that coordinate is retained exactly. Indeed the elapsed time has modulus at least $2h/3$, and after the interchange on the second branch the limiting relative velocity has axial component bounded away from zero. The error in the relative position is $O(hE_N)=o(h)$.
Thus the contribution of partners to the interaction energy is bounded by
\begin{equation}
 \frac1{N^2}\sum_{\{i,j\}\ {\rm partners}} \frac1{\rs(ch)^\rs}
 \le \frac C{Nh^\rs}=C N^{a\rs-1}=o(1),
\end{equation}
since $a<1/\rdim$ and $\rs<\rdim$. The correction after filling is still a
product of densities bounded by $f_0/\gamma$, giving the same
weighted energy bound as in Section~\ref{sec:correct}. At fixed
$N$ the filled likelihood ratios converge in $L^1$ and remain
bounded under smoothing, by conditional expectation. Product
integrability of the energy permits us to choose the smoothing parameter in Theorem~\ref{th:round} small enough to incur an additional error of at most $1/N$ in the expected energy of the filled configuration, simultaneously for the finitely many observations. Thus~\eqref{eq:gibbs} holds also for $\widehat Q_N$. Since $(D^N)_\#\widehat Q_N=(D^N)_\#Q_N$, the data processing inequality gives
\begin{equation}
 \cH\big((D^N)_\#Q_N\mid (D^N)_\#\Gamma_{N,\beta}\big)
 \le \cH(\widehat Q_N\mid\Gamma_{N,\beta})
 =\cH(\widehat Q_N\mid P_0)+o(N)=o(N)
\end{equation}
uniformly in $\beta\in[0,B]$.
\end{proof}

\smallskip
\noindent\emph{Bounded relative entropy per particle.}\enspace Theorem~\ref{th:slow} leaves a distinction between a uniform bound on the relative entropy per particle and a bound which, however slowly, tends to infinity. Already for smooth compactly supported data in~\eqref{eq:range}, is a uniform bound sufficient if we impose also~\eqref{eq:init} and~\eqref{eq:energy}? What if the relative entropy per particle tends to zero? In the latter case~\eqref{eq:blocks} implies the entropy assertion of~\eqref{eq:init}. The rounded observations in Theorem~\ref{th:round} show why one must specify precisely which variables are observed. In dimension three, at Coulomb, even the case of zero relative entropy with respect to $P_0$ for every $N$ remains to be treated.

\appendix

\section{Choice of the exponents in the proof of Theorem~\ref{thm:main}}\label{sec:powers}
We use the notation of Section~\ref{sec:iid}. For convenience, in this appendix $\rs$ again means the exponent after the increase at the beginning of Section~\ref{sec:setup}.
Compute first with $t_p=\theta$, $\delta=\kappa=\xi_0=0$.
All inequalities below are strict for the chosen $e,a,c_j$.
We can therefore increase $t_p$ slightly, then take $\delta,\kappa$
sufficiently small with $\kappa<2x_*$ and $\delta$ small compared
with $\min q$ where a shift is used. Finally take $\xi_0$ sufficiently
small compared with $\kappa$ and all the strict margins. None of the
estimates of singular integrals uses an endpoint exponent.

\subsection{The pair primitive}
In all rows $0<a<2x_*$, $\rho-1+2a>0$, $c_2\rho>1$ and
$c_2(\alpha-1)<1$. Write
\begin{equation}
 z(c)=\min\{\beta c,\tfrac23(1-(\alpha-1)c)\},
 \qquad c_b=(\tfrac32\beta+\alpha-1)^{-1}.
\end{equation}
Thus $z(c)$ is the exponent of $b^{-1}$, with its corner at $c_b$.
For~\eqref{eq:allmom} and~\eqref{eq:score3} the powers to check on
$[0,c_1]$ are
\begin{equation}\label{eq:bpowers}
 -1/2+z(c)-(x_*+a/2)c,\qquad
 3\theta-2+(\theta-1-a\theta)c+(2-5\theta/2)z(c).
\end{equation}
Indeed, at $t_p=\theta$ we have $(\rdim-1)t_p=\alpha-\theta$
and $2-5\theta/2>0$. In particular the factor in~\eqref{eq:score3}
becomes
\begin{align}
 N^{3\theta-2}r^{(\rdim-1)\theta+1-\alpha}h^\theta b^{-(2-5\theta/2)}
 &= h_0^\theta N^{3\theta-2+(2-5\theta/2)z(c)}
 r^{1-\theta+a\theta}\notag\\
 &= h_0^\theta N^{3\theta-2+(\theta-1-a\theta)c+(2-5\theta/2)z(c)} .
\end{align}
Both decrease past $c_b$. On $[0,c_0]$ the power in
\eqref{eq:coarse3}, replaced by~\eqref{eq:mixed3} if $\rdim=3$, is
\begin{equation}\label{eq:basepowers}
 \begin{cases}
 2\theta-3/2+c(1-x_*-3a/2),&\rdim=3,\\
 3\theta-2+c(\theta-(1+\theta)a),&\rdim\ne3 .
 \end{cases}
\end{equation}

For $\rdim=2$ the second line of~\eqref{eq:basepowers} at $c=1/\rho$
and $\epsilon=0$ equals $(e^2-10e+3)/(2(e-1))<0$
just below $5-\sqrt{22}$. The other endpoint is strict even at
the limit. For the two-body flow and the projections we need
\begin{align}
 .46(\alpha+1)-2a&<1/c_0,\quad .46\alpha-a<\alpha-1,\quad
 .46\rho>1-\rho,\quad .46\alpha<\rho+a,\notag\\
 -1/2+(.46\alpha-\rho-a)c&+\max\{(1-a)c,z(c)\}<0 .
\end{align}
To see this at $\epsilon=0$, write $\alpha=1+e$,
$\rho=1-e$, $a=1-2e$. Subtracting the right sides of the first
four inequalities from the left sides, reversing the sign for
the third, gives
\begin{equation}
 5.46e-2.08,\qquad 1.46e-.54,\qquad 1.46e-.46,\qquad
 3.46e-1.54 .
\end{equation}
All are negative at the limit since $.3095<5-\sqrt{22}<.3096$.
For the last inequality the maximum of the two affine functions
on each side of $c_b$ is convex there. Substituting
$c_b=(3/2+4e)^{-1}$ and $c_0=(1-e)^{-1}$ gives the following upper
bounds at the limit, using the same bounds on $e$.
\begin{equation}
\begin{array}{c|rrr}
 &0&c_b&c_0\\ \hline
 \eqref{eq:bpowers}\ (1)&-.50&-.047&-.68\\
 \eqref{eq:bpowers}\ (2)&-.035&-.037&-.76\\
 \text{last inequality, left side}&-.50&-.079&-.28
\end{array}
\end{equation}
Choose $\epsilon$ sufficiently small after $e$.

For $\rdim\ge6$ at $x_*=\epsilon=0$ the largest power
in~\eqref{eq:basepowers} is
\begin{equation}
 -\tfrac12+\frac3{2\rdim}+\frac{\rdim+1}{\rdim(\rdim-1)}
 =\frac{-\rdim^2+6\rdim-1}{2\rdim(\rdim-1)}<0 .
\end{equation}
In~\eqref{eq:bpowers} at $c_b=2/(\rdim+5)$ the first power is
$-1/2+4/(\rdim+5)<0$ and the second is
$3\theta-2+(3-4\theta)2/(\rdim+5)$, negative since
$\theta\le7/12$ and $3\theta-2\le-1/4$, $3-4\theta\le1$.
The values at zero are negative. Now take $x_*>0$ small and then
$\epsilon>0$ small.

\subsection{Powers involving a displacement}
Set $q=ac$ on the third range and write
\begin{equation}
 u=1-\rho c,\qquad v=(\rho-1+2a)c,\qquad w=1/2-v+e q .
\end{equation}
These give the powers $u,-v,w$ of $\A,r^{\rho-1}h^2,D$ respectively.
All entries in the following lists must be negative. First for
both ranges, the estimates~\eqref{eq:J}, \eqref{eq:fieldlp}
and~\eqref{eq:cost} require
\begin{align}
 &-q,\quad q-m_0,\quad -1-q+\alpha m_0,\quad \alpha q-1,\notag\\
 &-(\rdim-1)+((\rdim-1)\alpha-\rho)m_0-(\rdim-2)q,\notag\\
 &1-v-\rho m_0,\qquad 1-\eta_*-v-2q .\label{eq:commonpowers}
\end{align}
For example, $\rho-(\rdim-1)\alpha<0$, so with $\delta=0$
the velocity derivative sum in~\eqref{eq:J} satisfies
\begin{align}
 \frac1H\sum_{L\ge M}L^\rho\delta_L^{\rdim-1}
 &= N^{-(\rdim-1)}H^{\rdim-2}
 \sum_{L\ge M} L^{\rho-(\rdim-1)\alpha}\notag\\
 &\le C N^{-(\rdim-1)-(\rdim-2)q+((\rdim-1)\alpha-\rho)m_0}.
\end{align}
This gives the fifth entry. For the last two, the first term
in~\eqref{eq:cost} without its constant is
\begin{equation}
 \frac{\A h^2}r(M^\rho+H^2N^{-\eta_*}+N^{-1})
 =h_0^2 N^{1-v}\big(N^{-\rho m_0}+H^2N^{-\eta_*}+N^{-1}\big),
\end{equation}
where $H=N^{-q}$ or $h_0N^{-q}$ and $v>0$.
The inequality~\eqref{eq:young} is strict for all three rows.

In the second range the size of $H/h$, the two projections
in~\eqref{eq:removeproj} and the last score error in~\eqref{eq:mid}
require, respectively,
\begin{align}
 &ac-q,\quad 2\theta-1-(\rho+a)c,\quad 1/2-(\rho+2a)c,\notag\\
 &\theta-(\rho+a)c+2\eta\big((1-a)c-1/2-(1-e)q\big).
 \label{eq:midpowers}
\end{align}
Indeed the last contribution, from H\"older's inequality, has
at $t_p=\theta$ the form
\begin{equation}
 \A h N^{\theta-1}(hHZ/r)^{2(1-\theta)}
 =h_0 N^{\theta-(\rho+a)c}
 \left(h_0 N^{(1-a)c-1/2-(1-e)q}\right)^{2\eta}.
\end{equation}
For~\eqref{eq:Qbound} in order, followed by the matrix replacement,
the list is
\begin{align}
 &w-1+(\rdim-1+a)c/2,\quad w-1/2,\quad
 w+((1-a)c-1-q)/2,\notag\\
 &w-1/2-3q/2+(1-x_*)m_0,\quad
 w-c-eq,\quad w-1/2-(1-e)q .\label{eq:gradpowers}
\end{align}
For the two terms involving $Y$ in~\eqref{eq:plain} and for
removing prescribed sources we need
\begin{equation}\label{eq:clippowers}
 u+w-1/2-(2-e)q,\qquad u-2q,\qquad u-v-q .
\end{equation}
In the third range, besides~\eqref{eq:commonpowers}, we need
\begin{equation}\label{eq:finepowers}
 \theta-(\rho+a)c,\quad 1-(\rho+2a)c,\quad
 1/2-\rho c,\quad 1-(2\rho-1+2a)c,\quad 1-(\rho+3\beta/2)c .
\end{equation}
Indeed $\A/(N r^{(\rdim-1)/2}\sqrt h)=r^{x_*}/\sqrt h$ in
\eqref{eq:Tbound}. The last entry above is for~\eqref{eq:floorsmall}.

For $\rdim=3,4$ evaluate all expressions at the endpoints of their
intervals of affinity, including $c_b$ in the first range. Here are
upper bounds on the maxima, rounded upwards.
\begin{equation}
\begin{array}{c|rrr}
 & [0,c_0]&[c_0,c_1]&[c_1,c_2]\\ \hline
 \rdim=3&-.00094&-.00048&-.00037\\
 \rdim=4&-.00038&-.00042&-.00046
\end{array}
\end{equation}
For instance the third entry of~\eqref{eq:commonpowers} at the
left endpoint of the last interval in dimension three equals
$-1-.19598\cdot .703+1.902\cdot .598=-.00037794$.
The fourth entry of~\eqref{eq:gradpowers} at the right endpoint
of the middle interval there equals
$-(.098+2\cdot .19598)\cdot .703-1.098\cdot .178
+.902\cdot .598=-.00048988$.
For $\rdim=4$ the three maxima occur, respectively, at
$c_0,c_1,c_1$ in~\eqref{eq:basepowers}, the first entry of
\eqref{eq:gradpowers} and the sixth of~\eqref{eq:commonpowers}.
Substituting $\theta=2.455/4$ gives
\begin{align}
 3\theta-2+.338(\theta-(1+\theta)\cdot.08998)
 &=-.00038186605,\notag\\
 -.5-(.545+2\cdot.08998)\cdot.58+.455\cdot.05265
 + (3+.08998)\cdot.58/2
 &=-.00042685,\notag\\
 1-(.545+2\cdot.08998)\cdot.58-1.545\cdot.3754
 &=-.0004698.
\end{align}

For $\rdim=5$ the two powers in~\eqref{eq:bpowers} are at most
$-.08$ at $x_*=0$ by substitution at $0,1/5$. For the remaining
lists use $c=0,1/3$ and $c=1/3,1/2$ in the respective ranges.
At $x_*=0$ the entries are strictly negative except as follows.
We give the linear coefficients in $x_*$ in their order within
each display.
\begin{equation}
\begin{array}{c|l|l}
 c&\text{entry}&\text{linear coefficient}\\\hline
 1/3&\eqref{eq:basepowers},\ \eqref{eq:commonpowers}\ (6)
 &-6/5,\ -4/3\\
 1/2&\eqref{eq:commonpowers}\ (1),(6),(7)
 &-3/5,\ -7/4,\ -27/10\\
 1/2&\eqref{eq:midpowers}\ (1),\ \eqref{eq:gradpowers}\ (1),
       \ \eqref{eq:clippowers}\ (2)
 &-1/10,\ -19/20,\ -17/10
\end{array}
\end{equation}
All required powers are therefore negative for sufficiently small
$x_*>0$.

\section{The Vlasov equation}\label{sec:continuum}

We collect the continuum estimates used in the proofs of Theorems~\ref{thm:main} and~\ref{th:main} and in the construction of the counterexamples with slowly diverging entropy. Until Section~\ref{sec:local} we assume $\rdim\ge2$ and $\rs<\rdim-1$. We first consider the weights of~\eqref{eq:weight} for a general force in~\eqref{eq:K}. For repulsive Riesz interactions we will then make the velocity estimates independent of the derivatives and the support of the initial datum.

\subsection{Local existence and continuation in the weighted class}
Write $\rho_f=\int f\dd v$. Local integrability of $K$ and boundedness outside the unit ball give
\begin{equation}\label{eq:conv}
 \|K*\rho_g\|_\infty
 \le C(\|\rho_g\|_\infty+\|\rho_g\|_1)\le C'\|g/w_t\|_\infty .
\end{equation}
Indeed, taking absolute values before integrating in velocity, we have
\begin{align}
 \|\rho_g\|_1&\le\|g/w_t\|_\infty\iint w(x-tv,v)\dd x\dd v
 =\|g/w_t\|_\infty\|w\|_1,\notag\\
 \|\rho_g\|_\infty
 &\le\|g/w_t\|_\infty\int\sup_y w(y,v)\dd v
 \le C\|g/w_t\|_\infty\|w\|_1.
\end{align}
In the last line we used $w(y,v)\le C\int_{B(y,1)}w(x,v)\dd x$
by~\eqref{eq:weight}. The same estimate holds with spatial
derivatives transferred to $g$.
For completeness, iterate the linear transport equation with the
preceding force, starting with free transport
$f_t^{(0)}(x,v)=f_0(x-tv,v)$. Thus the initial iterate and its
first two derivatives are bounded by $C w_t$. The characteristics
of a bounded Lipschitz field are invertible and preserve volume
by zero divergence (or by spatial mollification). If the field
and its first two spatial derivatives are bounded by $B$, write
$b_u(x,v)=(v,F_u(x))$ and $Y_u$ for the flow starting at either
endpoint of $[0,t]$. For its first and second variations we have
\begin{align}
 \partial_u DY_u&=Db_u(Y_u)DY_u,\notag\\
 \partial_u D^2Y_u&=Db_u(Y_u)D^2Y_u+D^2b_u(Y_u)[DY_u,DY_u].
\end{align}
Hence, with the second variation initially zero,
\begin{equation}
 \|DY_u\|_\infty\le e^{(1+B)t},\qquad
 \|D^2Y_u\|_\infty\le e^{(1+B)t}\int_0^t B e^{2(1+B)t}\dd r .
\end{equation}
For Lipschitz first derivatives these bounds follow by mollification.
Writing $Y_u=(X_u,V_u)$, we have
\begin{align}
 \frac{\dd}{\dd u}\log w_u(Y_u)
 &=(-uF_u(X_u),F_u(X_u))\cdot\nabla\log w(X_u-uV_u,V_u),\notag\\
 \left|\log\frac{w_t(Y_t)}{w_0(Y_0)}\right|
 &\le C\int_0^t(1+u)\|F_u\|_\infty\dd u.
\end{align}
Consequently, for $t\le1$, the weighted supremum norms
of the iterates through order two stay bounded by twice the sum of
the initial norms for a common positive time, by~\eqref{eq:conv}
and the chain rule. In fact if the sum of initial norms is $M$,
the inductive bound $2M$ permits the same $B=C M$ at each step,
and the chain rule gives at most
$M e^{C(1+B)t}(1+C Bt)$ for the next sum. The initial Hessian
bound holds also almost
everywhere on the zero set, since the gradient vanishes there.

Subtract the equations for two successive iterates. With
$F^{(n)}=K*\rho_{f^{(n)}}$ we obtain
\begin{align}
 &(\partial_t+v\cdot\nabla_x+F^{(n)}\cdot\nabla_v)
        (f^{(n+1)}-f^{(n)})\notag\\
 &\hspace{4em}=-(F^{(n)}-F^{(n-1)})\cdot\nabla_v f^{(n)} .
\end{align}
Integrate along the characteristics of $F^{(n)}$, divide by
$w_t$ and use the weight ratio estimate and~\eqref{eq:conv} to obtain
\begin{equation}
 \big\|(f^{(n+1)}_t-f^{(n)}_t)/w_t\big\|_\infty
 \le C\int_0^t\big\|(f^{(n)}_u-f^{(n-1)}_u)/w_u\big\|_\infty\dd u,
 \qquad n\ge1.
\end{equation}
Iteration gives convergence, and the same inequality gives uniqueness.
The limit inherits the derivative bounds by weak compactness, and is
transported by the limiting field by uniform convergence of the
fields and their flows. The gradient of the density is jointly
continuous by local interpolation. The force is continuous with
two continuous bounded spatial derivatives on compact time intervals.
For the latter assertion, localize $K$ smoothly. Its local part
convolves the bounded second derivatives of $\rho_f$ and can be
approximated in $L^1$ by smooth kernels, uniformly in the resulting
convolution. In the remaining part differentiate the kernel and
use narrow continuity and uniform tightness (the weights $w_t$
are uniformly tight by the bounded linear shears). In particular the characteristic flow is
$C^2$ in the initial point.

At any later starting time $u$ use $w_u$ as initial weight.
The logarithmic derivative bounds on this weight are uniform for
$u$ bounded, and $w_u(x-(t-u)v,v)=w_t(x,v)$. Restarting gives
the maximal interval. A finite endpoint requires
divergence of
\begin{equation}\label{eq:continuation}
 \int_0^{T_*}(\|F_t\|_\infty+\|\nabla F_t\|_\infty)\dd t .
\end{equation}
Indeed, finiteness bounds the weight ratios and first variations.
Then $\|\nabla^2 F_t\|_\infty\le C\|\nabla^2 f_t/w_t\|_\infty$
by~\eqref{eq:conv}. The equation for the second variations and
Gronwall's inequality bound the second derivatives of the inverse
flow, hence of the density. More explicitly, the inverse flow has
second derivative bounded by $C\int_0^t\|\nabla^2F_u\|_\infty\dd u$,
so $\|\nabla^2 f_t/w_t\|_\infty\le C(1+\int_0^t
\|\nabla^2 f_u/w_u\|_\infty\dd u)$. When $\rdim\ge3$ in~\eqref{eq:range},
$|\nabla K|$ is locally integrable and no boundary term
occurs at the origin when taking the distributional derivative of $K$.
A bound on the velocity increments along characteristics alone
then suffices for continuation at a finite endpoint. In fact
for any dimension, if $P$ bounds the velocity increments from
time zero,~\eqref{eq:envelope} and transport give
\begin{equation}\label{eq:rhoP}
 \|\rho_f(t)\|_\infty\le C(1+P)^\rdim .
\end{equation}
This controls both $F$ and $\nabla F$ in dimensions at least three.

In dimension two let $\chi$ be a smooth cutoff equal to one on
the unit ball and supported in the ball of radius two. For the
derivative of $(\chi K)*\rho_f$ integrate $\nabla(\chi K)(y)$
against $\rho_f(x-y)-\rho_f(x)$. With a $C^\gamma$ density the
boundary term at radius $b$ is $O(b^{\gamma-\rs})$ and the small
radii cost $C[\rho_f]_\gamma\int_0^1 u^{\gamma-\rs-1}\dd u$.
This proves the assertion following Corollary~\ref{cor:weak}.
For $\rs=0$ in all dimensions, splitting the force integral
at $(1+P)^{-1}$ and using~\eqref{eq:rhoP} gives $\|F\|_\infty\le C(1+P)$,
so $P$ stays bounded on finite intervals. In dimension two the same
subtraction, split at $(1+\|\nabla\rho_f\|_\infty)^{-1}$, gives
\begin{equation}
 \|\nabla F_t\|_\infty\le C_T(1+\log(1+\|\nabla\rho_f(t)\|_\infty)).
\end{equation}
The inverse flow bounds $\|\nabla\rho_f(t)\|_\infty$ by
$C_T\exp(\int_0^t\|\nabla F_u\|_\infty\dd u)$, and Gronwall again
gives continuation.

\subsection{Velocity bounds for the Riesz force}\label{sec:global}
We give the argument simultaneously for the weighted solutions in Corollary~\ref{cor:global} and the smooth compact approximations to be used in Proposition~\ref{pr:continuum}. Let $F_t$ denote the phase density in this subsection, $E_t=c\Force_\rs*\rho_{F_t}$ the field and $P(t)$ the supremum over all characteristics of the velocity increments $|V(u)-V(0)|$ for $0\le u\le t$. We take $c\ne0$. All bounds are uniform given the first sum in~\eqref{eq:slabs}, the initial kinetic energy, $c$, $\rdim$, $\rs$ and the upper bound on the time interval. The first sum is finite under~\eqref{eq:weight} and~\eqref{eq:length} by the cube comparison in Section~\ref{sec:vacuum}. Transport gives
\begin{equation}\label{eq:densityP}
 \|\rho_{F_t}\|_\infty\le
 \int\sup_{x,\,|w-v|\le P(t)} F_0(x,w)\dd v
 \le C(1+P(t))^\rdim .
\end{equation}
Indeed each velocity cube contributes its supremum times the
volume of its $P(t)$-neighborhood. Splitting the field at
$(1+P(t))^{-1}$ gives $\|E_t\|_\infty\le C(1+P(t))^{\rs+1}$.
This gives a common local bound and a global one for $\rs=0$.

For $\rs>0$ and $\rdim\ge3$ we claim that
\begin{equation}\label{eq:globalP}
 \sup_{t\le T}P(t)\le C_T \quad\text{if}\quad
 \rs\le\frac{3(\rdim-1)}{\rdim+2},\qquad \rs<2\ \text{if }c<0,
\end{equation}
on the interval of smooth or weighted existence. We use the argument of Pfaffelmoser~\cite{Pfa}. Keeping the dependence on the length of the interval will allow us to include the endpoint.

First the second velocity moment $E(t)=\iint |v|^2 F_t\dd x\dd v$
is uniformly bounded. Write $\rho=\rho_{F_t}$, $j=\int vF_t\dd v$
and $U(t)=\frac c2\int(\g_\rs*\rho)\rho\dd x$. Differentiating
along the flow and using $\partial_t\rho=-\operatorname{div} j$ gives
\begin{align}
 \tfrac12 E'(t)&=\iint v\cdot E_t(x) F_t(x,v)\dd x\dd v
 =\int j\cdot E_t\dd x,\notag\\
 U'(t)&=-c\int (\g_\rs*\rho)\operatorname{div}j\dd x
 =c\int (\nabla\g_\rs*\rho)\cdot j\dd x
 =-\int E_t\cdot j\dd x .
\end{align}
One can first cut off $\g_\rs$ smoothly inside radius $r$ and
differentiate the pair integral in initial coordinates. The omitted
gradient, including the differentiated cutoff, contributes at most
\begin{equation}
 C\int |j|(x)\int_{|y|\le2r}|y|^{-1-\rs}\rho(x-y)\dd y\dd x
 \le C\|j\|_1\|\rho\|_\infty r^{\rdim-1-\rs},
\end{equation}
which tends to zero locally uniformly in time by~\eqref{eq:weight}
or compact support. Thus $E/2+U$ is constant. For $c>0$ use positivity
and the uniform initial potential bound from~\eqref{eq:densityP}.
For $c<0$, writing $f=F_t$, splitting the velocity integral at radius $R$ bounds
$\rho_f(x)$ by $C R^\rdim+R^{-2}\int|v|^2 f(x,v)\dd v$, by preservation
of the supremum norm. Optimizing gives
$\|\rho_f\|_{(\rdim+2)/\rdim}\le C E^{\rdim/(\rdim+2)}$. With $b=(1+E)^{-1/2}$,
Young's inequality gives
\begin{align}
 \iint |x-y|^{-\rs}\rho_f(x)\rho_f(y)\dd x\dd y
 &\le b^{-\rs}+\|\rho_f\|_{(\rdim+2)/\rdim}^2
       \||\cdot|^{-\rs}\ind_{B_b}\|_{(\rdim+2)/4}\notag\\
 &\le b^{-\rs}+C E^{2\rdim/(\rdim+2)} b^{4\rdim/(\rdim+2)-\rs}
 \le C(1+E)^{\rs/2}.
\end{align}
This proves the assertion since $\rs<2$.

Fix a time interval $[a,b]$ of length $L\le1$. Starting at $a$,
end each successive subinterval the first time the supremum of
the velocity change from its left endpoint reaches one. This
supremum is continuous, since the force is bounded on every
closed interval of smooth existence. If $M$ subintervals are
completed, put $A=2+P(a)+M$, so $1+P(b)\le A$.
On a completed subinterval of length $\Delta$ fix any target
characteristic and let $v$ be its velocity at the left endpoint.
We label sources by their phases there, writing $v'$ for the
source velocity.

The sources with $\min(|v'|,|v'-v|)<4$ have bounded spatial density
at all times in this subinterval. Indeed their velocities belong
to two balls of radius five and the phase density stays bounded.
They cost $C\Delta$ in integrated absolute force. For the others
separate the dyadic groups
\begin{equation}
 W\le\min(|v'|,|v'-v|)<2W,\qquad W=4,8,\ldots .
\end{equation}
Each has mass at most $C W^{-2}$ by the kinetic energy and spatial
density at most $C D_W$ with $D_W=\min(W,A)^\rdim$, by the same
two-ball argument and~\eqref{eq:densityP}. For any one source the
component of relative position along $(v'-v)/|v'-v|$ has derivative
at least $W-2$. Thus time in a ball of radius $r$ about the
target costs at most $2r/(W-2)$. Write $I$ for the subinterval,
$Y=X'-X$ and $\dd F_{\inf I}$ for the source measure at its left
endpoint. For $R>0$ we have
\begin{align}
 \int_I\!\int_{\mathrm{group}}
 \frac{\ind_{\{|Y|<R\}}}{|Y|^{1+\rs}}\dd F_{\inf I}\dd t
 &\le C\Delta D_W\int_0^R r^{\rdim-2-\rs}\dd r,\notag\\
 \int_I\!\int_{\mathrm{group}}
 \frac{\ind_{\{|Y|\ge R\}}}{|Y|^{1+\rs}}\dd F_{\inf I}\dd t
 &\le C W^{-2}\sum_{k\ge0}(2^kR)^{-1-\rs}\frac{2^{k+1}R}{W}\notag\\
 &\le C W^{-3}R^{-\rs}.
\end{align}
In the last line we used $\rs>0$. Adding and balancing give
\begin{align}
 \int_I\int_{\mathrm{group}}|c\Force_\rs(X'-X)|\dd F_{\inf I}\dd t
 &\le C\big(\Delta D_W R^{\rdim-1-\rs}+W^{-3}R^{-\rs}\big)\notag\\
 &\le C(\Delta D_W)^\sigma W^{-3+3\sigma},
 \qquad \sigma=\frac{\rs}{\rdim-1},
\end{align}
where $R=(\Delta D_W W^3)^{-1/(\rdim-1)}$. The last expression sums to at
most $C\Delta^\sigma A^\sigma$. Indeed for $W\le A$ the power
of $W$ is $(\rdim+3)\sigma-3\le\sigma$, so we may sum $W^\sigma$
geometrically. Above $A$ the exponent $-3+3\sigma$ is negative
and the sum costs $C A^{(\rdim+3)\sigma-3}\le C A^\sigma$.

Take the supremum over targets and sum over completed subintervals.
If the completed subintervals have lengths $\Delta_i$ and $M\ge1$,
then by the stopping rule and concavity,
\begin{align}
 M&\le C\sum_{i=1}^M (\Delta_i+A^\sigma\Delta_i^\sigma)
 \le C L+C A^\sigma M^{1-\sigma}
               \left(\sum_{i=1}^M\Delta_i\right)^\sigma\notag\\
 &\le C L+C L^\sigma(2+P(a)+M),
\end{align}
where we used $M\le A$.
Choose $L$ so that $C L^\sigma\le1/2$, independently of $P(a)$.
Then $1+P(b)\le C'(1+P(a))$, also when no subinterval is completed.
Iteration proves~\eqref{eq:globalP}. This includes $(\rdim,\rs)=(3,1)$.
In dimension four it gives $\rs\le3/2$.

This proves Corollary~\ref{cor:global} by the continuation criterion above. To reach the four-dimensional repulsive Coulomb potential, $\rs=2$, we need a further estimate. From now until Section~\ref{sec:weak} we take $c=1$.

\subsection{A velocity bound up to the inverse cube force}\label{sec:stress}
For $\rdim\ge4$ we prove that
\begin{equation}\label{eq:inversecube}
 \sup_{t\le T} P(t)\le C_T\qquad(0<\rs\le 2).
\end{equation}
In particular this covers the four-dimensional Coulomb problem.
We adapt the argument of Katriadakis~\cite[Sections~5--9]{Kat}.
The issue is to make the constants uniform as the initial velocity
support increases. We use different Galilean frames on different
parts of the initial distribution. In the last step a single
dyadic decomposition suffices. Throughout the proof $F_0$ is
smooth and compactly supported, and all bounds are on
an arbitrary closed interval of existence $[0,T]$, uniformly for
$T$ bounded above. No bound on the size of the support will enter.
Conservation and positivity of the energy give the uniform
kinetic bound used below just as in the preceding subsection.

\smallskip
\noindent\emph{Two space-time estimates.} Write $\rho=\rho_{F_t}$ and
\begin{equation}
 a(z)=\int_0^T |E_t(X_t(z))|\dd t,\quad
 G_\lambda=\{a\ge\lambda\},\quad
 J_\lambda=\int_{G_\lambda}a F_0\dd z ,
\end{equation}
where $(X_t,V_t)$ is the flow. Denote by $\rho_\lambda$ the
spatial density obtained by transporting $\ind_{G_\lambda} F_0$ by
the same flow. Its mass is at most $J_\lambda/\lambda$ for
$\lambda>0$. With $p_*=(\rdim+3)/\rdim$ we claim
\begin{equation}\label{eq:serbounds}
 \int_0^T\!\!\int\rho^{p_*}\dd x\dd t\le C,\qquad
 \|\rho_\lambda\|_{L^{p_*}_{t,x}}
 \le C\lambda^{-1/(\rdim+3)}J_\lambda^{(\rdim+1)/(\rdim+3)}
 \quad(\lambda\ge1).
\end{equation}

We use Serre's compensated integrability inequality
\cite[Theorem~2.2]{Serre}. For an integrable, compactly supported,
positive semidefinite symmetric matrix field $A$ on $\R^{1+\rdim}$
whose row divergence is a finite measure, it gives
\begin{equation}\label{eq:ser}
 \int_{\R^{1+\rdim}}(\det A)^{1/\rdim}
 \le C_\rdim\|\operatorname{Div} A\|_{\mathcal M}^{1+1/\rdim}.
\end{equation}
Apply the cited result on a ball containing the support in its
interior. For a nonnegative phase density $h\le b$, with spatial
density $m$, momentum $j$ and second moment tensor $\Pi$, put
\begin{equation}
 A_h=\int (1,v)^{\otimes 2}h\dd v
     =\begin{pmatrix}m&j^T\\j&\Pi\end{pmatrix}.
\end{equation}
At points of positive mass,
$\det A_h=m^{\rdim+1}\det\Sigma$, with $\Sigma$ the covariance matrix
of $h/m$ in velocity, by taking the Schur complement. This covariance
is positive definite by absolute continuity. The ellipsoid
$|\Sigma^{-1/2}(v-j/m)|\le\sqrt{2\rdim}$ contains at least half the
mass by Markov's inequality. Thus $m\le C_\rdim b\sqrt{\det\Sigma}$
and
\begin{equation}\label{eq:detlower}
 m^{p_*}\le C_\rdim b^{2/\rdim}(\det A_h)^{1/\rdim}.
\end{equation}

For the full solution add to the spatial block the repulsive
stress of Serre~\cite{Serre},
\begin{equation}
 S_t(x)=\frac12\int_0^1\!\!\int
 \frac{y\otimes y}{|y|^{\rs+2}}\rho(t,x+(1-u)y)\rho(t,x-u y)
 \dd y\dd u .
\end{equation}
It is positive semidefinite and supported in the spatial convex
hull since $x$ lies on the segment between the two arguments of
$\rho$. At fixed $t$, changing variables $x'=x-u y$ gives
\begin{align}
 \int\operatorname{tr} S_t\dd x
 &=\frac12\iint |y|^{-\rs}\rho(x'+y)\rho(x')\dd y\dd x',\notag\\
 \int S_t:\nabla\psi\dd x
 &=\frac12\iint\rho(x'+y)\rho(x')
     \frac{y}{|y|^{\rs+2}}\cdot\int_0^1
      \frac{\dd}{\dd u}\psi(x'+u y)\dd u\dd y\dd x'\notag\\
 &=\frac12\iint\rho(x'+y)\rho(x')\Force_\rs(y)\cdot
       (\psi(x'+y)-\psi(x'))\dd y\dd x'\notag\\
 &=\int \rho E_t\cdot\psi\dd x .
\end{align}
Here $\psi$ is a smooth compactly supported vector field and in
the last line we interchanged $x'$ and $x'+y$ in the second term.
The trace integral is $\rs$ times the potential energy. In particular
$S_t$ is integrable and its divergence is $-\rho E_t$. Put
$A=A_{F_t}+\operatorname{diag}(0,S_t)$. By the mass and momentum
equations,
\begin{align}
 \operatorname{Div} A
 &=\binom{\partial_t\rho+\operatorname{div}j}
           {\partial_t j+\operatorname{div}\Pi-\rho E_t}=0
           \quad (0<t<T),\notag\\
 \operatorname{Div}(\ind_{(0,T)} A)
 &=\delta_0\otimes(\rho_0,j_0)-\delta_T\otimes(\rho_T,j_T).
\end{align}
Each boundary term has variation at most
$1+(\iint |v|^2F_t\dd x\dd v)^{1/2}$. Since $A\ge A_{F_t}\ge0$,
the determinant increases. Thus~\eqref{eq:detlower} and~\eqref{eq:ser} give
\begin{equation}
 \int_0^T\!\!\int\rho^{p_*}\dd x\dd t
 \le C\|F_0\|_\infty^{2/\rdim}
          \int_0^T\!\!\int(\det A)^{1/\rdim}\dd x\dd t
 \le C .
\end{equation}

For the second estimate partition $G_\lambda$ by the initial
velocity cubes $\nu+[0,1)^\rdim$, and denote the mass and integral of
$a$ over each part by $M_\nu$ and $J_\nu'$ with respect to $F_0$.
Call this part $H_\nu$. In the coordinates
$(Y_t,U_t)=(X_t-t\nu,V_t-\nu)$ write $h_t$ for its transported
phase density. Thus $h_t\le b_\nu=\sup_{D_\nu} F_0$. For a smooth
test function $\varphi$ we have, componentwise,
\begin{align}
 &\frac{\dd}{\dd t}\int_{H_\nu}\binom{1}{U_t}\varphi(t,Y_t)F_0\dd z
 \notag\\
 &\quad=\int_{H_\nu}\binom{1}{U_t}(\partial_t+U_t\cdot\nabla)
         \varphi(t,Y_t)F_0\dd z
   +\int_{H_\nu}\binom{0}{E_t(X_t)}\varphi(t,Y_t)F_0\dd z .
\end{align}
Consequently $\operatorname{Div} A_h=(0,m E_t(x+t\nu))$ in the
open slab, without differentiating the restriction to $H_\nu$.
Moreover,
\begin{align}
 \int_0^T\!\!\int m(t,x)|E_t(x+t\nu)|\dd x\dd t
 &=\int_{H_\nu} a F_0\dd z=J'_\nu,\notag\\
 \|j(t)\|_1&\le\int_{H_\nu}(|U_0|+a) F_0\dd z
 \le \sqrt\rdim M_\nu+J'_\nu.
\end{align}

Use time $u=\lambda t$ and the positive semidefinite matrix
\begin{equation}
 \begin{pmatrix}
 \lambda m& j^T\\j&\lambda^{-1}\Pi
 \end{pmatrix}(u/\lambda,x).
\end{equation}
Its interior divergence is divided by $\lambda$ and the time
measure is multiplied by $\lambda$. The boundary columns cost at
most $C(\lambda M_\nu+J_\nu')\le C'J_\nu'$. Its determinant is
$\lambda^{1-\rdim}\det A_h$, so~\eqref{eq:ser} gives
\begin{equation}
 \lambda^{1/\rdim}\int_0^T\!\!\int(\det A_h)^{1/\rdim}\dd x\dd t
 \le C (J_\nu')^{1+1/\rdim}.
\end{equation}
Apply~\eqref{eq:detlower}, take the $p_*$th root and undo the
translation in position, which preserves the space-time norm.
The triangle inequality and H\"older give
\begin{align}
 \|\rho_\lambda\|_{L^{p_*}_{t,x}}
 &\le C\lambda^{-1/(\rdim+3)}
          \sum_\nu b_\nu^{2/(\rdim+3)}(J_\nu')^{(\rdim+1)/(\rdim+3)}\notag\\
 &\le C\lambda^{-1/(\rdim+3)}
   \left(\sum_\nu b_\nu\right)^{2/(\rdim+3)}
   J_\lambda^{(\rdim+1)/(\rdim+3)} .
\end{align}
This is where the summability in~\eqref{eq:slabs} replaces the
velocity support bound.

\smallskip
\noindent\emph{The tail of the integrated force.} Since $|\Force_\rs(y)|\le 1+|y|^{-3}$, the
Hardy--Littlewood--Sobolev inequality~\cite{Lieb} and interpolation
with mass one give
\begin{equation}
 J_0=\int_0^T\!\!\int\rho|E_t|\dd x\dd t
 \le T+C\int_0^T\|\rho\|_{2\rdim/(2\rdim-3)}^2\dd t
 \le T+C\int_0^T\|\rho\|_{p_*}^{p_*}\dd t\le C_T .
\end{equation}
Here the interpolation parameter is $p_*/2$. Suppose
$J_\lambda\le C_T\lambda^{-\beta}$ for $\lambda$ large, starting
with $\beta=0$. Choose $L=c_T\lambda^{1/3}$ for a sufficiently
small fixed $c_T>0$ and take $\lambda$ so large that $L\ge1$.
Let $\rho_{<L}=\rho-\rho_L$. On the initial labels contributing
to this density, $|V_t-V_0|<L$. Hence~\eqref{eq:densityP} applied
only to these labels gives $\|\rho_{<L}\|_\infty\le C L^\rdim$.
Consequently
\begin{align}
 \||\Force_\rs|*\rho_{<L}\|_\infty
 &\le 1+C L^\rdim\int_0^{L^{-1}}r^{\rdim-4}\dd r + L^3
 \le C L^3,\notag\\
 J_\lambda&=\int_0^T\!\!\int\rho_\lambda|E_t|\dd x\dd t\notag\\
 &\le (C L^3+1)T\frac{J_\lambda}{\lambda}
 +\int_0^T\!\!\iint
       \frac{\rho_\lambda(t,x)\rho_L(t,y)}{|x-y|^3}\dd x\dd y\dd t .
\end{align}
Since $(C L^3+1)T/\lambda=C T c_T^3+T/\lambda\le1/2$ for our
choices, absorption yields
\begin{equation}
 J_\lambda\le C\int_0^T\!\!\iint
 \frac{\rho_\lambda(t,x)\rho_L(t,y)}{|x-y|^3}\dd x\dd y\dd t .
\end{equation}
Put $\theta_0=3/\rdim$, $1/r=1-3\theta_0/(\rdim+3)$ and
$1/u=\theta_0/p_*$. Then $1/r+1/p_*+3/\rdim=2$ and
$1/u+1/p_*=1$. Apply the same fractional integration inequality
in space and H\"older in time. Interpolating the first factor with
its mass gives
\begin{align}
 J_\lambda
 &\le C\|\rho_\lambda\|_{L^u_t L^r_x}
       \|\rho_L\|_{L^{p_*}_{t,x}}\notag\\
 &\le C (J_\lambda/\lambda)^{1-\theta_0}
   \big(\lambda^{-1/(\rdim+3)}J_\lambda^{(\rdim+1)/(\rdim+3)}\big)^{\theta_0}
   L^{-1/(\rdim+3)}J_L^{(\rdim+1)/(\rdim+3)} .
\end{align}
Consequently, unless $J_\lambda=0$,
\begin{equation}
 J_\lambda^{2\theta_0/(\rdim+3)}
 \le C_T\lambda^{-1+(\rdim+2)\theta_0/(\rdim+3)
                       -(1+(\rdim+1)\beta)/(3(\rdim+3))}.
\end{equation}
This replaces $\beta$ by
\begin{equation}\label{eq:boost}
 \frac{3\rdim^2+\rdim-18+\rdim(\rdim+1)\beta}{18}.
\end{equation}
The expression is increasing in $\rdim\ge4$ for $\beta\ge0$.
At $\rdim=4$ the first two exponents are $17/9$ and $323/81$.
We therefore have, uniformly on the smooth interval under
consideration,
\begin{equation}
 \int_{G_\lambda} F_0\dd z\le C_T\lambda^{-1-\beta},
 \qquad \beta=323/81,\qquad \lambda\ge1 ,
\end{equation}
after increasing the constant for bounded $\lambda$.

\smallskip
\noindent\emph{Closing the velocity estimate.} Put $\Lambda=1+\sup_z a(z)$, finite for each of the individual
smooth solutions. Fix any target path $(X_*,V_*)$.
We estimate the integral along this path of the absolute
interaction with all sources. Use $1+|x|^{-3}$ again. The constant
term costs $T$. For the singular term group the sources at time $t$
according to
\begin{equation}
 W\le \min\{a(z),|V_t(z)-V_*(t)|\}<2W,\qquad W=1,2,4,\ldots .
\end{equation}
The part where the minimum is less than one costs $C T$.
Indeed $a(z)<1$ gives a bounded density by the velocity envelope,
while $|V_t(z)-V_*(t)|<1$ gives the same bound by phase volume.
Likewise the spatial density on each displayed group is at most
$C W^\rdim$. Although the group can depend on time, its labels
belong to the fixed set $G_W$, and $W\le\Lambda$.

Let $H_W(t)$ denote the group in the preceding display.
Fix a label $z\in G_W$ and put $Y_t=X_t(z)-X_*(t)$. Partition
time by stopping whenever the integral of the sum of the two
absolute accelerations reaches $W/4$. The number of intervals is
at most $1+8\Lambda/W$. If $z\in H_W(t_0)$ at some time in such
an interval $I$, set $e=\dot Y_{t_0}/|\dot Y_{t_0}|$. Then
\begin{align}
 e\cdot\dot Y_t
 &\ge |\dot Y_{t_0}|-\int_I(|E_u(X_u(z))|+|E_u(X_*(u))|)\dd u
 \ge 3W/4,\notag\\
 \int_I \ind_{\{|Y_t|<r\}}\dd t
 &\le\int_I\ind_{\{|e\cdot Y_t|<r\}}\dd t\le\frac{8r}{3W}.
\end{align}
Thus for every such label, summing only over intervals meeting
the group,
\begin{align}
 \int_0^T\!\ind_{H_W(t)}(z)\frac{\ind_{\{|Y_t|\ge R\}}}{|Y_t|^3}\dd t
 &\le C\frac{\Lambda}{W}\sum_{k\ge0}(2^k R)^{-3}
                      \frac{2^{k+1} R}{W}
 \le C\frac{\Lambda}{W^2 R^2}.
\end{align}
Use the spatial density inside $R$ and integrate this last estimate
in the initial labels outside $R$. We obtain
\begin{align}
 \int_0^T\!\int_{H_W(t)} |Y_t|^{-3} F_0\dd z\dd t
 &\le C T W^\rdim\int_0^R r^{\rdim-4}\dd r
    + C\frac{\Lambda}{W^2 R^2}\int_{G_W} F_0\dd z\notag\\
 &\le C_T\left(W^\rdim R^{\rdim-3}+\Lambda W^{-3-\beta}R^{-2}\right).
\end{align}
With $R^{\rdim-1}=\Lambda W^{-\rdim-3-\beta}$ and
$\kappa_0=(\rdim-3)/(\rdim-1)$ we obtain
\begin{equation}\label{eq:single}
 C_T\Lambda^{\kappa_0}W^{\rdim-(\rdim+3+\beta)\kappa_0}.
\end{equation}
Summing~\eqref{eq:single} and taking the supremum over targets gives
\begin{align}
 \Lambda
 &\le 1+C_T+C_T\Lambda^{\kappa_0}
       \sum_{\substack{1\le W\le\Lambda \\ W\ \mathrm{dyadic}}}
            W^{\rdim-(\rdim+3+\beta)\kappa_0}\notag\\
 &\le C_T(1+\log(2+\Lambda))\Lambda^{
 \max\{\kappa_0,\,\rdim-(\rdim+2+\beta)\kappa_0\}} .
\end{align}
Both exponents are strictly less than one, since
$(\rdim+2+\beta)(\rdim-3)>(\rdim+5)(\rdim-3)\ge(\rdim-1)^2$ for $\rdim\ge4$.
For $\rdim=4$ the larger exponent is $4-(6+323/81)/3=163/243$.
This bounds $\Lambda$, hence $P(T)$, and proves~\eqref{eq:inversecube}.

\subsection{Construction and stability for rough initial data}\label{sec:rough}
We prove the first assertion of Proposition~\ref{pr:continuum}, together with the approximation prior to cutting off the angular momenta. Here we use only the hypotheses on $f_0$ in Section~\ref{sec:rotstatement}. We set $\alpha=\rs+1$.

We explain the continuation and approximation arguments. As long
as a smooth compact solution has bounded velocity increments and
$\int\|\nabla E_t\|_\infty\dd t<\infty$, it continues. Indeed its
support remains in a ball, the first variation of the inverse flow
is bounded by $\exp(\int(1+\|\nabla E_t\|_\infty)\dd t)$, and
the second derivative of $F_t$ satisfies a linear Gronwall bound
by~\eqref{eq:conv}, once $\nabla F_t$ is bounded.
Section~\ref{sec:transport} applies at any later initial time.
The ball here may depend on the individual smooth solution.

We first approximate $f_0$ from below. Put $z=(x,v)$ and
\begin{equation}
 h_j(z)=\inf_{z'}\{ f_0(z')+j|z-z'|\}.
\end{equation}
These functions are invariant and $j$-Lipschitz, and increase
pointwise to $f_0$. Indeed approximate minimizers lie within
$(\|f_0\|_\infty+1)/j$ of $z$ and we use lower semicontinuity.
Convolve with a smooth radial probability kernel supported in the
ball of radius $j^{-2}$ and subtract $1/j$. The result is at most
$h_j$. Compose with a smooth function $\zeta_j$ with
$\zeta_j(0)=0$ and derivative between zero and one, zero up to zero
and one from $1/j$ onwards. Multiply by a smooth radial cutoff
between zero and one, equal to one on the ball of radius $j$ and
zero outside the ball of radius $2j$, of gradient at most $C/j$.
Write $u_j$ for the resulting smooth invariant function.
The error of mollifying $h_j$ is at most $j\cdot j^{-2}$ and
$(r-1/j)_+\le\zeta_j(r)\le r_+$. Consequently
\begin{align}
 \ind_{\{|z|\le j\}}(h_j(z)-3/j)_+&\le u_j(z)\le f_0(z),\notag\\
 \int(1+|v|^2)(f_0-u_j)\dd z&\longrightarrow0
\end{align}
by dominated convergence. If the second sum in~\eqref{eq:slabs}
is finite, $f_0$ is globally Lipschitz by subdivision along segments.
Thus $h_j=f_0$ for $j\ge\operatorname{Lip} f_0$. Differentiating
the smoothed function and the cutoff, respectively, gives
\begin{equation}
 \operatorname{Lip}_{D_\nu}u_j
 \le\sum_{|\mu-\nu|_\infty\le 2}\operatorname{Lip}_{D_\mu} f_0
       +\frac Cj\sup_{D_\nu} f_0 .
\end{equation}
Indeed these slabs cover the $j^{-2}$-neighborhood of $D_\nu$.
The sums remain bounded after normalization since $\int u_j\to1$.

Write $\alpha=\rs+1<\rdim$. For any two smooth solutions starting from
normalized approximations $F_0^i,F_0^j$ of this kind set
\begin{equation}
 \delta=\|F_0^i-F_0^j\|_1,\qquad
 D(t)=\sup_z\sup_{u\le t}|\Phi^i_u(z)-\Phi^j_u(z)|.
\end{equation}
All estimates below are uniform on intervals where the velocity
increments are uniformly bounded. In particular the spatial
densities are uniformly bounded. In the force integrals in initial
coordinates a change of the initial density alone costs at most
\begin{equation}\label{eq:mass}
 C\left(r^{\rdim-\alpha}+r^{-\alpha}\delta\right)
 \le C'\delta^{1-\alpha/\rdim},\qquad r=\delta^{1/\rdim}.
\end{equation}
For the first term transport both initial densities by the same
flow and use~\eqref{eq:densityP} for each. For $\delta=0$ the cost is zero.

\smallskip
\noindent\emph{At and below Coulomb.} Suppose $\alpha\le \rdim-1$. For smooth solutions bounded velocity
increments alone imply continuation. When $\alpha<\rdim-1$ this follows
by local integrability of $\nabla\Force_\rs$. For $\alpha=\rdim-1$,
split $\Force_\rs$ smoothly at $r=(1+\|\nabla\rho_{F_t}\|_\infty)^{-1}$,
placing the derivative on the density in the inner part and on the
kernel elsewhere. This gives
\begin{equation}
 \|\nabla E_t\|_\infty
 \le C\big(1+r\|\nabla\rho_{F_t}\|_\infty+|\log r|\big).
\end{equation}
For each fixed smooth solution the spatial density gradient is
bounded by a constant times the inverse flow derivative, since
the velocity support is bounded. The resulting inequality for
$\int_0^t\|\nabla E_u\|_\infty\dd u$ is linear and Gronwall applies.

Here a change of flow costs at most $C\omega(D(t))$, where
$\omega(r)=r(1+\log^+(1/r))$ for $r>0$ and $\omega(0)=0$.
Indeed the two spatial arguments differ by at most $D(t)$ for a
fixed target, or $2D(t)$ for corresponding moving targets.
For $0<D(t)<1/8$ the union where either distance is at most
$4D(t)$ costs $C D(t)^{\rdim-\alpha}$ using the two density bounds.
Outside, the mean value theorem gives a cost bounded by
\begin{equation}
 C D(t)\left(1+\int_{4D(t)}^1 r^{\rdim-\alpha-2}\dd r\right).
\end{equation}
Larger displacements use the force bound. This also proves the
same modulus for a single field. Thus on $[0,T]$
\begin{equation}\label{eq:osgood}
 D(t)\le C_T\delta^{1-\alpha/\rdim}
      +C_T\int_0^t\omega(D(u))\dd u .
\end{equation}
Here the free transport term is bounded by $\int_0^t D(u)\dd u$.
Let $H$ denote the right side of~\eqref{eq:osgood}, increasing
the first term by $\eta>0$. Since $\omega$ is nondecreasing,
$H'\le C_T\omega(H)$. Up to $H=1$ we get
\begin{align}
 \log\frac{1+\log(1/H(0))}{1+\log(1/H(t))}
 &=\int_{H(0)}^{H(t)}\frac{\dd r}{\omega(r)}\le C_T t,\notag\\
 D(t)&\le H(t)\le e^{1-e^{-C_Tt}}H(0)^{e^{-C_Tt}}.
\end{align}
For $H(0)$ sufficiently small this precludes $H=1$ through time
$T$. Letting $\eta\downarrow0$ and then $\delta\downarrow0$
proves stability without differentiating the data. In
particular in this case we may perform the angular cutoffs of Proposition~\ref{pr:continuum}
directly on $u_j$, since domination before normalization is enough.

\smallskip
\noindent\emph{Above Coulomb.} Now take $\alpha>\rdim-1$ and impose the second sum in~\eqref{eq:slabs}.
For smooth normalized approximations the quantity
\begin{equation}
 B(t)=\int_0^t(\|E_u\|_\infty+\|\nabla E_u\|_\infty)\dd u
\end{equation}
is uniformly bounded on a common short time interval.
Indeed up to $B(t)\le M$, the flow and its inverse are
$e^{t+M}$-Lipschitz. The argument of~\eqref{eq:densityP} gives
\begin{equation}\label{eq:lipV}
 \|\nabla\rho_{F_t}\|_\infty
 \le C e^{t+M}(1+M)^\rdim
        \sum_\nu\operatorname{Lip}_{D_\nu} F_0 .
\end{equation}
Move a derivative onto $\rho_{F_t}$ for the force at distances
less than one, with a smooth cutoff. At large distances use the
mass and the bounded derivative of the remaining kernel. Thus
$B'(t)\le C_{M,T}$ on $[0,T]$ while $B(t)\le M$. The same
argument restarts uniformly whenever $B$ is bounded.

We prove stability with this bound. For an unchanged initial
density $F_0^i$ the two transported densities differ, after
integrating in velocity, by at most $C_{M,T}D(t)$ in supremum
norm for $D(t)\le1$. Indeed, putting $Z_k=(\Phi^k_t)^{-1}(x,v)$,
we have $|Z_i-Z_j|\le e^{T+M}|\Phi^j_t(Z_j)-\Phi^i_t(Z_j)|$.
The velocity components on the segment between them belong to
$B(v,M)$. With $Q_\nu=\nu+[-1,1]^\rdim$, we obtain
\begin{align}
 \int |F_0^i(Z_i)-F_0^i(Z_j)|\dd v
 &\le e^{T+M}D(t)\sum_\nu\operatorname{Lip}_{D_\nu} F_0^i
        \int\ind_{\{\operatorname{dist}(v,Q_\nu)\le M\}}\dd v\notag\\
 &\le C e^{T+M}D(t)(1+M)^\rdim
             \sum_\nu\operatorname{Lip}_{D_\nu}F_0^i .
\end{align}
This bounds the force difference for the local part of the
kernel by its $L^1$ norm times $C_{M,T}D(t)$. For the remaining
smooth part $K_1$, returning to initial coordinates gives
\begin{equation}
 \left|\int(K_1(x-X^i_t(z))-K_1(x-X^j_t(z)))F_0^i(z)\dd z\right|
 \le \|\nabla K_1\|_\infty D(t).
\end{equation}
Together with~\eqref{eq:mass} this gives
\begin{equation}\label{eq:super}
 \|E^i_t-E^j_t\|_\infty
 \le C_{M,T}(\delta^{1-\alpha/\rdim}+D(t)).
\end{equation}
The same inequality holds for $D(t)>1$ by boundedness. Gronwall
now gives $D(T)\le C_{M,T}\delta^{1-\alpha/\rdim}$.
The field derivatives converge uniformly as well. A smooth
splitting at any $r\in(0,1)$ gives
\begin{equation}\label{eq:superder}
 \|\nabla E^i_t-\nabla E^j_t\|_\infty
 \le C_{M,T} r^{\rdim-\alpha}+C_r(\delta+D(t)).
\end{equation}
Indeed the inner part uses~\eqref{eq:lipV} and the differentiated
outer part is bounded Lipschitz. First take $i,j\to\infty$, then
$r\downarrow0$.

\smallskip
\noindent\emph{Passage to the limit.} Take the supremum of the times up to which all sufficiently late
normalized approximations exist smoothly with a common bound on
$P$ if $\alpha\le \rdim-1$, on $B$ otherwise. This time is positive
by the preceding estimates. On each closed interval below this
time the flows are uniformly Cauchy. Their inverses are uniformly
Cauchy too. Indeed the inverse modulus is uniform, by the same
reciprocal-modulus argument backwards for $\alpha\le \rdim-1$ and
the inverse Lipschitz bound otherwise. Indeed, writing $\Omega_T$
for a common modulus of the inverse maps and $\Psi_t^i=(\Phi_t^i)^{-1}$,
we have
\begin{align}
 |\Psi_t^i(z)-\Psi_t^j(z)|
 &\le\Omega_T(|\Phi_t^j(\Psi_t^j(z))-\Phi_t^i(\Psi_t^j(z))|)
 \le\Omega_T(D(T)).
\end{align}
The limits $\Phi_t,\Psi_t$ are mutually inverse by continuity and
uniform convergence. Both maps preserve volume. Indeed pullbacks of
compactly supported tests have common compact support since
$|V_t-v|\le P(T)$ and $|X_t-x-tv|\le TP(T)$. Hence
\begin{equation}
 \int \varphi(\Phi_t(z))\dd z
 =\lim_{i\to\infty}\int \varphi(\Phi_t^i(z))\dd z
 =\int\varphi(z)\dd z,\qquad \varphi\in C_c(\D),
\end{equation}
and similarly for $\Psi_t$. Set $f_t=f_0\circ\Psi_t$. For
$g\in C_c(\D)$ with modulus of continuity $\omega_g$, let $K_g$
be a common compact set containing the supports of $g\circ\Psi_t^i$
and $g\circ\Psi_t$ for all $t\le T$. Then
\begin{align}
 \|F_t^i-f_t\|_1
 &\le\|F_0^i-f_0\|_1+2\|f_0-g\|_1
    +\|g\circ\Psi_t^i-g\circ\Psi_t\|_1\notag\\
 &\le\|F_0^i-f_0\|_1+2\|f_0-g\|_1
    +|K_g|\omega_g(\|\Psi_t^i-\Psi_t\|_\infty).
\end{align}
Take the supremum in time, let $i\to\infty$, then approximate $f_0$
in $L^1$ by $g$. For any bounded Lipschitz function $H$ on the
path space the other convergence in~\eqref{eq:applimit} follows from
\begin{align}
 &\left|\int H(\Phi^i_\cdot(z))F_0^i(z)\dd z
       -\int H(\Phi_\cdot(z)) f_0(z)\dd z\right|\notag\\
 &\qquad\le\|H\|_\infty\|F_0^i-f_0\|_1+
   \operatorname{Lip} H\sup_{t\le T}\|\Phi^i_t-\Phi_t\|_\infty.
\end{align}
The common bound on the spatial densities passes to the limit.
By the splitting in~\eqref{eq:mass},
\begin{equation}
 \sup_{t\le T}\|E_t^i-\Force_\rs*\rho_{f_t}\|_\infty
 \le C_T\left(\sup_{t\le T}\|F_t^i-f_t\|_1\right)^{1-\alpha/\rdim}
 \longrightarrow0 .
\end{equation}
For $\alpha>\rdim-1$ the derivatives converge uniformly as well
by~\eqref{eq:superder}. Thus we may pass to the limit in the
integral equations for the flow. Differentiating a test function
along the limiting trajectories and integrating against $f_0$
gives~\eqref{eq:vp} in distributions.

For uniqueness, any solution in the stated class has bounded
force on compact time intervals. Its flow preserves volume, by
smoothing the field in space and using the common modulus above
for convergence of both the flows and the inverses. More explicitly,
on compact time intervals the smoothed fields have the same spatial
modulus and differ uniformly from the given field by at most that
modulus at the smoothing radius. Integrate as in~\eqref{eq:osgood},
or apply Gronwall in the Lipschitz case. The smoothed flows have
Jacobian one by zero divergence. Thus the comparison arguments
apply to two such solutions with $\delta=0$. For $\alpha\le \rdim-1$
one may let the initial error decrease to zero in~\eqref{eq:osgood}.
For $\alpha>\rdim-1$ use~\eqref{eq:super}. The estimates also show
independence of the approximation.

The supremum just defined is the maximal existence time in this
class. Indeed if the limiting solution existed through a larger
closed interval, compare each approximation on that interval up
to the first time its $P$ or $B$ exceeds by one the bound for
the solution. In the first case convergence of the velocities
excludes this exit by~\eqref{eq:osgood}. In the second case
\eqref{eq:super} and~\eqref{eq:superder} exclude it. The latter
estimate applies to the limiting density by the Lipschitz
argument of~\eqref{eq:lipV}, using weak derivatives. Smooth
continuation excludes an earlier endpoint. This proves the claim,
and~\eqref{eq:life} follows from~\eqref{eq:globalP},
\eqref{eq:inversecube} and the estimate for $\rs=0$. For smooth compactly supported data we may
use the constant approximation, so this agrees with the smooth
lifespan.

\subsection{Identification of weak solutions}\label{sec:weak}
We return to the assumptions of Corollary~\ref{cor:weak}, with $F=K*\rho_f$. We give the details for measure solutions. The proof uses the
logarithmic transportation cost of Seis~\cite[Section~3]{Seis}.
Write $g$ for the given solution, $G$ for its force, $b(z)=(v,G(x))$
and $\rho_g$ for its spatial marginal. We work on a common compact
interval of existence. For $h=g-f$ we have
\begin{equation}\label{eq:diffweak}
 \partial_t h+\operatorname{div}(b h)=S,\qquad
 S=(F-G)\cdot\nabla_v f,\qquad
 \|S_t\|_1\le C\|h_t\|_{\TV}.
\end{equation}
Indeed $m_t(x)=\int|\nabla_v f_t(x,v)|\dd v$ is bounded in
$L^1\cap L^\infty$ by~\eqref{eq:weight} and the weighted bounds.
Since $F-G$ is minus the convolution of $K$ with the spatial
marginal of $h$, we have
\begin{align}
 \|S_t\|_1
 &\le\int_\D\left(\int |K(x-y)|m_t(x)\dd x\right)
                               |h_t|(\dd y\dd w)\notag\\
 &\le C(\|m_t\|_1+\|m_t\|_\infty)\|h_t\|_{\TV}.
\end{align}
We claim
\begin{equation}\label{eq:tvest}
 \tfrac12\|h_t\|_{\TV}\le\int_0^t\|S_u\|_1\dd u .
\end{equation}

For $\rdim\ge3$ set $J(x)=|x|^{-\rs-2}\ind_{\{|x|\le2\}}$ and
$B_t=C(1+J*\rho_g)$. We have
\begin{equation}\label{eq:pointwise}
 |G_t(x)|\le B_t(x),\qquad
 |b_t(z)-b_t(z')|\le |z-z'|(B_t(x)+B_t(x'))
\end{equation}
where the right side is finite. Indeed the corresponding difference
bound for $K$ follows from~\eqref{eq:K} by the mean value theorem
when the arguments differ by less than half the smaller radius,
and directly by size otherwise. With $p$ as in~\eqref{eq:spatial},
write $q=p/(2p-2)$, so $(\rs+2)q<\rdim$ and
$1/q+1/p=1+1/p'$, where $p'=p/(p-1)$. Thus $J\in L^q$. For any
probability measure $\nu$ on space we obtain
\begin{align}
 \int B_t\dd((\rho_g+\rho_f)*\nu)
 &\le C+C\|J*\rho_g\|_{p'}\|(\rho_g+\rho_f)*\nu\|_p\notag\\
 &\le C+C\|J\|_q\|\rho_g\|_p(\|\rho_g\|_p+\|\rho_f\|_p)\notag\\
 &\le C'(1+\|\rho_g(t)\|_p^2)=:A_t .
\end{align}
In particular we may take $\nu=\delta_0$. In dimension two take instead
$B_t=1+\|G_t\|_{W^{1,\infty}}$ and $A_t=2B_t$. In particular
$A\in L^1$. Let $\chi$ be a smooth nonnegative cutoff equal to
one on the unit ball and zero outside the ball of radius two.
Test the equation with $\chi(x/R)\psi_n(v)$, where
$\psi_n(v)=\langle v\rangle\chi(v/n)$. Since
$\|\nabla\psi_n\|_\infty\le C$, we obtain
\begin{align}
 \int\chi(x/R)\psi_n(v)\dd g_t
 &\le\int\chi(x/R)\psi_n(v)\dd f_0
    +\frac{C(1+n)^2t}R+C\int_0^t\!\!\int|G_u|\dd\rho_g(u)\dd u .
\end{align}
Let $R\to\infty$ for fixed $n$ and then use Fatou's lemma as
$n\to\infty$. Thus
\begin{equation}
 \int\langle v\rangle\dd g_t\le
 \int\langle v\rangle\dd f_0+C\int_0^t A_u\dd u.
\end{equation}
In particular $bh$ has integrable total variation in time.

Convolve~\eqref{eq:diffweak} in phase space with a smooth probability
kernel $\eta_\epsilon$ supported in the ball of radius $\epsilon$,
denoting convolution by a subscript $\epsilon$. Write
$\nu_\epsilon$ for its spatial marginal. By~\eqref{eq:pointwise}
and $|h|\le g+f$,
\begin{align}
 \|(b h)_\epsilon-b h_\epsilon\|_1
 &\le\iint\eta_\epsilon(z-z')|b(z')-b(z)|\dd z\,|h|(\dd z')\notag\\
 &\le\epsilon\int B_t\dd(\rho_g+\rho_f)
    +\epsilon\int B_t\dd((\rho_g+\rho_f)*\nu_\epsilon)\notag\\
 &\le 2\epsilon A_t.
\end{align}
For $\delta>0$ put $L=\log(1+1/\delta)$ and let $D(t)$ be the
optimal transportation cost between $g_\epsilon$ and $f_\epsilon$
for the bounded distance
\begin{equation}
 d_\delta(z,z')=L^{-1}\log(1+\min(|z-z'|,1)/\delta).
\end{equation}
By Kantorovich--Rubinstein duality~\cite[Particular Case~5.16]{Villani}
it is the supremum of $\int\varphi h_\epsilon$ over functions with
$|\varphi(z)-\varphi(z')|\le d_\delta(z,z')$, normalized to vanish
at zero. The supremum is attained by local compactness, and the
minimum over plans by tightness. Since $h_\epsilon$ is absolutely
continuous in $L^1$ by the mollified equation, $D$ is absolutely
continuous. At a time of differentiability of both, $D'=\int
\varphi\,\partial_t h_\epsilon$ for any optimizer at this time,
by testing at neighboring times with that same function. Indeed,
the difference between $D$ and the integral with the optimizer
held fixed has a minimum of zero at the time in question.

For an optimal plan $\pi$, $\varphi(z)-\varphi(z')=d_\delta(z,z')$
almost everywhere for $\pi$. Both gradients exist there up to a
null set by absolute continuity of the marginals. Translating both
points together and then varying one point gives
\begin{equation}
 \nabla\varphi(z)=\nabla\varphi(z'),\qquad
 |\nabla\varphi(z)|\le \frac1{L(\delta+|z-z'|)} .
\end{equation}
At the corner of the cost the same bound follows from its one-sided
slopes. Integrating the mollified equation against $\varphi$ is
legitimate by bounded Lipschitz approximation and integrability
of the flux. The saturation identity and the two marginal
conditions give
\begin{align}
 \int\nabla\varphi\cdot b h_\epsilon\dd z
 &=\iint\nabla\varphi(z)\cdot(b(z)-b(z'))\dd\pi(z,z')\notag\\
 &\le\frac1L\iint\frac{|z-z'|}{\delta+|z-z'|}
        (B_t(x)+B_t(x'))\dd\pi(z,z')
 \le\frac{A_t}L.
\end{align}
Using $\|\varphi\|_\infty\le1$ and $\|\nabla\varphi\|_\infty\le
1/(\delta L)$ for the two remaining terms, we find
\begin{align}
 D'(t)&=\int\varphi S_\epsilon\dd z+
  \int\nabla\varphi\cdot((bh)_\epsilon-bh_\epsilon)\dd z
   +\int\nabla\varphi\cdot b h_\epsilon\dd z\notag\\
 &\le\|S_t\|_1+\frac{A_t}L(1+2\epsilon/\delta).
\end{align}
Let $D_\delta(t)$ denote the cost for $g_t,f_t$ themselves. Coupling
each measure to its mollification by the translation defining the
convolution gives $|D_\delta(t)-D(t)|\le2\epsilon/(\delta L)$.
Integrate from $D(0)=0$ and let $\epsilon\downarrow0$ to obtain
\begin{equation}
 D_\delta(t)\le\int_0^t\|S_u\|_1\dd u+
               \frac1L\int_0^t A_u\dd u.
\end{equation}
For $a=\min(|z-z'|,1)$ the quotient
$\log(1+a/\delta)/\log(1+1/\delta)$ increases to $\ind_{\{a>0\}}$
as $\delta\downarrow0$. Indeed it is the average of the increasing
function $a(1+r)/(1+ar)$ on $[0,1/\delta]$ against $\dd r/(1+r)$.
Take minimizing plans $\pi_n$ for $\delta_n\downarrow0$ converging
narrowly along a subsequence to $\pi_*$, by tightness of the fixed
marginals. For every $\delta>0$,
\begin{align}
 \liminf_n D_{\delta_n}(t)
 &\ge\lim_n\iint d_\delta\dd\pi_n=\iint d_\delta\dd\pi_*,\notag\\
 \liminf_n D_{\delta_n}(t)
 &\ge\pi_*\{z\ne z'\}\ge\tfrac12\|g_t-f_t\|_{\TV},
\end{align}
by monotone convergence and the fact that the diagonal part is
dominated by both marginals. Indeed their largest common part is
$(g_t+f_t-|g_t-f_t|)/2$, and coupling it identically attains this
lower bound on the mass off the diagonal. Since $L\to\infty$, this
proves~\eqref{eq:tvest}. Gronwall now identifies $g_t=f_t$.

Finally, for $\rdim\ge3$ let $P(t)$ denote the supremum of the absolute
velocity increments from time zero up to $t$. As before
$\|\rho_f(t)\|_\infty\le C(1+P(t))^\rdim$. Split the convolution at
$R=(1+P(t))^{-p}$. Since $\rho_f=\rho_g$ on the common
interval, H\"older gives, with $p'=p/(p-1)$,
\begin{align}
 \|F_t\|_\infty
 &\le C+C(1+P)^\rdim R^{\rdim-1-\rs}
  +C\|\rho_g\|_p\left(\int_R^1 u^{\rdim-1-(\rs+1)p'}\dd u\right)^{1/p'} .
\end{align}
If $\rdim<(\rs+1)p'$ the last factor is at most
\begin{equation}
 C R^{\rdim/p'-\rs-1}
 = C(1+P)^{\rdim-p(\rdim-1-\rs)}
 \le C(1+P),
\end{equation}
by~\eqref{eq:spatial}. The inner term has the same power of $1+P$.
When $\rdim=(\rs+1)p'$ the factor is $(p\log(1+P))^{1/p'}$,
and when $\rdim>(\rs+1)p'$ it is bounded. In all cases,
\begin{equation}
 \|F_t\|_\infty\le C(1+\|\rho_g(t)\|_p)(1+P(t)).
\end{equation}
Gronwall bounds $P$ through $T$. The continuation criteria apply
in both cases, proving Corollary~\ref{cor:weak}.

\subsection{Smooth solutions for the full range of potentials}\label{sec:local}
We finally give the local theory used in Sections~\ref{sec:compare} and~\ref{sec:entropy}. We allow also $\rdim=1$ for $\rs>0$. When $\rdim-1\le \rs<\rdim$, estimating the highest derivative of the force by
absolute values before integrating in velocity would lose a
derivative. We use averaging along a short characteristic segment.
Compare Chaub~\cite{Chaub} on the torus and Choi and Jeong~\cite{CJ}
for the Vlasov--Riesz system.

\begin{lemma}\label{lem:local}
For $0<\rs<\rdim$, or $\rs=0$ and $\rdim\ge2$, smooth compactly supported or
Schwartz initial probability densities have a unique local smooth
rapidly decreasing solution. Compactly supported data remain
compactly supported locally uniformly in time. For any fixed finite
interval containing zero the solution exists on that interval for
sufficiently small coupling, and the characteristics converge
uniformly to free ones as the coupling tends to zero. On that interval the densities converge locally uniformly with every fixed number of derivatives to the free transport of the initial datum. For compactly supported data a finite endpoint of smooth existence requires divergence of the support radius or of the spatial $C^6$ norm of the force.
\end{lemma}
\begin{proof}
Fix $m\ge6$ and $L>2\rdim+4$. Let $A$ be the supremum norm of the
phase derivatives of $f$ through order $m-1$ multiplied by
$\langle z\rangle^L=(1+|z|^2)^{L/2}$ and $B$ the corresponding
norm of the spatial derivatives of $\rho$ through order $m$ with
weight $\langle x\rangle^{L-\rdim}$. We first convolve the potential
with a nonnegative smooth mollifier $\chi_\epsilon$ supported in
a ball of radius $\epsilon\le1$. For fixed $\epsilon$ the
regularized force and its derivatives are bounded. Iteration of
the characteristic equations with the preceding pushforward as
source is a contraction on short intervals in supremum distance
from free trajectories. Indeed the change of the force along two
families is at most twice the Lipschitz constant times the
supremum position difference. This gives global regularized flows
by iteration, smooth by differentiation.

Bootstrap $A+B\le M$. Write $F$ for the unmultiplied regularized
field, so the acceleration is $\lambda F$. With $\chi$ a smooth
cutoff to the unit ball, for $|\beta|\le m-1$ we have
\begin{align}
 \partial^\beta F
 &=- (\chi\g_\rs)*\chi_\epsilon*\nabla\partial^\beta\rho
   -\nabla\partial^\beta((1-\chi)\g_\rs)*\chi_\epsilon*\rho,\notag\\
 \|\partial^\beta F\|_\infty
 &\le \|\chi\g_\rs\|_1\|\nabla\partial^\beta\rho\|_\infty
 +\|\nabla\partial^\beta((1-\chi)\g_\rs)\|_\infty\|\rho\|_1
 \le C B .
\end{align}
The phase weights at the ends of a characteristic segment are
comparable by bounded acceleration. Write $Z_{u,t}=(X_{u,t},V_{u,t})$
for the phase at $u$ with terminal phase $(x,v)$ at $t$ and
$D_t=\partial_t+v\cdot\nabla_x+\lambda F\cdot\nabla_v$. Then
\begin{align}
 D_t(\partial_x^\beta\partial_v^\gamma f)
 &=-\sum_{i:\gamma_i>0}\gamma_i
          \partial_x^{\beta+e_i}\partial_v^{\gamma-e_i}f\notag\\
 &\quad-\lambda\sum_{0<|\eta|,\ \eta\le\beta}
    \binom\beta\eta\partial_x^\eta F\cdot
                  \nabla_v\partial_x^{\beta-\eta}\partial_v^\gamma f .
\end{align}
The first sum and the terms with $|\eta|=1$ act linearly on the
vector of all phase derivatives of order $|\beta|+|\gamma|$. For
$|\beta|+|\gamma|\le m$ and $2\le|\eta|\le m-1$ the phase
derivative on the right has order at most $m-1$, so these terms
cost at most $|\lambda| C_M\langle z\rangle^{-L}$. The only
remaining terms have $|\eta|=|\beta|=m$.

Let $U(t,u)$ be the propagator of the order $m$ linear system
along $Z_{r,t}$, with coefficient matrix $C(r)$ consisting of
the free terms and entries linear in $\lambda\nabla F_r(X_{r,t})$.
On a short interval we have
\begin{align}
 \|U(t,u)\|&\le\exp\!\left(C_m\int_u^t
                  (1+|\lambda|\|\nabla F_r\|_\infty)\dd r\right),\notag\\
 D_v U(t,u)&=\int_u^t U(t,r)D_v C(r) U(r,u)\dd r,\notag\\
 \|D_v C(r)\|&\le C_m |\lambda|\|\nabla^2F_r\|_\infty
                                  \|D_v X_{r,t}\|.
\end{align}
Solve by variation of constants, project onto pure spatial
derivatives and integrate in terminal velocity. The terms of
order $m$ on the field then require estimating, componentwise,
\begin{equation}\label{eq:regularavg}
 \int a(v)\,(-\nabla\g_\rs*b)(X_{u,t}(x,v))\dd v,\qquad
 b=\chi_\epsilon*\partial^\beta\rho_u .
\end{equation}
Here $X_{u,t}$ is the position at $u$ with terminal phase $(x,v)$.
Both the amplitude $a$ and its first derivatives are bounded by
$C_M\langle(x,v)\rangle^{-L}$, by the first two phase derivatives
of $f$, the variation of the flow and the propagator bound.

Write $\tau=t-u$, $Q_u=D_vX_{u,t}$ and $R_u=D_v^2X_{u,t}$.
Twice integrating the characteristic equations gives
\begin{align}
 Q_u&=-\tau I+\lambda\int_u^t(r-u)\nabla F_r(X_{r,t}) Q_r\dd r,\notag\\
 R_u&=\lambda\int_u^t(r-u)
   \big(\nabla F_r(X_{r,t})R_r+
      \nabla^2 F_r(X_{r,t})[Q_r,Q_r]\big)\dd r.
\end{align}
In particular, with $q=\sup_{u\le r<t}\|Q_r\|/(t-r)$, we have
\begin{align}
 q&\le1+C|\lambda| M q\tau^2/6,\notag\\
 \|Q_u+\tau I\|&\le C|\lambda| M q\tau^3/6,\notag\\
 \sup_{u\le r\le t}\|R_r\|
 &\le C|\lambda| M\left(\frac{\tau^2}2\sup_{u\le r\le t}\|R_r\|
                            +\frac{q^2\tau^4}{12}\right).
\end{align}
Thus, if $C|\lambda|M\tau^2$ is sufficiently small, $q\le2$ and
\begin{equation}
 \|Q_u^{-1}\|\le2/\tau,\qquad
 \|D_vQ_u^{-1}\|\le\|Q_u^{-1}\|^2\|R_u\|\le C|\lambda|M\tau^2 .
\end{equation}

Take $0<\tau\le1$ and set $g_1(y)=\chi(y/\tau)\g_\rs(y)$,
$g_2=\g_\rs-g_1$. In the inner convolution in~\eqref{eq:regularavg}
write $H=g_1*b$. The chain rule gives
$\partial_i H(X_{u,t})=(Q_u^{-1} e_i)\cdot\nabla_v(H(X_{u,t}))$.
Thus, first introducing a velocity cutoff and then removing it
by decay,
\begin{align}
 -\int a(v)\partial_i H(X_{u,t})\dd v
 &=\int H(X_{u,t})\operatorname{div}_v(a(v)Q_u^{-1}e_i)\dd v,\notag\\
 \left|\int a(v)\partial_i H(X_{u,t})\dd v\right|
 &\le\frac{C_M}\tau\|g_1\|_1\|b\|_\infty
                        \int\langle(x,v)\rangle^{-L}\dd v\notag\\
 &\le C_M B(u)\langle x\rangle^{\rdim-L}
                   \tau^{\rdim-\rs-1}(1+|\log\tau|).
\end{align}
For the outer convolution the derivative on the cutoff is supported
on $\tau\le |y|\le2\tau$. Since $\|b\|_1+\|b\|_\infty\le C B(u)$,
\begin{align}
 \|\nabla g_2*b\|_\infty
 &\le C\|b\|_1+C\|b\|_\infty\bigg(
   \frac1\tau\int_{\tau\le|y|\le2\tau}|\g_\rs(y)|\dd y+
                      \int_\tau^1 r^{\rdim-\rs-2}\dd r\bigg).
\end{align}
Multiply by $\int |a(v)|\dd v\le C_M\langle x\rangle^{\rdim-L}$
and add the two estimates. After multiplication by the spatial
weight,~\eqref{eq:regularavg} is bounded by
\begin{equation}
 C_M B(u)\left(1+\tau^{\rdim-\rs-1}(1+|\log\tau|)
                +\int_\tau^1 r^{\rdim-\rs-2}\dd r\right)
 \le C_{M,\sigma} B(u)\tau^{-\sigma}
\end{equation}
for $\max(0,1+\rs-\rdim)<\sigma<1$. We used $\|b\|_1\le C B(u)$ for
the far part. The logarithm in the second term allows $\rs=0$.

To close the estimates on a prescribed interval of length $T$,
first take $M$ larger than four times the homogeneous bounds
obtained from the initial derivatives through order $m$, with
acceleration and its first derivative bounded by one. These bounds
come from the first-order variation system at each derivative
order and weight comparison, and depend only on $m,L,T$ and the
data. Now choose $\lambda$ small so that
$\lambda C M(1+T)^2$ is small. The inverse matrix estimate then
holds on this entire interval by the integrated variation equation,
using the cutoff radius $\min(1,\tau)$. Denoting the sum of
the homogeneous bounds by $H_{m,L,T}$, we obtain for $0\le t\le T$
\begin{align}
 A(t)+B(t)
 &\le H_{m,L,T}+|\lambda| C_{M,T}
       \int_0^t(1+(t-u)^{-\sigma})\dd u\notag\\
 &\le H_{m,L,T}+|\lambda| C_{M,T}
        \left(T+\frac{T^{1-\sigma}}{1-\sigma}\right)<M/2
\end{align}
for sufficiently small $|\lambda|$. For fixed coupling take $T\le1$
small instead. Under $T(1+|\lambda| C M)\le1$, both the exponential
bound for the propagators and the weight comparison are bounded
independently of $M$. Choose $M$ using these homogeneous bounds and
then decrease $T$ for the inhomogeneous terms.

Higher orders follow by induction on this same interval.
At a new order the highest derivative of the field multiplies a
bounded first derivative of the density in phase space and the
next highest multiplies a bounded second derivative. In estimating
the new $A$ the highest field derivative uses only the new $B$,
linearly. All coefficients of~\eqref{eq:regularavg} are bounded
by lower orders. Thus, denoting the new sum by $Y=A+B$, we have
\begin{align}
 Y(t)&\le C_0+C_1\int_0^t(1+(t-u)^{-\sigma})Y(u)\dd u,\notag\\
 \sup_{a\le t\le a+h}Y(t)
 &\le C_0+C_1\left(T+\frac{T^{1-\sigma}}{1-\sigma}\right)
                                  \sup_{0\le t\le a}Y(t)\notag\\
 &\qquad+C_1\left(h+\frac{h^{1-\sigma}}{1-\sigma}\right)
                                  \sup_{a\le t\le a+h}Y(t)
\end{align}
for $a+h\le T$. Choose $h$ to make the last coefficient at most
$1/2$ and absorb successively. Higher weights follow by transport
using these field bounds.

Write $f^\epsilon$ for the regularized solutions. The equation
bounds $\partial_t\partial_z^\beta f^\epsilon$ locally uniformly
for every $\beta$. Thus a subsequence converges locally uniformly
with all phase derivatives to some $f$. For every $k$ the higher
weight bounds give
\begin{equation}
 \sup_{t\le T}\sum_{|\beta|\le k}
 \|\langle z\rangle^L\partial_z^\beta(f^\epsilon_t-f_t)\|_\infty
 \longrightarrow0 .
\end{equation}
Indeed outside $|z|\le R$ the bound with weight $L+1$ costs
$C_k/R$. Integration in velocity gives the corresponding limit
for $\rho^\epsilon-\rho$ with weight $L-\rdim$. Hence, for every
$\beta$, uniformly in time,
\begin{align}
 \|\chi_\epsilon*\partial^\beta\rho^\epsilon-
                              \partial^\beta\rho\|_{L^1\cap L^\infty}
 &\le\|\partial^\beta(\rho^\epsilon-\rho)\|_{L^1\cap L^\infty}
 +\epsilon\|\nabla\partial^\beta\rho\|_{L^1\cap L^\infty}
 \longrightarrow0.
\end{align}
Splitting the potential at unit radius as above gives convergence
of the fields with every spatial derivative. Passing to the limit
in the time integral of the equation and then differentiating it
gives a smooth solution. The uniform acceleration bound preserves
compact support on bounded intervals for compact initial data.
For small coupling we have
\begin{equation}
 \sup_{\substack{z\in\D\\0\le t\le T}}|V_t-v|\le C_T|\lambda|,\qquad
 \sup_{\substack{z\in\D\\0\le t\le T}}|X_t-x-tv|\le C_T T|\lambda|.
\end{equation}
The same compactness argument as $\lambda\to0$ gives convergence
of the densities with their derivatives, since every limit solves
the free transport equation.

If the support and the force through order six stay bounded,
the differentiated transport equations above, used successively
through order six, bound the phase derivatives through order six.
In particular $A,B$ for $m=6$ and the order-six initial phase
derivatives needed in the homogeneous estimate at a restart are
uniformly bounded. Thus the local time obtained above is uniform,
and higher derivatives are propagated on that same interval.
Restarting sufficiently close to the endpoint gives continuation.

Finally let $f^1,f^2$ be two solutions agreeing at time $a$, and
use the flow of the first. With $b_u=\rho^1_u-\rho^2_u$ we have
\begin{align}
 b_t(x)
 &=-\lambda\int_a^t\!\!\int
  (-\nabla\g_\rs*b_u)(X_{u,t})\cdot\nabla_v f^2_u(Z_{u,t})\dd v\dd u,
 \notag\\
 \|\langle x\rangle^{L-\rdim} b_t\|_\infty
 &\le C\int_a^t (1+(t-u)^{-\sigma})
            \|\langle x\rangle^{L-\rdim} b_u\|_\infty\dd u .
\end{align}
Indeed the proof of the estimate for~\eqref{eq:regularavg} uses
only $\|b_u\|_1+\|b_u\|_\infty$ after integration by parts.
On sufficiently short intervals the time integral of the kernel,
including $C$, is less than $1/2$. Taking a supremum gives $b=0$,
hence equality by transport. Repeat on successive intervals.
Time reversal gives the other direction.
\end{proof}

\begin{remark}\label{rem:stability}
We give the stability assertion used in Section~\ref{sec:scatter}. On a fixed
finite interval of smooth existence for compact data, an added
external field tending uniformly to zero with its spatial derivatives
of every fixed order gives convergence of the densities and of the
characteristics on the support. To see this, bootstrap the phase
norm through order five and the spatial density norm through order
six within one of the reference norms, with supports inside a fixed
larger ball. The time length needed for invertibility of
$D_v X_{u,t}/(t-u)$ is bounded below by a constant depending only
on these low bounds. Subdivide into finitely many intervals of
this length. On the first, up to exit, the higher-order convolution
argument gives bounds at \emph{every} fixed order starting with the
smooth data. On the next, the initial phase derivatives of any
order $j$ are available from the preceding estimate at order $j+1$.
This is a finite induction on the intervals and does not require
an estimate of the top phase derivative by the density of the same
order. Equivalently one can start with as many additional orders as
there are intervals. To exclude a first exit, suppose along a
sequence that the exit times $t_j$ converge to some $t_*\in[0,T]$.
Denote the perturbed densities and external fields by $f^j$ and
$G^j$. Extend $f^j$ constantly after $t_j$ for the compactness
argument. The bounds just obtained, together with the equation,
give compactness uniformly in time through six phase derivatives
on the common support ball. Every subsequential limit agrees with
$f$ up to $t_*$ by uniqueness on $[0,t_*)$ and continuity, also
when $t_*=0$ by the initial condition. In particular
\begin{align}
 \sup_{t\le t_j}\|f_t^j-f_t\|_{C^6}
 &\longrightarrow0,\notag\\
 \sup_{t\le t_j}\|\lambda(F_t^j-F_t)+G_t^j\|_\infty
 &\le C\sup_{t\le t_j}\|f_t^j-f_t\|_{C^1}
       +\sup_{t\le T}\|G_t^j\|_\infty\longrightarrow0.
\end{align}
For the first limit one can take times of maximal difference
and extract a convergent subsequence with limit at most $t_*$.
The second follows by splitting the potential at unit radius.
For trajectories from the same point, Gronwall gives
\begin{equation}
 \sup_{t\le t_j}|Z_t^j-Z_t|
 \le T e^{T(1+|\lambda|\sup_{t\le T}\|\nabla F_t\|_\infty)}
       \sup_{t\le t_j}\|\lambda(F_t^j-F_t)+G_t^j\|_\infty .
\end{equation}
This excludes exit by either the norms or the support. The argument applies
also to fields given only on a fixed neighborhood of the reference
support by a smooth cutoff there. The same continuation argument
gives continuous dependence for smooth data varying in a common
compact set with convergence of all derivatives.
\end{remark}


\begin{thebibliography}{DGR26}

\bibitem[BD85]{BD}
Claude Bardos and Pierre Degond.
\href{https://www.numdam.org/item/AIHPC_1985__2_2_101_0/}{Global existence for the Vlasov--Poisson equation in 3 space variables with small initial data}.
\emph{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire}, 2(2):101--118, 1985.

\bibitem[BH77]{BH}
W.~Braun and K.~Hepp.
\href{https://doi.org/10.1007/BF01611497}{The Vlasov dynamics and its fluctuations in the $1/N$ limit of interacting classical particles}.
\emph{Comm. Math. Phys.}, 56(2):101--113, 1977.

\bibitem[BDJ26]{BDJ}
Didier Bresch, Mitia Duerinckx, and Pierre-Emmanuel Jabin.
\href{https://arxiv.org/abs/2402.04695v3}{A duality method for mean-field limits with singular interactions}.
arXiv:2402.04695v3.

\bibitem[Cha22]{Chaub}
Thomas Chaub.
\href{https://arxiv.org/abs/2202.07287}{Local well-posedness for a class of singular Vlasov equations}.
arXiv:2202.07287.

\bibitem[CJ22]{CJ}
Young-Pil Choi and In-Jee Jeong.
\href{https://arxiv.org/abs/2201.12988}{Well-posedness and singularity formation for Vlasov--Riesz system}.
arXiv:2201.12988.

\bibitem[DGR26]{DGR}
Matias G.~Delgadino, Rishabh Gvalani, and Matthew Rosenzweig.
\href{https://arxiv.org/abs/2609.02743}{Sharp mean-field estimates for diffusive log/Riesz gases in the Hilbert--Schmidt regime}.
arXiv:2609.02743.

\bibitem[Dob79]{Dob}
R.~L.~Dobrushin.
\href{https://doi.org/10.1007/BF01077243}{Vlasov equations}.
\emph{Funct. Anal. Appl.}, 13(2):115--123, 1979.

\bibitem[DJ26a]{DJlin}
Mitia Duerinckx and Pierre-Emmanuel Jabin.
\href{https://arxiv.org/abs/2605.28979}{Singular mean-field limits for fluctuations around equilibrium}.
arXiv:2605.28979.

\bibitem[DJ26b]{DJ}
Mitia Duerinckx and Pierre-Emmanuel Jabin.
\href{https://arxiv.org/abs/2608.04104v3}{A duality method for mean-field limits with singular interactions: The 2D Vlasov--Poisson equation and fluctuations}.
arXiv:2608.04104v3.

\bibitem[FHP26]{FHP}
Manuela Feistl-Held and Peter Pickl.
\href{https://doi.org/10.1007/s10955-026-03687-y}{On the mean-field limit for the Vlasov--Poisson system}.
\emph{J. Stat. Phys.}, 193, Paper No.~129, 2026.

\bibitem[HJ15]{HJ}
Maxime Hauray and Pierre-Emmanuel Jabin.
\href{https://doi.org/10.24033/asens.2261}{Particle approximation of Vlasov equations with singular forces: propagation of chaos}.
\emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4), 48(4):891--940, 2015.

\bibitem[JW16]{JW}
Pierre-Emmanuel Jabin and Zhenfu Wang.
\href{https://arxiv.org/abs/1511.03769}{Mean field limit and propagation of chaos for Vlasov systems with bounded forces}.
\emph{J. Funct. Anal.}, 271(12):3588--3627, 2016.

\bibitem[Kat26]{Kat}
Emmanouil Katriadakis.
\href{https://arxiv.org/abs/2609.09512v2}{Global well-posedness for the four-dimensional repulsive Vlasov--Poisson system and for Vlasov--Riesz equations}.
arXiv:2609.09512v2.

\bibitem[LP17]{LP}
Dustin Lazarovici and Peter Pickl.
\href{https://doi.org/10.1007/s00205-017-1125-0}{A mean field limit for the Vlasov--Poisson system}.
\emph{Arch. Ration. Mech. Anal.}, 225(3):1201--1231, 2017.
\href{https://arxiv.org/abs/1502.04608}{arXiv:1502.04608}.

\bibitem[Lie83]{Lieb}
Elliott H.~Lieb.
Sharp constants in the Hardy--Littlewood--Sobolev and related inequalities.
\emph{Ann. of Math.} (2), 118(2):349--374, 1983.

\bibitem[Loe06]{Loe}
Gr\'egoire Loeper.
\href{https://arxiv.org/abs/math/0504140}{Uniqueness of the solution to the Vlasov--Poisson system with bounded density}.
arXiv:math/0504140.

\bibitem[NN26]{NN}
Phan Thành Nam and Toan T.~Nguyen.
\href{https://arxiv.org/abs/2611.25687}{Propagation of chaos with singular potentials: A weighted duality approach}.
arXiv:2611.25687.

\bibitem[Pfa92]{Pfa}
Klaus Pfaffelmoser.
\href{https://doi.org/10.1016/0022-0396(92)90033-J}{Global classical solutions of the Vlasov--Poisson system in three dimensions for general initial data}.
\emph{J. Differential Equations}, 95(2):281--303, 1992.

\bibitem[Sei17]{Seis}
Christian Seis.
\href{https://doi.org/10.1016/j.anihpc.2017.01.001}{A quantitative theory for the continuity equation}.
\emph{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire}, 34(7):1837--1850, 2017.

\bibitem[Ser20]{Ser}
Sylvia Serfaty.
\href{https://arxiv.org/abs/1803.08345}{Mean field limit for Coulomb-type flows}.
\emph{Duke Math. J.}, 169(15):2887--2935, 2020.
With an appendix by Mitia Duerinckx and Sylvia Serfaty.

\bibitem[Ser18]{Serre}
Denis Serre.
\href{https://arxiv.org/abs/1803.02641}{Compensated integrability. Applications to the Vlasov--Poisson equation and other models in mathematical physics}.
arXiv:1803.02641.

\bibitem[Vil09]{Villani}
C\'edric Villani. \emph{Optimal transport. Old and new}.
Grundlehren der mathematischen Wissenschaften, vol.~338,
Springer, Berlin, 2009.

\bibitem[WZ26]{WZ}
Zhenfu Wang and Xianliang Zhao.
\href{https://arxiv.org/abs/2609.00867}{Uniform partition-function estimates for Coulomb modulated energy at all positive temperatures}.
arXiv:2609.00867.

\end{thebibliography}
\end{document}